\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={A Planar Hard-Sphere Boltzmann Gas Follows Euler's Equations Until the First Shock, However Far From Local Equilibrium It Starts},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Sph}{\mathbb{S}^2}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\,\mathrm{d}}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Far-from-equilibrium gases follow Euler's equations]{A Planar Hard-Sphere Boltzmann Gas Follows Euler's Equations Until the First Shock, However Far From Local Equilibrium It Starts}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25783827}{December 30, 2026, 09:25 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/ZCDNX.RMSDN}{mathpreprints.org/ZCDNX.RMSDN}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
If the mean free path $\varepsilon$ of a gas is small, the equations of Euler should describe it until a shock appears. This is a part of Hilbert's sixth problem. For the Boltzmann equation and smooth flows it is known for data that are close to a local Maxwellian. How much must one know about the gas at the beginning? We consider hard spheres, with one space and three velocity variables, and flows of any size with velocities in the direction of the space variable that are smooth on $[0,T]$, without vacuum and constant far away. We give two answers. First, the gas may start far from local equilibrium. Let the datum be smooth in space, but possibly far from every Maxwellian at each point of a bounded interval outside of which the gas is in equilibrium. Then after a time of the order $\varepsilon|\log\varepsilon|$ the gas follows the flow that starts with the density, velocity and temperature of the datum, uniformly in space and in a weighted supremum norm in the velocity. Nothing has to be small except $\varepsilon$. Second, for rough data small entropy is enough. The entropy of the gas relative to the flow is on $[0,T]$ at most $C(H_0+\varepsilon^2)$, where $H_0$ is its value at the time zero and $C$ depends only on the flow. The method of relative entropy would give such a bound if one could control the heat flux. To our knowledge this needed until now an assumption on the solution or stronger ones on the data. Here the data may contain dense drops, holes and beams of fast particles. The order is exact: on $[0,T]$ no solution stays closer than $c(H_0+\varepsilon^2)$ to a nonconstant flow, if $\varepsilon$ is small. With a weaker rate the flow may have contact discontinuities of any strength, and the limit holds for all Riemann problems with velocities in this direction and without shocks and vacuum, on bounded time intervals. A rarefaction wave of any strength without vacuum, even one that starts from a jump, absorbs every disturbance with finite norm and entropy, however large: for fixed $\varepsilon$ the solution converges to the wave for large times, uniformly in space. All data are bounded with velocity decay of an order larger than six, and in the second answer this need not be uniform in $\varepsilon$. The proof uses an exact identity for the entropy relative to the flow, with the temperature of the flow as a weight and in the mass coordinate of the gas. For every velocity distribution, however dense, hot or cold, the entropy production and the frequency of the collisions control the flux of entropy. And dense gas has few collisions, because it flies apart.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/ZCDNX.RMSDN}{mathpreprints.org/ZCDNX.RMSDN} and \href{https://github.com/david44hello/paper_hard_sphere_gas_follows_euler/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-30, 09:25 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25783827}{doi:10.5281/zenodo.25783827} (latest \href{https://doi.org/10.5281/zenodo.25783826}{25783826}) \textperiodcentered{} \href{https://github.com/david44hello/paper_hard_sphere_gas_follows_euler/tree/v1}{GitHub v1}
\item \textbf{2026-12-30, 15:10 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25790940}{doi:10.5281/zenodo.25790940} \textperiodcentered{} \href{https://github.com/david44hello/paper_hard_sphere_gas_follows_euler/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_hard_sphere_gas_follows_euler/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}
A gas in which every particle collides very often should follow the equations of Euler as long as no shocks appear. How much must one know about the gas at the beginning? We give two answers for gases of hard spheres whose state depends on one space variable.

\emph{The gas may start far from local equilibrium.} Collisions should bring it to a local equilibrium at each point, and from then on density, velocity and temperature determine its motion. We prove this if the state varies smoothly in space at the beginning and is an equilibrium on each side of a bounded interval. In this interval it may be as far from local equilibrium as one likes.

\emph{For rough data small entropy is enough.} If the entropy of the gas relative to the flow is small at the beginning, it remains small, and we find the exact order of its largest value. Such a gas may contain drops of dense gas, small regions without gas and beams of fast particles, if there are few of them.

Neither answer contains the other: in the first one the entropy of the data is not small, and in the second one the data need not be smooth. The Boltzmann equation is
\begin{equation}\label{eq:Seps}
\partial_tf+v_1\partial_xf=\frac1\varepsilon\,Q(f,f),\qquad f(0)=f_0,\qquad x\in\R,\quad v\in\R^3,
\end{equation}
where the number $\varepsilon>0$ is proportional to the mean free path,
\[
Q(f,f)=\int_{\R^3}\int_{\Sph}|v-w|\,(f'f'_*-ff_*)\dd\sigma\dd w,\qquad v'=\frac{v+w}2+\frac{|v-w|}2\sigma,\quad w'=\frac{v+w}2-\frac{|v-w|}2\sigma ,
\]
$f_*=f(w)$, $f'=f(v')$, $f'_*=f(w')$, and $\dd\sigma$ is the uniform probability measure on $\Sph$. Let $\ang v=(1+|v|^2)^{1/2}$ and $\norm g_p=\sup\ang v^p|g|$, with essential suprema over all variables of $g$, and
\[
H(f|g)=\int_\R\int_{\R^3}\Bigl(f\log\frac fg-f+g\Bigr)\dd v\dd x .
\]
Data are measurable functions. A \emph{solution} is a function $f\ge0$ that is bounded in $\norm\cdot_p$ on bounded time intervals, where $p$ is the number in the theorem, and that is absolutely continuous and satisfies the equation along almost every free path $(t,x+tv_1,v)$, with the value $f_0$ at the beginning. Functions that are equal almost everywhere are not distinguished.

\emph{The two parts.} All main theorems stand in this section. Part~I (Sections~\ref{sec:entropy} to~\ref{sec:Smooth}) contains the proofs for the data far from local equilibrium, for disturbances that are bounded uniformly in $\varepsilon$, and for old rarefaction waves (Theorems~\ref{thm:layer} to~\ref{thm:main} and Corollaries~\ref{cor:weak} and~\ref{cor:mirror}). Part~II (Sections~\ref{e:sec:Lsetup} to~\ref{e:sec:Rate}) contains the proofs of the theorems in which only the entropy of the data matters (Theorems~\ref{e:thm:Flow} to~\ref{e:thm:AEuler}). Section~\ref{e:sec:Lsetup} collects what Part~II uses from Part~I. Theorem~\ref{e:thm:Flow} is proved in Sections~\ref{e:sec:Flow} and~\ref{e:sec:Rate}, Theorems~\ref{e:thm:FlowBV} and~\ref{e:thm:Riemann} in Section~\ref{e:sec:Kontact}, and Theorems~\ref{e:thm:Aage} and~\ref{e:thm:AEuler} in Section~\ref{e:sec:Age}.

\subsection{Smooth flows}\label{sec:flows}
Let $T>0$, and let $(\rho^{\mathrm E},u^{\mathrm E},\theta^{\mathrm E})(t,x)$ be a solution of the equations of Euler with the adiabatic exponent $\frac53$ on $[0,T]\times\R$ that is twice continuously differentiable. Let the density and the temperature be positive, and let the solution be constant for $x\le-L_0$ and for $x\ge L_0$ with some number $L_0$, at all times $t\in[0,T]$. The two constant states may be different. We call this \emph{a smooth flow}, and $M^{\mathrm E}(t,x,v)$ is the Maxwellian with its density, temperature and mean velocity $(u^{\mathrm E},0,0)$. Here the Maxwellian with the density $\rho$, the mean velocity $U\in\R^3$ and the temperature $\theta$ is $\rho\,(2\pi\theta)^{-3/2}\exp(-|v-U|^2/(2\theta))$, and the temperature of a function $g(v)\ge0$ with the density $\rho$ and the mean velocity $U$ is $\frac1{3\rho}\int|v-U|^2g\dd v$.

\emph{Data far from local equilibrium.} Let $F(x,v)\ge0$ be a function such that the map $x\mapsto F(x,\cdot)$ with values in the space with the norm $\norm\cdot_p$ is infinitely differentiable. For each $x$ let the density and the temperature of $F(x,\cdot)$ be positive and its mean velocity parallel to the $x$-axis, and let $F(x,\cdot)$ be a Maxwellian that does not depend on $x$ for $x\le-L_0$, and a Maxwellian that does not depend on $x$, the same or another one, for $x\ge L_0$. For $|x|<L_0$ the function $F(x,\cdot)$ may be any function of $v$ of this kind. Let $\phi(\tau,x,\cdot)$, $\tau\ge0$, be the solution of the homogeneous equation $\partial_\tau\phi=Q(\phi,\phi)$ with $\phi(0,x,\cdot)=F(x,\cdot)$, separately for each $x$.
\begin{theorem}\label{thm:layer}
Let $p>6$, let $F$ be as above, and let $(\rho^{\mathrm E},u^{\mathrm E},\theta^{\mathrm E})$ be a smooth flow on $[0,T]$ that has the density, the velocity and the temperature of $F$ at the time zero. For small $\varepsilon$ the equation \eqref{eq:Seps} has exactly one solution $f^\varepsilon$ on $[0,T]$ with $f^\varepsilon(0)=F$, and
\begin{equation}\label{eq:Lmain}
\sup_{0\le t\le T}\,\sup_{x\in\R}\,\bigl\|f^\varepsilon(t,x,\cdot)-\phi(t/\varepsilon,x,\cdot)+M^{\mathrm E}(0,x,\cdot)-M^{\mathrm E}(t,x,\cdot)\bigr\|_p\to0\qquad(\varepsilon\to0).
\end{equation}
There are $A$, $a>0$ and $C$ such that $H(f^\varepsilon(t)|M^{\mathrm E}(t))\le C\,\varepsilon^{1+a}$ for $A\,\varepsilon|\log\varepsilon|\le t\le T$. For these times $f^\varepsilon(t)$ tends to $M^{\mathrm E}(t)$ in $\norm\cdot_p$, uniformly in $x$ and $t$.
\end{theorem}
So there is an initial layer of the order $\varepsilon|\log\varepsilon|$, in which the gas relaxes at each point as if it were homogeneous, and after it the gas follows the flow. \emph{Nothing is supposed to be small except $\varepsilon$.} At the beginning the velocities of the particles at a point may, for example, form two separate groups. The numbers $A$, $a$ and $C$ depend on $F$ and on the flow, and so does the bound for $\varepsilon$.

\emph{Rough disturbances.} The next theorem needs no smoothness of the datum. The disturbance is measured by its entropy.
\begin{theorem}\label{thm:Sflow}
Let $p>6$ and $P,h>0$. For every smooth flow there are $\varepsilon_0>0$ and $C$, depending only on $p$, $P$, $h$ and the flow, with the following property. Let $0<\varepsilon\le\varepsilon_0$, and let $f_0\ge0$ satisfy $\norm{f_0}_p\le P$ and $H(f_0|M^{\mathrm E}(0))\le h\,\varepsilon$. Then \eqref{eq:Seps} has exactly one solution on $[0,T]$, and for $0\le t\le T$
\[
\norm{f(t)}_p\le C,\qquad H\bigl(f(t)\,|\,M^{\mathrm E}(t)\bigr)\le C\,\varepsilon .
\]
Moreover, for every $\kappa>0$ there is $C'$, depending also on $\kappa$, such that
\[
\sup_x\,\norm{f(t,x,\cdot)-M^{\mathrm E}(t,x,\cdot)}_p\le\kappa
\]
for all $t\in[0,T]$ outside of a set whose measure is at most $C'\varepsilon$.
\end{theorem}
It follows that the integral of $|f(t)-M^{\mathrm E}(t)|$ over a bounded interval of $x$ and over $v$ is at most a constant times $\varepsilon^{1/2}$. The numbers $P$ and $h$ need not be small. On a set of the length $\varepsilon$, which is the order of the mean free path, there may be no gas at all, or a gas that is very dense or very hot. And everywhere we may add to $M^{\mathrm E}(0)$ a function $\varepsilon^{1/2}g$, where the integral of $g^2/M^{\mathrm E}(0)$ is bounded, as long as $f_0\ge0$ and $\norm{f_0}_p\le P$. If we give up the bound for the norm of the solution, then a small entropy of the data is enough, and neither $P$ nor $h$ is needed (Theorem~\ref{e:thm:Flow}).

\emph{Flows that expand.} After the time $T$ a smooth flow may have a shock. But there are flows that stay smooth, and they describe the gas for all times, with an error that does not grow. Let the entropy of the flow be constant, that is, $\theta=\mathrm{const}\cdot\rho^{2/3}$, and let $c=(\frac53\theta)^{1/2}$ be the speed of sound. We call a flow \emph{expanding}, if at the time zero $\rho$, $u$ and $\theta$ are infinitely differentiable functions of $x$ and constant for $x\le-L_0$ and for $x\ge L_0$, the entropy is constant, the two functions $u\pm3c$ do not decrease in $x$, and
\begin{equation}\label{eq:Xvac}
u_+-u_-<3\,(c_-+c_+)
\end{equation}
for the values at the two ends. The last inequality says that there will be no vacuum. Such a flow is smooth for all times $t\ge0$ (Lemma~\ref{lem:Xflow}), and $M^{\mathrm E}(t,x,v)$ is defined as above for all these times.
\begin{theorem}\label{thm:Xflow}
Let $p>6$ and $P,h>0$. For every expanding flow there are $\varepsilon_0>0$ and $C$ with the following property. Let $0<\varepsilon\le\varepsilon_0$, and let $f_0\ge0$ satisfy $\norm{f_0}_p\le P$ and $H(f_0|M^{\mathrm E}(0))\le h\,\varepsilon$. Then \eqref{eq:Seps} has exactly one solution for all $t\ge0$, and
\[
\norm{f(t)}_p\le C,\qquad H\bigl(f(t)\,|\,M^{\mathrm E}(t)\bigr)\le C\,\varepsilon\qquad\text{for all }t\ge0 .
\]
For each of these solutions $\sup_x\norm{f(t,x,\cdot)-M^{\mathrm E}(t,x,\cdot)}_p\to0$ for $t\to\infty$. For a datum $F$ as in Theorem~\ref{thm:layer} whose density, velocity and temperature are those of an expanding flow at the time zero the same is true for small $\varepsilon$, where the bound $C\varepsilon$ for the entropy holds for $t\ge A\,\varepsilon|\log\varepsilon|$, and where $\varepsilon_0$, $A$ and $C$ depend on $F$ too.
\end{theorem}

\subsection{Rarefaction waves}\label{sec:waves}
In the long run an expanding flow becomes a rarefaction wave. Now we take the mean free path as the unit of length and time, so that $\varepsilon=1$:
\begin{equation}\label{eq:Bz}
\partial_tf+v_1\partial_xf=Q(f,f),\qquad x\in\R,\quad v\in\R^3 .
\end{equation}
Let $M_-$ and $M_+$ be two Maxwellians on $\R^3$ with positive densities and temperatures and with mean velocities in the direction $x$. We suppose that the equations of Euler for a gas with the adiabatic exponent $\frac53$ connect $M_-$ at $x=-\infty$ with $M_+$ at $x=+\infty$ by a rarefaction wave of the first family, by one of the third family, or by both with a constant state between them, without vacuum. The centered wave is a function of $\xi=x/t$, and $M^{\mathrm R}(\xi,v)$ denotes the Maxwellian with its density, velocity and temperature. So at the time $t$ the wave $M^{\mathrm R}(x/t,v)$ has a width that is proportional to $t$. The disturbance meets the wave at a time $t_0$.
\begin{theorem}\label{thm:main}
Let $p>6$. For all $P,h>0$ there is $t_*\ge1$, depending only on $p$, $P$, $h$, $M_-$ and $M_+$, with the following property. Let $t_0\ge t_*$, and let $f_0\ge0$ be a measurable function of $(x,v)$ with $\norm{f_0}_p\le P$ and $H\bigl(f_0\,|\,M^{\mathrm R}(\cdot/t_0,\cdot)\bigr)\le h$. Then the equation \eqref{eq:Bz} has exactly one solution $f$ for $t\ge t_0$ with $f(t_0)=f_0$. It is bounded in $\norm\cdot_p$ for all $t\ge t_0$, and
\[
\lim_{t\to\infty}\ \sup_{x\in\R}\bigl\|f(t,x,\cdot)-M^{\mathrm R}(x/t,\cdot)\bigr\|_p=0 .
\]
The number $t_*$ and the bound can be chosen uniformly for all $M_-$ and $M_+$ for which the states in the wave lie in a fixed compact set of states with positive density and temperature.
\end{theorem}
The entropy relative to the wave stays bounded for all times too, and for a given wave the distance of $f$ to $M^{\mathrm R}$ in $L^1(\R^3)$ is in the mean over the wave at most $Ct^{-1/2}$ for large $t$, where $C$ depends on the strength of the wave and on $h$ (Proposition~\ref{prop:Xmean}). The wave may be as strong as we like, and neither $P$ nor $h$ has to be small: in some region there may be no gas at all, or a gas that is very dense or very hot. But in this theorem the wave has opened for some time when the disturbance meets it, and for how long depends on the size of the disturbance. Theorem~\ref{e:thm:Aage} removes this condition. Its proof uses Theorem~\ref{thm:main} from a late time on. For $M_-=M_+$ there is no wave, and the theorem is contained in \cite[Theorem 1.1]{G2}, where $t_0$ need not be large. For weak waves already Part~I shows that they need not be old. The \emph{strength} of a wave is the largest distance between two of the constant states in it, where a state consists of the density, the velocity and the temperature.
\begin{corollary}\label{cor:weak}
Let $p>6$ and $P,h>0$, and let $M_-$ lie in a compact set of states with positive density and temperature. There is $\delta_0>0$, depending only on $p$, $P$, $h$ and this set, with the following property. Suppose that $M_-$ and $M_+$ are connected by a wave as above whose strength is at most $\delta_0$, and let $f_0\ge0$ satisfy $\norm{f_0}_p\le P$ and $H(f_0\,|\,M_-\mathbf 1_{\{x<0\}}+M_+\mathbf 1_{\{x>0\}})\le h$. Then the solution of \eqref{eq:Bz} with $f(0)=f_0$ exists for all $t\ge0$, is bounded in $\norm\cdot_p$, and $f(t,x,\cdot)-M^{\mathrm R}(x/t,\cdot)$ tends to zero in $\norm\cdot_p$, uniformly in $x$.
\end{corollary}
\emph{A gas that flows away from a mirror.} Let the gas fill the half line $x>0$, let the wall at $x=0$ reflect it like a mirror, $f(t,0,v)=f(t,0,\mathsf Rv)$ with $\mathsf Rv=(-v_1,v_2,v_3)$ (the values at the wall are the limits along almost every free path that ends or begins there), and let the gas far away have a velocity $u_+$ that points away from the wall. If $0<u_+<3c_+$, where $c_+=(\frac53\theta_+)^{1/2}$ is the speed of sound of $M_+$, then the equations of Euler have a rarefaction wave of the third family that connects a gas at rest near the wall with $M_+$, without vacuum. For small disturbances and with a bound for the strength of the wave Yang and Zhao \cite{YZ} proved its stability. The even reflection $f(t,-x,v)=f(t,x,\mathsf Rv)$ gives a solution on the whole line, and the two waves are images of each other.
\begin{corollary}\label{cor:mirror}
For $0<u_+<3c_+$ Theorem~\ref{thm:main} holds for the gas above the mirror, with $M^{\mathrm R}$ and the entropy restricted to $x>0$. If $0<u_+\le\delta_0$, where $\delta_0>0$ depends on $p$, $P$, $h$ and a compact set for $M_+$, then Corollary~\ref{cor:weak} holds above the mirror for all $f_0\ge0$ with $\norm{f_0}_p\le P$ whose entropy on the half line relative to $M_+$ is at most $h$.
\end{corollary}
\begin{proof}
The reflected datum satisfies the hypotheses of Theorem~\ref{thm:main} or of Corollary~\ref{cor:weak} with $2h$ in place of $h$, since the centered wave on the line is symmetric. By uniqueness the solution on the line is symmetric too, and so it satisfies the condition at the wall. Every solution above the mirror gives a solution on the line in this way, and so it is unique too.
\end{proof}

\subsection{Small entropy is enough}\label{e:sec:Iflows}
The method of relative entropy is made for rough data. But for the compressible equations of Euler it had a gap. The relative entropy does not control the heat flux of the disturbance, and one had to suppose that the \emph{solution} has bounds for high moments, or to deduce such bounds from much stronger conditions on the data. We close this gap for hard spheres and states that depend on one space variable. Let $\varepsilon$ again be proportional to the mean free path, as in \eqref{eq:Seps}, and let a smooth flow be as in Section~\ref{sec:flows}.
\begin{theorem}\label{e:thm:Flow}
For every smooth flow on $[0,T]$ there is a constant $C$ with the following property. Let $\varepsilon\in(0,1]$, and let $f_0\ge0$ satisfy $\norm{f_0}_p<\infty$ for some $p>6$ and $H(f_0|M^{\mathrm E}(0))<\infty$. Then \eqref{eq:Seps} has exactly one solution on $[0,T]$ with $f(0)=f_0$, and
\begin{equation}\label{e:eq:Flow}
H\bigl(f(t)\,|\,M^{\mathrm E}(t)\bigr)\le C\,\bigl(H(f_0\,|\,M^{\mathrm E}(0))+\varepsilon^2\bigr)\qquad(0\le t\le T).
\end{equation}
If the flow is not constant, there are $c>0$ and $\varepsilon_0>0$, depending only on the flow, such that for $\varepsilon\le\varepsilon_0$ all these solutions satisfy
\begin{equation}\label{e:eq:Flowlow}
\sup_{0\le t\le T}H\bigl(f(t)\,|\,M^{\mathrm E}(t)\bigr)\ge c\,\bigl(H(f_0\,|\,M^{\mathrm E}(0))+\varepsilon^2\bigr).
\end{equation}
\end{theorem}
\emph{The constant $C$ depends only on the flow.} So if the flow is not constant and $\varepsilon$ is small, the largest value on $[0,T]$ of the entropy of the gas relative to the flow is known up to a constant factor, for all data. The norm $\norm{f_0}_p$ does not occur in \eqref{e:eq:Flow}. We suppose that it is finite for each $\varepsilon$, because our proof of the existence needs this, but it may tend to infinity in any way for $\varepsilon\to0$. So if the entropy of the data relative to the flow tends to zero, no matter how slowly, then the entropy of the solutions relative to the flow tends to zero too, uniformly on $[0,T]$, and nothing about the solutions is supposed. The flow may expand or be compressed, up to any time before its first shock, and its entropy per mass need not be constant. The density, the momentum and the energy converge in $L^1$ on bounded intervals, because of the inequality
\begin{equation}\label{e:eq:Lmoments}
\int\ang v^2\,|g-M|\dd v\le C\,\bigl(\mathsf e+\mathsf e^{1/2}\bigr),\qquad\mathsf e=\int\Bigl(g\log\frac gM-g+M\Bigr)\dd v ,
\end{equation}
which holds for all $g(v)\ge0$ and for all Maxwellians $M$ with a state in a compact set, with $C$ depending on this set. So if the gas starts in the local equilibrium $M^{\mathrm E}(0)$, or if its entropy at the time zero is at most $\varepsilon^2$, then these functions differ from the ones of the flow at most by $C\varepsilon$ in this norm, where $C$ depends on the length of the interval too. For special data, which are close to the first terms of Hilbert's expansion, the solution is $M^{\mathrm E}$ up to an error of the order $\varepsilon$ \cite{Caf}, and so one expects a relative entropy of the order $\varepsilon^2$. \emph{Theorem~\ref{e:thm:Flow} gives this rate for all data whose entropy relative to the flow is at most of this order at the beginning.}

At a contact discontinuity the density, the temperature and the entropy per mass jump, while the velocity and the pressure are continuous. Let $y$ be the mass coordinate of the flow, so that $\partial_xy=\rho^{\mathrm E}$ and $\partial_ty=-\rho^{\mathrm E}u^{\mathrm E}$. In the coordinates $(t,y)$ a contact discontinuity does not move, because the entropy per mass is a function $s=s(y)$. We speak of a \emph{flow with contact discontinuities} on $[0,T]$ if $(\rho^{\mathrm E},u^{\mathrm E},\theta^{\mathrm E})$ is a solution of the equations of Euler with positive density and temperature, constant for large $|x|$, whose entropy $s(y)$ has bounded variation and whose pressure has Lipschitz continuous first derivatives in $(t,y)$. (The exact definition stands in Section~\ref{e:sec:Kflows}. There are many such flows, for example, for a short time, if the velocity and the pressure are smooth at the beginning and $s$ is piecewise constant with finitely many jumps, near which they are constant.)
\begin{theorem}\label{e:thm:FlowBV}
For every flow with contact discontinuities on $[0,T]$ there is a constant $C$ such that for all $\varepsilon$ and $f_0$ as in Theorem~\ref{e:thm:Flow} there is exactly one solution on $[0,T]$, and with $E=H(f_0|M^{\mathrm E}(0))+\varepsilon^{1/2}$
\[
H\bigl(f(t)\,|\,M^{\mathrm E}(t)\bigr)\le C\,\bigl(E+E^{1/2}\bigr)\qquad(0\le t\le T).
\]
\end{theorem}
\emph{There may be any number of contact discontinuities, also infinitely many, and they may be strong.} The term $\varepsilon^{1/2}$ corresponds to the width of the layer into which one expects the heat conduction to spread a jump of the temperature. The power $\frac12$ of $E$ comes from the motion of the contact discontinuities with the gas. (For the part $\varepsilon^{1/4}$ we do not claim that it is sharp.)

\subsection{Riemann problems for all times}\label{e:sec:Iriemann}
Let $M_-$ and $M_+$ be two Maxwellians on $\R^3$ with positive densities and temperatures and with mean velocities in the direction $x$. If the gas is in the state $M_-$ for $x<0$ and in the state $M_+$ for $x>0$ at the beginning, the solution of the equations of Euler is a function of $x/t$. We suppose that it contains no shock and no vacuum. So it consists of a rarefaction wave of the first family, a contact discontinuity and a rarefaction wave of the third family, where each of the three may be missing. Let $M^{\mathrm R}(x/t,v)$ be the Maxwellian with its density, velocity and temperature, and for $t=0$ the jump from $M_-$ to $M_+$ at $x=0$, which we call $M^{\mathrm R}(0)$. Among the pairs $(M_-,M_+)$ with such velocities the ones with these properties contain an open set.
\begin{theorem}\label{e:thm:Riemann}
Let $M_\pm$ be as above, $\varepsilon\in(0,1]$, and let $f_0\ge0$ satisfy $\norm{f_0}_p<\infty$ for some $p>6$ and $H_0=H(f_0|M^{\mathrm R}(0))<\infty$. Then \eqref{eq:Seps} has exactly one solution for all $t\ge0$ with $f(0)=f_0$, and with $E(t)=H_0+(\varepsilon t)^{1/2}+\varepsilon$
\[
H\bigl(f(t)\,|\,M^{\mathrm R}(\cdot/t,\cdot)\bigr)\le C\,\bigl(E(t)+(t\,E(t))^{1/2}\bigr)\qquad(t>0).
\]
If there is no contact discontinuity, then
\begin{equation}\label{e:eq:Rlinear}
H\bigl(f(t)\,|\,M^{\mathrm R}(\cdot/t,\cdot)\bigr)\le C\,(H_0+\varepsilon)\qquad(t>0).
\end{equation}
The constant $C$ depends only on a compact set $\mathsf K_0$ of states with positive density and temperature that contains all states in the solution of the Riemann problem.
\end{theorem}
The first estimate is a part of Theorem~\ref{e:thm:Kontact}, which says more on the place of the contact discontinuity, and \eqref{e:eq:Rlinear} is a part of Theorem~\ref{e:thm:AEuler}. For $\varepsilon=1$ the first estimate is at most $C(H_0)\,t^{3/4}$ for $t\ge1$. So for every datum of this kind the density, the momentum and the energy of the gas converge, as functions of $x/t$ and in $L^1$ on bounded intervals, to the ones in the solution of the Riemann problem. The term $\varepsilon$ in \eqref{e:eq:Rlinear} is of the right order. Let $M_-\ne M_+$, let $f_0$ be the jump itself, and let $f^1$ be the solution for $\varepsilon=1$. The solution for another $\varepsilon$ is $f^1(t/\varepsilon,x/\varepsilon,v)$, and the left side of \eqref{e:eq:Rlinear} at the time $\varepsilon t$ is $\varepsilon$ times $H(f^1(t)|M^{\mathrm R}(\cdot/t,\cdot))$. This function of $t$ is not identically zero, because $M^{\mathrm R}(x/t,v)$ is not a solution.

\subsection{Rarefaction waves absorb every disturbance}\label{e:sec:Irare}
If there are only rarefaction waves, they become wider and flatter with time, and the gas follows them better and better. Now let $\varepsilon=1$. We allow that the wave has the age $t_0\ge0$ when the disturbance comes. Here $M^{\mathrm R}(x/t,\cdot)$ is the wave of Section~\ref{sec:waves}, and for $t=0$ the jump from $M_-$ to $M_+$ at $x=0$.
\begin{theorem}\label{e:thm:Aage}
Let $p>6$ and $\varepsilon=1$, and let $M_-$ and $M_+$ be connected by rarefaction waves without vacuum. Let $t_0\ge0$, and let $f_0\ge0$ be a measurable function of $(x,v)$ with
\[
\norm{f_0}_p<\infty\qquad\text{and}\qquad H\bigl(f_0\,|\,M^{\mathrm R}(\cdot/t_0,\cdot)\bigr)<\infty .
\]
Then \eqref{eq:Seps} has exactly one solution for $t\ge t_0$ with $f(t_0)=f_0$. It is bounded in $\norm\cdot_p$ for all $t\ge t_0$, and
\[
\lim_{t\to\infty}\ \sup_{x\in\R}\bigl\|f(t,x,\cdot)-M^{\mathrm R}(x/t,\cdot)\bigr\|_p=0 .
\]
Moreover, for all $t\ge t_0$ with $t>0$
\begin{equation}\label{e:eq:Alinear}
H\bigl(f(t)\,|\,M^{\mathrm R}(\cdot/t,\cdot)\bigr)\le C\,\bigl(H(f_0\,|\,M^{\mathrm R}(\cdot/t_0,\cdot))+1\bigr),
\end{equation}
where $C$ depends only on a compact set $\mathsf K_0$ of states with positive density and temperature that contains all states in the waves.
\end{theorem}
So every rarefaction wave without vacuum survives every disturbance with a finite norm and a finite entropy, however strong the wave is and however early the disturbance comes. In Theorem~\ref{thm:main} we had to suppose that the wave is old enough, and the necessary age depended on the size of the disturbance. The bound for $\norm{f(t)}_p$ depends only on $p$, on $\mathsf K_0$ and on bounds for $\norm{f_0}_p$ and for the entropy, but not on $t_0$. For $M_-=M_+$ there is no wave, and this case is contained in \cite[Theorem 1.1]{G2}.

The next theorem contains also the expanding flows of Section~\ref{sec:flows}. In contrast to Theorem~\ref{e:thm:Flow} the constant does not depend on the time, but the rate is $\varepsilon$ and not $\varepsilon^2$. For expanding flows Theorem~\ref{thm:Xflow} gives in addition a bound for the norm that is uniform in $\varepsilon$, if the data have one and their entropy is at most of the order $\varepsilon$.
\begin{theorem}\label{e:thm:AEuler}
Let $M^{\mathrm E}(t,x,\cdot)$ be the Maxwellians of the rarefaction waves $M^{\mathrm R}(x/t,\cdot)$, with the jump at $t=0$, or of an expanding flow. There is a constant $C$ such that for all $\varepsilon\in(0,1]$ and all $f_0\ge0$ with $\norm{f_0}_p<\infty$ for some $p>6$ and $H(f_0|M^{\mathrm E}(0))<\infty$ the equation \eqref{eq:Seps} has exactly one solution $f$ for all $t\ge0$ with $f(0)=f_0$, and
\begin{equation}\label{e:eq:Llimit}
H\bigl(f(t)\,|\,M^{\mathrm E}(t)\bigr)\le C\,\bigl(H(f_0\,|\,M^{\mathrm E}(0))+\varepsilon\bigr)\qquad\text{for all }t\ge0 .
\end{equation}
For the rarefaction waves $C$ depends only on a compact set $\mathsf K_0$ as in Theorem~\ref{e:thm:Aage}, and for an expanding flow it depends on the flow.
\end{theorem}

\emph{A gas that flows away from a mirror.} By reflection Theorems~\ref{e:thm:Aage} and~\ref{e:thm:AEuler} hold for the gas in Corollary~\ref{cor:mirror} with $0<u_+<3c_+$ too, also if at the beginning it is everywhere in the state that it has far away, as if the wall were suddenly withdrawn (Corollary~\ref{e:cor:Amirror}).

\subsection{What we do not prove}
All states depend on one space variable, the mean velocity of the flows is parallel to the $x$-axis, and there is no vacuum in them. So we do not treat flows in which the other components of the velocity vary, for example at a contact discontinuity. Our proof does not work in more than one space variable, since there is no mass coordinate. We do not go beyond the time at which a flow has a shock. For the limit of small mean free paths with shocks see \cite{CK,Yu}. In Theorem~\ref{thm:layer} the datum is smooth in $x$. If a large rough disturbance is added to such a datum, we do not prove convergence. Theorem~\ref{e:thm:Flow} gives the solution, but only a bound of the order one for its entropy relative to the flow. In the theorems in which only the entropy of the data is small, Theorems~\ref{e:thm:Flow} to~\ref{e:thm:Riemann} and~\ref{e:thm:AEuler}, we have for $\varepsilon\to0$ no bound for the norm that is uniform in $\varepsilon$ and no convergence in a supremum norm. If there is a contact discontinuity or if the flow is neither a rarefaction wave nor an expanding flow, we have no bound for $\norm{f(t)}_p$ that is uniform in $t$, and no convergence in a supremum norm for large times. For the supremum we show no rate (in the mean the entropy gives one), and $\varepsilon_0$ and $t_*$ are not explicit, because our proof uses compactness.

\subsection{Idea of the proof, Part~I}
\emph{One problem.} In the units of the mean free path a smooth flow varies on the length $1/\varepsilon$, and we look at it for a time of the order $1/\varepsilon$. A rarefaction wave of the age $t_0$ varies on the length $t_0$. So with $t_0=1/\varepsilon$ all theorems are about a gas that is compared with a slowly varying reference. We first explain the proof for rarefaction waves.

\emph{An identity.} We compare $f$ with a Maxwellian $\bar M$ whose parameters $\bar\rho$, $\bar u$, $\bar\theta$ are those of a smooth wave that is close to the centered one. Two choices are important. The entropy density $f\log(f/\bar M)-f+\bar M$ gets the weight $\bar\theta$, and the wave is taken in the mass coordinate $y$ of the \emph{gas} and not in the one of the wave. Then no derivative of $f$ occurs in the balance of the total weighted entropy $\mathcal E(t)$, and we find an exact formula (Lemma~\ref{lem:identity}). Its macroscopic part is $-\partial_y\bar u$ times a function that is not negative, \emph{for all states of the gas and not only near the wave}, since the pressure is a convex function of the specific volume and the entropy. For the equations of Euler and of Navier and Stokes this is well known.

\emph{The entropy that the wave produces.} There remain terms that are linear in the stress and in the heat flux of the gas. A gas that follows the wave is not exactly a Maxwellian. By the expansion of Chapman and Enskog its stress is of the order $t^{-1}$ on a length of the order $t$. So it produces entropy at the rate $t^{-1}$, and the total amount grows like $\log t$. With a disturbance of any size we cannot afford this. We subtract from the entropy the integral of $f\varphi$, where $\varphi$ is the first correction of Chapman and Enskog for the wave. Then the square in the entropy production can be completed, and what the wave produces is cancelled by the derivative of the new term (Lemma~\ref{lem:square}). All errors that remain are products of two small quantities.

\emph{Entropy production without lower bounds.} One of the errors is $\partial_y\bar\theta$ times the flux of the entropy of $f$ relative to its local Maxwellian. We need that this flux is smaller than a power larger than $\frac12$ of the entropy production $\mathfrak D$. Most inequalities of this kind need a pointwise lower bound for $f$, and we have none. Wang and Li \cite{WL} recently proved some without it, for hard spheres if the entropy and an exponential moment of $f$ are bounded. We have only polynomial decay. Lemma~\ref{lem:Eprod} gives the power $1-\frac2{q-4}$ if $\norm f_q$ is bounded and the density is bounded from below, and for $q>8$ this is larger than $\frac12$. The proof is short. The entropy production controls the difference of $\sqrt f$ and the square root of the local Maxwellian, because the linearized operator controls the linear part, and because the five moments of the linear part are quadratic in the difference. Where the gas is thin we use the good term of the wave.

\emph{Fast particles.} If the datum decays only like $\ang v^{-p}$ with $6<p\le8$, the solution does not have the decay that we need. But a fast particle does not stay fast for long. We show that $f$ is a sum of a function that decays as fast as we like in $v$ and of a part whose norm tends to zero exponentially in time (Lemma~\ref{lem:tail}). The reason is that in a collision of a fast and a slow particle we can follow the fast one, and that two fast particles rarely meet. In the correction $\varphi$ we leave out the velocities above a bound that grows with time.

\emph{The argument is not circular.} Altogether we get
\[
\mathcal E(t)\le(1+C_Wt_0^{-a})\,\mathcal E(t_0)+C_Wt_0^{-a}
\]
as long as $\norm{f}_p\le W$ and the entropy and the dissipation satisfy rough bounds that do not depend on $W$ (Proposition~\ref{prop:entropy} and \eqref{eq:Chyp}). If $t_0$ is large, the rough bounds follow from this inequality with a factor $\frac12$, and so they hold for all times. On the other hand, the method of \cite{Zhu,R1,G2} bounds the norm by a number that depends only on the datum, on a bound for the entropy and on the number of time intervals in which much entropy is produced (Proposition~\ref{prop:Cbound}). So we first choose $W$, which depends on $p$, on $P$, on $h$ and on the states in the wave but not on $t_0$, and then $t_0$ so large that $C_Wt_0^{-a}$ is small. The convergence follows as in \cite{G2}: far in the future the gas in a bounded region is close to a solution of the equation of free transport that consists of Maxwellians, and since its entropy relative to one Maxwellian is finite on the whole line, it is this Maxwellian.

\emph{Smooth flows that do not expand.} The entropy of the flow need not be constant: in the identity its derivative is multiplied by zero. But for a general smooth flow the macroscopic part of the identity has no sign. Over a time of the order $1/\varepsilon$ it multiplies $\mathcal E$ by a factor of the order one. This is harmless only if the factor does not depend on the bound $W$, but for a very dense gas it does depend on $W$. The way out is that the gas is far from the flow only for a short time: the times at which it is not near the flow have a total measure that depends on $W$ but not on $\varepsilon$ (Lemma~\ref{lem:Sgood} and \eqref{eq:Sbad}).

\emph{The initial layer.} A smooth datum varies on the length $1/\varepsilon$ too. So on a bounded time interval the gas follows at each point the homogeneous equation, up to an error of the order $\varepsilon$. But the relaxation needs a time of the order $|\log\varepsilon|$, and an error that grows like $e^{Ct}$ would be too large. We show that the first derivative in $x$ grows only like $\varepsilon^{-\kappa}$ with a small $\kappa$. For this we compare it on long but fixed time intervals with the homogeneous linear equation, whose solutions stay bounded. The error contains the second derivative, and we get it by interpolation between the first one and a derivative of a very high order, for which a rough bound is enough. After the layer the entropy relative to the flow is small, and Theorem~\ref{thm:Sflow} applies (Section~\ref{sec:layer}).

\subsection{Idea of the proof, Part~II}\label{e:sec:Lidea}
In Part~I the constants of the errors depend on a bound for $\norm f_p$, and a large $t_0$ compensates this. In Part~II no constant may depend on the norm. Again we take the mean free path as the unit of length and time. So $\varepsilon=1$, and the flow varies slowly, on the length and the time $1/\varepsilon$.

\emph{The heat flux and the mass coordinate.} We compare $f$ with a Maxwellian $\hat M$ and give the relative entropy the temperature $\bar\theta$ of the flow as a weight. In the balance of this entropy the derivative of $\bar\theta$ is multiplied by $\int(v_1-u)f\log f\dd v$, where $u$ is the velocity of the gas. This integral contains the heat flux, and for a gas with fast particles or dense beams it is not bounded by the entropy. If we take $\bar\theta$ at the point $y(t,x)$, where $y$ is the mass coordinate of the \emph{gas}, then $\partial_x\bar\theta=\rho\,\partial_y\bar\theta$, and the integral gets the density $\rho$ of the gas as a factor. So $|v-u|$ stands together with the density, and $\rho\,|v-U|$ is at most the frequency $\nu_f(v)=\int|v-w|f(w)\dd w$ of the collisions of a particle with the velocity $v$, where $U$ is the mean velocity. The entropy production $\mathfrak D$ controls the rest. The right scale for this is not the temperature, which a few very fast particles can make large, but the radius of the smallest ball that contains three quarters of the mass. We show for functions $g$ with the mass one for which the unit ball contains three quarters of the mass and no smaller ball does
\begin{equation}\label{e:eq:LS}
\int\nu_g\,g\log^+g\dd v\le C\,\bigl(1+\mathfrak D(g)\bigr).
\end{equation}
The reason is that the gain term is less singular than $g$. For a fixed partner $w$ the square of its norm in $L^2$ is a Coulomb energy of $g$ and does not depend on $w$ (Section~\ref{e:sec:Aprod}).

\emph{A mixed reference.} If the velocity of the reference is taken in the mass coordinate too, then the pressure of the gas is multiplied by its density. In an expanding wave this term has a good sign for all states of the gas, but in a compressed flow it is dangerous, and the entropy does not bound it. So we take the density and the temperature of $\hat M$ at the point $y(t,x)$, but its velocity at the point $x$ itself. \emph{Then the entropy controls the pressure, and the entropy production controls the flux of the entropy, multiplied by the density.} (It does not control the third moments of $f$ themselves. A few very fast particles can make them large, although the entropy and its production are small.) Far from the flow all other terms are at most linear in the entropy. Near the flow they are quadratic in the disturbance, except for the stress, and this one is controlled by the entropy production too. In the identity the entropy per mass $s(y)$ of the reference is free. This is why a contact discontinuity costs so little: we only replace the jump by a layer. For a flow on a bounded time interval its width is of the order $h+\varepsilon^{-1/2}$, where $h$ is the entropy of the datum, all in the units of the mean free path.

\emph{Dense and cold gas.} After this there remains one error, of the order $\mathsf a^2\nu$ per particle, where $\mathsf a$ is the slope of the flow and $\nu$ is the frequency of the collisions. It is harmless for a normal gas, but a drop of dense and cold gas may have an enormous frequency. No inequality at a fixed time helps, because a drop can be in perfect equilibrium. What helps is time: a drop that is not held together flies apart. We make this quantitative with the method of Zhu \cite[Section~3]{Zhu}. He used a functional of the pairs of particles for the part $F=(f-G)_+$ of $f$ above a fixed Gaussian $G$, and showed that the number of collisions in $F$ in a time interval of the length $T$ is at most $C(1+T)$. We use it for a Gaussian with a very large constant $\Lambda$, and we follow how the bound depends on the mass of $F$. Since $G$ is a solution of the free equation and since $G'G'_*=GG_*$, the change of $F$ by the collisions is controlled by the entropy production together with the number of collisions, and one can solve for this number. The result is (Lemma~\ref{e:lem:Adense})
\begin{equation}\label{e:eq:LF}
\int\!\!\int\!\!\int\!\!\int|v-w|\,FF_*\dd w\dd v\dd x\dd t\le C\,m^2+C\,(1+m)^2\int\!\!\int\mathfrak D\dd x\dd t+C\,\Lambda\int m_1\dd t,
\end{equation}
where $m$ is the largest mass of $F$, and $m_1$ is the first moment of the gas above $\frac12G$. \emph{Dense gas has few collisions, or it produces entropy.} Dense gas is expensive: a unit of mass above a Gaussian with the constant $\Lambda=\varepsilon^{-c}$, which is wider than all Maxwellians of the reference, costs at least $c'\log\frac1\varepsilon$ of the entropy. So $m$ is at most a constant times the entropy divided by $\log\frac1\varepsilon$, and this logarithm makes the error small, also if the entropy is of the order $1/\varepsilon$. (Near a contact discontinuity we take a large constant for $\Lambda$.)

\emph{The rate.} The first pass of this argument gives the bound $C(H_0+\varepsilon)$ in Theorem~\ref{e:thm:Flow} (Section~\ref{e:sec:Flow}), because the errors that belong to the flow itself are of the order $\varepsilon^2$ at each point, on the length and the time $1/\varepsilon$. (The Maxwellians of the flow produce no entropy. But a gas that follows the flow differs from them by a term of the order $\varepsilon$, and this one does.) If $H_0\ge\varepsilon$, we are done. If not, the entropy of the disturbance is bounded now, in the units of the mean free path, and the terms in which the gas far from the flow is multiplied by $\varepsilon^2$ and a small negative power of $\varepsilon$ are harmless. So we can go through the proof a second time and subtract the first correction of Chapman and Enskog, now with the parameters of the mixed reference (Section~\ref{e:sec:Rate}). Then these errors cancel, and what is left is quadratic in the disturbance or smaller by a factor $\varepsilon$. For the lower bound we test the equation: the Maxwellians of the flow do not solve the equation without collisions, and collisions that make up for this need a distance of the order $\varepsilon$ from them.

\emph{Large times.} In Theorems~\ref{e:thm:Riemann}, \ref{e:thm:Aage} and~\ref{e:thm:AEuler} the time interval is infinite, and the integral of the errors that belong to the wave itself is not bounded. There we take the velocity in the mass coordinate, use the good sign of the pressure in an expanding wave, and subtract the first correction of Chapman and Enskog, as in Part~I. Now the slope of the reference is at most a constant times $A(t)=\min\{\epsilon,1/t\}$, with a small number $\epsilon$ of the order $1/(1+h)$, where $h$ is the entropy of the datum, and all errors are bounded without the norm. (With a contact discontinuity we choose the reference anew for each final time.)

\emph{There is no circle.} In all cases the entropy is bounded by a number that does not depend on the norm. With this number the method of \cite{Zhu,R1,G2} bounds the norm and gives the existence of the solution. At a late time Theorem~\ref{thm:main} on old waves applies and gives the convergence in Theorem~\ref{e:thm:Aage}.

\subsection{Earlier work}
\emph{The limit to the equations of Euler.} For smooth flows Nishida \cite{Nis} proved it for analytic data, Ukai and Asano \cite{UA} with an initial layer, and Caflisch \cite{Caf} with a finite part of Hilbert's expansion and a small remainder. Lachowicz \cite{Lac} added an initial layer for data that are close enough to a local Maxwellian, and Guo, Jang and Jiang \cite{GJJ} admit remainders that need not be zero at the beginning, if the temperature varies by less than a factor of two. Yu \cite{Yu} and Huang, Wang, Wang and Yang \cite{HWWY} treat given flows with shocks and the waves of a Riemann problem, and Choe, Kang and Kim \cite{ChKK} proved the limit to small solutions of Riemann problems, for data near their local Maxwellians, with a weighted relative entropy. Chen and Kim \cite{CK} recently derived the global flow of small total variation, shocks included, for data near one Maxwellian that need not be local Maxwellians. They too describe the initial layer by the homogeneous equation at each point, as in \eqref{eq:Lmain}. Neither result contains the other: theirs has shocks and holds for all times, and here the flow and the distance of the datum from local equilibrium may be as large as one likes. In these works the datum is close to a local Maxwellian, or all data are close to one Maxwellian. In the works on smooth flows among them, and in Theorems~\ref{thm:layer} to~\ref{thm:Xflow}, the data are controlled in a strong norm, uniformly in $\varepsilon$. Theorem~\ref{e:thm:Flow} needs no such control. Our theorems suppose nothing about the solution. The idea to compare a gas that varies slowly in space with homogeneous solutions goes back to Arkeryd, Esposito and Pulvirenti \cite{AEP}, who proved global existence for such data on a torus.

\emph{The method of relative entropy.} Dafermos \cite{Daf} and DiPerna \cite{DiP} used it for conservation laws. Yau \cite{Yau} introduced it for the hydrodynamic limit of interacting particle systems, and Bardos, Golse and Levermore \cite{BGL} and many others used the relative entropy for the Boltzmann equation, above all for incompressible limits. For compressible limits one needs a control of the heat flux, that is, of the third moments of the disturbance. In kinetic models of an isentropic gas there is no heat flux, and Berthelin and Vasseur \cite{BV} proved the limit for such models before shocks, in several space variables and without a hypothesis on high velocities. Berthelin, Tzavaras and Vasseur \cite{BTV} have finitely many velocities, and there a small relative entropy of the data is enough, if their entropy is bounded. For the BGK model with a temperature Alves \cite{Al} supposes bounds for the solution: for its moments of the order six, its macroscopic velocity, its temperature and the inverse of the temperature. Saint-Raymond \cite[p.~711]{SR} proposed to modulate the entropy and the entropy dissipation in a local version of the entropy inequality, and wrote that this, together with solutions in one space dimension, should offer perspectives for compressible limits. Our identity is of this kind: the weight $\bar\theta$ depends on $t$ and on the mass coordinate. To our knowledge Theorem~\ref{e:thm:Flow} is the first limit from the Boltzmann equation with continuous velocities to general smooth planar flows of the compressible equations of Euler in which the only quantitative hypothesis is that the relative entropy of the data is small. (For the special flows whose Maxwellians solve the equation without collisions this follows at once from Boltzmann's theorem on the entropy.)

\emph{Riemann problems.} For rarefaction waves Xin and Zeng \cite{XZ}, Huang, Wang and Yang \cite{HWY}, who include a contact discontinuity, and in three dimensions Wang, Wang and Zhou \cite{WWZ} construct solutions that are close to the given waves. In \cite{HWY} the contact discontinuity is weak, and Remark 6 there says that on bounded time intervals this is not needed. The rarefaction waves are not supposed to be weak there. For contact discontinuities see also \cite{HWYc}. The works with shocks \cite{Yu,HWWY,ChKK,CK} are described above. In Theorem~\ref{e:thm:Riemann} the solutions are the ones of all data with a finite norm and a finite relative entropy, and the waves and the contact discontinuity may be strong. On the other hand we have no shocks. For the equations of Navier, Stokes and Fourier Vasseur and Wang \cite{VW} proved the limit to a contact discontinuity of any strength with the method of relative entropy.

\emph{Rarefaction waves.} Liu, Yang, Yu and Zhao \cite{LYYZ} proved the stability of rarefaction waves under small disturbances with the energy method, and Yang and Zhao \cite{YZ} did this for a gas that flows away from a mirror. The waves need not be weak there, but their strength is bounded. In \cite{YZ}, for example, the temperature in the wave varies by less than a factor of two. The later results that we know concern small disturbances too: Wang and Wang \cite{WW} studied planar rarefaction waves in three space dimensions, and Wang and Yu \cite{WY} the superposition of a rarefaction wave, a contact wave and a shock profile, where all waves are small. For the Boltzmann equation we know of no earlier result on rarefaction waves for large disturbances. For large data in one space dimension with finite entropy relative to one Maxwellian Zhu \cite{Zhu} proved a bound for each finite time. For equal states at both ends of the line \cite{G2} contains a uniform bound, the convergence and its rate, and \cite{R1} treats a gas that is periodic in $x$. Biryuk, Craig and Panferov \cite{BCP} have solutions for large data in one space dimension for kernels that are bounded, vanish for small relative velocities, are soft for large ones and satisfy a condition on the angle.

\emph{Fluids.} For the compressible Navier--Stokes equations in one space dimension large disturbances of rarefaction waves are known to die out in several cases. Nishihara, Yang and Zhao \cite{NYZ} proved this for strong waves, for isentropic gases under conditions on the pressure law and for the ideal gas if the adiabatic exponent is near one, depending on the size of the disturbance. Duan, Liu and Zhao \cite{DLZ} let the smooth wave start at a late time $t_0$, as we do in Theorem~\ref{thm:main}, and allow disturbances that grow with $t_0/\delta$, where $\delta$ is the strength of the wave. See also Matsumura and Nishihara \cite{MN}. Huang and Wang \cite{HuW} proved stability for the ideal gas with any adiabatic exponent, also with a contact wave between the two rarefaction waves, if the waves are weak, depending on the size of the disturbance, and have comparable strengths. Corollary~\ref{cor:weak} is a kinetic analogue of their result for rarefaction waves. For the ideal gas these results have a condition that connects the size of the disturbance with the adiabatic exponent, with the strength of the wave or with its age. Theorem~\ref{e:thm:Aage} has no such condition.

\emph{Entropy production.} For lower bounds of $\mathfrak D$ in terms of the relative entropy see \cite{BC,V}, and \cite{WL} for recent results without a pointwise lower bound for $f$. Bisi, Ca\~nizo and Lods \cite{BCL} use the entropy of the gain term for the linear Boltzmann equation. In \eqref{e:eq:LS} it is not the distance to a Maxwellian that is controlled but the size of the dense part of $g$, weighted with the frequency of the collisions. The square in the entropy production that is completed with the inverse of the linearized operator goes back to \cite{BGL}, and Chen and Jiang \cite{CJ} used it recently for the entropy relative to a local Maxwellian near a constant state. Here the correction is a part of the functional, the cancellation holds for all times, and neither the wave nor the disturbance has to be near a constant state.

\part{Data far from local equilibrium, and old rarefaction waves}

\section{The wave and the entropy relative to it}\label{sec:entropy}
\subsection{Rarefaction waves in the mass coordinate}\label{sec:wave}
In Sections~\ref{sec:entropy} to~\ref{sec:follow} the mean free path is one, and the equation is \eqref{eq:Bz}. We write the equations of Euler in the coordinates $(t,y)$, where $y$ is the mass coordinate. For an ideal gas with the specific volume $\tau$, the velocity $u$, the temperature $\theta$, the pressure $p=\theta/\tau$ and the entropy $s=\log\tau+\frac32\log\theta$ they are $\partial_t\tau=\partial_yu$, $\partial_tu+\partial_yp=0$ and $\partial_ts=0$. We have
\begin{equation}\label{eq:pts}
p=p(\tau,s)=\tau^{-5/3}e^{2s/3},\qquad p_\tau=-\frac53\,\frac p\tau,\qquad p_s=\frac23\,p .
\end{equation}
(In this section $p$ is the pressure. The exponent $p$ of the norm occurs only in $\norm\cdot_p$ and in conditions like $p>6$.) In a rarefaction wave the entropy is a constant $\bar s$. Let $c(\tau)=(-p_\tau(\tau,\bar s))^{1/2}$. This decreases in $\tau$. Let $w(t,y)$ be a smooth solution of $\partial_tw+w\,\partial_yw=0$ with negative values, define $\bar\tau$ by $-c(\bar\tau)=w$, and let $\bar u$ be a function of $\bar\tau$ with the derivative $c(\bar\tau)$. Then $(\bar\tau,\bar u,\bar s)$ is a solution, a wave of the first family. For positive values of $w$ one takes $c(\bar\tau)=w$ and the derivative $-c(\bar\tau)$, and gets a wave of the third family. In both cases $\partial_y\bar u$ is a positive multiple of $\partial_yw$.

\emph{The smooth wave.} Let $t_0\ge1$ be the time at which the datum is given. The centered wave belongs to the function $\min\{\max\{y/t,w_-\},w_+\}$. This is not smooth, and so we take as reference a wave that is smooth and close to it for $t\ge t_0$. For $w_-<w_+$ let $w$ be the solution with
\begin{equation}\label{eq:burg}
w(0,y)=\tfrac12(w_-+w_+)+\tfrac1\pi(w_+-w_-)\arctan(\varepsilon y),\qquad\varepsilon=t_0^{-a_0}.
\end{equation}
Here $a_0\in(0,\frac13]$ depends only on $p$, and we choose it after Lemma~\ref{lem:wave}.
\begin{lemma}\label{lem:burg}
The solution $w$ is smooth for all $t\ge0$ and increases in $y$ from $w_-$ to $w_+$. For $t>0$
\begin{gather*}
\sup_y\partial_yw\le\frac1t,\qquad\int|\partial_yw|^l\dd y\le C\,t^{1-l}\ (l\ge1),\qquad|\partial_y^2w|\le\varepsilon\,\partial_yw,\\
\int_0^\infty\norm{\partial_y^2w}_{L^l}\dd t\le C\varepsilon^{1-1/l}\ (1<l\le\infty).
\end{gather*}
The constants $C$ depend only on $l$ and on an upper bound of $w_+-w_-$. So they do not become large if $w_+-w_-$ is small.
\end{lemma}
\begin{proof}
Let $w_0=w(0,\cdot)$, $z=\varepsilon y_0$ and $\beta=w_+-w_-$. Along $y=y_0+tw_0(y_0)$ we have $\partial_yw=w_0'/(1+tw_0')$ and $\partial_y^2w=w_0''/(1+tw_0')^3$. This proves the first bound, and the second one follows since the integral of $\partial_yw$ is $\beta$. We have $w_0'=\frac{\beta\varepsilon}\pi(1+z^2)^{-1}$ and $|w_0''|=\frac{2\varepsilon|z|}{1+z^2}\,w_0'\le\varepsilon w_0'$, and this gives the third bound. Also $|w_0''|\le C\beta\varepsilon^2(1+z^2)^{-3/2}$. For $t\le1/(\beta\varepsilon)$ we get $\norm{\partial_y^2w}_{L^l}\le C\beta\varepsilon^{2-1/l}$, and the integral over these times is at most $C\varepsilon^{1-1/l}$. Let $t\ge1/(\beta\varepsilon)$ and $z_*=(\beta\varepsilon t)^{1/2}\ge1$. For $|z|\ge z_*$ we have $|\partial_y^2w|\le C\beta\varepsilon^2|z|^{-3}$, and for $|z|\le z_*$ we have $1+tw_0'\ge cz_*^2/(1+z^2)$ and so $|\partial_y^2w|\le C\beta\varepsilon^2z_*^{-6}(1+z^2)^{3/2}$. Since $\dd y=(1+tw_0')\varepsilon^{-1}\dd z$ and $1+tw_0'\le C(1+z_*^2/(1+z^2))$, the norm in $L^l$ is at most
\[
C\beta\varepsilon^{2-1/l}z_*^{-3+1/l}=C\beta\varepsilon^{2-1/l}(\beta\varepsilon t)^{-1-\frac12(1-1/l)} .
\]
The integral of this over $t\ge1/(\beta\varepsilon)$ is at most $C\varepsilon^{1-1/l}$.
\end{proof}
\emph{Two waves.} Let the states $(\tau_\pm,u_\pm,\theta_\pm)$ be connected by a rarefaction wave of the first family, a constant state $(\tau_m,u_m,\theta_m)$ and a rarefaction wave of the third family. All three states have the entropy $\bar s$. Let $(\tau_1,u_1)$ and $(\tau_3,u_3)$ be the smooth waves that belong to \eqref{eq:burg}, and let
\begin{equation}\label{eq:twowaves}
\bar\tau=\tau_1+\tau_3-\tau_m,\qquad\bar u=u_1+u_3-u_m,\qquad\bar\theta=\bar\tau^{-2/3}e^{2\bar s/3},\qquad\bar p=p(\bar\tau,\bar s),\qquad\bar\rho=1/\bar\tau .
\end{equation}
If there is only one wave, the other one is constant. Where $\bar\tau>0$, we have
\begin{equation}\label{eq:Euler}
\partial_t\bar\tau=\partial_y\bar u,\qquad\partial_t\bar u+\partial_y\bar p=\mathsf r_0,\qquad\partial_t\bar\theta=-\tfrac23\,\bar p\,\partial_y\bar u ,
\end{equation}
with $\mathsf r_0=\partial_y(p(\bar\tau,\bar s)-p(\tau_1,\bar s)-p(\tau_3,\bar s))$, and this is zero for one wave. Let $\mathsf a=\partial_y\bar u$, and let $\mathsf r$ be the sum of $\mathsf a^2$, $|\mathsf r_0|$ and the absolute values of the second derivatives of $\bar\tau$, $\bar u$ and $\bar\theta$ with respect to $(t,y)$.
\begin{lemma}\label{lem:wave}
Let $l_0>1$. If $a_0\le\frac12(1-\frac1{l_0})$, then there are $a>0$, depending only on $a_0$ and $l_0$, and for every compact set of states $(\tau,u,\theta)$ with $\tau,\theta>0$ numbers $C$ and $t_*$ such that for all waves whose states lie in this set, also the state in the middle, and for $t_0\ge t_*$ and $t\ge t_0$ the following holds. The functions $\bar\tau$, $\bar u$ and $\bar\theta$ are in a compact set of $(0,\infty)\times\R\times(0,\infty)$ that does not depend on $t_0$. We have $\mathsf a\ge0$,
\begin{gather*}
|\partial_y\bar\tau|+|\partial_y\bar\theta|\le C\,\mathsf a,\qquad\sup_y\mathsf a\le\frac Ct,\qquad\int\mathsf a^l\dd y\le C_l\,t^{1-l}\ (l\ge1),\qquad|\mathsf r_0|\le\mathsf r\le C\,\mathsf a,\\
\int_{t_0}^\infty\bigl(\sup_y\mathsf r+\norm{\mathsf r(t)}_{L^l}\bigr)\dd t\le C_l\,t_0^{-a}\qquad\text{for all }l\in[l_0,\infty).
\end{gather*}
\end{lemma}
We use this lemma only for finitely many numbers $l$. They come from H\"older's inequality with the exponents in \eqref{eq:Fe} below and depend only on $p$. Let $l_0>1$ be the smallest of them, and $a_0=\min\{\frac13,\frac12(1-\frac1{l_0})\}$.
\begin{proof}
Constants depend on the compact set and on $l$. By Lemma~\ref{lem:burg} $\mathsf a=\partial_yu_1+\partial_yu_3$ is the sum of two functions that are not negative and satisfy the bounds for $\mathsf a$. Derivatives in $t$ of $(\tau_1,u_1)$ and $(\tau_3,u_3)$ are given by the equations. So all second derivatives are at most $C(|\partial_y^2w|+|\partial_yw|^2)$, with the sum over the two waves, and this is at most $C\mathsf a$. By Lemma~\ref{lem:burg} the integral over $t\ge t_0$ of the norms in $L^l$ and in $L^\infty$ of $\partial_y^2w$ is at most $C\varepsilon^{1-1/l}$ and $C\varepsilon$, and the one of $\mathsf a^2$ is at most $C\int_{t_0}^\infty(t^{-2+1/l}+t^{-2})\dd t\le Ct_0^{-(1-1/l)}$.

\emph{Two waves.} We have $w\le-c_0$ for the first wave and $w\ge c_0$ for the third one, with a constant $c_0>0$. Let $y\le0$. The point $(t,y)$ lies on a characteristic of the third wave that starts at $y_0\le y-c_0t$. There $w_0(y_0)-w_-\le C/(\varepsilon|y_0|)$, and so
\begin{equation}\label{eq:apart}
|\tau_3-\tau_m|\le\frac C{\varepsilon t}\quad(y\le0),\qquad\partial_yu_3\le\frac C{\varepsilon\,(|y|+c_0t)^2}\quad(y\le0),
\end{equation}
because $w_0'(y_0)\le C\varepsilon^{-1}y_0^{-2}$. For the first wave the same holds for $y\ge0$. Since $\varepsilon t\ge t_0^{1-a_0}$, this proves the claim about the compact set for large $t_0$. Moreover
\[
|\mathsf r_0|\le C\bigl(\partial_yu_1\,|\tau_3-\tau_m|+\partial_yu_3\,|\tau_1-\tau_m|\bigr)\le C\,\mathsf a .
\]
For $y\le0$ the first product is at most $C(\varepsilon t)^{-1}\partial_yu_1$, and for $y\ge0$ it is at most $C\varepsilon^{-1}(|y|+c_0t)^{-2}$. So its norm in $L^l$ is at most $C\varepsilon^{-1}t^{-2+1/l}$, and its supremum at most $C\varepsilon^{-1}t^{-2}$. The second product is the same. The integrals over $t\ge t_0$ are at most
\[
C\varepsilon^{-1}t_0^{-(1-1/l)}=C\,t_0^{a_0-(1-1/l)}\le C\,t_0^{-a_0} .
\]
So the last claim holds with $a=a_0(1-\frac1{l_0})$.
\end{proof}
\emph{The mass coordinate of the reference will be the one of the gas.} For a solution $f$ of the Boltzmann equation on $[t_0,T]$ let $\rho=\int f\dd v$ and $\rho u=\int v_1f\dd v$. Let $x_0=t_0u^{\mathrm R}(0)$, where $u^{\mathrm R}(0)$ is the velocity of the centered wave at the point $y=0$ of the mass coordinate, not at the point $x=0$, see Section~\ref{sec:start}. For two waves this is $u_m$. Let $y(t,x)$ be the Lipschitz continuous function with
\begin{equation}\label{eq:ycoord}
\partial_xy=\rho,\qquad\partial_ty=-\rho u,\qquad y(t_0,x_0)=0 .
\end{equation}
It exists, because the mass is conserved, and the equations hold almost everywhere.
Let
\begin{equation}\label{eq:Mbar}
\bar M(t,x,v)=\bar\rho\,(2\pi\bar\theta)^{-3/2}\exp\Bigl(-\frac{|v-\bar ue_1|^2}{2\bar\theta}\Bigr),
\end{equation}
where $\bar\rho$, $\bar u$ and $\bar\theta$ are taken at the point $(t,y(t,x))$. The function $y(t,\cdot)$ need not be strictly increasing. For a function $k(t,y,v)$ we write $k$ also for $k(t,y(t,x),v)$. Then
\begin{equation}\label{eq:transport}
(\partial_t+v_1\partial_x)\bigl[k(t,y(t,x),v)\bigr]=\partial_tk+\rho\,(v_1-u)\,\partial_yk ,
\end{equation}
\emph{and no derivative of $f$ occurs.} Since $\rho$ and $\rho u$ are bounded, \eqref{eq:transport} has a meaning also where $\rho=0$.

\subsection{An exact identity}\label{sec:identity}
For $f,g\ge0$ let $\mathsf h[f|g]=f\log\frac fg-f+g\ge0$. In this subsection let $f$ be a solution on $[t_0,T]$ that is bounded in $\norm\cdot_p$, $p>6$. Where $\rho>0$ let $M_f$ be the Maxwellian with the density $\rho$, the mean velocity and the temperature $\theta$ of $f$, let $U=\rho^{-1}\int vf\dd v=(u,U_2,U_3)$, $c=v-U$, $\tau=1/\rho$, $p=\rho\theta$, and
\[
P=\int(v_1-u)^2f\dd v,\qquad\sigma=P-p,\qquad\mathsf q=\int\tfrac12c_1|c|^2f\dd v,\qquad s=\log\tau+\tfrac32\log\theta .
\]
We define the entropy per mass of the gas by
\begin{equation}\label{eq:sf}
\int f\log f\dd v=-\rho\,(s_f+c_0),\qquad c_0=\tfrac32\log(2\pi)+\tfrac32,\qquad\text{so that}\quad\rho\,(s-s_f)=\int\mathsf h[f|M_f]\dd v\ge0 .
\end{equation}
Let $p(\tau,s|\bar\tau,\bar s)=p(\tau,s)-\bar p-p_\tau(\bar\tau,\bar s)(\tau-\bar\tau)-p_s(\bar\tau,\bar s)(s-\bar s)$. The function $p(\tau,s)$ is convex, since $p_{\tau\tau}p_{ss}-p_{\tau s}^2=(\frac{40}9\cdot\frac49-\frac{100}{81})\,p^2\tau^{-2}=\frac{20}{27}\,p^2\tau^{-2}>0$. So
\begin{equation}\label{eq:Ppos}
\mathsf P:=\rho\,\Bigl(p(\tau,s|\bar\tau,\bar s)+\tfrac23\,\bar p\,(s-s_f)\Bigr)\ge0 .
\end{equation}
The number $\mathfrak D\ge0$ in the next lemma is the entropy production of $f(t,x,\cdot)$. Its formula stands at the beginning of Section~\ref{sec:production}.
\begin{lemma}\label{lem:identity}
Let
\begin{equation}\label{eq:identity}
\mathsf I=-\bar\theta\,\mathfrak D-\mathsf a\,\mathsf P-\rho\,\mathsf a\,\sigma+\rho\,\partial_y\bar\theta\int(v_1-u)f\log f\dd v-\rho\,(u-\bar u)\,\mathsf r_0 .
\end{equation}
For smooth and positive solutions that decay fast, $\int(\partial_t+v_1\partial_x)(\bar\theta\,\mathsf h[f|\bar M])\dd v=\mathsf I$. In general let $\chi_L(x)\in[0,1]$, $L\ge1$, be smooth functions with $\chi_L=1$ for $|x|\le L$, $\chi_L=0$ for $|x|\ge2L$ and $|\chi_L'|\le CL^{-1}$. Then for $t_0\le t'\le t\le T$
\begin{equation}\label{eq:cutoff}
\Bigl[\int\!\!\int\chi_L\,\bar\theta\,\mathsf h[f|\bar M]\dd v\dd x\Bigr]_{t'}^t\le\int_{t'}^t\!\int\chi_L\,\mathsf I\dd x\dd s+\int_{t'}^t\!\int\!\!\int v_1\chi_L'\,\bar\theta\,\mathsf h[f|\bar M]\dd v\dd x\dd s .
\end{equation}
\end{lemma}
\begin{proof}
First we compute formally. Let $\psi=\bar\theta\log\bar M=-\bar\theta\,(\bar s+\frac32\log(2\pi))-\frac12|v-\bar ue_1|^2$. Then $\bar\theta\,\mathsf h[f|\bar M]=\bar\theta(f\log f-f)-f\psi+\bar\theta\bar M$. For each $(t,x)$ the function $\psi$ is a linear combination of $1$, $v$ and $|v|^2$. So $\int Q(f,f)(\bar\theta\log f-\psi)\dd v=-\bar\theta\,\mathfrak D$. By \eqref{eq:transport} the other terms are
\begin{gather*}
\partial_t\bar\theta\int(f\log f-f)\dd v+\rho\,\partial_y\bar\theta\int(v_1-u)f\log f\dd v
-\int f\bigl(\partial_t\psi+\rho\,(v_1-u)\,\partial_y\psi\bigr)\dd v\\
+\int(\partial_t+v_1\partial_x)(\bar\theta\bar M)\dd v .
\end{gather*}
We have $\partial_t\psi=-\partial_t\bar\theta\,(\bar s+\frac32\log(2\pi))+(v_1-\bar u)\partial_t\bar u$ and the same for $\partial_y$. Since $\int(v_1-u)f\dd v=0$ and $\int(v_1-u)(v_1-\bar u)f\dd v=P$, the term with $\psi$, with its sign, is
\[
\partial_t\bar\theta\,\rho\,\bigl(\bar s+\tfrac32\log(2\pi)\bigr)-\rho\,(u-\bar u)\,\partial_t\bar u-\rho\,\mathsf a\,P .
\]
With \eqref{eq:sf} the terms with $\partial_t\bar\theta$ are together $-\rho\,\partial_t\bar\theta\,(s_f-\bar s+\frac52)$, and by \eqref{eq:Euler} this is $\rho\,\mathsf a\,(\frac23\bar p\,(s_f-\bar s)+\frac53\bar p)$. Since $\int\bar\theta\bar M\dd v=\bar p$ and $\int v_1\bar\theta\bar M\dd v=\bar p\,\bar u$, the last integral is $\partial_t\bar p-\rho u\,\partial_y\bar p+\rho\,\partial_y(\bar p\,\bar u)=\partial_t\bar p+\rho\,\bar p\,\mathsf a-\rho\,(u-\bar u)\,\partial_y\bar p$. Here $\partial_t\bar p=-\frac53\bar p\,\bar\rho\,\mathsf a$. We insert $\partial_t\bar u=-\partial_y\bar p+\mathsf r_0$. The terms with $\partial_y\bar p$ cancel, and there remains
\[
-\bar\theta\,\mathfrak D+\rho\,\partial_y\bar\theta\int(v_1-u)f\log f\dd v-\rho\,(u-\bar u)\,\mathsf r_0-\rho\,\mathsf a\,\Bigl(P-\bar p-\tfrac23\bar p\,(s_f-\bar s)+\tfrac53\bar p\,\bar\rho\,(\tau-\bar\tau)\Bigr).
\]
By \eqref{eq:pts} the last bracket is $\sigma+p(\tau,s|\bar\tau,\bar s)+\frac23\bar p(s-s_f)$. Where $\rho=0$ all formulas hold with $\mathsf P=\frac53\bar p\bar\rho$, and the other terms with the factor $\rho$ are zero there. (The stress $\sigma$ has nothing to do with the variable $\sigma\in\Sph$ in the collision integral.)

\emph{Proof of} \eqref{eq:cutoff}. We multiply the equation by $\chi_L(\bar\theta\log(f+\epsilon M_*)-\psi)$ with a fixed Gaussian $M_*$, integrate over $x$, $v$ and $[t',t]$, and let $\epsilon\to0$. As in the proof of \cite[Lemma 2.1]{G2} the terms with $\log f$ converge by dominated convergence, and for the dissipation we use Fatou's lemma. This gives an inequality. (There the reference is one Maxwellian. Here the derivatives fall also on $\bar\theta$ and on $\psi$. They give bounded functions times $1$, $v$ and $|v|^2$, and since $p>6$, these terms converge too. The function $M_*$ depends only on $v$, so that no derivative falls on it.)
\end{proof}
\emph{The macroscopic part has a sign for all states of the gas, not only near the wave.} This is known for the equations of Euler and of Navier and Stokes. For it one needs the weight $\bar\theta$ and the mass coordinate of the gas.

\subsection{The first correction}\label{sec:corr}
The terms in \eqref{eq:identity} with $\sigma$ and $\partial_y\bar\theta$ are not quadratic. For a gas that follows the wave they are of the order $t^{-2}$ on a set whose length grows like $t$, and so is $\mathfrak D$. This is the entropy that the wave itself produces by viscosity and heat conduction. If the wave is not constant, its integral over time grows like $\log t$. We show that it cancels exactly.

For functions $g$ and $k$ of $v$ let $\nu_g(v)=\int|v-w|\,g(w)\dd w$ and
\[
Q^+(g,k)(v)=\int|v-w|\,g(v')\,k(w')\dd\sigma\dd w,\qquad Q(g,k)=Q^+(g,k)-\tfrac12\bigl(g\,\nu_k+k\,\nu_g\bigr).
\]
Both $Q^+$ and $Q$ are symmetric, because $\sigma\mapsto-\sigma$ exchanges $v'$ and $w'$. For a Maxwellian $M'$ let $\mathcal L_{M'}$ be defined by $2Q(M',M'k)=-M'\mathcal L_{M'}k$. For $\Delta k=k(v')+k(w')-k(v)-k(w)$ we have
\begin{equation}\label{eq:weak}
\int Q(f,f)\,k\dd v=-\frac14\int|v-w|\,(f'f'_*-ff_*)\,\Delta k,\qquad\int M'k\,\mathcal L_{M'}k\dd v=\frac14\int|v-w|\,M'M'_*\,(\Delta k)^2 ,
\end{equation}
where integrals without a measure are over $v$, $w$ and $\sigma$. Let $M$ be the Maxwellian with density one, mean velocity zero and temperature one, and let $\chi_1$ and $\chi_4$ be the solutions of
\[
\mathcal L_M\chi_1=\zeta_1=v_1^2-\tfrac13|v|^2,\qquad\mathcal L_M\chi_4=\zeta_4=\tfrac12v_1(|v|^2-5)
\]
that are orthogonal to $1$, $v$ and $|v|^2$ with the weight $M$. \emph{In this subsection and in the next one we may suppose that $p\le13$.} For, if $p>13$, then $\norm f_{13}\le\norm f_p$, and we use the results for the weight $13$. Let $m=\min\{3,\frac{p-2}2\}$. So $2<m<p-4$, because $p>6$. By Lemma~\ref{lem:Linv} $\chi_1$, $\chi_4$, their derivatives and the functions $v\cdot\nabla\chi_1$ and $v\cdot\nabla\chi_4$ are at most $C\ang v^m$.

\emph{A cut-off for large velocities.} The solution $f$ may decay so slowly that $\int f\chi_i^2\dd v$ is infinite. So we cut the functions $\chi_i$ off at a velocity that grows with time. Let $\vartheta_0:[0,\infty)\to[0,1]$ be smooth, equal to one on $[0,1]$ and zero on $[2,\infty)$. For a number $b\in(0,\frac1{20}]$, which we choose later, let
\begin{equation}\label{eq:Rt}
R=R(t)=t_0^b\,e^{b(t-t_0)}\quad(t\ge t_0),\qquad\ang v_R=\min\{\ang v,R\},\qquad\chi_i^R(v)=\vartheta_0(|v|/R)\,\chi_i(v).
\end{equation}
With $\bar c=v-\bar ue_1$ and $\tilde c=\bar\theta^{-1/2}\bar c$ let
\begin{equation}\label{eq:phi}
\varphi=-\bar\theta^{1/2}\,\mathsf a\,\chi_1^R(\tilde c)-\partial_y\bar\theta\,\chi_4^R(\tilde c).
\end{equation}
We have $\mathcal L_{\bar M}[k(\tilde c)]=\bar\rho\,\bar\theta^{1/2}(\mathcal L_Mk)(\tilde c)$ for hard spheres. The function $\chi_i-\chi_i^R$ is zero for $|v|\le R$, and for $|v|\le\frac R2$ one of the velocities $w$, $v'$, $w'$ can be larger than $R$ only if $|w|^2\ge\frac34R^2$. So
\begin{equation}\label{eq:Lphi}
\begin{gathered}
\mathcal L_{\bar M}\varphi=-\mathsf b+\mathsf z,\qquad\mathsf b=\bar\rho\,\mathsf a\,\bigl(\bar c_1^2-\tfrac13|\bar c|^2\bigr)+\bar\rho\,\frac{\partial_y\bar\theta}{\bar\theta}\,\bar c_1\bigl(\tfrac12|\bar c|^2-\tfrac52\bar\theta\bigr),\\
|\mathsf z|\le C\,\mathsf a\ang v^{m+1}\bigl(\mathbf 1_{\{|v|\ge cR\}}+e^{-cR^2}\bigr).
\end{gathered}
\end{equation}
Without the cut-off $\bar M(1+\varphi/\bar\theta)$ is the first approximation of Chapman and Enskog. We suppose that $t_0^b$, and so $R(t)$, is larger than a constant. Since $R'=bR$, $\mathsf a^2\le\mathsf r$ and $\tilde c$ contains the factor $\bar\theta^{-1/2}$, we have
\begin{equation}\label{eq:phibound}
|\varphi|\le C\,\mathsf a\ang v_R^m,\qquad|\partial_t\varphi|+|\partial_y\varphi|\le C\,\mathsf r\ang v_R^m+C\,\mathsf a\ang v_R^m\,\mathbf 1_{\{|v|\ge cR\}} .
\end{equation}
In this subsection we suppose that $\norm{f(t)}_p\le W$ and that there are $\gamma\in(0,1]$ and functions $f^1,f^2\ge0$ with
\begin{equation}\label{eq:Hsplit}
f=f^1+f^2,\qquad\norm{f^1(t)}_p\le We^{-\gamma(t-t_0)},\qquad\norm{f^2(t)}_{13}\le W\qquad(t_0\le t\le T).
\end{equation}
This is what Lemma~\ref{lem:tail} gives, if $W$ is replaced by a larger number. If $8b\le\gamma$, then
\begin{equation}\label{eq:momR}
\int\ang v^{1+\delta}\ang v_R^k\,f\dd v\le C\,t_0^{8b}\qquad\bigl(0\le k\le8,\ 0\le\delta\le\tfrac12\bigr),
\end{equation}
because $f^2$ contributes at most a constant and $f^1$ at most $Ce^{-\gamma(t-t_0)}R^k$.
\begin{lemma}\label{lem:square}
Let $\Lambda$ be the logarithmic mean of $f'f'_*$ and $ff_*$, that is, $\Lambda=(f'f'_*-ff_*)/\log\frac{f'f'_*}{ff_*}$, and
\[
\mathfrak D_\varphi=\frac14\int|v-w|\,\frac{\bigl(f'f'_*-ff_*-\bar\theta^{-1}\Lambda\,\Delta\varphi\bigr)^2}\Lambda\ge0,\qquad\mathsf A_g=\frac1{4\bar\theta}\int|v-w|\,g\,g_*\,(\Delta\varphi)^2 .
\]
If the two products are equal and positive, $\Lambda$ is this number. If only one of them is zero, the integrand of $\mathfrak D_\varphi$ is infinite, and if both are zero, it is zero, as for $\mathfrak D$. Then
\begin{gather}
-\bar\theta\,\mathfrak D-2\int Q(f,f)\,\varphi\dd v\le-\bar\theta\,\mathfrak D_\varphi+\mathsf A_f,\qquad\mathfrak D\le2\,\mathfrak D_\varphi+C\,t_0^{8b}\,\mathsf a^2,\label{eq:square}\\
\Bigl|\int\bar M\bigl(\partial_t\varphi+\bar\rho\,\bar c_1\,\partial_y\varphi\bigr)\dd v-\mathsf A_{\bar M}\Bigr|\le C\,\mathsf a\,e^{-cR^2} .\label{eq:cancel}
\end{gather}
Here $C$ depends on $W$ too.
\end{lemma}
\begin{proof}
Let $X=f'f'_*-ff_*$. Then $\mathfrak D=\frac14\int|v-w|X^2/\Lambda$, and by \eqref{eq:weak}
\begin{equation}\label{eq:squareex}
-\bar\theta\,\mathfrak D-2\int Q(f,f)\,\varphi\dd v=\frac14\int|v-w|\Bigl(-\bar\theta\,\frac{X^2}\Lambda+2X\Delta\varphi\Bigr)=-\bar\theta\,\mathfrak D_\varphi+\frac1{4\bar\theta}\int|v-w|\,\Lambda\,(\Delta\varphi)^2 .
\end{equation}
The logarithmic mean is at most the arithmetic one, and $(\Delta\varphi)^2$ is symmetric under the exchange of the velocities before and after the collision. This proves the first claim. For the second one we use $X^2\le2(X-\bar\theta^{-1}\Lambda\Delta\varphi)^2+2\bar\theta^{-2}\Lambda^2(\Delta\varphi)^2$. Since $\ang{v'}_R\le\ang v_R+\ang w_R$, \eqref{eq:phibound} gives $(\Delta\varphi)^2\le C\mathsf a^2(\ang v_R^{2m}+\ang w_R^{2m})$, and $2m\le6$. So $\mathsf A_f\le C\,t_0^{8b}\,\mathsf a^2$ by \eqref{eq:momR}.

Now \eqref{eq:cancel}. Let first $R=\infty$. Then $\varphi$ is orthogonal to $1$, $v$ and $|v|^2$ with the weight $\bar M$. So the integrals of $\bar M\varphi$ and $\bar M\bar c_1\varphi$ are zero for all $(t,y)$, and we can put the derivatives on $\bar M$:
\[
-\int\bar M\bigl(\partial_t\varphi+\bar\rho\,\bar c_1\,\partial_y\varphi\bigr)\dd v=\int\varphi\,\bar M\,\bigl(\partial_t+\bar\rho\,\bar c_1\partial_y\bigr)\log\bar M\dd v .
\]
(If the derivative in $y$ falls on $\bar c_1$, the result is zero for the same reason.) Up to a linear combination of $1$, $v$ and $|v|^2$ the function $(\partial_t+\bar\rho\bar c_1\partial_y)\log\bar M$ is
\[
\frac{\bar\rho\,\mathsf a\,\bar c_1^2}{\bar\theta}+\frac{\bar\rho\,\partial_y\bar\theta}{2\bar\theta^2}\,\bar c_1|\bar c|^2 ,
\]
and so it is $\mathsf b/\bar\theta$ up to such a combination. For $R=\infty$ we have $\mathsf z=0$, the integral is $-\bar\theta^{-1}\int\bar M\varphi\,\mathcal L_{\bar M}\varphi\dd v$, and by \eqref{eq:weak} this is $-\mathsf A_{\bar M}$. For finite $R$ the functions $\varphi$, $\partial_t\varphi$ and $\partial_y\varphi$ differ from the ones for $R=\infty$ only for $|v|\ge cR$, and there at most by $C\mathsf a\ang v^m$, since $\mathsf r\le C\mathsf a$. With the weight $\bar M$ this gives an error of at most $C\mathsf a\,e^{-cR^2}$. The number $\mathsf A_{\bar M}$ changes at most by $C\mathsf a^2e^{-cR^2}$, since $\Delta\varphi$ changes only where $|v|^2+|w|^2\ge cR^2$.
\end{proof}

\subsection{The entropy stays bounded}\label{sec:bounded}
Let
\[
\mathcal E(t)=\iint\bar\theta\,\mathsf h[f|\bar M]\dd v\dd x ,\qquad\mathsf e(t,x)=\int\mathsf h[f|\bar M]\dd v .
\]
In this subsection constants $C$ and $c>0$ depend on $p$, on $W$, on a compact set that contains all states of the wave and on the numbers that are named.

\emph{The set where the density is small.} Let $\rho_0>0$ be a small constant, which we choose in the proof of Proposition~\ref{prop:entropy}, and $\mathcal N(t)=\{x:\rho(t,x)<\rho_0\}$. If $\rho_0$ is small, Jensen's inequality gives $\mathsf e\ge c$ in $\mathcal N$. So $|\mathcal N(t)|\le C\mathcal E(t)$. For a function $k(t,y)\ge0$ we have $\dd x\le\rho_0^{-1}\dd y$ outside of $\mathcal N$, and therefore
\begin{equation}\label{eq:dxdy}
\int k(t,y(t,x))\dd x\le\rho_0^{-1}\int k\dd y+C\sup_yk(t,\cdot)\;\mathcal E(t).
\end{equation}
\begin{lemma}\label{lem:crude}
Let $\norm{f(t)}_p\le W$ on $[t_0,T]$ and $\mathcal E(t_0)<\infty$. Then $\mathcal E$ is bounded on $[t_0,T]$, and for $t\le t'\le\min\{t+1,T\}$
\begin{equation}\label{eq:Ecrude}
\mathcal E(t')+c\int_t^{t'}\!\int\mathfrak D\dd x\dd s\le\mathcal E(t)+C\,(t'-t)\,(1+\mathcal E(t)).
\end{equation}
\end{lemma}
\begin{proof}
Let $\chi_L(x)$ be the cut-off functions in \eqref{eq:cutoff}. They are one for $|x|\le L$ and zero for $|x|\ge2L$, and $|\chi_L'|\le CL^{-1}$. All terms on the right side of \eqref{eq:identity} except the first two are at most $C\mathsf a$, since $\norm f_p\le W$ and $p>6$, and the first two are not positive. Let $\mathcal E_L=\iint\chi_L\bar\theta\,\mathsf h[f|\bar M]\dd v\dd x$. Since $\mathsf e\ge c$ in $\mathcal N$, \eqref{eq:dxdy} holds with $\chi_L$ in the integral on the left side and $C\mathcal E_L$ in place of $C\mathcal E$. With $k=\mathsf a$ this gives $\int\chi_L\mathsf a\dd x\le C(1+\mathcal E_L)$. The term with $\chi_L'$ is at most a constant, because $\int|v_1|\,\mathsf h[f|\bar M]\dd v\le C$. So $\mathcal E_L(t')\le\mathcal E(t_0)+C\int_{t_0}^{t'}(1+\mathcal E_L)\dd s$, and Gronwall's inequality bounds $\mathcal E_L$ uniformly in $L$. Now the term with $\chi_L'$ tends to zero for $L\to\infty$: the velocities $|v|\le V$ contribute at most $CVL^{-1}\int\mathcal E\dd s$ and the others at most $CV^{6-p}$, uniformly in $L$, and we let first $L\to\infty$ and then $V\to\infty$. This gives $\mathcal E(t')+c\int_t^{t'}\!\int\mathfrak D\le\mathcal E(t)+C\int_t^{t'}(1+\mathcal E)\dd s$ and with Gronwall's inequality the claim.
\end{proof}
\begin{proposition}\label{prop:entropy}
Let $p>6$. For every compact set of states with positive density and temperature there is $c_1>0$ with the following property. For all $W\ge1$ and $\gamma\in(0,1]$ there are $C\ge1$, $t_*\ge1$ and $a,b\in(0,1)$, depending only on $p$, $W$, $\gamma$ and this set, such that the following holds, if all states of the wave are in this set (for two waves also the one in the middle): for $t_0\ge t_*$ and every solution on $[t_0,T]$ with $\norm{f(t)}_p\le W$, \eqref{eq:Hsplit} and $\mathcal E(t_0)<\infty$
\[
\mathcal E(t)+c_1\int_{t_0}^t\!\int\bigl(\mathfrak D_\varphi+\mathsf a\,\mathsf P\bigr)\dd x\dd s\le(1+Ct_0^{-a})\,\mathcal E(t_0)+Ct_0^{-a}\qquad(t_0\le t\le T).
\]
Moreover, for every interval $I\subset[t_0,T]$
\begin{equation}\label{eq:Ddiss}
\int_I\int\mathfrak D\dd x\dd t\le2\int_I\int\mathfrak D_\varphi\dd x\dd t+C\int_It^{-1/2}\,(1+\mathcal E(t))\dd t .
\end{equation}
\end{proposition}
It is important that $c_1$ and the factor $1$ in front of $\mathcal E(t_0)$ do not depend on $W$. So the entropy and the integral of $\mathfrak D_\varphi$ over all $x$ and $t$ are bounded by numbers that do not depend on the bound for the norm, if $t_0$ is large, depending on this bound. (The integral of $\mathfrak D$ itself is not bounded for a wave that is not constant, since the wave produces entropy, see the remark after the proof.)
\begin{proof}
Constants $C$ and $c>0$ depend only on $p$, $W$, $\gamma$ and the compact set. The letter $a$ stands for a number in $(0,\frac12]$ that depends only on $p$ and may be different at each place. We choose $b$ at the end. Let $\norm{g}_{(k)}=\int\ang v^k|g|\dd v$, and let $F=f-\bar M$. We have $\mathsf e\le C$, because $p>5$. We claim that
\begin{equation}\label{eq:Fe}
\begin{gathered}
\norm F_{(2)}\le C\,\mathsf e^{1/2},\qquad\norm F_{(m+1)}\le C\,\mathsf e^{a},\\
\int\ang v\,\ang v_R^{2m}|F|\dd v\le C\,t_0^{8b}\,\mathsf e^a,\qquad\int_{\{|v|\ge cR\}}\ang v^{m+1}|F|\dd v\le CR^{-a}\,\mathsf e^a .
\end{gathered}
\end{equation}
Where $f\le2\bar M$, we have $\mathsf h[f|\bar M]\ge cF^2/\bar M$, and the Cauchy--Schwarz inequality gives the first claim for this part. Where $f>2\bar M$, we have $0\le F\le f\le C\mathsf h[f|\bar M]$. If in addition $f\le\bar M^{1/2}$, the Cauchy--Schwarz inequality gives $\int\ang v^2F\dd v\le(\int F\dd v)^{1/2}(\int\ang v^4\bar M^{1/2}\dd v)^{1/2}$. If $f>\bar M^{1/2}$, then $\log(f/\bar M)\ge c\ang v^2$ and $\ang v^2F\le C\mathsf h[f|\bar M]$. This proves the first claim. The others follow from it by H\"older's inequality, since the integrals of $\ang v^{m+1+\delta}|F|$ and of $\ang v^{1+\delta}\ang v_R^{(1+\delta)2m}|F|$ are bounded by $C$ and $Ct_0^{8b}$ for a small $\delta>0$, by $m+4<p$ and \eqref{eq:momR}.

With $k=\mathsf a^l$ and $k=\mathsf r^l$, $\frac1l=1-a$, H\"older's inequality and Lemma~\ref{lem:wave} give
\begin{equation}\label{eq:aint}
\int\mathsf a\dd x\le C(1+\mathcal E),\qquad\int\mathsf a\,\mathsf e^a\dd x\le Ct^{-a}(1+\mathcal E),\qquad\int\mathsf r\,\mathsf e^a\dd x\le\mathsf g(t)\,(1+\mathcal E).
\end{equation}
Here and below $\mathsf g$ stands for functions with $\int_{t_0}^\infty\mathsf g\dd t\le Ct_0^{-a}$, which may be different at each place.

\emph{The balance.} Let $\mathcal C(t)=\iint f\varphi\dd v\dd x$. By \eqref{eq:transport} its derivative is the integral of $\int Q(f,f)\varphi\dd v+\int f(\partial_t\varphi+\rho(v_1-u)\partial_y\varphi)\dd v$ over $x$. By Lemma~\ref{lem:crude} $\mathfrak D$ is finite for almost every $(t,x)$. With Lemmas~\ref{lem:identity} and~\ref{lem:square}
\begin{equation}\label{eq:balance}
\frac{\mathrm d}{\mathrm dt}(\mathcal E-\mathcal C)\le-\int\bigl(\bar\theta\,\mathfrak D_\varphi+\mathsf a\,\mathsf P\bigr)\dd x+\int\bigl(\mathsf R_1+\mathsf R_2+\mathsf R_3+C\,\mathsf a\,e^{-cR^2}\bigr)\dd x
\end{equation}
in the sense of integrals over time intervals, where
\begin{align*}
\mathsf R_1&=\mathsf A_f-\mathsf A_{\bar M}-\int f\bigl(\partial_t\varphi+\rho\,(v_1-u)\,\partial_y\varphi\bigr)\dd v+\int\bar M\bigl(\partial_t\varphi+\bar\rho\,\bar c_1\,\partial_y\varphi\bigr)\dd v,\\
\mathsf R_2&=\int Q(f,f)\,\varphi\dd v-\rho\,\mathsf a\,\sigma+\rho\,\partial_y\bar\theta\int(v_1-u)f\log f\dd v,\qquad\mathsf R_3=-\rho\,(u-\bar u)\,\mathsf r_0 .
\end{align*}
Indeed, $\mathsf A_{\bar M}$ is cancelled by \eqref{eq:cancel}. (All integrals converge by Lemma~\ref{lem:crude}. The terms with the derivative of the cut-off functions $\chi_L$ in the proof of this lemma tend to zero for $L\to\infty$. For, the velocities $|v|\le V$ contribute at most $CVL^{-1}\int\mathcal E\dd s$ and the others at most $CV^{6-p}$, and in the balance of $\mathcal C$ these terms are at most $CL^{-1}\int\!\int\mathsf a\dd x\dd s$.)

\emph{The linear errors.} All terms in $\mathsf R_1$ and $\mathsf R_3$ vanish for $f=\bar M$. The difference of $\rho(v_1-u)$ and $\bar\rho\,\bar c_1$ is at most $C\ang v\norm F_{(1)}$, and $\rho(u-\bar u)=\int(v_1-\bar u)F\dd v$. By \eqref{eq:phibound}, \eqref{eq:Fe}, \eqref{eq:momR} and since $\mathsf a^2\le\mathsf r$ and $\int_{\{|v|\ge cR\}}\ang v^{m+1}(f+\bar M)\dd v\le CR^{-a}$,
\[
|\mathsf R_1|+|\mathsf R_3|\le C\bigl(t_0^{8b}\,\mathsf r+R^{-a}\,\mathsf a\bigr)\,\mathsf e^a .
\]
Since $\int_{t_0}^\infty R^{-a}\dd t\le C_bt_0^{-ab}$, we get from \eqref{eq:aint}
\begin{equation}\label{eq:Rone}
\int\bigl(|\mathsf R_1|+|\mathsf R_3|+\mathsf a\,e^{-cR^2}\bigr)\dd x\le t_0^{8b}\,\mathsf g(t)\,(1+\mathcal E(t))+C\bigl(R^{-a}+e^{-cR^2}\bigr)(1+\mathcal E(t)).
\end{equation}

\emph{The quadratic errors for small density.} Let $x\in\mathcal N(t)$. Since $\norm f_p\le W$, we have $\norm f_{(k)}\le C\rho^{1-k/(p-3)}$ for $0\le k<p-3$, and $|u|\le C\rho^{-1/(p-3)}$. Moreover $f|\log f|\le C_\delta(f^{1-\delta}+f^{1+\delta})$, and for small $\delta$ H\"older's inequality gives $\int\ang v\,f|\log f|\dd v\le C\rho^{a}$. So each of the three terms in $\mathsf R_2$ is at most $C\,\mathsf a\,\rho^{a}$. On the other hand
\[
\mathsf P\ge\rho\,p(\tau,s|\bar\tau,\bar s)\ge\tfrac53\,\bar p\,\bar\rho-C\rho-\tfrac23\,\bar p\,\rho\,\max\{s,0\}\ge c ,
\]
because $\theta\le C\rho^{-2/(p-3)}$ and so $s\le C\log\frac1\rho$. If $\rho_0$ is small enough, then $|\mathsf R_2|\le\frac12\mathsf a\mathsf P$ in $\mathcal N$. \emph{Here the good term of the wave controls the gas near vacuum.}

\emph{The quadratic errors for $\rho\ge\rho_0$.} Now $\theta$ is between two positive constants, and $|u|\le C$. Let $G=f-M_f$. So $\sigma$ and $\mathsf q$ are moments of $G$, and
\[
\int(v_1-u)f\log f\dd v=-\frac{\mathsf q}\theta+\int(v_1-u)\,\mathsf h[f|M_f]\dd v .
\]
Let $\mu=We^{-\gamma(t-t_0)}$. Lemma~\ref{lem:Eprod} with $q=13$ gives, since $\eta=\frac29<\frac14$,
\begin{equation}\label{eq:useE}
\norm G_{(m+1)}\le C\,(\mathfrak D^{1/2}+\mu^a\,\mathsf e^a),\qquad\int\ang v\,\mathsf h[f|M_f]\dd v\le C\,(\mathfrak D^{3/4}+\mathfrak D+\mu^a\,\mathsf e^a).
\end{equation}
To get the factor $\mathsf e^a$ we use that both left sides are at most $C\mathsf e^a$, and that $\min\{r_1+r_2,r_3\}\le r_1+(r_2r_3)^{1/2}$ for positive numbers. For, the parameters of $M_f$ are smooth functions of moments of $f$ of the order at most two, so that $\norm{M_f-\bar M}_{(m+1)}\le C\mathsf e^{1/2}$, and $\int\mathsf h[f|M_f]\dd v\le\mathsf e$ while the integral of $\ang v^{1+\delta}\mathsf h[f|M_f]$ is bounded for $3+\delta<p-3$.

We have $Q(M_f,M_f)=0$. By \eqref{eq:Lphi} and the definition of $\mathcal L_{\bar M}$
\[
2\int Q(\bar M,G)\,\varphi\dd v=\int G\,(\mathsf b-\mathsf z)\dd v=\bar\rho\,\Bigl(\mathsf a\,\sigma+\frac{\partial_y\bar\theta}{\bar\theta}\bigl(\mathsf q+(u-\bar u)\,\sigma+U_2\Pi_2+U_3\Pi_3\bigr)\Bigr)-\int G\,\mathsf z\dd v
\]
with $\Pi_i=\int c_1c_iG\dd v$, because $G$ is orthogonal to $1$, $v$ and $|v|^2$. The components $u-\bar u$, $U_2$ and $U_3$ are at most $C\mathsf e^{1/2}$. So
\begin{multline*}
\mathsf R_2=2\int Q(M_f-\bar M,G)\,\varphi\dd v+\int Q(G,G)\,\varphi\dd v+\rho\,\partial_y\bar\theta\int(v_1-u)\,\mathsf h[f|M_f]\dd v\\
+(\bar\rho-\rho)\,\mathsf a\,\sigma+\partial_y\bar\theta\,\Bigl(\frac{\bar\rho}{\bar\theta}-\frac\rho\theta\Bigr)\mathsf q+\frac{\bar\rho\,\partial_y\bar\theta}{\bar\theta}\bigl((u-\bar u)\,\sigma+U_2\Pi_2+U_3\Pi_3\bigr)-\int G\,\mathsf z\dd v .
\end{multline*}
By \eqref{eq:Lphi} and \eqref{eq:Fe} the last integral is at most $C\mathsf a(R^{-a}\mathsf e^a+e^{-cR^2})$. Altogether
\[
|\mathsf R_2|\le C\,\mathsf a\,\bigl(\mathsf e^{1/2}\,\mathfrak D^{1/2}+\mathfrak D+\mathfrak D^{3/4}+(\mu^a+R^{-a})\,\mathsf e^a+e^{-cR^2}\bigr).
\]
\emph{We may not simply absorb a small multiple of $\mathfrak D$, since the wave itself produces entropy at all times.} But $\mathfrak D\le2\mathfrak D_\varphi+Ct_0^{8b}\mathsf a^2$. So for each $\kappa\in(0,1)$
\begin{equation}\label{eq:Rtwo}
|\mathsf R_2|\le\kappa\,\mathfrak D_\varphi+C_\kappa\,t_0^{8b}\bigl(\mathsf a^2\,\mathsf e+\mathsf a^2\,\mathsf e^{1/2}+\mathsf a^{5/2}\bigr)+C\,\mathsf a\bigl((\mu^a+R^{-a})\,\mathsf e^a+e^{-cR^2}\bigr),
\end{equation}
if $t_0$ is large, depending on $\kappa$. For the term $\mathsf a\,\mathfrak D$ we used $\mathsf a\le Ct^{-1}$, and $\mathsf a\,\mathfrak D_\varphi^{3/4}\le\kappa\,\mathfrak D_\varphi+C_\kappa\,\mathsf a^4$. By \eqref{eq:dxdy} and Lemma~\ref{lem:wave} the integral of $\mathsf a^2\mathsf e+\mathsf a^2\mathsf e^{1/2}+\mathsf a^{5/2}$ over $x$ is at most $Ct^{-3/2}(1+\mathcal E)$. \emph{This is the place where the power of $\mathfrak D$ in the second bound of \eqref{eq:useE} matters: it must be larger than $\frac12$.} By \eqref{eq:aint} the integral of the last term is at most $C(\mu^at^{-a}+R^{-a}+e^{-cR^2})(1+\mathcal E)$.

\emph{Conclusion.} Now we choose $b$ so small, depending on $p$ and $\gamma$, that $8b\le\gamma$ and that $t_0^{8b}$ times each of the powers $t_0^{-a}$ and $t_0^{-1/2}$ that stand with this factor is still a negative power of $t_0$. (The exponents of these powers do not depend on $b$. The powers whose exponent depends on $b$ come from the cut-off, and they stand without the factor $t_0^{8b}$.) Since $e^{-cR^2}\le CR^{-1}$, all errors together are at most $\mathsf g(t)(1+\mathcal E)$ with $\int_{t_0}^\infty\mathsf g\dd t\le Ct_0^{-a}$, where now $a$ depends on $b$ too. We take $\kappa=c_1=\frac12\min\{1,\min\bar\theta\}$. So
\[
\frac{\mathrm d}{\mathrm dt}(\mathcal E-\mathcal C)\le-c_1\int(\mathfrak D_\varphi+\mathsf a\,\mathsf P)\dd x+\mathsf g(t)\,(1+\mathcal E).
\]
By \eqref{eq:phibound}, \eqref{eq:Fe} and \eqref{eq:aint} $|\mathcal C|\le C\int\mathsf a\,(\mathsf e^a+e^{-cR^2})\dd x\le Ct_0^{-a}(1+\mathcal E)$, because without the cut-off $\int\bar M\varphi\dd v=0$. Now Gronwall's inequality proves the first claim. The second one follows from \eqref{eq:square}, since $\int\mathsf a^2\dd x\le Ct^{-1}(1+\mathcal E)$ by \eqref{eq:dxdy} and $8b\le\frac12$.
\end{proof}
\begin{remark}
\emph{Up to a bounded amount the gas produces no more entropy than the wave.} Let $\mathsf A_\Lambda$ be the last term in \eqref{eq:squareex}. This is an equality, and by the balance of $\mathcal C$ the integral of $\int Q(f,f)\varphi\dd v$ is the one of $-\mathsf A_{\bar M}$ up to a bounded amount. Since $\Lambda\ge\min\{ff_*,f'f'_*\}$, we have $\mathsf A_{\bar M}-\mathsf A_\Lambda\le Ct_0^{8b}\,\mathsf r\,\mathsf e^a$. On the other hand $\mathsf A_\Lambda\le\mathsf A_f\le\mathsf A_{\bar M}+Ct_0^{8b}\,\mathsf r\,\mathsf e^a$. So the integrals of $\bar\theta\,\mathfrak D$ and of $\mathsf A_{\bar M}$ differ by a bounded amount. The second one is at most $C(1+\log t)$. If the wave is not constant, it is also at least $c\log(t/t_0)-C$. For, $\mathsf A_{\bar M}\ge c\,\mathsf a^2$ if $R$ is larger than a constant, we have $\dd x\ge c\dd y$ since $\rho\le C$, and the integral of $\mathsf a$ over an interval $\{|y|\le Ct\}$ is at least a positive constant for large $t$, so that $\int\mathsf a^2\dd x\ge ct^{-1}$. Here $c$ depends on the wave and on $W$.
\end{remark}

\section{Entropy production with polynomial tails}\label{sec:production}
Let $p>6$ and $\norm g_{(k)}=\int\ang v^k|g|\dd v$. For a function $f=f(v)\ge0$ of the velocity let $\mathfrak D$ be the entropy production of $f$,
\[
\mathfrak D=\frac14\int|v-w|\,\frac{X^2}\Lambda\dd\sigma\dd w\dd v,\quad X=f'f'_*-ff_*,\quad\Lambda=\frac{f'f'_*-ff_*}{\log(f'f'_*)-\log(ff_*)}\le\tfrac12(ff_*+f'f'_*).
\]
Here $\Lambda$ is the logarithmic mean of $f'f'_*$ and $ff_*$. If these two numbers are equal and positive, $\Lambda$ is this number. If only one of these numbers is zero, the integrand is infinite, and if both are zero, it is zero. For $\rho=\int f\dd v>0$ let $M_f$ be the Maxwellian with the density, the mean velocity and the temperature of $f$, and $\mathsf h[f|M_f]=f\log\frac f{M_f}-f+M_f$. We show that $\mathfrak D$ controls the distance to $M_f$ with the full power $\frac12$, and the relative entropy with almost the full power one. \emph{No pointwise lower bound for $f$ is necessary,} only one for its density. The loss in the power is smaller if $f$ decays faster. The datum need not decay faster than $\ang v^{-p}$ with $p$ near six. But the particles of the datum that are very fast disappear after a short time, and this comes first.

\subsection{The far tail of the datum}\label{sec:tail}
Let $f$ be a solution on $[t_0,T)$ with $f(t_0)=f_0$ and $\norm{f(t)}_p\le W$, where $W\ge1$. We suppose that there is a number $T_1\ge1$ with
\begin{equation}\label{eq:Tloss}
\int_{t-T_1}^t\nu_f\bigl(s,x-(t-s)v_1,v\bigr)\dd s\ge\log8\qquad\text{for $t_0+T_1\le t<T$ and almost every }(x,v).
\end{equation}
For the solutions in Section~\ref{sec:follow} this follows from \eqref{eq:Chyp}, that is, from bounds for the entropy and for its production.
\begin{lemma}\label{lem:tail}
For every $q\ge p$ there are $\gamma\in(0,1]$ and $C$, depending only on $p$, $q$, $W$ and $T_1$, and functions $f^1,f^2\ge0$ with $f=f^1+f^2$ and
\[
\norm{f^1(t)}_p\le Ce^{-\gamma(t-t_0)},\qquad\norm{f^2(t)}_q\le C\qquad(t_0\le t<T).
\]
\end{lemma}
\begin{proof}
\emph{A collision with a fast partner.} Let $\eta_0\in(0,\frac12)$. For fixed $v$ we divide each function $k(w)\ge0$ into its slow part $k_{\mathrm s}=k\,\mathbf 1_{\{\ang w<\eta_0\ang v\}}$ and its fast part $k_{\mathrm f}=k-k_{\mathrm s}$. If $\eta_0$ is small, depending on $p$ and $q$, then for $j\in\{p,q\}$
\begin{equation}\label{eq:Tgain}
2\ang v^jQ^+(f_{\mathrm s},k)(v)\le(1-\eta_0)\,\nu_f(v)\,\norm k_j,\qquad2\ang v^jQ^+(f_{\mathrm f},k_{\mathrm f})(v)\le CW\ang v^{4-p}\,\norm k_j .
\end{equation}
The first inequality follows from the estimate of the gain term just before (4.3) in the proof of \cite[Lemma 4.1]{Zhu}. There $k=f$, but only the norm of this factor is used. The number in front of $\nu_f$ is $4(j-2)^{-1}(1-\eta_0)^{-2-j/2}$, and this is less than $1-\eta_0$ for small $\eta_0$, because $j>6$. From now on $\eta_0$ is fixed, and $C$ may depend on it. For the second one we use the formula \cite[(4.1)]{Zhu}
\[
Q^+(g,k)(v)=\frac1\pi\int_{\Sph}\int_{\Sph\cap\omega^\perp}\Bigl(\int_0^\infty z\,g(v+z\omega)\dd z\Bigr)\Bigl(\int_0^\infty z\,k(v+ze)\dd z\Bigr)\dd e\dd\omega ,
\]
where $\dd\omega$ is the area on $\Sph$ and $\dd e$ the length on the circle. Since $\ang{v+ze}\ge\eta_0\ang v$ where $k_{\mathrm f}(v+ze)\ne0$, and $\ang{v+ze}\ge\frac z2$ for $z\ge2\ang v$, the last integral for $k_{\mathrm f}$ is at most $C\ang v^{2-j}\norm k_j$. The integral of the first one for $g=f_{\mathrm f}$ over $\omega$ is
\[
\int\frac{f_{\mathrm f}(w)}{|v-w|}\dd w\le CW\ang v^{2-p}.
\]
\emph{The splitting.} Let $R_0\ge1$. If $v$ is the velocity of a particle after a collision, then $\ang v^2\le\ang{v'}^2+\ang{w'}^2$. So at least one of the velocities $v'$, $w'$ before the collision is fast, that is, $Q^+(f_{\mathrm s},f_{\mathrm s})(v)=0$. We follow the fast one. Let $k_0=0$, and let $k_{n+1}$ be the solution of
\[
(\partial_t+v_1\partial_x+\nu_f)k_{n+1}=\mathbf 1_{\{|v|\le R_0\}}\,Q^+(f,f)+\mathbf 1_{\{|v|>R_0\}}\bigl(2Q^+(f_{\mathrm s},k_{n,\mathrm f})+Q^+(k_{n,\mathrm f},k_{n,\mathrm f})\bigr)
\]
with $k_{n+1}(t_0)=0$. With $f$ in place of $k_n$ the right side is $Q^+(f,f)$. So $0\le k_n\le k_{n+1}\le f$ by induction. Let $Y_n$ be the supremum of $\norm{k_n(t)}_q$ over $[t_0,T)$. For $|v|\le R_0$ we have $\ang v^qk_{n+1}\le\ang{R_0}^{q-p}W$. For $|v|>R_0$ the function $\mathsf y=\ang v^qk_{n+1}$ satisfies along a path, by \eqref{eq:Tgain} and $k_n\le f$,
\[
\mathsf y'\le-\nu_f\,\mathsf y+(1-\eta_0)\,\nu_f\,Y_n+CWR_0^{4-p}\,Y_n .
\]
By \eqref{eq:Tloss}, used at the times $t$, $t-T_1$, $t-2T_1$ and so on, the integral of $\exp(-\int_s^t\nu_f)$ over $s\in[t_0,t]$ is at most $2T_1$. So $\mathsf y\le(1-\eta_0+CWT_1R_0^{4-p})\,Y_n$, and since $p>4$, this is at most $(1-\frac{\eta_0}2)Y_n$, if $R_0$ is large, depending on $W$ and $T_1$. Hence $Y_n\le\ang{R_0}^{q-p}W$ for all $n$. Let $f^2$ be the limit of the $k_n$, and $f^1=f-f^2\ge0$. So $\norm{f^2(t)}_q\le\ang{R_0}^{q-p}W$.

\emph{The function $f^1$.} We have $f^1(t_0)=f_0$ and
\[
(\partial_t+v_1\partial_x+\nu_f)f^1=\mathbf 1_{\{|v|>R_0\}}\bigl(2Q^+(f_{\mathrm s},f^1_{\mathrm f})+Q^+(f_{\mathrm f}+f^2_{\mathrm f},f^1_{\mathrm f})\bigr),
\]
and in the last term $f_{\mathrm f}+f^2_{\mathrm f}\le2f_{\mathrm f}$. Let $t\ge t_0+T_1$, and let $\bar m$ be the supremum of $\norm{f^1}_p$ over $[t-T_1,t]$. It is at most $W$. By \eqref{eq:Tloss} and \eqref{eq:Tgain}
\[
\norm{f^1(t)}_p\le\Bigl(\tfrac18+\tfrac78(1-\eta_0)+CWT_1R_0^{4-p}\Bigr)\bar m\le\Bigl(1-\frac{\eta_0}2\Bigr)\bar m .
\]
Let $\bar m_n$ be the supremum over $[t_0+nT_1,t_0+(n+1)T_1)\cap[t_0,T)$. So $\bar m_n\le(1-\frac{\eta_0}2)\max\{\bar m_{n-1},\bar m_n\}$, and since these numbers are finite, $\bar m_n\le(1-\frac{\eta_0}2)^nW$.
\end{proof}
Near equilibrium such decompositions are known. Lin, Wang and Wu \cite{LWW} write the solution as the sum of a part with a polynomial tail, which decays exponentially in time, and a part with a Gaussian tail, see also \cite[Section 5]{G2}. \emph{But here nothing is small.} The lower bound for the loss along the paths is enough, because the partner of a fast particle is usually slow, and because two fast particles rarely meet.

\subsection{The inverse of the linear collision operator}
Let $M$ be the Maxwellian with the density one, the mean velocity zero and the temperature one, and $\nu=\nu_M$. For functions $k$ of $v$ let $\Delta k=k'+k'_*-k-k_*$ and
\[
\mathcal L_Mk(v)=-\int|v-w|\,M(w)\,\Delta k\dd\sigma\dd w=\nu k-\mathsf Kk,\qquad\mathsf Kk=\int|v-w|\,M(w)\,(k'+k'_*-k_*)\dd\sigma\dd w .
\]
So $2Q(M,Mk)=-M\mathcal L_Mk$. This operator is symmetric in $L^2(M)=L^2(M\dd v)$, and its null space is spanned by $1$, $v$ and $|v|^2$. By \cite[Lemma 5.5]{R1} it is coercive, $\int Mk\,\mathcal L_Mk\dd v\ge c\int\nu Mk^2\dd v$ for all $k$ that are orthogonal to the null space, and by the formula for the kernel in the proof there we have $\norm{\mathsf Kk}_{L^2(M)}\le C\norm k_{L^2(M)}$ and $|\mathsf Kk|\le CM^{-1/2}\norm k_{L^2(M)}$. So for each $\psi$ with $\nu^{-1/2}\psi\in L^2(M)$ that is orthogonal to the null space there is exactly one $\varphi$ that is orthogonal to it too, with
\begin{equation}\label{eq:LinvL2}
\mathcal L_M\varphi=\psi,\qquad\int\nu M\varphi^2\dd v\le C\int\nu^{-1}M\psi^2\dd v .
\end{equation}
\begin{lemma}\label{lem:Linv}
Let $m>2$. If in addition $|\psi|\le\ang v^{m+1}$, then $|\varphi|\le C_m\ang v^m$. If $\psi$ is smooth and if all its derivatives and $v\cdot\nabla\psi$ are at most $C\ang v^{m+1}$, then all derivatives of $\varphi$ and $v\cdot\nabla\varphi$ are at most $C\ang v^m$, where $C$ depends on the order of the derivative.
\end{lemma}
\begin{proof}
Let $\norm k_{[m]}$ be the supremum of $\ang v^{-m}|k|$. For fixed $w$ and $|v|\to\infty$ we have $|v'|^2=\frac12(1+z)|v|^2+O(|v|)$ and $|v'_*|^2=\frac12(1-z)|v|^2+O(|v|)$, where $z$ is uniformly distributed in $[-1,1]$. The mean of $(\frac{1+z}2)^{m/2}$ is $\frac2{m+2}$. So by dominated convergence in $w$, with a multiple of $\ang w^{m+1}M(w)$ as a bound, we have for $|v|\to\infty$
\[
\nu^{-1}\ang v^{-m}|\mathsf Kk|\le\Bigl(\frac4{m+2}+o(1)\Bigr)\norm k_{[m]} .
\]
\emph{Since $m>2$, the number $\frac4{m+2}$ is less than one.} Let $R\ge1$ and $\mathsf T=\mathbf 1_{\{|v|\ge R\}}\nu^{-1}\mathsf K$. For large $R$ the norm of $\mathsf T$ is less than one, both for $\norm\cdot_{[m]}$ and in $L^2(M)$, where it is at most $CR^{-1}$. We have $\varphi=\mathsf T\varphi+k$ with
\[
k=\mathbf 1_{\{|v|<R\}}\nu^{-1}\mathsf K\varphi+\nu^{-1}\psi .
\]
By \eqref{eq:LinvL2} and the pointwise bound of $\mathsf K\varphi$ we have $\norm k_{[m]}\le C$. The series $\sum_n\mathsf T^nk$ converges for both norms, and in $L^2(M)$ its sum is $\varphi$. This proves the first claim.

For the derivatives let $e$ be a unit vector, $h\in(0,1)$ and $k_h(v)=h^{-1}(k(v+he)-k(v))$ for functions $k$. If we shift all velocities by $he$, we get
\[
\mathcal L_M\varphi_h=\psi_h+\int|v-w|\,M_h(w)\,(\Delta\varphi)(v+he,w+he,\sigma)\dd\sigma\dd w .
\]
Since $|M_h|\le CM^{1/2}$, the right side is at most $C\ang v^{m+1}$. It is orthogonal to the null space, because it is in the range of $\mathcal L_M$. The projection of $\varphi_h$ to the null space is at most $C\ang v^2$, because we can put the difference quotient on $M$ and on the functions $1$, $v$ and $|v|^2$. For the rest of $\varphi_h$ we use the first claim. So $|\varphi_h|\le C\ang v^m$ with $C$ independent of $h$. Hence $\varphi$ is Lipschitz continuous on bounded sets, its derivatives satisfy the equation with $h\to0$, and for higher derivatives we repeat the argument. For $v\cdot\nabla\varphi$ we use a dilation in place of the translation. For $\lambda\in[1,2]$ the substitution $w\mapsto\lambda w$ gives
\[
-\int|v-w|\,M(\lambda w)\,\Delta[\varphi(\lambda\,\cdot)]\dd\sigma\dd w=\lambda^{-4}\,\psi(\lambda v) .
\]
We subtract the equation for $\lambda=1$ and divide by $\lambda-1$. So the quotients $(\lambda-1)^{-1}(\varphi(\lambda v)-\varphi(v))$ satisfy an equation as before, whose right side is at most $C\ang v^{m+1}$, because $|M(\lambda w)-M(w)|\le C(\lambda-1)M(w)^{1/2}$ and by the bounds for $\psi$ and $v\cdot\nabla\psi$. Their projections to the null space are at most $C\ang v^2$, again because we can put the difference on $M$ and on the functions $1$, $v$ and $|v|^2$.
\end{proof}

\subsection{Little entropy production means that $f$ is close to a Maxwellian}
Let $W\ge1$ and $\rho_0\in(0,1)$, and let $\mathcal F$ be the set of all functions $f=f(v)\ge0$ with $\norm f_p\le W$ and $\rho\ge\rho_0$. In the rest of this section constants $C,c>0$ depend only on $p$, $W$, $\rho_0$ and the numbers that are named. For $f\in\mathcal F$ the density, the mean velocity $U$ and the temperature $\theta$ are bounded, and $\theta\ge c$. Indeed, $\rho\le CWr^3+3\rho\theta r^{-2}$ for all $r>0$, and we take $r^2=6\theta$.
\begin{lemma}\label{lem:Eclose}
For every $\kappa'>0$ there is $\kappa>0$, depending on $p$, $W$, $\rho_0$ and $\kappa'$, such that $f\in\mathcal F$ and $\mathfrak D\le\kappa$ imply $\norm{f-M_f}_{(2)}\le\kappa'$.
\end{lemma}
\begin{proof}
Otherwise there are $f_n\in\mathcal F$ with $\mathfrak D(f_n)\to0$ and $\norm{f_n-M_{f_n}}_{(2)}>\kappa'$. A subsequence converges weakly-$*$ in $L^\infty$ to some $f$, and $\norm f_p\le W$. Since $p>5$, the integrals of $f_n$ against functions that grow at most like $\ang v^2$ converge too. By the Cauchy--Schwarz inequality
\[
\Bigl(\int|v-w|\,|X_n|\Bigr)^2\le4\,\mathfrak D(f_n)\int|v-w|\,\Lambda_n\le4\,\mathfrak D(f_n)\int|v-w|\,f_nf_{n*}\to0 ,
\]
and so $Q(f_n,f_n)\to0$ in $L^1$. The functions $\nu_{f_n}$ converge to $\nu_f\ge c$, uniformly on bounded sets. By the smoothing property of the gain term $Q^+(f_n,f_n)$ converges in $L^1$ on bounded sets, see the proof of \cite[Proposition 5.1]{R1}. Hence $f_n=(Q^+(f_n,f_n)-Q(f_n,f_n))/\nu_{f_n}$ converges to $f$ in $L^1$ on bounded sets, and because of the bound for $\norm{f_n}_p$ also in the norm $\norm\cdot_{(2)}$. By Fatou's lemma $\mathfrak D(f)=0$. So $f$ is a Maxwellian. The parameters of $M_{f_n}$ converge to those of $f$, and we get $\norm{f_n-M_{f_n}}_{(2)}\to0$. This is a contradiction.
\end{proof}

\subsection{The entropy production bounds the distance to equilibrium}
Now we use the decay of $f$. Let $q\ge p$ and $0\le\mu\le W$, and suppose that
\begin{equation}\label{eq:Esplit}
f=f^1+f^2,\qquad f^1,f^2\ge0,\qquad\norm{f^1}_p\le\mu,\qquad\norm{f^2}_q\le W .
\end{equation}
In Section~\ref{sec:entropy} this will hold with the functions of Lemma~\ref{lem:tail} and $\mu=Ce^{-\gamma(t-t_0)}$. One may also take $\mu=0$, $q=p$ and $f^1=0$.
\begin{lemma}\label{lem:Eprod}
Let $f\in\mathcal F$. Then
\begin{equation}\label{eq:Ehell}
\int\ang v\,\bigl(\sqrt f-\sqrt{M_f}\,\bigr)^2\dd v\le C\,\mathfrak D .
\end{equation}
If $f$ satisfies \eqref{eq:Esplit}, then the following holds with constants $C$ that depend on $q$ and $m$ too.
\begin{itemize}
\item[(i)] Let $0\le m<p-4$ and $2m+4<q$. Then $\norm{f-M_f}_{(m+1)}\le C\,(\mathfrak D^{1/2}+\mu^b)$ with $b=1-\frac{m+4}q>0$.
\item[(ii)] We have
\[
\int\ang v\,\mathsf h[f|M_f]\dd v\le C\,(\mathfrak D^{1-\eta}+\mathfrak D+\mu)\qquad\text{with }\eta=\frac2{q-4}<1 .
\]
So $\eta$ is as small as we like, if $q$ is large.
\end{itemize}
\end{lemma}
\begin{proof}
A translation and a dilation of $v$ and a multiplication by a constant change $\mathfrak D$ and all norms only by bounded factors, because $\rho$, $U$, $\theta$ and $1/\theta$ are bounded. So we may suppose that $M_f=M$. Let
\[
g=\sqrt f-\sqrt M,\qquad\mathsf Z=\int\ang v\,g^2\dd v .
\]
We have $g^2\le|f-M|\le f+M$. All left sides in the lemma are bounded, since $m+1<p-3$, $3<p-3$ and $\mathsf h[f|M]\le C\ang v^2f+M$. So we may suppose that $\mathfrak D$ and $\mu$ are smaller than a constant.

\emph{Proof of} \eqref{eq:Ehell}. Let $k=g/\sqrt M$. Since $MM_*=M'M'_*$, the difference of $\sqrt{f'f'_*}$ and $\sqrt{ff_*}$ is $\sqrt{MM_*}\,\Delta k+g'g'_*-gg_*$. We have $(\alpha-\beta)\log\frac\alpha\beta\ge4(\sqrt\alpha-\sqrt\beta)^2$ for $\alpha,\beta>0$, and so
\[
\mathfrak D\ge\int|v-w|\,\bigl(\sqrt{f'f'_*}-\sqrt{ff_*}\,\bigr)^2\ge\tfrac12\int|v-w|\,MM_*\,(\Delta k)^2-\int|v-w|\,(g'g'_*-gg_*)^2 .
\]
The last integral is at most $4\int|v-w|\,g^2g_*^2\le C\mathsf Z^2$, and $\int|v-w|\,MM_*(\Delta k)^2=4\int Mk\,\mathcal L_Mk\dd v$. Let $\mathbf\Pi$ be the projection to the null space of $\mathcal L_M$ in $L^2(M)$. Since $\mathcal L_M$ is coercive,
\[
\int\ang v\,M\,(k-\mathbf\Pi k)^2\dd v\le C\int Mk\,\mathcal L_Mk\dd v\le C\,(\mathfrak D+\mathsf Z^2).
\]
\emph{The projection is quadratic in $g$.} For, let $\psi$ be one of the functions $1$, $v_1$, $v_2$, $v_3$ and $|v|^2$. The integral of $(f-M)\,\psi$ is zero, and $f-M=2\sqrt M\,g+g^2$. So $\int Mk\,\psi\dd v=-\frac12\int g^2\psi\dd v$, and by the Cauchy--Schwarz inequality
\[
\int\ang v\,M\,(\mathbf\Pi k)^2\dd v\le C\Bigl(\int\ang v^2g^2\dd v\Bigr)^2\le C\,\mathsf Z\int\ang v^3g^2\dd v .
\]
By Lemma~\ref{lem:Eclose} the numbers $\mathsf Z$ and $\int\ang v^3g^2\dd v$ are as small as we like if $\mathfrak D$ is small, because for $L\ge1$ they are at most
\[
\int\ang v^3|f-M|\dd v\le2L\,\norm{f-M}_{(2)}+CL^{6-p}.
\]
\emph{This is the place where we need $p>6$.} Since $\mathsf Z\le2\int\ang v\,M(k-\mathbf\Pi k)^2\dd v+2\int\ang v\,M(\mathbf\Pi k)^2\dd v$, we get $\mathsf Z\le C\mathfrak D+\frac12\mathsf Z$ if $\mathfrak D$ is small.

\emph{Proof of} (i). Let $R=\mu^{-1/q}\ge1$, and $R=\infty$ for $\mu=0$. We have $|f-M|=|g|\,(\sqrt f+\sqrt M)$. By the Cauchy--Schwarz inequality and \eqref{eq:Ehell}
\[
\int_{\{|v|<R\}}\ang v^{m+1}|f-M|\dd v\le C\,\mathfrak D^{1/2}\Bigl(\int_{\{|v|<R\}}\ang v^{2m+1}(f+M)\dd v\Bigr)^{1/2}\le C\,\mathfrak D^{1/2},
\]
because in the last integral $f^2$ and $M$ contribute at most a constant, since $q>2m+4$, and $f^1$ at most $C\mu R^{2m}\le C$. For $|v|\ge R$ the integral of $\ang v^{m+1}(f+M)$ is at most $C\mu+CR^{m+4-q}\le C\mu^b$.

\emph{Proof of} (ii). For $z\ge0$ we have $z\log z-z+1\le C(1+\max\{\log z,0\})(\sqrt z-1)^2$. Since $f\le C$, this gives $\mathsf h[f|M]\le C\ang v^2g^2$. For $L\ge1$ we use this for $|v|<L$, and $\mathsf h[f|M]\le C\ang v^2f+M$ for $|v|\ge L$. So
\[
\int\ang v\,\mathsf h[f|M]\dd v\le C\,\bigl(L^2\,\mathfrak D+L^{6-q}+\mu\bigr).
\]
For $0<\mathfrak D\le1$ we take $L=\mathfrak D^{-1/(q-4)}$. If $\mathfrak D=0$, then $f=M$.
\end{proof}
\begin{remark}
\emph{For $\mu=0$ and $q=p$ no larger power than $1-\frac2{p-4}$ is possible in} (ii). Let $f=M+R^{-p}\mathbf 1_{\{|v|<2R\}}$ with a large number $R$. Then $\norm f_p\le C$. For $R<|v|<2R$ we have $f\ge R^{-p}$ and $M_f\le e^{-cR^2}$, and so $\int\ang v\,\mathsf h[f|M_f]\dd v\ge cR^{6-p}$. In $X=f'f'_*-ff_*$ the products of $M$ with $M$ cancel. So by the exchange of the velocities before and after a collision $\mathfrak D$ is at most a constant times the integral of $|v-w|$ and the logarithm over the other products in $ff_*$. \emph{Products of $R^{-p}$ at $v$, $|v|<2R$, and $M(w)$.} If all four velocities are less than $2R$, the logarithm is at most $C\log R$, and this gives $CR^{4-p}\log R$. Now let $|v'|\ge2R$ and $|w|\le\frac R2$. Then $|v'_*|\le|w|$ by the conservation of the energy, and $|v-w|\ge R$. So this holds only for a part of the size $C|w|^2R^{-2}$ of all $\sigma$. The logarithm is at most $CR^2$, and so these collisions contribute at most $CR^{4-p}$. For $|w|>\frac R2$ the factor $M(w)$ makes the contribution smaller than every power of $R$. \emph{Products of $R^{-p}$ with $R^{-p}$.} They contribute at most $CR^{9-2p}\le CR^{4-p}$, also if the logarithm is as large as $CR^2$. So $\mathfrak D\le CR^{4-p}\log R$, and the integral of $\ang v\,\mathsf h$ is at least $c\,(\mathfrak D/\log\frac1{\mathfrak D})^{1-2/(p-4)}$.
\end{remark}
\begin{remark}
By a conjecture of Cercignani the entropy production should be at least a constant times the relative entropy. For hard spheres this is not true in general \cite{BC}. Villani \cite{V} proved it up to an arbitrarily small loss in the exponent for functions with a Gaussian lower bound and with bounds for moments and derivatives whose order depends on the loss, see also the review \cite{DMV}. Near vacuum and for solutions that are only bounded in $\norm\cdot_p$ we do not have such bounds. Recently Wang and Li \cite{WL} proved inequalities of this kind without a lower bound for $f$. \emph{The inequality \eqref{eq:Ehell} is theirs under another hypothesis.} For hard spheres they suppose that the entropy and an integral $\int e^{a|v|^\beta}f\dd v$ with $0<\beta\le2$ are bounded (with $a<\frac12$ for $\beta=2$, if $M$ has the temperature one), and prove \eqref{eq:Ehell} \cite[(5.3)]{WL}. They too work with $\sqrt f-\sqrt M$ and use that its moments with the weight $\sqrt M$ are quadratic. Lemma~\ref{lem:Eprod} says that a pointwise bound with a polynomial decay is enough, $\norm f_p\le W$ with $p>6$, and then the proof is short. In both cases the constant comes from a compactness argument.
\end{remark}

\section{The gas follows the wave}\label{sec:follow}
In this section we prove Theorem~\ref{thm:main} and Corollary~\ref{cor:weak}. Let $p>6$. The datum is given at the time $t_0\ge1$, so that $f(t_0)=f_0$, and all times are at least $t_0$. Let $\mathsf K$ be a compact set of states $(\tau,u,\theta)$ with $\tau,\theta>0$ that contains a neighborhood of all values of the waves that we consider. Constants $C\ge1$ and $c\in(0,1)$ depend only on $p$ and $\mathsf K$, unless another dependence is shown. We always suppose that $t_0$ is so large, depending on $\mathsf K$, that the parameters $(\bar\tau,\bar u,\bar\theta)$ of the reference in Section~\ref{sec:entropy} lie in $\mathsf K$. Let $A_0,\lambda_0>0$ be numbers with
\begin{equation}\label{eq:Cgauss}
\bar M\le A_0e^{-\lambda_0|v|^2}\qquad\text{for all Maxwellians }\bar M\text{ with parameters in }\mathsf K .
\end{equation}
For a time interval $I$ let $\mathsf D(I)=\int_I\int\mathfrak D\dd x\dd t$.

\subsection{The datum in the mass coordinate}\label{sec:start}
\emph{The centered wave in both coordinates.} For the numbers $w_-<w_+$ of a wave let $w^{\mathrm R}(\eta)=\min\{\max\{\eta,w_-\},w_+\}$. This is the centered solution of Burgers' equation at $\eta=y/t$. Let $(\tau^{\mathrm R},u^{\mathrm R},\theta^{\mathrm R})(\eta)$ be the functions that belong to these $w^{\mathrm R}$ as in \eqref{eq:twowaves}. For two waves at most one of the terms is not constant at each $\eta$. Let
\[
\Xi(\eta)=u^{\mathrm R}(0)+\int_0^\eta\tau^{\mathrm R}\dd\eta' .
\]
This function increases. We have $-\eta\,\frac{\mathrm d\tau^{\mathrm R}}{\mathrm d\eta}=\frac{\mathrm du^{\mathrm R}}{\mathrm d\eta}$, and so $\Xi-\eta\,\Xi'=u^{\mathrm R}$. Hence for $X(t,y)=t\,\Xi(y/t)$ we have $\partial_yX=\tau^{\mathrm R}$ and $\partial_tX=u^{\mathrm R}$. \emph{So $M^{\mathrm R}(\Xi(\eta),\cdot)$ is the Maxwellian with the parameters $(\tau^{\mathrm R},u^{\mathrm R},\theta^{\mathrm R})(\eta)$.} These functions are Lipschitz continuous, and constant for $\eta\le-K_0$ and for $\eta\ge K_0$ with a number $K_0=C$.

\emph{The smooth wave is close to it.} In Section~\ref{sec:wave} the smooth wave starts at the time zero with a function that varies on the length $1/\varepsilon$, where $\varepsilon=t_0^{-a_0}$ and $a_0\in(0,\frac13]$ depends only on $p$.
\begin{lemma}\label{lem:Cfan}
Let $\mathsf l(t,y)$ be the distance between $(\bar\tau,\bar u,\bar\theta)(t,y)$ and $(\tau^{\mathrm R},u^{\mathrm R},\theta^{\mathrm R})(y/t)$. Then for $t\ge t_0$
\[
\sup_y\mathsf l(t,y)\le C\,(\varepsilon t)^{-1/2},\qquad\int\mathsf l(t,y)^2\dd y\le C\,\varepsilon^{-3/2}\,t^{-1/2}\le C .
\]
\end{lemma}
\begin{proof}
It is enough to compare the solution $w(t,y)$ of Burgers' equation with $w^{\mathrm R}(y/t)$, for each of the waves. We denote the function \eqref{eq:burg} by $w_0(z)$. So $w(t,y)=w_0(z)$ for $y=z+tw_0(z)$. The function $w^{\mathrm R}$ has the Lipschitz constant one, and $w^{\mathrm R}(w_0(z))=w_0(z)$. So the difference is at most $|z|/t$. For $z>0$ the numbers $w_0(z)$ and $w^{\mathrm R}(w_0(z)+z/t)$ are both between $w_0(z)$ and $w_+$, and $w_+-w_0(z)\le C/(\varepsilon z)$. So the difference is at most $C/(\varepsilon|z|)$ too, also for $z<0$. Let $Z=(t/\varepsilon)^{1/2}$. We use the first bound for $|z|\le Z$ and the second one for $|z|\ge Z$, and get the first claim. Moreover $\dd y=(1+tw_0'(z))\dd z$ and $w_0'\le C\varepsilon(1+\varepsilon^2z^2)^{-1}$. So the integral of the square is at most
\[
C\int_{\{|z|\le Z\}}\Bigl(\frac{z^2}{t^2}+\frac1{\varepsilon t}\Bigr)\dd z+C\int_{\{|z|\ge Z\}}\Bigl(\frac1{\varepsilon^2z^2}+\frac t{\varepsilon^3z^4}\Bigr)\dd z\le C\,\varepsilon^{-3/2}\,t^{-1/2},
\]
and for $t\ge t_0$ this is at most $C\,t_0^{(3a_0-1)/2}\le C$.
\end{proof}
\emph{The reference.} The wave $M^{\mathrm R}(x/t_0,\cdot)$ in the datum is given in the coordinate $x$. But the reference in Section~\ref{sec:entropy} is given in the mass coordinate of the gas. If the datum has more or less mass than the wave, the two coordinates differ, and far away the difference may be large. We show that this costs only a bounded amount of entropy. The point $y=0$ of the wave is at $x_0=t_0u^{\mathrm R}(0)$ at the time $t_0$, and by \eqref{eq:ycoord} $y(t_0,x)=\int_{x_0}^x\rho(t_0,x')\dd x'$. Let $\bar M(t,x,v)$ be the function in \eqref{eq:Mbar}.
\begin{lemma}\label{lem:Cstart}
If $H(f_0|M^{\mathrm R}(\cdot/t_0))\le h$ and $t_0\ge h+1$, then $\mathcal E(t_0)\le C\,(h+1)$.
\end{lemma}
\begin{proof}
For $r,s\ge0$ we have $s|r-1|\le(r\log r-r+1)+(e^s-1-s)$. Let $M_1$ be a Maxwellian with parameters in $\mathsf K$ and $0\le s(v)\le c_2\ang v^2$ with a small constant $c_2$. Then
\begin{equation}\label{eq:Cyoung}
\int s\,|f_0-M_1|\dd v\le\int\mathsf h[f_0|M_1]\dd v+\int M_1(e^s-1-s)\dd v .
\end{equation}
Now let $M_1(x,\cdot)=M^{\mathrm R}(x/t_0,\cdot)$. With a constant function $s=c\min\{1,(h/|B|)^{1/2}\}$ we get for every bounded interval $B$
\begin{equation}\label{eq:Cmass}
\int_B\int|f_0-M_1|\dd v\dd x\le C\bigl(h+(h|B|)^{1/2}\bigr).
\end{equation}
Let $z(x)=\int_{x_0}^x\rho^{\mathrm R}(x'/t_0)\dd x'$ with the density $\rho^{\mathrm R}$ of $M^{\mathrm R}$, and $z'(x)=y(t_0,x)$. (This is a second coordinate and not a derivative.) So $x=t_0\,\Xi(z/t_0)$, and $M_1(x,\cdot)$ has the parameters $(\tau^{\mathrm R},u^{\mathrm R},\theta^{\mathrm R})(z/t_0)$. By \eqref{eq:Cmass}
\begin{equation}\label{eq:Czz}
|z-z'|\le C\bigl(h+(h|z|)^{1/2}\bigr),\qquad\text{and}\quad|z-z'|\le\tfrac12|z|\quad\text{for }|z|\ge C(h+1).
\end{equation}
Let $M_2(x,\cdot)=\bar M(t_0,x,\cdot)$. It has the parameters $(\bar\tau,\bar u,\bar\theta)(t_0,z')$. Let $\varsigma(x)$ be the distance between the parameters of $M_1$ and $M_2$. Then $\varsigma\le\varsigma_1+\varsigma_2$, where $\varsigma_1$ is the distance between the values of $(\tau^{\mathrm R},u^{\mathrm R},\theta^{\mathrm R})$ at $z/t_0$ and at $z'/t_0$, and $\varsigma_2=\mathsf l(t_0,z')$.

We have $\varsigma_1\le C|z-z'|/t_0$. If $|z|\ge C(t_0+h+1)$ with a large constant, then by \eqref{eq:Czz} $z/t_0$ and $z'/t_0$ are both larger than $K_0$ or both smaller than $-K_0$, and $\varsigma_1=0$. Since $\dd x\le C\dd z$ and $t_0\ge h+1$,
\begin{equation}\label{eq:Cvar}
\int\varsigma_1^2\dd x\le\frac C{t_0^2}\int_{\{|z|\le Ct_0\}}(h^2+h|z|)\dd z\le C\,\Bigl(\frac{h^2}{t_0}+h\Bigr)\le C\,h .
\end{equation}
For $\varsigma_2$ we have to be careful, since the density $\rho(t_0,x)$ of the datum may be small or zero. Let $\rho_*>0$ be a constant that is so small that $\rho(t_0,x)<\rho_*$ implies $\int\mathsf h[f_0|M_1]\dd v\ge c$. The set of these $x$ has at most the measure $Ch$, and $\varsigma_2\le C$. For the other $x$ we have $\dd x\le\rho_*^{-1}\dd z'$. So by Lemma~\ref{lem:Cfan} $\int\varsigma_2^2\dd x\le C(h+1)$.

Finally we have
\[
\mathsf h[f_0|M_2]=\mathsf h[f_0|M_1]+(f_0-M_1)\log\frac{M_1}{M_2}+\mathsf h[M_1|M_2] ,
\]
$|\log\frac{M_1}{M_2}|\le C\varsigma\ang v^2$ and $\int\mathsf h[M_1|M_2]\dd v\le C\varsigma^2$. The number $\varsigma$ is bounded. We use \eqref{eq:Cyoung} with $s=c\,\varsigma\ang v^2$. The last integral in it is at most $C\varsigma^2$. So
\begin{equation}\label{eq:Cthree}
\int\mathsf h[f_0|M_2]\dd v\le C\int\mathsf h[f_0|M_1]\dd v+C\varsigma^2 ,
\end{equation}
and we integrate over $x$.
\end{proof}

\subsection{A bound for the norm that uses only entropy}\label{sec:Cnorm}
On the whole line with one Maxwellian at infinity the solution is bounded in $\norm\cdot_p$ \cite[Theorem 2.2]{G2}. The proof there uses that the entropy relative to this Maxwellian is bounded and that the dissipation is small in most time intervals. We show that the Maxwellian may depend on $(t,x)$. \emph{The bound must depend only on the entropy, and not on a bound for the norm that we suppose for other purposes.}

Let $H_1\ge1$. In this subsection constants may depend on $H_1$ too. Let $T\in(t_0,\infty]$, and let $f$ be a solution on $[t_0,T)$ that is bounded in $\norm\cdot_p$ on compact subintervals. Let $\bar M(t,x,\cdot)$ be Maxwellians with parameters in $\mathsf K$ that depend measurably on $(t,x)$. For a number $\kappa_1\in(0,1)$ we suppose that
\begin{equation}\label{eq:Chyp}
\iint\mathsf h[f|\bar M](t)\dd v\dd x\le H_1\ \ (t_0\le t<T),\qquad\mathsf D(I)\le H_1+\kappa_1|I|\ \text{ for all intervals }I\subset[t_0,T).
\end{equation}
\begin{proposition}\label{prop:Cbound}
There are $\kappa_1,\delta,c_3\in(0,1)$, $T_1\ge1$ and $\Gamma\ge1$, depending only on $p$, $\mathsf K$ and $H_1$, such that \eqref{eq:Chyp} implies the following.
\begin{itemize}
\item[(i)] For $t_0\le t<t+T'<T$ with $T'\ge T_1$ and almost every $(x,v)$
\begin{equation}\label{eq:Closs}
\int_t^{t+T'}\nu_f(s,x+(s-t)v_1,v)\dd s\ge c_3\ang v\,T',\qquad e^{-c_3T_1}\le\tfrac18 .
\end{equation}
\item[(ii)] If $\mathsf D([t_0+kT_1,t_0+(k+2)T_1]\cap[t_0,T))>\delta$ for at most $n$ integers $k\ge0$, then
\[
\sup_{t_0\le t<T}\norm{f(t)}_p\le\Gamma^{\,n+2}\,(\norm{f_0}_p+1).
\]
\end{itemize}
\end{proposition}
So \eqref{eq:Tloss} holds, and Lemma~\ref{lem:tail} can be used.
\begin{proof}
\emph{The gas in an interval.} From $rs\le(r\log r-r+1)+e^s-1$ we get for every interval $B$ and every function $\vartheta(v)\ge0$
\[
\int_B\int\vartheta f\dd v\dd x\le H_1+|B|\,\sup_{\bar M}\int\bar M(e^\vartheta-1)\dd v .
\]
So the proof of \cite[Lemma 2.3]{G2} gives $\ell\ge1$ such that for every interval $B$ of the length $2\ell$ the integral of $\ang v^2f$ over $B\times\R^3$ is at most $C$, the mass in $B$ is at least $c\,\ell$, and the parts of the mass with $|v|>R_1$ or with $|v_1-b|<\kappa$ are as small as we like, uniformly in $b$, if $R_1$ is large and $\kappa$ is small. For the lower bound of the mass we use Jensen's inequality with the weight $\bar M\dd v\dd x$. The mass in an interval of the length $r\le1$ is at most $\omega(r)$ with $\omega(r)\to0$ for $r\to0$. For $\lambda\ge C$ let $G=e^\lambda e^{-\lambda_0|v|^2/2}$. Where $f>G$, we have $\log(f/\bar M)\ge\lambda+\frac12\lambda_0|v|^2-C$ by \eqref{eq:Cgauss}, and so
\begin{equation}\label{eq:Ctail}
\iint(\lambda+|v|^2)\,(f-G)_+\dd v\dd x\le C .
\end{equation}

\emph{Collisions in a strip.} Let $\mathcal S$, $N(\mathcal S)$ and $K(\mathcal S)$ be as in \cite[Section 2]{G2}. For $|I|\ge1$ we claim that
\begin{equation}\label{eq:Cstrip}
N(\mathcal S)\le C(1+|I|),\qquad K(\mathcal S)\le C\bigl((1+|I|)\,\mathsf D(I)\bigr)^{1/2} .
\end{equation}
In \cite[Lemmas 3.1 and 3.2]{Zhu} we take $g=A_0e^{1-\lambda_0|v|^2/2}$. This is a multiple of a Maxwellian, so that $gg_*=g'g'_*$. \emph{It does not depend on $(t,x)$, although $\bar M$ does.} So $(f-g)_+$ satisfies the transport equation with the source $\mathbf 1_{\{f>g\}}Q(f,f)$ as there, and for $(f-G)_+$ it is the same. Where $f>g$, we have $f/\bar M\ge e^{1+\lambda_0|v|^2/2}$ by \eqref{eq:Cgauss}, and so $\mathsf h[f|\bar M]\ge c\ang v^2f$. Hence the integral of $\ang v^2f$ over the set $\{f>g\}$ is at most $C$ at each time. These properties of $g$, its finite moments and the dissipation in $I$ are all that is used there. With $A(t)$ and $K$ for the interval $I$ as there we get
\[
K^2\le C\,\mathsf D(I)\int_I(1+A)\dd t,\qquad\int_IA\dd t\le C(1+|I|+K).
\]
Since $\mathsf D(I)\le H_1+|I|$, this gives $K+\int_IA\dd t\le C(1+|I|)$, and \eqref{eq:Cstrip} follows as in \cite[Lemma 2.4]{G2}. For $|I|\le1$ the proof of \cite[Lemma 8.2]{G2}, without the terms at the wall, gives $N(\mathcal S)\le\omega(|I|)$ with a function $\omega$ that tends to zero. It uses only the small mass in short intervals and that $\mathsf D(I)\le2H_1$.

\emph{Proof of} (i). As in the proof of \cite[Lemma 2.6]{G2} the flux along the path is at least $c\ang{v_1}T'-C-K(\mathcal S)$. By \eqref{eq:Cstrip} and \eqref{eq:Chyp} $K(\mathcal S)\le C\,T'^{1/2}+C\kappa_1^{1/2}T'$. The constants $C$ here do not depend on $\kappa_1$. So the claim holds for all large $T'$, if $\kappa_1$ is small. \emph{Here we fix $\kappa_1$ and $c_3$, and then $T_1$.}

\emph{Growth.} There are $\tau_1\in(0,1]$ and $C$ such that $\norm{f(s)}_p\le C\norm{f(t)}_p$ for $t\le s\le t+\tau_1$, $s<T$. Let $\bar m$ be the supremum of $\norm f_p$ over $[t,t']$ with $t'\le t+\tau_1$. It is finite. By \cite[(2.6)]{G2} the function $\mathsf y=\ang v^pf$ satisfies along a path $\mathsf y'\le\nu_f((1-\eta)\bar m-\mathsf y)+C\bar m\,\mathsf h_1$, where $\mathsf h_1$ is the integral of $|w_1-v_1|f$ over $\{\ang w\ge\eta\ang v\}$. So $\mathsf y(t')\le(1-\eta)\bar m+\norm{f(t)}_p+C\bar m\int\mathsf h_1\dd s$. By \cite[(8.4), (8.5)]{G2} the last integral is at most $C\ang v^{-1}+2N(\mathcal S)$, and for $|v|\le R_0$ at most $\omega_{R_0}(\tau_1)$. First we take $R_0$ large and then $\tau_1$ small. Hence $\bar m\le(1-\frac\eta2)\bar m+\norm{f(t)}_p$.

\emph{Contraction.} We may enlarge $T_1$. There are $\delta>0$ and $C_2$ such that $\mathsf D([t-T_1,t])\le\delta$ implies
\[
\norm{f(t)}_p\le\Bigl(1-\frac\eta2\Bigr)\sup_{t-T_1\le s\le t}\norm{f(s)}_p+C_2 .
\]
This is \cite[Proposition 2.7]{G2} with the same proof and with $G$ as in \eqref{eq:Ctail}. It uses only the facts that we have shown.

\emph{Proof of} (ii). Let $J_k=[t_0+kT_1,t_0+(k+1)T_1)\cap[t_0,T)$ for all $k\ge0$ for which this is not empty, let $a_k$ be the supremum of $\norm f_p$ over $J_k$, $C_\infty=2C_2/\eta$ and $b_k=\max\{a_k,C_\infty\}+1$. By the bound for the growth all $a_k$ are finite, also for the last interval if $T<\infty$. If $k\ge1$ and $\mathsf D(J_{k-1}\cup J_k)\le\delta$, then $a_k\le(1-\frac\eta2)\max\{a_{k-1},a_k\}+C_2$, and so $b_k\le b_{k-1}$. For the other $k\ge1$ we have $b_k\le\Gamma_0b_{k-1}$ by the bound for the growth, and there are at most $n$ of them. In the same way $b_0\le\Gamma_0(\max\{\norm{f_0}_p,C_\infty\}+1)$. So the claim holds with $\Gamma=\Gamma_0(C_\infty+1)$.
\end{proof}

\subsection{Existence and the uniform bound}\label{sec:Cglobal}
We use the results of Section~\ref{sec:entropy} in the following form. Let $f$ be a solution on $[t_0,T)$ with $\norm{f(t)}_p\le W$ and with \eqref{eq:Chyp}. By Proposition~\ref{prop:Cbound}(i) and Lemma~\ref{lem:tail} with $q=\max\{13,p\}$ it has the splitting that Proposition~\ref{prop:entropy} needs. So for $t_0\ge t_1(W)$, $t_0\le t<T$ and every interval $I\subset[t_0,T)$
\begin{gather}
\mathcal E(t)+c_1\int_{t_0}^t\!\int\mathfrak D_\varphi\dd x\dd s\le(1+C_Wt_0^{-a})\,\mathcal E(t_0)+C_Wt_0^{-a},\label{eq:Cent}\\
\mathsf D(I)\le2\int_I\int\mathfrak D_\varphi\dd x\dd s+C_W\int_Is^{-a}\dd s .\label{eq:CD}
\end{gather}
\emph{Here $c_1>0$ does not depend on $W$.} The numbers $C_W$ and $t_1(W)$ depend on $W$, $H_1$ and $\kappa_1$. We also use the crude bound \eqref{eq:Ecrude}. It says that for a solution with $\norm{f(t)}_p\le W$, without \eqref{eq:Chyp},
\begin{equation}\label{eq:Cshort}
\mathcal E(t')\le\mathcal E(t)+C_W\,(t'-t)\,(1+\mathcal E(t))\qquad(t\le t'\le t+1).
\end{equation}
\begin{proposition}\label{prop:Cglobal}
Let $P\ge1$ and $h\ge0$. There are $t_*$ and $W$, depending only on $p$, $\mathsf K$, $P$ and $h$, such that for $t_0\ge t_*$ and all $f_0\ge0$ with $\norm{f_0}_p\le P$ and $H(f_0|M^{\mathrm R}(\cdot/t_0))\le h$ there is exactly one solution, it exists for all times $t\ge t_0$, and
\[
\sup_{t\ge t_0}\norm{f(t)}_p\le W,\qquad\sup_{t\ge t_0}\mathcal E(t)+\int_{t_0}^\infty\!\int\mathfrak D_\varphi\dd x\dd t<\infty .
\]
\end{proposition}
\begin{proof}
\emph{Local solutions.} By \cite[Section 8.1]{G2} there are $C_4\ge1$ and for every $P'\ge1$ a time $\tau(P')>0$ such that for every datum with $\norm{f_0}_p\le P'$ there is a solution on a time interval of the length $\tau(P')$ with a norm of at most $C_4P'$. Two solutions with the same datum that are bounded in this norm are equal as long as both exist. There the gas is above a wall, and one uses the weight $e^{-x/r}$. On the line we take $e^{-|x|/r}$, and there are no terms at the wall. \emph{Nothing is supposed about $f_0$ for $x\to\pm\infty$.}

\emph{The numbers.} We choose them in this order. Let $h_1=C(h+1)$ be the bound for $\mathcal E(t_0)$ in Lemma~\ref{lem:Cstart}. Let
\[
H_1=\max\Bigl\{1,\ \frac{2(2h_1+1)}{\min\bar\theta},\ \frac{4(2h_1+1)}{c_1}\Bigr\} ,
\]
where the minimum is over $\mathsf K$. This gives $\kappa_1$, $\delta$, $T_1$ and $\Gamma$ in Proposition~\ref{prop:Cbound}. Let $n$ be the largest integer with $n\le8(2h_1+1)/(c_1\delta)$, let $\Psi=\Gamma^{\,n+2}(P+1)$ and $W=C_4\Psi$. \emph{None of these numbers depends on $t_0$.} Finally let $t_*$ be large, depending on all of them. In what follows $t_0\ge t_*$.

\emph{As long as the norm is at most $W$, \eqref{eq:Chyp} holds.} Let $f$ be a solution on $[t_0,T)$ with $\norm{f(t)}_p\le W$, and let $T'\in[t_0,T]$ be the supremum of the times for which \eqref{eq:Chyp} holds on $[t_0,T')$. By \eqref{eq:Cent} we have for $t_0\le t<T'$
\begin{equation}\label{eq:Csum}
\mathcal E(t)\le2h_1+1,\qquad\int_{t_0}^{T'}\!\int\mathfrak D_\varphi\dd x\dd s\le\frac{2h_1+1}{c_1},
\end{equation}
if $C_Wt_*^{-a}$ is small. The first inequality, divided by $\min\bar\theta$, shows that the entropy in \eqref{eq:Chyp} is at most $\frac12H_1$, and the second one gives with \eqref{eq:CD} that $\mathsf D(I)\le\frac12H_1+\frac12\kappa_1|I|$ for $I\subset[t_0,T')$. \emph{So both inequalities hold with a factor $\frac12$.} Suppose that $T'<T$. By \eqref{eq:Cshort} the entropy is less than $H_1$ a little longer. By \eqref{eq:Ecrude} $\mathfrak D$ is integrable on bounded time intervals. So there is $\tau>0$ with $\mathsf D([T',T'+\tau])\le\frac12H_1$, and if we divide an interval $I\subset[t_0,T'+\tau)$ at the time $T'$, we see that \eqref{eq:Chyp} holds a little longer too. This is a contradiction. For $T'=t_0$ the argument is the same, because $\mathcal E(t_0)\le h_1$. Hence $T'=T$.

\emph{The norm is smaller than $W$.} By \eqref{eq:CD} $\mathsf D(I)\le2\int_I\int\mathfrak D_\varphi+\frac\delta2$ for intervals of a length of at most $2T_1$, if $t_*$ is large. So if $\mathsf D(I)>\delta$ for $I=[t_0+kT_1,t_0+(k+2)T_1]\cap[t_0,T)$, then the integral of $\mathfrak D_\varphi$ over this time interval is at least $\frac\delta4$. Each time belongs to at most two of these intervals, up to finitely many times on each bounded interval. By \eqref{eq:Csum} there are at most $n$ such $k$, and Proposition~\ref{prop:Cbound} gives $\norm{f(t)}_p\le\Psi$ on $[t_0,T)$.

\emph{Continuation.} Let $T$ be the supremum of all times such that there is a solution on $[t_0,T)$ with $\norm{f(t)}_p\le W$. We have $T>t_0$, since $C_4P\le W$. By uniqueness these solutions agree where two of them exist, and so there is one on $[t_0,T)$. Suppose that $T<\infty$. We have just seen that the norm is at most $\Psi$ on $[t_0,T)$. We start again at a time $t>T-\frac12\tau(\Psi)$, and get a solution on $[t_0,t+\tau(\Psi)]$ with a norm of at most $C_4\Psi=W$. This is a contradiction. So $T=\infty$.
\end{proof}
\emph{There is no circle, because the entropy depends on $W$ only by the factor $1+C_Wt_0^{-a}$.}

\subsection{Convergence to the wave}\label{sec:Cconv}
From now on $f$ is one of these solutions, constants $C$ may depend on $W$ and $h$, and $\bar M=\bar M(t,x,v)$ is the reference in Section~\ref{sec:start}. By \eqref{eq:CD}, Proposition~\ref{prop:Cglobal} and Lemma~\ref{lem:wave}
\begin{equation}\label{eq:Czero}
\mathsf D([t,t+L])\to0\quad(t\to\infty)\ \text{ for every }L,\qquad|(\partial_t+v_1\partial_x)\bar M|+|\partial_x\bar M|\le\frac Ct\,e^{-c|v|^2} .
\end{equation}
The second claim follows from \eqref{eq:transport}, since all derivatives of the parameters are at most $C\mathsf a\le C/t$ and $\rho$ and $\rho u$ are bounded.
\begin{proposition}\label{prop:Cmean}
For every $L\ge1$
\[
\sup_{x_1\in\R}\int_{\{|x-x_1|<L\}}\int\ang v^2\,|f-\bar M|(t,x,v)\dd v\dd x\to0\qquad(t\to\infty).
\]
\end{proposition}
\begin{proof}
Let $t_n\to\infty$ and $x_n\in\R$, $f_n(t,x,v)=f(t_n+t,x_n+x,v)$, and let $\bar M_n$ be defined in the same way. By \eqref{eq:Czero} a subsequence of $\bar M_n$ converges to a Maxwellian $\bar M_\infty(v)$ that does not depend on $(t,x)$, uniformly for bounded $(t,x)$. The parameters of $\bar M_\infty$ are in $\mathsf K$. We follow the proof of \cite[Proposition 3.2]{G2}. The dissipation of $f_n$ on $[0,1]\times\R$ tends to zero. So as there a subsequence of $f_n$ converges in $L^1((0,1)\times(-L,L)\times\R^3)$ for every $L$ and almost everywhere to a function $\mathsf G$. It is a solution of the free transport equation, and it is not zero because of the lower bound for the mass in intervals of the length $2\ell$. The proof of \cite[(3.2)]{G2} uses nothing else. So there are a Maxwellian $M'$ and $\varkappa\in\R$ with
\[
\mathsf G(t,x,v)=M'(v)\,e^{\varkappa(x-tv_1)} .
\]
By Fatou's lemma we have for every bounded interval $B$ and almost every $t\in(0,1)$
\[
\int_B\int\mathsf h[\mathsf G(t)|\bar M_\infty]\dd v\dd x\le\liminf_{n\to\infty}\int_B\int\mathsf h[f_n|\bar M_n](t)\dd v\dd x\le C .
\]
Here $C$ does not depend on $B$. \emph{So the entropy of $\mathsf G$ relative to a single Maxwellian is finite on the whole line.} As in \cite{G2} this is possible only for $\varkappa=0$ and $M'=\bar M_\infty$. The last step of the proof there goes from the mean over $t\in(0,1)$ to the time zero. It uses that the limit does not change under free transport. This is true for $\bar M_\infty$, and $\bar M_n\to\bar M_\infty$ uniformly for bounded $(t,x)$.
\end{proof}
\begin{proposition}\label{prop:Cconv}
$\displaystyle\sup_{x\in\R}\norm{f(t,x,\cdot)-\bar M(t,x,\cdot)}_p\to0$ for $t\to\infty$.
\end{proposition}
\begin{proof}
Let $d=f-\bar M$ and $\mathsf m=(\partial_t+v_1\partial_x)\bar M$. Since $Q(\bar M,\bar M)=0$,
\begin{equation}\label{eq:Cd}
(\partial_t+v_1\partial_x+\nu_f)|d|\le2Q^+(\bar M,|d|)+\bar M\,\nu_{|d|}+Q^+(|d|,|d|)+|\mathsf m| ,
\end{equation}
and by \eqref{eq:Czero} the norm $\norm{\mathsf m(t)}_{p+1}$ is at most $C/t$. We go through the proof of \cite[Theorem 3.1]{G2}.

\emph{The norm $\norm\cdot_q$ for $q<p$.} It is enough to consider $|v|\le R$. On a path of the fixed length $T'$ that ends at the time $t$, the function $|\mathsf m|$ contributes at most $CT'/t$ for large $t$. In the lemma on the flux \cite[Lemma 2.5]{G2} for the function $\ang w|d|$ the source is now at most $\ang w(|Q(f,f)|+|\mathsf m|)$. Its integral over a strip of the length $T'$ tends to zero for $t\to\infty$, by \eqref{eq:Cstrip}, \eqref{eq:Czero} and the uniformly small tails. The mean values of $\ang w^2|d|$ tend to zero by Proposition~\ref{prop:Cmean}. So $\norm{d(t)}_q\to0$ as there.

\emph{The norm $\norm\cdot_p$.} By \cite[Lemma 5.4]{R1} there are $\eta_1\in(0,\frac14)$ and $R$ such that for $|v|\ge R$ the first two terms on the right side of \eqref{eq:Cd} are at most $(1-2\eta_1)\nu_{\bar M}\ang v^{-p}\sup_x\norm{d(t,x,\cdot)}_p$. The proof there uses only bounds for the parameters of the Maxwellian, so that $\eta_1$ and $R$ can be chosen for all Maxwellians with parameters in $\mathsf K$. Along a path $\nu_{\bar M}$ changes, but $\nu_{\bar M}$ and $\nu_f$ are taken at the same point, and there $|\nu_{\bar M}-\nu_f|\le C\ang v\norm{d(t)}_q$ with a number $q\in(4,p)$. Since $\norm{d(t)}_q\to0$ and $\nu_{\bar M}\ge c\ang v$, we have $\nu_{\bar M}\le(1+C\norm{d(t)}_q)\,\nu_f$ for all large $t$. So the comparison with the loss works as before. The term $|\mathsf m|$ adds at most $Ca^{-1}$ to the inequality at the end of the proof of \cite[Theorem 3.1]{G2} for times after $a$. The rest does not change.
\end{proof}

\subsection{The wave in space}\label{sec:Cspace}
It remains to compare $\bar M(t,x,\cdot)$ with $M^{\mathrm R}(x/t,\cdot)$. The first function is given in the mass coordinate of the gas, the second one in the coordinate $x$.
\begin{lemma}\label{lem:Cspace}
$\displaystyle\sup_{x\in\R}\norm{\bar M(t,x,\cdot)-M^{\mathrm R}(x/t,\cdot)}_p\to0$ for $t\to\infty$.
\end{lemma}
\begin{proof}
\emph{Step 1.} Let
\[
\bar X(t,y)=x_0+\int_{t_0}^t\bar u(s,0)\dd s+\int_0^y\bar\tau(t,y')\dd y',\qquad\text{so that}\quad\partial_y\bar X=\bar\tau,\quad\partial_t\bar X=\bar u ,
\]
because $\partial_t\bar\tau=\partial_y\bar u$ exactly. We have $x_0=t_0u^{\mathrm R}(0)$. By Lemma~\ref{lem:Cfan} for each $K'$
\[
\bar X(t,y)=t\,\Xi\Bigl(\frac yt\Bigr)+O(t^{1/2})\qquad(t\to\infty)\quad\text{uniformly for }|y|\le K't .
\]
\emph{Step 2.} Let $\mathsf Z(t,x)=\bar X(t,y(t,x))-x$ with the mass coordinate $y(t,x)$ of the gas. By \eqref{eq:ycoord}
\[
\partial_x\mathsf Z=\bar\tau\,(\rho-\bar\rho),\qquad\partial_t\mathsf Z=\bar\tau\,(\bar\rho\bar u-\rho u),\qquad\mathsf Z(t_0,x_0)=0 .
\]
Both derivatives are at most a bounded function $\epsilon(t)$, and by Proposition~\ref{prop:Cconv} we can choose it such that it does not increase and tends to zero for $t\to\infty$. The equations hold for almost every $(t,x)$. So we integrate in $t$ at almost every point near $x_0$ and use that $\mathsf Z$ is continuous, and get
\[
|\mathsf Z(t,x)|\le\int_{t_0}^t\epsilon(s)\dd s+\epsilon(t)\,|x-x_0| ,
\]
and for $|x|\le K't$ this is $o(t)$. \emph{This is the only place where we need that $f$ is near $\bar M$ to compare the two coordinates.}

\emph{Step 3.} Let $|x|\le K't$ and $y=y(t,x)$. Since $y$ is Lipschitz continuous and $y(t_0,x_0)=0$, we have $|y|\le Ct$ for large $t$, where $C$ depends on $K'$, and $x/t=\Xi(y/t)+o(1)$ uniformly. Since $M^{\mathrm R}(\xi,\cdot)$ is uniformly continuous in $\xi$, Lemma~\ref{lem:Cfan} gives
\[
M^{\mathrm R}(x/t,\cdot)=M^{\mathrm R}(\Xi(y/t),\cdot)+o(1)=\bar M(t,x,\cdot)+o(1)
\]
in $\norm\cdot_p$. Let $K'$ be so large that $M^{\mathrm R}(\xi,\cdot)=M_+$ for $\xi\ge K'-1$. For $x\ge K't$ we have $y(t,x)\ge y(t,K't)$, since $y$ increases in $x$. So $\Xi(y(t,x)/t)\ge K'-o(1)$, and by Lemma~\ref{lem:Cfan} $\bar M(t,x,\cdot)=M_++o(1)$ uniformly for these $x$. For $x\le-K't$ it is the same with $M_-$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Existence, uniqueness and the bound are Proposition~\ref{prop:Cglobal}. The convergence follows from Proposition~\ref{prop:Cconv} and Lemma~\ref{lem:Cspace}. The number $t_*$ depends on $M_-$ and $M_+$ only by the compact set $\mathsf K$.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{cor:weak}]
Let $\beta_0$ be the strength of the wave. For two waves the state in the middle is one of the constant states. For $\beta_0=0$ see \cite[Theorem 1.1]{G2}. For $\beta_0>0$ let $t_0=\beta_0^{-2}$, and let the datum be given at this time. At the time $t_0$ the centered wave differs from $M_-\mathbf 1_{\{x<0\}}+M_+\mathbf 1_{\{x>0\}}$ only for $|x|\le Ct_0$, and there the distance $\varsigma(x)$ between the parameters is at most $C\beta_0$. So $\int\varsigma^2\dd x\le C\beta_0^2t_0=C$. By \eqref{eq:Cthree}, with the two Maxwellians that belong to the jump and to the centered wave, $H(f_0|M^{\mathrm R}(\cdot/t_0))\le C(h+1)$. Now $t_0\to\infty$ for $\beta_0\to0$, and Theorem~\ref{thm:main} with $C(h+1)$ in place of $h$ gives the claim, first with the wave $M^{\mathrm R}(x/(t+t_0),\cdot)$, if $t$ is the time since the start. This function differs from $M^{\mathrm R}(x/t,\cdot)$ by a function that tends to zero uniformly in $x$, because $M^{\mathrm R}(\xi,\cdot)$ is Lipschitz continuous in $\xi$ and constant for large $|\xi|$.
\end{proof}

\section{Smooth flows}\label{sec:Smooth}
In this section we prove Theorems~\ref{thm:Sflow}, \ref{thm:Xflow} and~\ref{thm:layer}. We begin with Theorem~\ref{thm:Sflow}.

In the proof of Theorem~\ref{thm:main} we have used the following properties of the rarefaction wave: the bounds in Lemma~\ref{lem:wave}, the sign of $\partial_y\bar u$, the constant entropy, and that the wave is close to the centered one. The bounds hold for every smooth flow, if it varies on the length $t_0$ and if we look at it for a time of the order $t_0$. We shall see that the entropy need not be constant, and no centered wave is needed. For infinitely long times our proof needs the sign. For a time of the order $t_0$ we can do without it. In other units this is the limit from the Boltzmann equation to the equations of Euler.

\subsection{The flow in the mass coordinate}\label{sec:Sflow}
In this section constants $C$ and $c>0$ depend on $p$ and on the smooth flow, thus on $T$ too, and other dependences are shown. \emph{In particular, $C_W$ may depend on $W$ and $C$ may not.} Let $t_0=1/\varepsilon$ and
\[
\tilde f(t,x,v)=f\Bigl(\frac{t-t_0}{t_0},\,\frac x{t_0},\,v\Bigr)\qquad\bigl(t_0\le t\le(1+T)\,t_0\bigr).
\]
This is a solution of \eqref{eq:Bz}, the norms $\norm\cdot_p$ are the same, and entropies are multiplied by $t_0$. \emph{From now on we write $f$ for $\tilde f$.} So $f$ is given at the time $t_0$, with $H(f(t_0)|M^{\mathrm E}(0,x/t_0,\cdot))\le h$.

Let $y^{\mathrm E}(t,x)$ be the mass coordinate of the flow, with $\partial_xy^{\mathrm E}=\rho^{\mathrm E}$, $\partial_ty^{\mathrm E}=-\rho^{\mathrm E}u^{\mathrm E}$ and $y^{\mathrm E}(0,0)=0$, and let $X^{\mathrm E}(t,\cdot)$ be its inverse function for each $t$. Let $(\bar\tau,\bar u,\bar\theta)(t,y)$ be the specific volume, the velocity and the temperature of the flow at the time $\frac t{t_0}-1$ and at the point $X^{\mathrm E}(\frac t{t_0}-1,\frac y{t_0})$. This is a solution of the equations of Euler in the mass coordinate, so that \eqref{eq:Euler} holds with $\mathsf r_0=0$. The entropy $\bar s=\log\bar\tau+\frac32\log\bar\theta$ depends on $y$, but not on $t$. The states lie in a compact set $\mathsf K$. Let $K_1$ be a large constant and
\[
\mathsf a(t,y)=\frac{K_1}{t_0}\,\mathbf 1_{\{|y|\le K_1t_0\}},\qquad\mathsf r=\mathsf a^2 .
\]
Then the first derivatives of $\bar\tau$, $\bar u$ and $\bar\theta$ in $(t,y)$ are at most $\mathsf a$ in absolute value and the second ones at most $\mathsf r$. Since $t_0\le t\le(1+T)t_0$, all bounds of Lemma~\ref{lem:wave} hold for these $t$:
\begin{equation}\label{eq:Sab}
\sup_y\mathsf a\le\frac Ct,\qquad\int\mathsf a^l\dd y\le C_lt^{1-l}\ (l\ge1),\qquad\int_{t_0}^{(1+T)t_0}\bigl(\sup_y\mathsf r+\norm{\mathsf r}_{L^l}\bigr)\dd t\le C_l\,t_0^{-(1-1/l)}\ (l>1),
\end{equation}
and $\mathsf a^2\le\mathsf r\le C\mathsf a$. Only the sign of $\partial_y\bar u$ is missing. Let $y(t,x)$ be the mass coordinate of the gas as in \eqref{eq:ycoord}, with $y(t_0,0)=0$, and let $\bar M$ be the function \eqref{eq:Mbar}. \emph{The inequalities \eqref{eq:Cyoung}, \eqref{eq:Cmass} and \eqref{eq:Cthree} hold for all functions $f(v)\ge0$ in place of $f_0$ and for all Maxwellians with parameters in $\mathsf K$,} where $h$ in \eqref{eq:Cmass} is a bound for the entropy. We use this without further mention.
\begin{lemma}\label{lem:Sstart}
For $t_0\ge h+1$ we have $\mathcal E(t_0)\le h_1$ with $h_1=C(h+1)$.
\end{lemma}
\begin{proof}
This is the proof of Lemma~\ref{lem:Cstart} with $M_1=M^{\mathrm E}(0,x/t_0,\cdot)$. Now the parameters of $M_1$ and $M_2=\bar M(t_0,x,\cdot)$ are the values of the same functions at the points $z$ and $z'$. So $\varsigma\le C|z-z'|/t_0$, this is zero for $|z|\ge C(t_0+h+1)$, and there is no function $\varsigma_2$.
\end{proof}

\subsection{The balance of the entropy without a sign}\label{sec:Sbal}
\emph{The identity.} Lemma~\ref{lem:identity} holds with
\begin{equation}\label{eq:Sid}
\mathsf I=-\bar\theta\,\mathfrak D-\partial_y\bar u\,(\mathsf P+\rho\,\sigma)+\rho\,\partial_y\bar\theta\int(v_1-u)f\log f\dd v .
\end{equation}
In its proof the only new term is the one with $\partial_y\bar s$ in $\partial_y\psi$, that is, $-\bar\theta\,\partial_y\bar s$. It is multiplied by $\rho\int(v_1-u)f\dd v=0$. The correction $\varphi$ is defined by \eqref{eq:phi} with $\partial_y\bar u$ in place of $\mathsf a$, and so is $\mathsf b$ in \eqref{eq:Lphi}. \emph{So we distinguish the slope $\partial_y\bar u$, which may have both signs, and its bound $\mathsf a\ge0$ from above. In all identities the slope stands in place of $\mathsf a$, also in $\mathsf R_2$, and in all upper bounds we use the bound $\mathsf a$.} The cancellation \eqref{eq:cancel} holds for all smooth parameters: up to a linear combination of $1$, $v$ and $|v|^2$ the function $(\partial_t+\bar\rho\,\bar c_1\partial_y)\log\bar M$ is $\mathsf b/\bar\theta$, since the term with $\partial_y\bar s$ is a multiple of $\bar c_1$. Lemma~\ref{lem:crude} holds too, because $\mathsf P\le C_W$ for $\norm f_p\le W$.

\emph{The balance.} Let $f$ be a solution on $[t_0,T')$, $T'\le(1+T)t_0$, with $\norm{f(t)}_p\le W$ and \eqref{eq:Hsplit}. We go through the proof of Proposition~\ref{prop:entropy}. By \eqref{eq:Sab} all bounds for the errors $\mathsf R_1$ and $\mathsf R_2$ are the same, and $\mathsf R_3=0$. The sign of the wave was used at two places: we dropped the term with $\mathsf P$, and near vacuum it controlled $\mathsf R_2$. There we have now $|\mathsf R_2|\le C_W\,\mathsf a\,\rho^a\le\mathsf a$ for $\rho<\rho_0$, if $\rho_0$ is small, depending on $W$. We take $\rho_0$ also smaller than a constant that does not depend on $W$, so that $\mathsf e\ge c$ for these $x$ with $c$ independent of $W$. Hence this is at most $\frac C{t_0}\,\mathsf e$, \emph{where $C$ does not depend on $W$}. (At all other places $\rho_0$ enters only in numbers $C_W$ that stand in front of a negative power of $t_0$.) So with $c_1=\frac12\min\{1,\min\bar\theta\}$
\begin{equation}\label{eq:Sbal}
\frac{\mathrm d}{\mathrm dt}(\mathcal E-\mathcal C)\le-c_1\int\mathfrak D_\varphi\dd x+\frac C{t_0}\int(\mathsf e+\mathsf P)\dd x+\mathsf g(t)\,(1+\mathcal E),\qquad\int\mathsf g\dd t\le C_Wt_0^{-a},
\end{equation}
and $|\mathcal C|\le C_Wt_0^{-a}(1+\mathcal E)$, for $t_0\ge t_1$ with a number $t_1$ that depends on $W$ and on $\gamma$ in \eqref{eq:Hsplit}. Also \eqref{eq:Ddiss} holds, with $C_W$ in place of $C$. (The integral of $\mathsf a^2$ over all $t$ and $y$ is of the order one here and not small. This is the entropy that the flow itself produces by viscosity and heat conduction. It does not appear in \eqref{eq:Sbal}, because by \eqref{eq:cancel} the correction $\varphi$ cancels it.)

\emph{The term with $\mathsf P$ is the worst one.} It acts for a time of the order $t_0$, and so it gives a factor of the order one. This would be harmless, if $\mathsf P\le C\mathsf e$ were true. But $\mathsf P$ contains $\rho^2\theta$, and for a dense gas this is only at most $C_W\mathsf e$. A factor that depends on $W$ is not allowed, because $W$ will be chosen after the bound for the entropy. \emph{The way out is that the gas is far from the flow only for a short time.}
\begin{lemma}\label{lem:SP}
There is $\kappa_0>0$, depending only on $\mathsf K$, such that $\int\ang v^2|f-\bar M|\dd v\le\kappa_0$ implies $\mathsf P\le C\,\mathsf e$. If only $\norm f_p\le W$, then $\mathsf P\le C_W\,\mathsf e$.
\end{lemma}
\begin{proof}
We have $\mathsf e=\int\mathsf h[f|M_f]\dd v+\int\mathsf h[M_f|\bar M]\dd v$, because $\log(M_f/\bar M)$ is a linear combination of $1$, $v$ and $|v|^2$. By \eqref{eq:sf} the second part of $\mathsf P$ is $\frac23\bar p\int\mathsf h[f|M_f]\dd v\le C\mathsf e$. The first part is $\rho\,p(\tau,s|\bar\tau,\bar s)$. \emph{It depends only on the density and the temperature of the gas, and not on higher moments.} In the first case these numbers and the mean velocity are near the ones of $\bar M$. So the first part is at most $C(|\tau-\bar\tau|^2+|s-\bar s|^2)$, and this is at most $C\int\mathsf h[M_f|\bar M]\dd v$.

In the second case let $\rho_0>0$ be so small that $\mathsf e\ge c$ for $\rho<\rho_0$. For $\rho\ge\rho_0$ the state of the gas lies in a compact set that depends on $W$. There the first part of $\mathsf P$ is at most $C_W(|\tau-\bar\tau|^2+|s-\bar s|^2)$ by Taylor's formula. And $\int\mathsf h[M_f|\bar M]\dd v$ is a continuous function of the two states that is zero only if they are equal, and there its second derivative with respect to the density, the mean velocity and the temperature of $M_f$ is positive definite. So it is at least $c_W(|\tau-\bar\tau|^2+|s-\bar s|^2)$. For $\rho<\rho_0$ the first part is at most $C_W$, since $\rho^2\theta\le C_W$ and $\rho\,|s|\le C_W$. (Here we use that $\rho\le CW\theta^{3/2}$ and $\rho\,\theta\le C_W$.)
\end{proof}
\begin{lemma}\label{lem:Sgood}
Let $W,H_1\ge1$, $\kappa_1\in(0,1)$ as in Proposition~\ref{prop:Cbound}, and $\kappa>0$. There are $T_2\ge1$, $\delta_2>0$ and $t_2$, depending only on these numbers, $p$ and the flow, with the following property. Let $t_0\ge t_2$, let $f$ be a solution on $[t_0,T')$ with $T'\le(1+T)t_0$, $\norm{f(t)}_p\le W$ and \eqref{eq:Chyp}, and let $t_0+T_2\le t<T'$. Then $\mathsf D([t-T_2,t])\le\delta_2$ implies $\sup_x\norm{f(t,x,\cdot)-\bar M(t,x,\cdot)}_p\le\kappa$.
\end{lemma}
\begin{proof}
Suppose that this is false. Then there are numbers $t_0^n\ge n$, solutions $f_n$ with these properties and with the references $\bar M_n$, and times $t_n\ge t_0^n+n$ with $\mathsf D_n([t_n-n,t_n])\le\frac1n$ and $\sup_x\norm{f_n(t_n,x,\cdot)-\bar M_n(t_n,x,\cdot)}_p>\kappa$. By \eqref{eq:transport} the derivatives of the parameters of $\bar M_n$ in $(t,x)$ are at most $C_W/t_0^n$, and this tends to zero.

\emph{Means.} For every $L$ the numbers
\[
\sup_{x_1\in\R}\int_{\{|x-x_1|<L\}}\int\ang v^2\,|f_n-\bar M_n|(t,x,v)\dd v\dd x
\]
tend to zero, uniformly for $t\in[t_n-n+1,t_n]$. This is Proposition~\ref{prop:Cmean} with the same proof. We take times $t_n'$ in this interval and points $x_n$ at which the supremum is almost attained, and use the time interval $[t_n'-1,t_n']$. (In the last step of the proof of \cite[Proposition 3.2]{G2} the time that we want stands at the beginning of the interval, and here at the end. So we integrate $|Q(f_n,f_n)|$ backward along the paths with bounded $v$, with the same bound.) The proof uses the dissipation there, that $\bar M_n$ becomes constant on bounded sets, the bound for the entropy in \eqref{eq:Chyp}, and the lower bound for the mass in intervals of the length $2\ell$.

\emph{Each point.} Let $t\in[t_n-\frac n2,t_n]$. The first part of the proof of Proposition~\ref{prop:Cconv} considers a path of a fixed length $T_4$ that ends at the time $t$. It gives with constants $C(R)$ and $C(R,\vartheta,T_4)$ that do not depend on $n$ and $t$
\[
\sup_x\sup_{|v|\le R}|f_n-\bar M_n|(t,x,v)\le C_We^{-cT_4}+C(R)\,T_4\,\vartheta+C(R,\vartheta,T_4)\,o(1)\qquad(n\to\infty),
\]
where $o(1)$ contains the means above, the dissipation on $[t-T_4,t]$, the tails of $f_n$ and the derivatives of $\bar M_n$. (The tails are small uniformly in $n$ if we cut off the velocities at a large number. So this number is chosen first, and then $n$ is large.) We let $n\to\infty$, then $\vartheta\to0$ and then $T_4\to\infty$. For $|v|>R$ and $q<p$ we have $\ang v^q|f_n-\bar M_n|\le C_W\ang R^{q-p}$. So the supremum of $\norm{f_n-\bar M_n}_q$ over $x$ and $t\in[t_n-\frac n2,t_n]$ tends to zero for every $q<p$.

\emph{The norm $\norm\cdot_p$.} For $l\ge0$ let $\mathsf d_l$ be the upper limit for $n\to\infty$ of the supremum of $\norm{f_n-\bar M_n}_p$ over $x$ and $t\in[t_n-l,t_n]$. It is at most $C_W$. The second part of the proof of Proposition~\ref{prop:Cconv} gives numbers $\eta_1,\nu_0\in(0,1)$ with $\mathsf d_l\le C_We^{-\nu_0l'/2}+(1-\eta_1)\,\mathsf d_{l+l'}$ for all $l,l'\ge0$, because the terms with $\norm\cdot_q$ and with the derivatives of $\bar M_n$ tend to zero. We use this $k$ times and get
\[
\mathsf d_0\le C_W\bigl(\eta_1^{-1}e^{-\nu_0l'/2}+(1-\eta_1)^k\bigr).
\]
For $l'\to\infty$ and $k\to\infty$ we get $\mathsf d_0=0$. This is a contradiction.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:Sflow}}\label{sec:Sproof}
\emph{The numbers.} We choose them in this order. Let $C_5\ge1$ be a constant, depending only on $p$ and the flow, that is larger than the constants $C$ in \eqref{eq:Sbal} and in the first part of Lemma~\ref{lem:SP} and larger than $1/\min\bar\theta$. Let
\[
H_2=2\,e^{4C_5^3T}(h_1+1),\qquad H_1=\max\Bigl\{1,\ \frac{2H_2}{\min\bar\theta},\ \frac{4H_2}{c_1}\Bigr\}.
\]
This gives $\kappa_1$, $c_3$, $\delta$, $T_1$ and $\Gamma$ in Proposition~\ref{prop:Cbound}. Let $n$ be the largest integer with $n\le8H_2/(c_1\delta)$, $\Psi=\Gamma^{\,n+2}(P+1)$ and $W=C_4\Psi$ with $C_4$ as in the proof of Proposition~\ref{prop:Cglobal}. Lemma~\ref{lem:tail} gives $\gamma$ and the splitting \eqref{eq:Hsplit}, and Lemma~\ref{lem:Sgood} gives $T_2$ and $\delta_2$ for a number $\kappa$ that is so small that $\norm{f-\bar M}_p\le\kappa$ implies $\int\ang v^2|f-\bar M|\dd v\le\kappa_0$. Finally $t_0$ is large, depending on all of them.

\emph{As long as the norm is at most $W$.} Let $f$ be a solution on $[t_0,T')$ with $\norm{f(t)}_p\le W$ and $T'\le(1+T)t_0$. As in the proof of Proposition~\ref{prop:Cglobal} we carry along the hypothesis \eqref{eq:Chyp}, and in addition
\begin{equation}\label{eq:Shyp}
\Phi(t):=\int_{t_0}^t\!\int\mathfrak D_\varphi\dd x\dd s\le\frac{2H_2}{c_1}.
\end{equation}
Suppose that both are true on $[t_0,T'')$ with $t_0<T''\le T'$. (There is such a time $T''$, because $\mathcal E(t_0)\le h_1<H_2$ and by \eqref{eq:Ecrude}.) We call $t\in[t_0,T'')$ \emph{a bad time}, if $t<t_0+T_2$ or $\mathsf D([t-T_2,t])>\delta_2$. In the second case \eqref{eq:Ddiss} gives $\int_{t-T_2}^t\int\mathfrak D_\varphi\ge\frac14\delta_2$, if $t_0$ is large. We integrate this over $t$. So the measure of the set $\mathcal B$ of all bad times is at most
\begin{equation}\label{eq:Sbad}
T_2+\frac{4T_2}{\delta_2}\,\Phi(T'')\le C_W .
\end{equation}
\emph{This number does not depend on $t_0$.} At the other times $\int\mathsf P\dd x\le C_5\int\mathsf e\dd x$ by Lemmas~\ref{lem:Sgood} and~\ref{lem:SP}. At the bad times this integral is at most $C_W\int\mathsf e\dd x$. Since $\int\mathsf e\dd x\le C_5\,\mathcal E$, \eqref{eq:Sbal} gives
\[
\frac{\mathrm d}{\mathrm dt}(\mathcal E-\mathcal C)\le-c_1\int\mathfrak D_\varphi\dd x+\frac{2C_5^3+C_W\mathbf 1_{\mathcal B}(t)}{t_0}\,\mathcal E+\mathsf g(t)\,(1+\mathcal E).
\]
We have $t-t_0\le T\,t_0$, and the integral of $C_W\mathbf 1_{\mathcal B}/t_0$ is at most $C_W/t_0$. Since $|\mathcal C|\le C_Wt_0^{-a}(1+\mathcal E)$, we can go from $\mathcal E-\mathcal C$ to $\mathcal E$, and this costs only a factor $1+C_Wt_0^{-a}$ and a term $C_Wt_0^{-a}$. So Gronwall's inequality gives for $t_0\le t<T''$
\begin{equation}\label{eq:Sgron}
\mathcal E(t)+c_1\,\Phi(t)\le e^{2C_5^3T+C_Wt_0^{-a}}\bigl(\mathcal E(t_0)+C_Wt_0^{-a}\bigr)\le H_2 ,
\end{equation}
if $t_0$ is large. \emph{The number $W$ occurs only together with a negative power of $t_0$.} By \eqref{eq:Sgron} and \eqref{eq:Ddiss} both inequalities in \eqref{eq:Chyp} and the one in \eqref{eq:Shyp} hold with a factor $\frac12$ on the right side, if $t_0$ is large. The function $\mathfrak D_\varphi$ is at most $2\mathfrak D+C_W\mathsf a^2$, and so it is integrable on bounded time intervals as $\mathfrak D$ is. Hence $\Phi$ and $\mathsf D$ are continuous, and because of \eqref{eq:Ecrude} the inequalities stay true a little longer. So they are true on $[t_0,T')$.

\emph{Existence and the bound.} This is as in the proof of Proposition~\ref{prop:Cglobal}. If $\mathsf D(I)>\delta$ for one of the intervals $I$ in Proposition~\ref{prop:Cbound}(ii), whose length is at most $2T_1$, then the integral of $\mathfrak D_\varphi$ over this time interval is at least $\frac\delta4$. By \eqref{eq:Sgron} there are at most $n$ of them, and so $\norm{f(t)}_p\le\Psi$. Since $W=C_4\Psi$, the solution can be continued up to the time $(1+T)t_0$, with a norm of at most $W$.

\emph{Back to the coordinate $x$.} We know that $\mathcal E(t)\le H_2$. In what follows $C$ may depend on $H_2$ too. We have to compare $\bar M(t,x,\cdot)$ with $M^{\mathrm E}(\frac t{t_0}-1,\frac x{t_0},\cdot)$. Let
\[
\bar X(t,y)=t_0\,X^{\mathrm E}\Bigl(\frac t{t_0}-1,\frac y{t_0}\Bigr),\qquad\mathsf Z(t,x)=\bar X(t,y(t,x))-x .
\]
So $\bar M(t,x,\cdot)$ is the Maxwellian of the flow at the point $(x+\mathsf Z)/t_0$. We have $\partial_y\bar X=\bar\tau$ and $\partial_t\bar X=\bar u$, and as in the proof of Lemma~\ref{lem:Cspace}
\[
\partial_x\mathsf Z=\bar\tau\,(\rho-\bar\rho),\qquad\partial_t\mathsf Z=\bar\tau\,(\bar\rho\,\bar u-\rho u),\qquad\mathsf Z(t_0,0)=0 .
\]
We use \eqref{eq:Cyoung} for $f(t)$. With $M_1=\bar M(t,x,\cdot)$ and $s=c\min\{1,|B|^{-1/2}\}\ang v$ we get for every interval $B$ and at each time
\begin{equation}\label{eq:SB}
\int_B\int\ang v\,|f-\bar M|\dd v\dd x\le C\,(1+|B|^{1/2}).
\end{equation}
So $|\mathsf Z(t,x)-\mathsf Z(t,x')|\le C(1+|x-x'|^{1/2})$, and in particular $|\mathsf Z(t_0,x')|\le Ct_0^{1/2}$ for $0\le x'\le t_0$. The mean value of $|\mathsf Z(t,x')-\mathsf Z(t_0,x')|$ over these $x'$ is by \eqref{eq:SB} at most
\[
\frac C{t_0}\int_{t_0}^t\int_0^{t_0}|\bar\rho\,\bar u-\rho u|\dd x'\dd s\le\frac C{t_0}\cdot T\,t_0\cdot t_0^{1/2}=C\,t_0^{1/2}.
\]
Hence $|\mathsf Z(t,x)|\le C(t_0+|x|)^{1/2}$ for all $x$. The distance $\varsigma(x)$ between the parameters of the two Maxwellians is at most $C|\mathsf Z|/t_0$. For $|x|\ge2L_0t_0$ and large $t_0$ the points $x$ and $x+\mathsf Z$ are both on the same side outside of $[-L_0t_0,L_0t_0]$, and $\varsigma=0$. So
\[
\int\varsigma^2\dd x\le C\,t_0\cdot\frac{t_0}{t_0^2}=C ,
\]
and by \eqref{eq:Cthree} the entropy of $f(t)$ relative to $M^{\mathrm E}(\frac t{t_0}-1,\frac x{t_0},\cdot)$ is at most $C$. In the old units this is $C\varepsilon$.

\emph{The last claim.} We use Lemma~\ref{lem:Sgood} for the number $\frac\kappa2$. By \eqref{eq:Sbad} the set of the bad times has a measure of at most a constant, and in the old units this is a constant times $\varepsilon$. At the other times $f$ differs from $\bar M$ by at most $\frac\kappa2$, and $\bar M$ from the Maxwellian of the flow by at most $Ct_0^{-1/2}$. This proves the claim for $\varepsilon\le\varepsilon_1$ with a number $\varepsilon_1$ that depends on $\kappa$. For larger $\varepsilon$ nothing is claimed if $C'\ge T/\varepsilon_1$.\hfill\qed

\begin{remark}
\emph{The order $\varepsilon$ of the entropy is natural here.} In the units of the mean free path it means that the entropy of the disturbance is bounded. A larger entropy can consist of many large disturbances, one after the other on the path of a particle, and our bound for the norm depends on their number.
\end{remark}

\subsection{The entropy relative to the centered wave}\label{sec:Xmean}
Theorem~\ref{thm:main} contains no rate. But the proof gives more than the theorem says. The entropy relative to the wave stays bounded for all times, and so the gas is near the wave in the mean, with a rate.
\begin{proposition}\label{prop:Xmean}
Let $p$, $P$, $h$, $t_0$ and $f$ be as in Theorem~\ref{thm:main}, with a number $t_*$ that may be larger. There is a constant $C$, depending only on $p$ and $\mathsf K$, such that for all $t\ge t_0$ and $K'\ge1$
\begin{gather*}
H\bigl(f(t)\,|\,M^{\mathrm R}(\cdot/t,\cdot)\bigr)\le C\,(h+1),\\
\int_{\{|x|\le K't\}}\int|f(t,x,v)-M^{\mathrm R}(x/t,v)|\dd v\dd x\le C\,\bigl((h+1)\,K'\,t\bigr)^{1/2}.
\end{gather*}
\end{proposition}
If $M_-\ne M_+$, the wave has a width of the order $t$. \emph{So for a given wave the distance in $L^1(\R^3)$ is in the mean over the wave at most $C'((h+1)/t)^{1/2}$ for $t\ge h+1$.} Here $C'$ depends on the strength of the wave too, because a weak wave is narrow. The two inequalities in the proposition are uniform in the strength.
\begin{proof}
In this proof $C$ depends only on $p$ and $\mathsf K$. Let $h_2=h+1$ and $t_0\ge h_2$. By \eqref{eq:Csum} $\mathcal E(t)\le Ch_2$ for all $t\ge t_0$.

\emph{Step 1: means.} The inequality \eqref{eq:Cyoung} holds for every function $f(v)\ge0$ in place of $f_0$. For a bounded interval $B$ we take $M_1=\bar M(t,x,\cdot)$ and $s=c\min\{1,(h_2/|B|)^{1/2}\}\ang v$, which is at most $c\ang v^2$. The last integral in \eqref{eq:Cyoung} is at most $C\min\{1,h_2/|B|\}$. So at each time $t\ge t_0$
\begin{equation}\label{eq:Xmass}
\int_B\int\ang v\,|f-\bar M|\dd v\dd x\le C\bigl(h_2+(h_2|B|)^{1/2}\bigr).
\end{equation}

\emph{Step 2: the displacement.} Let $\mathsf Z(t,x)=\bar X(t,y(t,x))-x$ be the function in the proof of Lemma~\ref{lem:Cspace}. Since $\partial_x\mathsf Z=\bar\tau(\rho-\bar\rho)$, \eqref{eq:Xmass} gives
\begin{equation}\label{eq:Xosc}
|\mathsf Z(t,x)-\mathsf Z(t,x')|\le C\bigl(h_2+(h_2|x-x'|)^{1/2}\bigr).
\end{equation}
Let $B=[x_0,x_0+t]$. We have $\mathsf Z(t_0,x_0)=0$, and so $|\mathsf Z(t_0,x')|\le C(h_2t)^{1/2}$ for $x'\in B$, because $h_2\le t$. The mean value of $|\mathsf Z(t,x')-\mathsf Z(t_0,x')|$ over $x'\in B$ is by \eqref{eq:Xmass} at most
\[
\frac Ct\int_{t_0}^t\int_B|\bar\rho\,\bar u-\rho u|(s,x')\dd x'\dd s\le C\,(h_2t)^{1/2}.
\]
So there is $x'\in B$ with $|\mathsf Z(t,x')|\le C(h_2t)^{1/2}$. Since $|x_0|\le Ct_0\le Ct$, \eqref{eq:Xosc} gives
\begin{equation}\label{eq:XZ}
|\mathsf Z(t,x)|\le C\bigl(h_2\,(t+|x|)\bigr)^{1/2}\qquad(t\ge t_0,\ x\in\R).
\end{equation}

\emph{Step 3: the smooth wave and the centered wave.} We claim that with a constant that does not depend on $t_0$
\begin{equation}\label{eq:XX}
|\bar X(t,y)-t\,\Xi(y/t)|\le C\,(t+|y|)^{1/2}\qquad(t\ge t_0,\ y\in\R).
\end{equation}
The derivative in $y$ of the difference is at most $\mathsf l(t,y)$, and by Lemma~\ref{lem:Cfan} the integral of $\mathsf l$ over an interval of the length $|y|$ is at most $C|y|^{1/2}$. For $y=0$ the difference is $\int_{t_0}^t(\bar u(s,0)-u^{\mathrm R}(0))\dd s$, because $\bar X(t_0,0)=x_0=t_0u^{\mathrm R}(0)$. The point $y=0$ lies between the waves, or beside the wave if there is only one. So by \eqref{eq:apart}, which holds for the velocity too, $|\bar u(s,0)-u^{\mathrm R}(0)|\le C/(\varepsilon s)$ with the number $\varepsilon=t_0^{-a_0}$ of \eqref{eq:burg}, and since $a_0\le\frac13$ the integral is at most
\[
C\,t_0^{a_0}\log\frac t{t_0}\le C\,t_0^{1/3}\Bigl(\frac t{t_0}\Bigr)^{1/3}\le C\,t^{1/2}.
\]

\emph{Step 4.} Let $\varsigma(x)$ be the distance between the parameters of $\bar M(t,x,\cdot)$ and $M^{\mathrm R}(x/t,\cdot)$, and $y=y(t,x)$. The parameters of $\bar M$ differ by $\mathsf l(t,y)$ from $(\tau^{\mathrm R},u^{\mathrm R},\theta^{\mathrm R})(y/t)$, and these are the parameters of $M^{\mathrm R}$ at the point $\Xi(y/t)$. Since $\Xi'=\tau^{\mathrm R}\ge c$, we have $|y|\le C(t+|\bar X(t,y)|)$ by \eqref{eq:XX}, and $\bar X(t,y)=x+\mathsf Z$. So by \eqref{eq:XZ} and $h_2\le t$ we have $|y|\le C(t+|x|)$, and
\[
\Bigl|\Xi\Bigl(\frac yt\Bigr)-\frac xt\Bigr|\le\frac{|\mathsf Z|+C(t+|y|)^{1/2}}t\le\frac Ct\,\bigl(h_2\,(t+|x|)\bigr)^{1/2}.
\]
The function $M^{\mathrm R}(\xi,\cdot)$ is Lipschitz continuous in $\xi$, and constant for large positive and for large negative $\xi$. If $|x|\ge Ct$ with a large constant, then the right side is at most $\frac{|x|}{2t}$, and both points lie on the same side outside of the wave. Hence
\[
\varsigma(x)\le\mathsf l(t,y(t,x))+C\,(h_2/t)^{1/2}\,\mathbf 1_{\{|x|\le Ct\}} .
\]
The integral of the square of the last term is at most $Ch_2$. For the first term let $\rho_*$ be as in the proof of Lemma~\ref{lem:Cstart}. The set of all $x$ with $\rho(t,x)<\rho_*$ has at most the measure $C\mathcal E(t)\le Ch_2$, and $\mathsf l\le C$. For the other $x$ we have $\dd x\le\rho_*^{-1}\dd y$ and use Lemma~\ref{lem:Cfan}. So $\int\varsigma^2\dd x\le Ch_2$. Now \eqref{eq:Cthree}, which holds for every $f(v)\ge0$ in place of $f_0$, gives the first claim. The second one follows from it as \eqref{eq:Cmass}.
\end{proof}

\subsection{Expanding flows for all times}\label{sec:Xflow}
Now we prove Theorem~\ref{thm:Xflow} for data $f_0$ whose entropy relative to the flow is at most $h\,\varepsilon$. The claim for the data $F$ follows in Section~\ref{sec:layer}. For an expanding flow let $r_\pm=u\pm3c$. These are the Riemann invariants.

\emph{Up to the time $1/\varepsilon$ we compare the gas with the flow, and later with the rarefaction waves into which the flow has turned.} At this time the difference between the flow and the centered waves costs only the entropy $C\varepsilon$, and Theorem~\ref{thm:main} takes over. Before that, the sign of $\partial_y\bar u$ makes the argument with good and bad times superfluous. But we need bounds for the second derivatives of the flow, and they are not as good as in Lemma~\ref{lem:burg}, since the slope of the flow is zero outside of a bounded interval, and may be zero inside too.
\begin{lemma}\label{lem:Xburg}
Let $\phi$ be infinitely differentiable and nondecreasing, let $\phi'$ be zero outside of a bounded interval, and let $w$ be the solution of $\partial_sw+w\,\partial_yw=0$ with $w(0,\cdot)=\phi$. For every integer $k\ge2$ there is $C$, depending on $\phi$ and $k$, such that for $s\ge0$
\[
\sup_y|\partial_y^2w(s,y)|\le C(1+s)^{-1/2},\qquad\int|\partial_y^2w(s,y)|\dd y\le C(1+s)^{-1+1/k} .
\]
\end{lemma}
\begin{proof}
Let $g=\phi'\ge0$. Along $y=z+s\phi(z)$ we have $\partial_y^2w=g'(z)(1+sg(z))^{-3}$ and $\dd y=(1+sg)\dd z$. For $s\le1$ both claims are clear. Let $s\ge1$. Since $g\ge0$ and $g''$ is bounded, $|g'|\le Cg^{1/2}$. So
\[
|\partial_y^2w|\le Cs^{-1/2}\,(sg)^{1/2}(1+sg)^{-3}\le Cs^{-1/2}.
\]
For the second claim we have to estimate $\int|g'|(1+sg)^{-2}\dd z$. We divide the bounded interval into at most $Cs^{1/k}$ intervals of a length of at most $s^{-1/k}$. On each of them let $\mathsf p$ be the Taylor polynomial of $g$ of the degree $k-1$ at one point. So $|g-\mathsf p|\le K_2s^{-1}$ and $|g'-\mathsf p'|\le K_2s^{-1+1/k}$ there with a constant $K_2$. Let $\pi(z)=s\,\mathsf p(z)+K_2$. Then $\pi\ge sg\ge0$ and $sg\ge\pi-2K_2$. Both together give $1+sg\ge(1+\pi)/(1+2K_2)$. Hence
\[
\int\frac{|g'|}{(1+sg)^2}\dd z\le\frac Cs\int\frac{|\pi'|}{(1+\pi)^2}\dd z+K_2s^{-1+1/k}\cdot s^{-1/k}\le\frac Cs ,
\]
where the integrals are over one of the small intervals. Indeed, $\pi$ is a polynomial of a degree less than $k$, so that the interval consists of at most $k$ parts on which it is monotone, and on each of them the integral of $|\pi'|(1+\pi)^{-2}$ is at most one. We add these bounds.
\end{proof}
\begin{lemma}\label{lem:Xflow}
An expanding flow has a smooth solution for all $t\ge0$, with states in a compact set of positive densities and temperatures. Let $(\bar\tau,\bar u,\bar\theta)(t,y)$ be this solution in the mass coordinate with $y^{\mathrm E}(0,0)=0$. For every integer $k\ge2$ there is $C$ such that for all $t\ge0$ the following holds.
\begin{itemize}
\item[(i)] The derivatives of $\bar\tau$, $\bar u$ and $\bar\theta$ are zero for $|y|\ge C(1+t)$, $|\partial_y\bar\tau|+|\partial_y\bar\theta|\le C\,\partial_y\bar u$, and $0\le\partial_y\bar u\le C(1+t)^{-1}$.
\item[(ii)] Let $\mathsf d(t,y)$ be the sum of $(\partial_y\bar u)^2$ and of the absolute values of all second derivatives of $\bar\tau$, $\bar u$ and $\bar\theta$ in $(t,y)$. Then $\sup_y\mathsf d\le C(1+t)^{-1/2}$ and $\int\mathsf d\dd y\le C(1+t)^{-1+1/k}$.
\item[(iii)] Let $M^{\mathrm R}$ belong to the rarefaction waves that connect the two states at the ends. For $t\ge1$ the distance between the parameters of $M^{\mathrm E}(t,x,\cdot)$ and of $M^{\mathrm R}(x/t,\cdot)$ is at most $C/t$, and it is zero for $|x|\ge Ct$.
\end{itemize}
\end{lemma}
\begin{proof}
\emph{Existence.} Let $\mathsf c(\tau)=(-p_\tau(\tau,\bar s))^{1/2}$. In Section~\ref{sec:wave} this function was called $c(\tau)$, but now $c$ is the speed of sound. This is a constant times $c^4$, because $\rho$ is a constant times $c^3$ and $\mathsf c=\rho c$. In the mass coordinate the equations are
\[
\partial_tr_+ +\mathsf c\,\partial_yr_+=0,\qquad\partial_tr_--\mathsf c\,\partial_yr_-=0,\qquad c=\tfrac16(r_+-r_-).
\]
As long as the solution is smooth, $r_+$ and $r_-$ do not decrease in $y$ and take only their values at the time zero. So $6c$ is at least the value of $r_+$ at $-\infty$ minus the one of $r_-$ at $+\infty$, that is, $u_-+3c_--u_++3c_+>0$ by \eqref{eq:Xvac}. Hence the states lie in a compact set. The derivatives are bounded by a well-known argument of Lax. Let $\mathsf D_+=\partial_t+\mathsf c\,\partial_y$ and $\mathsf c'=\frac{\mathrm d\mathsf c}{\mathrm dc}>0$. We have $\mathsf D_+c=-\frac16\mathsf D_+r_-=-\frac13\mathsf c\,\partial_yr_-$, and therefore
\[
\mathsf D_+\partial_yr_+=-\tfrac16\,\mathsf c'\,(\partial_yr_+-\partial_yr_-)\,\partial_yr_+=-\tfrac16\,\mathsf c'\,(\partial_yr_+)^2-\tfrac12\,\frac{\mathsf D_+\mathsf c}{\mathsf c}\,\partial_yr_+ .
\]
So $\beta_+=\mathsf c^{1/2}\,\partial_yr_+\ge0$ satisfies $\mathsf D_+\beta_+=-\frac16\mathsf c'\mathsf c^{-1/2}\beta_+^2\le0$. It stays bounded, and for $\partial_yr_-$ it is the same. The higher derivatives satisfy linear equations along the characteristics. So the solution exists for all times, it is smooth, and on bounded time intervals all its derivatives are bounded.

\emph{The waves separate.} At the time zero $\partial_yr_\pm$ are zero for $|y|\ge L_1$. Since $\mathsf c\ge c_0$ with a constant $c_0>0$, at the time $t$ the function $\partial_yr_+$ is zero for $y\le c_0t-L_1$, and $\partial_yr_-$ for $y\ge L_1-c_0t$. Let $T_3\ge1$ be larger than $2L_1/c_0$. For $t\ge T_3$ we have $r_+=r_+(-\infty)$ where $\partial_yr_-\ne0$. So for $y\le0$ the speed $\mathsf c$ is a decreasing function of $r_-$ alone, $w=-\mathsf c$ does not decrease in $y$, and $\partial_tw+w\,\partial_yw=0$. For $y\ge0$ the same holds with $w=\mathsf c$. We extend these two functions by constants to $y\in\R$. Near $y=0$ the state is constant. (If one of the functions $r_\pm$ is constant, there is no wave of this family, and its function $w$ is constant.)

\emph{Proof of} (i) \emph{and} (ii). We have $\partial_yu=\frac12(\partial_yr_++\partial_yr_-)$ and $|\partial_yc|\le\frac13\partial_yu$, and the other functions are smooth functions of $c$. For $t\le T_3$ the claims are clear. For $t\ge T_3$ all functions are smooth functions of $w$, so that $\partial_y\bar u\le C\partial_yw$ and $\mathsf d\le C(|\partial_y^2w|+|\partial_yw|^2)$. Along the characteristics $\partial_yw=g/(1+sg)$ with $s=t-T_3$ and with the bounded slope $g\ge0$ at the time $T_3$. This is at most $C(1+t)^{-1}$, and its integral over $y$ is bounded. So Lemma~\ref{lem:Xburg} gives (ii).

\emph{Proof of} (iii). For $t\le T_3$ this is clear. Let $t\ge T_3$, and let $\phi$ be one of the functions $w(T_3,\cdot)$, with the values $w_-\le w_+$ at $\mp\infty$. Its slope is zero outside of an interval $J$. For $y=z+(t-T_3)\phi(z)$ with $z\in J$ we have $w(t,y)=\phi(z)=w^{\mathrm R}(\phi(z))$ and $|\frac yt-\phi(z)|\le C/t$. Since $w^{\mathrm R}$ has the Lipschitz constant one, $|w(t,y)-w^{\mathrm R}(y/t)|\le C/t$. If $z$ lies to the right of $J$, then $w(t,y)=w_+$ and $\frac yt\ge w_+-\frac Ct$, so that the same is true, and to the left of $J$ it is similar. For $|y|\ge Ct$ the two functions are equal, and on the other side of $y=0$ both have the value that belongs to the state in the middle. Now we go from $y$ to $x$. Let $X^{\mathrm E}(t,\cdot)$ be the inverse function of $y^{\mathrm E}(t,\cdot)$. For $t\ge T_3$ we have $\partial_tX^{\mathrm E}(t,0)=u^{\mathrm R}(0)$, and so $|X^{\mathrm E}(t,0)-t\,\Xi(0)|\le C$. The derivative of $X^{\mathrm E}(t,y)-t\,\Xi(y/t)$ in $y$ is at most $C/t$ for $|y|\le Ct$ and zero for the other $y$. Hence this difference is at most $C$ everywhere. So for $x=X^{\mathrm E}(t,y)$ we have $|\Xi(y/t)-\frac xt|\le C/t$, and the parameters of $M^{\mathrm E}(t,x,\cdot)$ differ from those of $M^{\mathrm R}(\Xi(y/t),\cdot)$ by at most $C/t$. Since $M^{\mathrm R}(\xi,\cdot)$ is Lipschitz continuous in $\xi$ and constant for large $|\xi|$, (iii) is proved.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:Xflow}]
Constants $C$ depend on $p$, $P$, $h$ and the flow. Let $\mathsf K$ contain a neighborhood of all states of the flow for all $t\ge0$ and of all states of the waves in Lemma~\ref{lem:Xflow}(iii). (If the two states at the ends are equal, the flow is constant, and there are no waves.) Let $t_0=1/\varepsilon$. We use the units of Section~\ref{sec:Sflow} and write $f$ for $\tilde f$. So the time $t\ge t_0$ here is the time $s=\frac t{t_0}-1$ in the theorem, the length $x$ is $\frac x{t_0}$ there, and entropies are multiplied by $t_0$. Let $t_1=t_0+t_0^2$. This is the time $s=1/\varepsilon$ in the theorem.

\emph{Step 1: the time from $t_0$ to $t_1$.} The reference is the flow, in the mass coordinate and in the new units, with $\mathsf a=\partial_y\bar u\ge0$ (now the slope itself, as in Section~\ref{sec:entropy}), $\mathsf r_0=0$, and $\mathsf r(t,y)=t_0^{-2}\,\mathsf d(\frac t{t_0}-1,\frac y{t_0})$. By Lemma~\ref{lem:Xflow}(i)
\[
\sup_y\mathsf a\le\frac C{t_0}\Bigl(1+\frac{t-t_0}{t_0}\Bigr)^{-1}=\frac Ct ,\qquad\int\mathsf a^l\dd y\le C_l\,t^{1-l}\quad(l\ge1).
\]
Let $l\ge l_0$ with the number $l_0>1$ in Section~\ref{sec:wave}. By Lemma~\ref{lem:Xflow}(ii) the norm of $\mathsf d(s,\cdot)$ in $L^l$ is at most $C(1+s)^{-\varpi_l}$ with $\varpi_l=\frac1l(1-\frac1k)+\frac12(1-\frac1l)<1$. So
\[
\int_{t_0}^{t_1}\norm{\mathsf r(t)}_{L^l}\dd t=t_0^{-1+1/l}\int_0^{t_0}\norm{\mathsf d(s)}_{L^l}\dd s\le C_l\,t_0^{-1+1/l}\,t_0^{1-\varpi_l}=C_l\,t_0^{-\frac12(1-\frac1l)+\frac1{kl}} .
\]
If we choose $k\ge4/(1-\frac1{l_0})$, the exponent is at most $-\frac14(1-\frac1{l_0})$. The integral of $\sup_y\mathsf r$ is at most $Ct_0^{-1/2}$. Here $k$ depends only on $p$. So all claims of Lemma~\ref{lem:wave} hold for $t_0\le t\le t_1$, with one exception. The inequality $\mathsf r\le C\mathsf a$ may be false. It was used only for the term with $\mathsf r_0$ in the proof of Lemma~\ref{lem:crude}, and here $\mathsf r_0=0$, and for the error in \eqref{eq:cancel}. Here this error is at most $C(\mathsf a+\mathsf r)e^{-cR^2}$, and since $\int\mathsf r\dd y=t_0^{-1}\int\mathsf d\dd y\le C$ and $\sup_y\mathsf r\le C$, its integral over $x$ is at most $Ce^{-cR^2}(1+\mathcal E)$ by \eqref{eq:dxdy}, as before. The bounds for the integrals of $\mathsf r$ over all times are used only up to the time up to which the solution is considered, and this is at most $t_1$ here.

By Lemma~\ref{lem:Sstart} $\mathcal E(t_0)\le h_1$ with $h_1=C(h+1)$. This lemma uses the flow only at the time zero, and so $h_1$ does not depend on $\varepsilon$. So Proposition~\ref{prop:entropy} and the proof of Proposition~\ref{prop:Cglobal} hold for the times between $t_0$ and $t_1$, if $t_0$ is large. We get a solution on $[t_0,t_1]$ with $\norm{f(t)}_p\le W_1$ and $\mathcal E(t)\le2h_1+1$, where $W_1$ does not depend on $\varepsilon$.

\emph{Step 2: the entropy relative to the flow up to the time $t_1$.} The function $\bar M(t,x,\cdot)$ is the Maxwellian of the flow at the time $\frac t{t_0}-1$ and at the point $(x+\mathsf Z)/t_0$, with $\mathsf Z$ as in Section~\ref{sec:Sproof}. Steps 1 and 2 in the proof of Proposition~\ref{prop:Xmean} use only the bound for $\mathcal E$, the equations for $\mathsf Z$ and that $t_0\ge h+1$. So with $x_0=0$ they give $|\mathsf Z(t,x)|\le C(t+|x|)^{1/2}$. In the new units the parameters of the flow have a derivative of at most $C/t$ in $x$ and are constant for $x\le-Ct$ and for $x\ge Ct$. For $|x|\ge Ct$ with a larger constant $|\mathsf Z|\le\frac12|x|$, and so $x$ and $x+\mathsf Z$ are on the same side. So the distance $\varsigma(x)$ between the parameters of $\bar M$ and of the flow at the point $x/t_0$ is at most $Ct^{-1/2}$, and zero for $|x|\ge Ct$. Hence $\int\varsigma^2\dd x\le C$, and by \eqref{eq:Cthree} the entropy of $f(t)$ relative to the flow is at most $C$. In the units of the theorem this is $C\varepsilon$.

\emph{Step 3: the time after $t_1$.} Let $t\ge t_1$ and $s=\frac t{t_0}-1\ge t_0$. By Lemma~\ref{lem:Xflow}(iii) the parameters of $M^{\mathrm E}(s,\frac x{t_0},\cdot)$ and of $M^{\mathrm R}(\frac x{t_0s},\cdot)$ differ by at most $C/s$, and for $|x|\ge Ct_0s$ they are equal. The same holds for $M^{\mathrm R}(\frac x{t_0s},\cdot)$ and $M^{\mathrm R}(\frac xt,\cdot)$, because $t=t_0(s+1)$ and so the two arguments differ by $\frac{|x|}{t_0s(s+1)}\le\frac Cs$ for $|x|\le Ct_0s$. So the distance $\varsigma(x)$ between the parameters of the flow and of $M^{\mathrm R}(\frac xt,\cdot)$ satisfies
\begin{equation}\label{eq:Xlate}
\int\varsigma^2\dd x\le C\,t_0s\cdot s^{-2}=\frac{C\,t_0}s\le C .
\end{equation}
\emph{Here we need that $s$ is at least of the order $1/\varepsilon$.} At the time $t_1$ the entropy $H(f(t_1)|M^{\mathrm R}(\cdot/t_1))$ is at most $C$, by Step 2 and \eqref{eq:Cthree}, and $\norm{f(t_1)}_p\le W_1$. \emph{These two bounds do not depend on $\varepsilon$.} They determine the number $t_*$ in Theorem~\ref{thm:main} and in Proposition~\ref{prop:Xmean}. We choose $\varepsilon_0$ last, so small that $t_1=t_0+t_0^2\ge t_*$ for $\varepsilon\le\varepsilon_0$. So we can use this theorem from the time $t_1$ on, and by Proposition~\ref{prop:Cglobal} the bound for the norm does not depend on $\varepsilon$. By Proposition~\ref{prop:Xmean} the entropy of $f(t)$ relative to $M^{\mathrm R}(\cdot/t)$ is at most $C$ for $t\ge t_1$, and by \eqref{eq:Xlate} and \eqref{eq:Cthree} the one relative to the flow too. The last claim follows from Theorem~\ref{thm:main} and Lemma~\ref{lem:Xflow}(iii).
\end{proof}

\subsection{Data far from local equilibrium}\label{sec:layer}
In this section we prove Theorem~\ref{thm:layer} and the last claim of Theorem~\ref{thm:Xflow}. Let $F$ and $\phi$ be as in Theorem~\ref{thm:layer}, where we may enlarge the number $L_0$ such that it serves for the flow and for $F$. At each point the gas first relaxes as if it were homogeneous in space. This takes a time of the order $\varepsilon|\log\varepsilon|$, and after this time the results from above can be used.

\emph{Units.} As in Section~\ref{sec:Sflow} let $t_0=1/\varepsilon$ and $f(t,x,v)=f^\varepsilon(t/t_0,x/t_0,v)$, but now the time begins at zero. So $f$ solves \eqref{eq:Bz} for $t\ge0$ with the datum $F(x/t_0,v)$, and entropies are multiplied by $t_0$. Let $Q(g,g')=Q^+(g,g')-\frac12(g\nu_{g'}+g'\nu_g)$ be the symmetric bilinear form that belongs to $Q$. We use that
\begin{equation}\label{eq:LQ}
\norm{\ang v^{-1}Q(g,g')}_p\le C\norm g_p\norm{g'}_p .
\end{equation}

\subsubsection*{Two lemmas}
The first one says that on a bounded time interval the linearized equation is stable also in a norm with a weight in $x$. The loss is under control if the background has a density that is bounded from below.
\begin{lemma}\label{lem:Lstab}
Let $p>6$ and $W,\nu_*>0$. There are $\ell_0\ge1$ and $C_S$, depending only on these numbers, with the following property. Let $G\ge0$ be measurable on $[a,b]\times\R\times\R^3$ with $\norm{G(t)}_p\le W$ and $\nu_G\ge\nu_*\ang v$, let $\omega:\R\to(0,1]$ be Lipschitz continuous with $|\omega'|\le\omega/\ell_0$ almost everywhere, and let $g$ be bounded in $\norm\cdot_p$, absolutely continuous along almost every path, and satisfy $(\partial_t+v_1\partial_x)g=2Q(G,g)+q$ there. Then for $a\le t\le b$
\[
\sup_x\omega(x)\norm{g(t,x,\cdot)}_p\le C_Se^{C_S(t-a)}\Bigl(\sup_x\omega(x)\norm{g(a,x,\cdot)}_p+\sup_{[a,t]\times\R}\omega\norm{\ang v^{-1}q}_p\Bigr).
\]
\end{lemma}
\begin{proof}
\emph{The gain.} We claim that there are $\eta\in(0,\frac14)$, $R$ and $C$, depending only on $p$, $W$ and $\nu_*$, such that for functions of $v$
\begin{equation}\label{eq:Lgain}
2\ang v^pQ^+(G,|g|)\le\begin{cases}(1-2\eta)\,\nu_G\norm g_p+C\ang v\int|g|\dd w&(|v|\ge R)\\C\norm g_p&(|v|<R).\end{cases}
\end{equation}
We have $2Q^+(G,|g|)=2\int|v-w|\,G(w')|g(v')|\dd\sigma\dd w$. Let $\delta\in(0,\frac12)$. For the part with $|w'|\le\delta|v|$ the proof of \cite[Lemma 5.4]{R1} uses only the mass $\rho_G$ of $G$. After multiplication by $\ang v^p$ it is at most $\frac4{p-2}(1-\delta)^{-p/2-1}\ang v^2|v|^{-1}\rho_G\norm g_p$. The part with $|v'|\le\delta|v|$ is the same with $G$ and $|g|$ exchanged, so it is at most $C\ang v\,W\int|g|\dd w$. In the rest both velocities are larger than $\delta|v|$, and one of them has at least the absolute value $((|v|^2+|w|^2)/2)^{1/2}$. So this part is at most
\[
C(\delta)\,W\norm g_p\int|v-w|\,(\ang v^2+\ang w^2)^{-p/2}\dd w\le C(\delta)\,W\norm g_p\ang v^{4-p}\le C(\delta)\,W\norm g_p\ang v^{-2}.
\]
Moreover, $\nu_G(v)\ge\rho_G|v|-CW$, and for $|v|\to\infty$ the hypothesis gives $\rho_G\ge\nu_*$. Since $4/(p-2)<1$, we can choose first $\delta$ small and then $R$ large. The second inequality is clear.

\emph{The estimate.} Along a path let $y=\omega\ang v^p|g|$, and let $Y(t)$ be the supremum of $\omega\norm{g(s)}_p$ over $x$ and $s\in[a,t]$, $\mathsf q$ the one of $\omega\norm{\ang v^{-1}q}_p$, and $\mathsf n(t)$ the one of $\omega\int\ang w|g(s,x,w)|\dd w$. If $\ell_0\ge2/(\eta\nu_*)$, then $|v_1\omega'|\le\frac\eta2\nu_G\,\omega$. Since $2|Q(G,g)+\frac12g\nu_G|\le2Q^+(G,|g|)+G\nu_{|g|}$, \eqref{eq:Lgain} gives
\[
y'\le-(1-\tfrac\eta2)\,\nu_G\,y+(1-2\eta)\,\nu_G\,Y+C\ang v\,(\mathsf n+\mathsf q)+C\,\mathbf 1_{\{|v|<R\}}Y .
\]
Hence $Y(t)\le Y(a)+(1-\eta)Y(t)+C\bigl(\mathsf n(t)+\mathsf q\bigr)+C\int_a^tY\dd s$. For $B\ge1$ the velocities $|w|>B$ contribute at most $CB^{4-p}Y(t)$ to $\mathsf n(t)$. For $|w|\le B$ we use the equation: along each path $\omega|g|(s)\le\omega|g|(a)+C(B)\int_a^s(Y+\mathsf q)\dd s'$. So $\mathsf n(t)\le CB^{4-p}Y(t)+C(B)\bigl(Y(a)+\int_a^t(Y+\mathsf q)\dd s\bigr)$. We choose $B$ large, and Gronwall's inequality gives the claim.
\end{proof}
\begin{lemma}\label{lem:Lhom}
Let $p>6$ and $P\ge1$, and let $\mathsf K'$ be a compact set of densities, velocities and temperatures with $\rho,\theta>0$. There are $\lambda\in(0,1)$, $r_0>0$ and $C_0$ with the following properties.
\begin{itemize}
\item[(i)] Let $G_0(v)\ge0$ have $\norm{G_0}_p\le P$ and a density, mean velocity and temperature in $\mathsf K'$, and let $M$ be the Maxwellian with these numbers. The solution of $\partial_t\Phi=Q(\Phi,\Phi)$, $\Phi(0)=G_0$, satisfies $\norm{\Phi(t)-M}_p\le C_0e^{-\lambda t}$ for all $t\ge0$. If $\norm{G_0-M}_p\le r_0$, then even $\norm{\Phi(t)-M}_p\le C_0e^{-\lambda t}\norm{G_0-M}_p$.
\item[(ii)] Let $M$ be a Maxwellian with parameters in $\mathsf K'$. The solution of $\partial_th=2Q(M,h)$ satisfies $\norm{h(t)}_p\le C_0\norm{h(0)}_p$ for all $t\ge0$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) By a translation and a dilation of $v$, a division by the density and a change of the unit of time we may assume that $M$ has the density one, the mean velocity zero and the temperature one. A homogeneous solution is a solution on the circle that does not depend on $x$. So \cite[Theorem 2.1]{R1} bounds the norm in terms of $P$, and the second claim is \cite[Proposition 5.7]{R1}. It remains to show that $\norm{\Phi(t)-M}_p\le r_0$ at some time $t\le C$ that depends only on $P$. If not, there are solutions $\Phi_n$ for which this is false up to the time $n$. Their entropy at the beginning has a common bound. So there are intervals in $[0,n]$, whose lengths tend to infinity, in which the total dissipation of $\Phi_n$ tends to zero. We consider the last parts of these intervals. By Steps 1 to 3 of the proof of \cite[Proposition 5.1]{R1} a subsequence of the $\Phi_n$ there tends to a solution of the equation of free transport that does not depend on $x$, thus not on $t$, and that has no dissipation. So it is a Maxwellian, and since $\norm{\Phi_n}_p$ is bounded and $p>5$, it has the density, the mean velocity and the temperature of $M$. As in \cite[Proposition 5.2]{R1} and with the iteration at the end of the proof of Lemma~\ref{lem:Sgood}, on intervals of a fixed length whose number tends to infinity, we get $\norm{\Phi_n-M}_p\to0$ at some times in these intervals, a contradiction. (In the proof of \cite[Lemma 4.2]{G2} the same argument is used on such finite intervals.)

(ii) Let $\mathcal Kh=2Q^+(M,h)-M\nu_h$. We write $h=h_1+h_2$ with $\partial_th_1+\nu_Mh_1=\mathbf 1_{\{|v|\ge R\}}\mathcal Kh_1$, $h_1(0)=h(0)$, and $\partial_th_2=2Q(M,h_2)+\mathbf 1_{\{|v|<R\}}\mathcal Kh_1$, $h_2(0)=0$. By \cite[Lemma 5.4]{R1} $\norm{h_1(t)}_p\le Ce^{-ct}\norm{h(0)}_p$ if $R$ is large. In $L^2(M^{-1}\dd v)$ the operator $2Q(M,\cdot)$ is symmetric and not positive, and so the norm of $h_2(t)$ in this space is at most $C\norm{h(0)}_p$. Hence $|\mathcal Kh_2|\le C(R')\norm{h(0)}_p$ for $|v|\le R'$. For $|v|>R'$ and large $R'$ we have $|\mathcal Kh_2|\le\frac12\nu_M\ang v^{-4}M^{1/2}\sup_w\bigl(\ang w^4M^{-1/2}|h_2|\bigr)$, see \cite[(5.3)]{G2}. The supremum of $\ang v^4M^{-1/2}|h_2|$ is finite on bounded time intervals, because $\mathcal K$ is bounded in this norm. So the integrated equation bounds it by $C\norm{h(0)}_p$ at all times.
\end{proof}

\subsubsection*{The layer}
\emph{The numbers.} From now on $C$ depends only on $p$, $F$ and the flow. Let $\bar M(x,v)$ be the Maxwellian with the density, the velocity and the temperature of $F(x/t_0,\cdot)$. So $\bar M=M^{\mathrm E}(0,x/t_0,\cdot)$. By Lemma~\ref{lem:Lhom}(i) $\norm{\phi(t,z)}_p\le C$ for all $t\ge0$ and $z\in\R$, and $\nu_{\phi(t,z)}\ge c\ang v$. Indeed, the density does not depend on $t$, and since $\phi\le C$, at least one half of the mass is outside of a small ball around $v$. For large $|v|$ we use $\nu_\phi\ge\rho_F|v|-C$. We take $W$ and $\nu_*$ such that $\norm{G-\phi(t,z)}_p\le\nu_*$ for some $t$ and $z$ implies $\norm G_p\le W$ and $\nu_G\ge\nu_*\ang v$ for $G\ge0$. Since $\bar M$ is a limit of $\phi$, this holds for $\norm{G-\bar M(x,\cdot)}_p\le\frac12\nu_*$ too. A solution with a norm of at most $W$ at some time exists at least for a further time $s_0\in(0,1]$, with a norm of at most $C_4W$, where $s_0$ and $C_4\ge1$ depend only on $W$ \cite[Section 8.1]{G2}. If $G$ satisfies the two inequalities above and $G'\ge0$ has a norm of at most $C_4W$, then $\frac12(G+G')$ satisfies them with $C_4W$ and $\frac12\nu_*$, \emph{whatever $G'$ is}. The numbers $C_4W$ and $\frac12\nu_*$ give $\ell_0$ and $C_S$ in Lemma~\ref{lem:Lstab}. We use Lemma~\ref{lem:Lhom} with $C_4W$ in place of $P$ and with a compact neighborhood $\mathsf K'$ of the states of $\bar M$, and this gives $\lambda$, $r_0$ and $C_0$. Let $\theta_*$ be the smallest temperature of $\bar M$, let $\beta>0$ be smaller than $1/(2\theta)$ for all temperatures $\theta$ of $\bar M$, and $\kappa=\min\{\frac1{16},\frac14\beta\theta_*\}$. Let
\[
t_1=A\log t_0 ,
\]
where $A$ is a large constant that we choose first, depending only on $\lambda$ and on the number $\gamma$ below. Then we choose the length $T'$ of a step, a small $\epsilon_1>0$, depending on $T'$, $r_0$, $C_0$ and $\nu_*$, a large time $T_1$ and a large integer $N$ in this order, and finally $t_0$. So the order is $W$ and $\nu_*$, then $\ell_0$ and $C_S$, then $\lambda$, $r_0$, $C_0$ and $\gamma$, then $A$, $T'$, $\epsilon_1$, $T_1$, $N$ and $t_0$. For $1\le k\le N$ let
\[
a_k(t)=\sup_x\norm{\partial_x^kf(t,x,\cdot)}_p .
\]
At the time zero $a_k\le C(k)\,t_0^{-k}$. As long as $f$ is bounded in $\norm\cdot_p$ and $\nu_f\ge\nu_*\ang v$, these derivatives exist and are bounded on bounded time intervals: the difference quotients of $f$ satisfy linear equations as in Lemma~\ref{lem:Lstab}, and one uses induction in $k$. (Bounds for the quotients of the order $k+1$ give the derivative of the order $k$.) For $k\ge1$ the equation of the derivative is
\begin{equation}\label{eq:Lk}
(\partial_t+v_1\partial_x)\partial_x^kf=2Q(f,\partial_x^kf)+q_k,\qquad q_k=\sum_{i=1}^{k-1}\binom ki\,Q(\partial_x^if,\partial_x^{k-i}f),\qquad q_1=0 .
\end{equation}

\emph{Step 1: a fixed time.} For $0\le t\le T_1$ and large $t_0$ the solution exists, and
\begin{equation}\label{eq:Lfix}
\sup_x\norm{f(t,x,\cdot)-\phi(t,x/t_0,\cdot)}_p\le\frac{C(T_1)}{t_0},\qquad a_k(t)\le C(k,T_1)\,t_0^{-k}\quad(k\le N).
\end{equation}
For the first claim let $d=f-\phi(t,x/t_0)$. We have $(\partial_t+v_1\partial_x)d=2Q(\frac12(f+\phi),d)-\frac{v_1}{t_0}(\partial_z\phi)(t,x/t_0)$ and $d(0)=0$. By Lemma~\ref{lem:Lstab}, applied to difference quotients of $\phi$ in $z$, $\norm{\partial_z\phi(t,z)}_p\le C(T_1)$. So the same lemma with $\omega=1$ gives the claim, as long as $\norm d_p\le\nu_*$, and for large $t_0$ this remains true up to the time $T_1$. (For, let $\norm d_p\le\nu_*$ up to a time $t'$. Then $\norm{f(t')}_p\le W$, the solution can be continued up to the time $t'+s_0$, and there $\frac12(f+\phi)$ satisfies the hypotheses of the lemma, since $\phi$ does. So the lemma holds for $d$ up to the time $t'+s_0$ and gives $\norm d_p\le C(T_1)/t_0\le\nu_*$. We do not need that the norm is continuous in $t$. Now $f$ itself satisfies the hypotheses, and the lemma can be used for its derivatives.) For the second claim we use the lemma for \eqref{eq:Lk} and induction, since $\norm{\ang v^{-1}q_k}_p\le C(k)\sum_ia_ia_{k-i}$.

\emph{Step 2: the derivatives grow slowly.} Let $[T_1,t^*]\subset[T_1,t_1]$ be a time interval on which
\begin{equation}\label{eq:Lhyp}
\sup_x\norm{f(t,x,\cdot)-\bar M(x,\cdot)}_p\le\epsilon_1,\qquad a_1(t)\le t_0^{-3/4}.
\end{equation}
We claim that for these times
\begin{equation}\label{eq:Lone}
a_1(t)\le C(T_1)\,t_0^{-1+\kappa/2} .
\end{equation}
\emph{The highest derivative.} The inequality of Landau and Kolmogorov, for the function $\partial_xf$ of $x$ with values in a normed space, gives $a_i\le C(N)\,a_1^{1-\frac{i-1}{N-1}}a_N^{\frac{i-1}{N-1}}$ for $1\le i\le N$. So for each $\mu>0$
\[
\norm{\ang v^{-1}q_N}_p\le C(N)\,a_1^{\frac N{N-1}}a_N^{\frac{N-2}{N-1}}\le\mu\,a_N+C(N,\mu)\,a_1^N .
\]
We use Lemma~\ref{lem:Lstab} on intervals of the length one. If $\mu$ is small, depending only on $C_S$, then the supremum of $a_N$ over $[t',t'+1]$ is at most $C_S'\,a_N(t')+C(N)\,t_0^{-3N/4}$, \emph{where $C_S'$ does not depend on $N$.} Hence $a_N(t)\le C(N,T_1)\,t_0^{-3N/4+C_2A}$ up to the time $t_1$, with a number $C_2$ that depends only on $C_S$. We choose $N\ge5+4C_2A$. Then the exponent is at most $-\frac12(N-1)$, and for $\mathsf b(t)=\max\{a_1(t),t_0^{-1}\}$ we get
\begin{equation}\label{eq:Ltwo}
a_2\le C(N)\,a_1^{\frac{N-2}{N-1}}a_N^{\frac1{N-1}}\le C(N,T_1)\,\mathsf b\cdot\mathsf b^{-\frac1{N-1}}\,t_0^{-1/2}\le C(N,T_1)\,t_0^{-1/4}\,\mathsf b .
\end{equation}
\emph{One step for the first derivative.} Let $x_1\in\R$, $t'\ge T_1$ and $M=\bar M(x_1,\cdot)$, and let $h(t,v)$ be the solution of $\partial_th=2Q(M,h)$ with $h(t')=\partial_xf(t',x_1,\cdot)$. For $r=\partial_xf-h$ we have
\[
(\partial_t+v_1\partial_x)r=2Q(f,r)+2Q(f-M,h),\qquad\norm{r(t',x,\cdot)}_p\le|x-x_1|\,a_2(t').
\]
We use Lemma~\ref{lem:Lstab} with $\omega(x)=(1+|x-x_1|/\ell_0)^{-1}$. Since $\bar M(x,\cdot)$ has a derivative of at most $C/t_0$ in $x$, $\omega\norm{f-M}_p\le\epsilon_1+C\ell_0/t_0\le2\epsilon_1$. By Lemma~\ref{lem:Lhom}(ii) $\norm{h(t)}_p\le C_0a_1(t')$. So at the point $x_1$ and for $t'\le t\le\min\{t'+T',t^*\}$
\[
\norm{\partial_xf(t,x_1,\cdot)}_p\le C_0a_1(t')+C(T')\bigl(a_2(t')+\epsilon_1a_1(t')\bigr)\le3C_0\,\mathsf b(t'),
\]
if $\epsilon_1$ is small, depending on $T'$, and by \eqref{eq:Ltwo} if $t_0$ is large. The point $x_1$ is arbitrary. So $\mathsf b$ grows in a time interval of the length $T'$ at most by the factor $3C_0$ (with $C_0\ge1$), and up to the time $t_1$ at most by the factor $3C_0\,t_0^{A\log(3C_0)/T'}$. \emph{We choose $T'$ so large that the exponent is at most $\frac\kappa2$.} With \eqref{eq:Lfix} this proves \eqref{eq:Lone}.

\emph{Step 3: the gas relaxes at each point.} Let $M_f(t,x,\cdot)$ be the Maxwellian with the density, the mean velocity and the temperature of $f(t,x,\cdot)$. By the conservation laws the derivatives in $t$ of the first five moments of $f$ are derivatives in $x$ of moments of the order at most three. So they are at most $Ca_1$, and with \eqref{eq:Lfix} and \eqref{eq:Lone} for $t\le\min\{t^*,t_1\}$
\begin{equation}\label{eq:Ldrift}
\sup_x\norm{M_f(t,x,\cdot)-\bar M(x,\cdot)}_p\le C(T_1)\,t_1\,t_0^{-1+\kappa/2}\le t_0^{-1+\kappa} .
\end{equation}
Let $e(t)=\sup_x\norm{f(t,x,\cdot)-M_f(t,x,\cdot)}_p$. For $x_1\in\R$ and $t'\ge T_1$ let $\Phi$ be the homogeneous solution with $\Phi(t')=f(t',x_1,\cdot)$. The difference $r=f-\Phi$ satisfies $(\partial_t+v_1\partial_x)r=2Q(\frac12(f+\Phi),r)$ and $\norm{r(t')}_p\le|x-x_1|\,a_1(t')$. So as before $\norm{f(t,x_1,\cdot)-\Phi(t)}_p\le C(T')\,a_1(t')$ for $t\le\min\{t'+T',t^*\}$, and the parameters of $M_f(t,x_1,\cdot)$ and of $\Phi$ differ by the same order. With Lemma~\ref{lem:Lhom}(i) we get for $t'\le t\le t'+T'$
\[
e(t)\le C_0e^{-\lambda(t-t')}e(t')+C(T')\,a_1(t'),
\]
if $e(t')\le r_0$. We may suppose that $C_0e^{-\lambda T'}\le e^{-\lambda T'/2}$. Hence
\begin{equation}\label{eq:Le}
e(t)\le C\,e^{-\frac\lambda2(t-T_1)}\,e(T_1)+C(T',T_1)\,t_0^{-1+\kappa/2}.
\end{equation}
By \eqref{eq:Lfix} and Lemma~\ref{lem:Lhom}(i) $e(T_1)\le Ce^{-\lambda T_1}+C(T_1)/t_0$. If $T_1$ is large, depending on $\epsilon_1$, and then $t_0$ is large, \eqref{eq:Ldrift}, \eqref{eq:Le} and \eqref{eq:Lone} show that both inequalities in \eqref{eq:Lhyp} hold up to the time $t^*$ with the factor $(4C_Se^{C_S})^{-1}$ on the right side. We continue the solution up to the time $t^*+s_0$ and apply Lemma~\ref{lem:Lstab} first to $f-\bar M$, with $G=\frac12(f+\bar M)$ as in Step 1, and then to $\partial_xf$. So both inequalities hold up to the time $t^*+s_0$, and hence up to the time $t_1$. For $A\ge4/\lambda$ we have in addition
\begin{equation}\label{eq:Lend}
\sup_x\norm{f(t,x,\cdot)-\bar M(x,\cdot)}_p\le C\,t_0^{-1+\kappa}\qquad(\tfrac12t_1\le t\le t_1).
\end{equation}

\emph{Step 4: Gaussian tails.} The entropy of a small function with a polynomial tail is not quadratic. So we need more than \eqref{eq:Lend}. Let $d=f-\bar M$ for $t\in[\frac12t_1,t_1]$ and $\mathcal Kg=2Q^+(\bar M,g)-\bar M\nu_g$ at each $x$. Then
\[
(\partial_t+v_1\partial_x+\nu_{\bar M})d=\mathcal Kd+Q(d,d)-v_1\partial_x\bar M .
\]
We write $d=d_1+d_2$ with $d_1(\frac12t_1)=d(\frac12t_1)$, $d_2(\frac12t_1)=0$ and
\begin{align*}
(\partial_t+v_1\partial_x+\nu_{\bar M})d_1&=\mathbf 1_{\{|v|\ge R\}}\mathcal Kd_1+Q(d_1,2d-d_1),\\
(\partial_t+v_1\partial_x+\nu_{\bar M})d_2&=\mathcal Kd_2+\mathbf 1_{\{|v|<R\}}\mathcal Kd_1+Q(d_2,d_2)-v_1\partial_x\bar M .
\end{align*}
By \cite[Lemma 5.4]{R1} $\ang v^p|\mathcal Kg|\le(1-2\eta_1)\nu_{\bar M}\norm g_p$ for $|v|\ge R$. So by \eqref{eq:LQ} and the contraction principle there is exactly one small $d_1$, and with a number $\gamma>0$ that depends only on $p$ and the compact set of the states
\[
\norm{d_1(t)}_p\le C\,e^{-\gamma(t-t_1/2)}\,t_0^{-1+\kappa},\qquad\text{and}\quad\norm{d_1(t_1)}_p\le t_0^{-2}\quad\text{for }A\ge4/\gamma .
\]
Hence $\norm{d_2(t)}_p\le Ct_0^{-1+\kappa}$. For $\norm g_\beta=\sup e^{\beta|v|^2}|g|$ the calculation of Grad gives as in \cite[Lemma 5.5(i)]{R1}
\[
|\mathcal Kg|\le\tfrac14\,\nu_{\bar M}\,e^{-\beta|v|^2}\norm g_\beta\quad(|v|\ge R'),\qquad|Q(g,g)|\le C\,\nu_{\bar M}\,e^{-\beta|v|^2}\norm g_\beta^2 .
\]
(We have $\bar M\le Ce^{-(\beta+\delta)|v|^2}$ with some $\delta>0$. In the gain term one takes out the factor $e^{-\beta(|v'|^2+|w'|^2)}=e^{-\beta(|v|^2+|w|^2)}$, and the mean of $e^{-\delta|v'|^2}$ over the sphere of the collision is at most $C(1+|v-w|)^{-2}$. So the gain term is at most $C\ang v^{-1}e^{-\beta|v|^2}\norm g_\beta$, and $\bar M\nu_{|g|}$ is smaller still.) For $|v|<R'$ we have $|\mathcal Kd_2|\le C\norm{d_2}_p$. Since $|v_1\partial_x\bar M|\le Ct_0^{-1}e^{-\beta|v|^2}$, the integrated equation gives $\norm{d_2}_\beta\le\frac14\sup\norm{d_2}_\beta+C\sup\norm{d_2}_\beta^2+Ct_0^{-1+\kappa}$, and as in Step 5 of the proof of \cite[Lemma 5.2]{G2}
\[
\norm{d_2(t)}_\beta\le C\,t_0^{-1+\kappa}\qquad(\tfrac12t_1\le t\le t_1).
\]

\emph{Step 5: the gas far away.} Let $|x_1|\ge2L_0t_0$ and, for example, $x_1>0$. Then $\bar M=M_+$ for all $x$ with $|x-x_1|\le\frac12|x_1|$, and $d_+=f-M_+$ satisfies $(\partial_t+v_1\partial_x)d_+=2Q(\frac12(f+M_+),d_+)$. We use Lemma~\ref{lem:Lstab} with $\omega=e^{-|x-x_1|/\ell_0}$. At the time zero $\omega\norm{d_+}_p\le Ce^{-|x_1|/(2\ell_0)}$. So
\begin{equation}\label{eq:Lfar}
\norm{f(t_1,x_1,\cdot)-\bar M(x_1,\cdot)}_p\le C\,t_0^{C_SA}\,e^{-|x_1|/(2\ell_0)} .
\end{equation}

\emph{Step 6: the entropy after the layer.} We claim that
\begin{equation}\label{eq:Lent}
H\bigl(f(t_1)\,|\,\bar M\bigr)\le C\,t_0^{-a}
\end{equation}
with some $a>0$. We have $\mathsf h[f|\bar M]\le d^2/\bar M$, and if $\norm f_p\le C$, also $\mathsf h[f|\bar M]\le C\ang v^2|d|$. For the second inequality consider $|d|\le\bar M$, where it follows from the first one, and $d>\bar M$, where $f\le2d$ and $\log(f/\bar M)\le C\ang v^2$. For $|x|\ge2L_0t_0$ we use the second inequality and \eqref{eq:Lfar}. Since $p>5$, the integral over these $x$ is smaller than any power of $1/t_0$. Let $|x|<2L_0t_0$. For $|v|^2\le\theta_*\log t_0$ we have $\bar M^{-1}\le Ct_0^{5/8}$. So the first inequality gives at most $C(t_0^{-4}+t_0^{-2+2\kappa})\,t_0^{5/8}(\log t_0)^{3/2}$, and this is at most $Ct_0^{-9/8}$. For $|v|^2>\theta_*\log t_0$ the second one gives at most $C\bigl(t_0^{-2}+t_0^{-1+\kappa-\frac34\beta\theta_*}\bigr)$. \emph{Here we use the Gaussian tail of $d_2$, and $\kappa\le\frac14\beta\theta_*$.} We multiply by the length $4L_0t_0$, and \eqref{eq:Lent} is proved.

\subsubsection*{The time after the layer}
\begin{proof}[Proof of Theorem~\ref{thm:layer}]
Let $s_1=t_1/t_0=A\,\varepsilon|\log\varepsilon|$. The parameters of $M^{\mathrm E}(s_1,x/t_0,\cdot)$ and of $\bar M$ differ by at most $Cs_1$, and they are equal for $|x|\ge Ct_0$. So by \eqref{eq:Cthree}, which holds for all $f(v)\ge0$ and for all Maxwellians with parameters in a compact set, and by \eqref{eq:Lent}
\[
H\bigl(f(t_1)\,|\,M^{\mathrm E}(s_1,\cdot/t_0,\cdot)\bigr)\le C\,t_0^{-a}+C\,t_0s_1^2\le C\,t_0^{-a},
\]
if we make $a$ smaller. Now we use Theorem~\ref{thm:Sflow} for the flow that starts at the time $s_1$. (From now on we shift the time such that the layer ends at the time $t_0$ of Section~\ref{sec:Sflow}.) Its constants can be chosen uniformly for $s_1\in[0,\frac T2]$. This gives the solution on $[0,T]$ and the bound for the norm. If the flow is expanding, we use Theorem~\ref{thm:Xflow} instead, and the claim for this case follows. (The derivatives of the flow at the time $s_1$ have common bounds.)

\emph{The entropy is small.} In the proof of Lemma~\ref{lem:Sstart} the number $h$ is now replaced by $Ct_0^{-a}$, and $M_1$ by $M^{\mathrm E}(s_1,x/t_0,\cdot)$. By \eqref{eq:Cyoung} with $s=c\min\{1,(t_0^{-a}/|B|)^{1/2}\}$ the integral of $|f-M_1|$ over an interval $B$ of $x$ is at most $C(t_0^{-a}+(t_0^{-a}|B|)^{1/2})$. So $|z-z'|\le C(t_0+|z|)^{1/2}t_0^{-a/2}$, hence $\int\varsigma^2\dd x\le Ct_0^{-a}$, and $\mathcal E\le Ct_0^{-a}$ at the end of the layer. By \eqref{eq:Sgron}, whose first factor is at most $C$, we get with a smaller $a$
\begin{equation}\label{eq:Lsmall}
\mathcal E(t)+c_1\Phi(t)\le C\,t_0^{-a}\qquad\text{from the end of the layer up to the time that belongs to }T.
\end{equation}
With this bound in place of $\mathcal E\le H_2$ the last part of Section~\ref{sec:Sproof}, back to the coordinate $x$, gives $|\mathsf Z|\le C(t_0+|x|)^{1/2}t_0^{-a/2}$, and $H(f|M^{\mathrm E})\le Ct_0^{-a}$. In the units of the theorem this is $C\varepsilon^{1+a}$.

\emph{Uniform convergence after the layer.} Let $\kappa_2>0$, and let $T_2$ and $\delta_2$ be the numbers that belong to $\kappa_2$ in Lemma~\ref{lem:Sgood}. (They can be chosen uniformly for $s_1\in[0,\frac T2]$, since its proof uses only the bounds for the parameters of the flow and their derivatives.) From now on $\bar M$ is the function \eqref{eq:Mbar} of that section. By \eqref{eq:Lsmall} and \eqref{eq:Ddiss} the dissipation in each interval of the length $T_2$ is at most $\delta_2$ if $t_0$ is large. So $\sup_x\norm{f(t,x,\cdot)-\bar M(t,x,\cdot)}_p\le\kappa_2$ from the time $T_2$ after the end of the layer on. At the end of the layer this norm is at most $Ct_0^{-a/2}$ by \eqref{eq:Lend} and the bound for $z-z'$. The derivatives of $\bar M$ are at most $C/t_0$. So Lemma~\ref{lem:Lstab} for $f-\bar M$ with $\omega=1$ shows that the norm is at most $\kappa_2$ in the time between too, if $t_0$ is large. Since $\kappa_2$ is arbitrary, and $\bar M$ differs from the Maxwellian of the flow at most by $Ct_0^{-1/2}$, the convergence is uniform after the layer.

\emph{Proof of} \eqref{eq:Lmain}. After the layer the norm of $\phi(t/\varepsilon,x,\cdot)-M^{\mathrm E}(0,x,\cdot)$ is at most $C\varepsilon^{\lambda A}$ by Lemma~\ref{lem:Lhom}(i), and the claim is the one that we have just proved. In the layer $M^{\mathrm E}(t)$ and $M^{\mathrm E}(0)$ differ by at most $Cs_1$. In the units of the mean free path we have \eqref{eq:Lfix} for $t\le T_1$, and for $T_1\le t\le t_1$ by \eqref{eq:Ldrift}, \eqref{eq:Le} and Lemma~\ref{lem:Lhom}(i)
\[
\sup_x\norm{f(t,x,\cdot)-\phi(t,x/t_0,\cdot)}_p\le C\,e^{-\lambda T_1}+o(1)\qquad(t_0\to\infty).
\]
Here $T_1$ can be any number that is large enough. We let first $t_0\to\infty$ and then $T_1\to\infty$.
\end{proof}

\part{Small entropy is enough}

\section{What we use from Part~I}\label{e:sec:Lsetup}
In the proofs of Part~II we take the mean free path as the unit of length and time, so that the equation is \eqref{eq:Bz}. Statements that contain $\varepsilon$ are in the original units. A solution $f(t,x,v)$ of \eqref{eq:Seps} becomes the solution $f(\varepsilon t,\varepsilon x,v)$ of \eqref{eq:Bz}. The norm does not change, and entropies are divided by $\varepsilon$. In this section we collect definitions and results of Part~I in the form in which we use them, so that some formulas stand here again. The numbers in brackets name the places of the proofs, which use some steps of \cite{G2,R1}. A solution has its initial value along almost every free path, and it is unique up to a set of measure zero.

\subsection{Rarefaction waves in the mass coordinate}\label{e:sec:wave}
In the coordinates $(t,y)$, where $y$ is the mass coordinate, the equations of Euler for the specific volume $\tau$, the velocity $u$, the temperature $\theta$, the pressure $p=\theta/\tau$ and the entropy $s=\log\tau+\frac32\log\theta$ are $\partial_t\tau=\partial_yu$, $\partial_tu+\partial_yp=0$ and $\partial_ts=0$, and
\begin{equation}\label{e:eq:pts}
p=p(\tau,s)=\tau^{-5/3}e^{2s/3},\qquad p_\tau=-\frac53\,\frac p\tau,\qquad p_s=\frac23\,p .
\end{equation}
(The exponent $p$ of the norm occurs only in $\norm\cdot_p$ and in conditions like $p>6$.) In a rarefaction wave the entropy is a constant $\bar s$. Let $c(\tau)=(-p_\tau(\tau,\bar s))^{1/2}$, let $w(t,y)$ be a smooth solution of $\partial_tw+w\,\partial_yw=0$ with negative values, define $\bar\tau$ by $-c(\bar\tau)=w$, and let $\bar u$ be a function of $\bar\tau$ with the derivative $c(\bar\tau)$. Then $(\bar\tau,\bar u,\bar s)$ is a wave of the first family. For positive values of $w$ one takes $c(\bar\tau)=w$ and the derivative $-c(\bar\tau)$ and gets the third family. In both cases $\partial_y\bar u$ is a positive multiple of $\partial_yw$. We always take $w$ with $\partial_yw\ge0$, so that the wave expands. (This $c$ is the speed of sound in the mass coordinate, that is, $\rho$ times the usual one.)

Let the states $(\tau_\pm,u_\pm,\theta_\pm)$ at $\pm\infty$ be connected by a wave of the first family, a constant state $(\tau_m,u_m,\theta_m)$ and a wave of the third family, all with the entropy $\bar s$. Let $(\tau_1,u_1)$ and $(\tau_3,u_3)$ be two smooth waves of this kind, of the first and of the third family, which connect the first state with the middle one and the middle one with the last one, and let
\begin{equation}\label{e:eq:twowaves}
\bar\tau=\tau_1+\tau_3-\tau_m,\qquad\bar u=u_1+u_3-u_m,\qquad\bar\theta=\bar\tau^{-2/3}e^{2\bar s/3},\qquad\bar p=p(\bar\tau,\bar s),\qquad\bar\rho=1/\bar\tau .
\end{equation}
If there is only one wave, the other one is constant. \emph{Here and in the following we suppose that $\bar\tau$ stays between two positive constants.} (For two strong waves that are close to each other this may be false. Section~\ref{e:sec:Awave} separates them from the beginning.) Then
\begin{equation}\label{e:eq:Euler}
\partial_t\bar\tau=\partial_y\bar u,\qquad\partial_t\bar u+\partial_y\bar p=\mathsf r_0,\qquad\partial_t\bar\theta=-\tfrac23\,\bar p\,\partial_y\bar u ,
\end{equation}
with $\mathsf r_0=\partial_y(p(\bar\tau,\bar s)-p(\tau_1,\bar s)-p(\tau_3,\bar s))$, and this is zero for one wave. The \emph{slope} of the wave is $\mathsf a=\partial_y\bar u\ge0$.

\emph{Expanding flows.} Let $(\rho^{\mathrm E},u^{\mathrm E},\theta^{\mathrm E})(t,x)$ be an expanding flow as in Section~\ref{sec:flows}. Its mass coordinate is the function $y^{\mathrm E}(t,x)$ with $\partial_xy^{\mathrm E}=\rho^{\mathrm E}$, $\partial_ty^{\mathrm E}=-\rho^{\mathrm E}u^{\mathrm E}$ and $y^{\mathrm E}(0,0)=0$. In this coordinate the flow satisfies \eqref{e:eq:Euler} with $\mathsf r_0=0$, and the Riemann invariants $r_\pm=u\pm3c$, where $c$ is the speed of sound, are transported and do not decrease in $y$.
\begin{lemma}[{Lemma~\ref{lem:Xflow}}]\label{e:lem:Xflow}
An expanding flow has a smooth solution for all $t\ge0$, with states in a compact set of positive densities and temperatures. Let $(\bar\tau,\bar u,\bar\theta)(t,y)$ be this solution in the mass coordinate. For every integer $k\ge2$ there is $C$ such that for all $t\ge0$ the following holds.
\begin{itemize}
\item[(i)] The derivatives of $\bar\tau$, $\bar u$ and $\bar\theta$ are zero for $|y|\ge C(1+t)$, $|\partial_y\bar\tau|+|\partial_y\bar\theta|\le C\,\partial_y\bar u$, and $0\le\partial_y\bar u\le C(1+t)^{-1}$.
\item[(ii)] Let $\mathsf d(t,y)$ be the sum of $(\partial_y\bar u)^2$ and of the absolute values of all second derivatives of $\bar\tau$, $\bar u$ and $\bar\theta$ in $(t,y)$. Then $\sup_y\mathsf d\le C(1+t)^{-1/2}$ and $\int\mathsf d\dd y\le C(1+t)^{-1+1/k}$.
\item[(iii)] Let $M^{\mathrm R}$ belong to the rarefaction waves that connect the two states at the ends. For $t\ge1$ the distance between the parameters of $M^{\mathrm E}(t,x,\cdot)$ and of $M^{\mathrm R}(x/t,\cdot)$ is at most $C/t$, and it is zero for $|x|\ge Ct$.
\end{itemize}
\end{lemma}
After a finite time $T_3$ the parts of the flow in which $r_+$ and $r_-$ are not constant are separated from each other, and then $r_+$ and $r_-$ are smooth functions of solutions of $\partial_tw+w\,\partial_yw=0$ (see the proof of Lemma~\ref{lem:Xflow}).

\subsection{The entropy relative to the wave}\label{e:sec:identity}
For a solution $f$ of \eqref{eq:Bz} let $\rho=\int f\dd v$ and $\rho u=\int v_1f\dd v$. The reference is taken in the mass coordinate of the \emph{gas}. Let $y(t,x)$ be the Lipschitz continuous function with
\begin{equation}\label{e:eq:ycoord}
\partial_xy=\rho,\qquad\partial_ty=-\rho u,\qquad y(t_0,x_0)=0 ,
\end{equation}
where $x_0=t_0u^{\mathrm R}(0)$, and $u^{\mathrm R}(0)$ is the velocity of the centered wave at the point $y=0$ of the mass coordinate. Let
\begin{equation}\label{e:eq:Mbar}
\bar M(t,x,v)=\bar\rho\,(2\pi\bar\theta)^{-3/2}\exp\Bigl(-\frac{|v-\bar ue_1|^2}{2\bar\theta}\Bigr),
\end{equation}
where $\bar\rho$, $\bar u$ and $\bar\theta$ are taken at the point $(t,y(t,x))$. For a function $k(t,y,v)$ we write $k$ also for $k(t,y(t,x),v)$. Then
\begin{equation}\label{e:eq:transport}
(\partial_t+v_1\partial_x)\bigl[k(t,y(t,x),v)\bigr]=\partial_tk+\rho\,(v_1-u)\,\partial_yk .
\end{equation}
For $a\ge0$ and $b>0$ let $\mathsf h[a|b]=a\log\frac ab-a+b\ge0$, and (with the value zero where both products are zero, and infinity where only one of them is)
\[
\mathfrak D(f)=\frac14\int|v-w|\,(f'f'_*-ff_*)\log\frac{f'f'_*}{ff_*}\dd\sigma\dd w\dd v\in[0,\infty],\qquad\mathcal E(t)=\iint\bar\theta\,\mathsf h[f|\bar M]\dd v\dd x .
\]
Where $\rho>0$ let $M_f$ be the Maxwellian with the density $\rho$, the mean velocity $U=(u,U_2,U_3)$ and the temperature $\theta$ of $f$, $\tau=1/\rho$, $p=\rho\theta$, $s=\log\tau+\frac32\log\theta$, $P=\int(v_1-u)^2f\dd v$ and $\sigma=P-p$. The entropy per mass $s_f$ of the gas is given by
\begin{equation}\label{e:eq:sf}
\int f\log f\dd v=-\rho\,(s_f+c_0),\qquad c_0=\tfrac32\log(2\pi)+\tfrac32,\qquad\text{so that}\quad\rho\,(s-s_f)=\int\mathsf h[f|M_f]\dd v\ge0 .
\end{equation}
With $p(\tau,s|\bar\tau,\bar s)=p(\tau,s)-\bar p-p_\tau(\bar\tau,\bar s)(\tau-\bar\tau)-p_s(\bar\tau,\bar s)(s-\bar s)$, which is not negative because $p(\tau,s)$ is convex, let
\begin{equation}\label{e:eq:Ppos}
\mathsf P=\rho\,\Bigl(p(\tau,s|\bar\tau,\bar s)+\tfrac23\,\bar p\,(s-s_f)\Bigr)\ge0,\qquad\text{and}\quad\mathsf P=\tfrac53\,\bar p\,\bar\rho\quad\text{where }\rho=0 .
\end{equation}
\begin{lemma}[{Lemma~\ref{lem:identity}}]\label{e:lem:identity}
Let $f$ be a solution on $[t_0,T]$ that is bounded in $\norm\cdot_p$, $p>6$, and let
\begin{equation}\label{e:eq:identity}
\mathsf I=-\bar\theta\,\mathfrak D-\mathsf a\,\mathsf P-\rho\,\mathsf a\,\sigma+\rho\,\partial_y\bar\theta\int(v_1-u)f\log f\dd v-\rho\,(u-\bar u)\,\mathsf r_0 .
\end{equation}
Let $\chi_L(x)\in[0,1]$, $L\ge1$, be smooth functions with $\chi_L=1$ for $|x|\le L$, $\chi_L=0$ for $|x|\ge2L$ and $|\chi_L'|\le CL^{-1}$. Then for $t_0\le t'\le t\le T$
\begin{equation}\label{e:eq:cutoff}
\Bigl[\int\!\!\int\chi_L\,\bar\theta\,\mathsf h[f|\bar M]\dd v\dd x\Bigr]_{t'}^t\le\int_{t'}^t\!\int\chi_L\,\mathsf I\dd x\dd s+\int_{t'}^t\!\int\!\!\int v_1\chi_L'\,\bar\theta\,\mathsf h[f|\bar M]\dd v\dd x\dd s .
\end{equation}
\end{lemma}
The proof of Lemma~\ref{lem:identity} uses only \eqref{e:eq:Euler}, that the entropy $\bar s$ of the reference is constant, that $\bar\tau$ and $\bar\theta$ lie between two positive constants, and that the derivatives of the reference are bounded. So the lemma holds for all references with a constant entropy below, also for $t_0\ge0$. The reference with a contact discontinuity is treated in Section~\ref{e:sec:Kontact}.

\emph{The term $-\mathsf a\mathsf P$ has a sign for all states of the gas.}

\subsection{The first correction}\label{e:sec:corr}
Let $Q(g,k)=\frac12\int|v-w|\,(g'k'_*+k'g'_*-gk_*-kg_*)\dd\sigma\dd w$ be the symmetric bilinear form that belongs to $Q$. For $\Delta k=k(v')+k(w')-k(v)-k(w)$ and a Maxwellian $M'$ with $2Q(M',M'k)=-M'\mathcal L_{M'}k$ we have
\begin{equation}\label{e:eq:weak}
\int Q(f,f)\,k\dd v=-\frac14\int|v-w|\,(f'f'_*-ff_*)\,\Delta k,\qquad\int M'k\,\mathcal L_{M'}k\dd v=\frac14\int|v-w|\,M'M'_*\,(\Delta k)^2 ,
\end{equation}
where integrals without a measure are over $v$, $w$ and $\sigma$. Let $M$ be the Maxwellian with density one, mean velocity zero and temperature one, $\nu(v)=\int|v-w|M(w)\dd w$, and let $\mathbf\Pi$ be the projection onto the span of $1$, $v$ and $|v|^2$ that is orthogonal with the weight $M$.
\begin{lemma}[{Lemma~\ref{lem:Linv}}]\label{e:lem:Linv}
If $\int\nu^{-1}M\psi^2\dd v<\infty$ and $\mathbf\Pi\psi=0$, then there is exactly one $\varphi$ with $\int\nu M\varphi^2\dd v<\infty$, $\mathcal L_M\varphi=\psi$ and $\mathbf\Pi\varphi=0$, and $\int\nu M\varphi^2\dd v\le C\int\nu^{-1}M\psi^2\dd v$. Let $m>2$. If in addition $|\psi|\le\ang v^{m+1}$, then $|\varphi|\le C_m\ang v^m$. If $\psi$ is smooth and if all its derivatives and $v\cdot\nabla\psi$ are at most $C\ang v^{m+1}$, then all derivatives of $\varphi$ and $v\cdot\nabla\varphi$ are at most $C\ang v^m$, where $C$ depends on the order of the derivative.
\end{lemma}
Let $\chi_1$ and $\chi_4$ be the solutions of
\begin{equation}\label{e:eq:chi}
\mathcal L_M\chi_1=v_1^2-\tfrac13|v|^2,\qquad\mathcal L_M\chi_4=\tfrac12v_1(|v|^2-5)
\end{equation}
with $\mathbf\Pi\chi_i=0$. For $\tilde c=\bar\theta^{-1/2}(v-\bar ue_1)$ and
\begin{equation}\label{e:eq:phi}
\varphi=-\bar\theta^{1/2}\,\mathsf a\,\chi_1(\tilde c)-\partial_y\bar\theta\,\chi_4(\tilde c)
\end{equation}
the function $\bar M(1+\varphi/\bar\theta)$ is the first approximation of Chapman and Enskog. In the balance of the entropy we subtract the integral of $f\varphi$. Two facts make this useful (Lemma~\ref{lem:square} and its proof). Let $\Lambda=(f'f'_*-ff_*)/\log\frac{f'f'_*}{ff_*}$ be the logarithmic mean of $f'f'_*$ and $ff_*$. For every function $\varphi(v)$ the square can be completed,
\begin{equation}\label{e:eq:squareex}
\begin{gathered}
-\bar\theta\,\mathfrak D-2\int Q(f,f)\,\varphi\dd v=-\bar\theta\,\mathfrak D_\varphi+\frac1{4\bar\theta}\int|v-w|\,\Lambda\,(\Delta\varphi)^2,\\
\mathfrak D_\varphi=\frac14\int|v-w|\,\frac{\bigl(f'f'_*-ff_*-\bar\theta^{-1}\Lambda\,\Delta\varphi\bigr)^2}\Lambda\ge0 ,
\end{gathered}
\end{equation}
if $\mathfrak D$ is finite and the integrals with $\varphi$ converge. (If the two products are equal and positive, $\Lambda$ is this number. Where both are zero, the integrand of $\mathfrak D_\varphi$ is zero, and where only one of them is, it is infinite, as for $\mathfrak D$.) And for $f=\bar M$ the last term is cancelled by the change of $\varphi$ along the wave: for \eqref{e:eq:phi}
\begin{equation}\label{e:eq:cancel}
\int\bar M\bigl(\partial_t\varphi+\bar\rho\,(v_1-\bar u)\,\partial_y\varphi\bigr)\dd v=\frac1{4\bar\theta}\int|v-w|\,\bar M\bar M_*\,(\Delta\varphi)^2 .
\end{equation}
\emph{A cut-off for large velocities.} In the proofs $\chi_i(v)$ is replaced by $\vartheta_0(|v|/R)\,\chi_i(v)$, where $\vartheta_0:[0,\infty)\to[0,1]$ is smooth, one on $[0,1]$ and zero on $[2,\infty)$, and where $R=R(t)$ is large and $|R'|\le R$. Then the two sides of \eqref{e:eq:cancel} differ at most by $C(\mathsf a+\mathsf r)e^{-cR^2}$, where $\mathsf r$ is the sum of $\mathsf a^2$ and of the absolute values of the second derivatives of $\bar\tau$, $\bar u$ and $\bar\theta$. With $\bar c=v-\bar ue_1$ we have in addition (see \eqref{eq:Lphi})
\begin{equation}\label{e:eq:Lphi}
\begin{gathered}
\mathcal L_{\bar M}\varphi=-\mathsf b+\mathsf z,\qquad\mathsf b=\bar\rho\,\mathsf a\,\bigl(\bar c_1^2-\tfrac13|\bar c|^2\bigr)+\bar\rho\,\frac{\partial_y\bar\theta}{\bar\theta}\,\bar c_1\bigl(\tfrac12|\bar c|^2-\tfrac52\bar\theta\bigr),\\
|\mathsf z|\le C\,\mathsf a\ang v^4\bigl(\mathbf 1_{\{|v|\ge cR\}}+e^{-cR^2}\bigr).
\end{gathered}
\end{equation}

\subsection{Three results on solutions}\label{e:sec:Lthree}
\emph{Change of the reference.} Let $M_1$ and $M_2$ be Maxwellians with parameters in a compact set $\mathsf K$ of states with positive densities and temperatures, let $\varsigma$ be the distance between the parameters, and let $0\le s(v)\le c\ang v^2$ with a small constant $c$. Then for all $f(v)\ge0$ (see \eqref{eq:Cyoung} and \eqref{eq:Cthree})
\begin{gather}
\int s\,|f-M_1|\dd v\le\int\mathsf h[f|M_1]\dd v+\int M_1(e^s-1-s)\dd v,\label{e:eq:Cyoung}\\
\int\mathsf h[f|M_2]\dd v\le C\int\mathsf h[f|M_1]\dd v+C\varsigma^2 .\label{e:eq:Cthree}
\end{gather}

\emph{The norm.} Let $T\in(t_0,\infty]$, and let $f$ be a solution on $[t_0,T)$ that is bounded in $\norm\cdot_p$ on compact subintervals. Let $\bar M(t,x,\cdot)$ be Maxwellians with parameters in $\mathsf K$ that depend measurably on $(t,x)$, and for a time interval $I$ let $\mathsf D(I)=\int_I\int\mathfrak D\dd x\dd t$. For numbers $H_1\ge1$ and $\kappa_1\in(0,1)$ we suppose that
\begin{equation}\label{e:eq:Chyp}
\iint\mathsf h[f|\bar M](t)\dd v\dd x\le H_1\ \ (t_0\le t<T),\qquad\mathsf D(I)\le H_1+\kappa_1|I|\ \text{ for all intervals }I\subset[t_0,T).
\end{equation}
\begin{proposition}[{Proposition~\ref{prop:Cbound}}]\label{e:prop:Cbound}
There are $\kappa_1,\delta\in(0,1)$, $T_1\ge1$ and $\Gamma\ge1$, depending only on $p$, $\mathsf K$ and $H_1$, such that \eqref{e:eq:Chyp} implies the following. If $\mathsf D([t_0+kT_1,t_0+(k+2)T_1]\cap[t_0,T))>\delta$ for at most $n$ integers $k\ge0$, then
\[
\sup_{t_0\le t<T}\norm{f(t)}_p\le\Gamma^{\,n+2}\,(\norm{f_0}_p+1).
\]
\end{proposition}

\emph{Old waves.} The following theorem is the end of our proof. We use it from a late time on.
\begin{theorem}[{Theorem~\ref{thm:main}}]\label{e:thm:main}
Let $p>6$. For all $P,h>0$ there is $t_*\ge1$, depending only on $p$, $P$, $h$, $M_-$ and $M_+$, such that for $t_0\ge t_*$ and for all $f_0\ge0$ with $\norm{f_0}_p\le P$ and $H(f_0|M^{\mathrm R}(\cdot/t_0,\cdot))\le h$ there is exactly one solution $f$ of \eqref{eq:Bz} for $t\ge t_0$ with $f(t_0)=f_0$. It is bounded in $\norm\cdot_p$, and $f(t,x,\cdot)-M^{\mathrm R}(x/t,\cdot)$ tends to zero in $\norm\cdot_p$ for $t\to\infty$, uniformly in $x$. The number $t_*$ can be chosen uniformly for all $M_-$ and $M_+$ for which the states in the wave lie in a fixed compact set.
\end{theorem}

\section{Entropy production without a bound for the norm}\label{e:sec:Aprod}
In the inequalities for the entropy production in Section~\ref{sec:production} the constants depend on a bound for $\norm f_p$. Now we look for inequalities that hold for all functions $f(v)\ge0$, however dense, thin, hot or cold the gas is. We suppose only that $\norm f_p=\sup\ang v^p|f|$ is finite for some $p>6$, so that $f$ is bounded and all moments that occur converge, and \emph{no constant depends on this number}. (If $\mathfrak D(f)=\infty$, there is nothing to prove.) In this section $C$ and $c>0$ are absolute constants, unless a dependence is shown.

\subsection{The scale of the bulk}\label{e:sec:Abulk}
A few very fast particles can carry almost all the energy of the gas. So the temperature is not a good scale. Let $\rho=\int f\dd v>0$. We say that a closed ball in $\R^3$ is \emph{full} if it contains at least $\frac34$ of the mass $\rho$. Let $r_b>0$ be the smallest radius of a full ball, and let $U_b$ be the center of a full ball with this radius. (The smallest radius is attained, because the centers of full balls with bounded radii are bounded, and the limit of full balls is full. If $f$ depends on $(t,x)$, then the mass in a ball is a measurable function of $(t,x)$ that is continuous in the center and in the radius. So $r_b$ is measurable. For each $(t,x)$ the possible centers form a compact set, and if we take the first one of them in the lexicographic order, $U_b$ is measurable too.) We call $\theta_b=r_b^2$ the temperature of the bulk. Let
\[
g(w)=\rho^{-1}r_b^3\,f(U_b+r_bw),\qquad\text{so that}\quad\mathfrak D(f)=\rho^2\theta_b^{1/2}\,\mathfrak D(g).
\]
Then $g$ is \emph{normal}: its mass is one, the closed unit ball $B$ is full, and no ball with a radius less than one is full. For normal functions let $m_1=\int|v|g\dd v$ and $\nu_g(v)=\int|v-w|\,g(w)\dd w$. The ball with the radius $\frac12$ around $v$ does not contain more than $\frac34$ of the mass, and so
\begin{equation}\label{e:eq:Anu}
\nu_g(v)\ge\tfrac18,\qquad\tfrac34(|v|-1)\le\nu_g(v)\le|v|+m_1 .
\end{equation}
For $a,b\ge0$ let $\mathsf h[a|b]=a\log\frac ab-a+b\in[0,\infty]$, with $\mathsf h[0|b]=b$ and $\mathsf h[a|0]=\infty$ for $a>0$. By the symmetry of the collisions
\begin{equation}\label{e:eq:Ahalf}
\mathfrak D(g)=\frac12\int|v-w|\,\mathsf h[gg_*|g'g'_*]\dd\sigma\dd w\dd v .
\end{equation}

\subsection{Fast particles}
\begin{lemma}\label{e:lem:Atail}
There is $K_0\ge2$, and for every $N\ge1$ there is $C_N$, such that for all normal $g$ and all $K\ge K_0$
\[
\int_{\{|v|\ge K\}}|v|\log|v|\,g\dd v\le C\,\mathfrak D(g)+C_N\,K^{-N}.
\]
In particular $m_1\le C(1+\mathfrak D(g))$.
\end{lemma}
\begin{proof}
For $j\ge0$ let $\omega_j$ be the integral of $|w|g$ over the shell $2^j\le|w|<2^{j+1}$, and for $j\ge1$ let $\bar\omega_j=\omega_{j-1}+\omega_j+\omega_{j+1}$. Let $\mathcal S_j$ be the set of all $(v,w,\sigma)$ with $|v|\le1$ and $2^j\le|w|<2^{j+1}$. These sets are disjoint. Let $A_j$ and $B_j$ be the integrals of $|v-w|gg_*$ and of $|v-w|g'g'_*$ over $\mathcal S_j$. By Jensen's inequality
\begin{equation}\label{e:eq:Alogsum}
\int_{\mathcal S_j}|v-w|\,\mathsf h[gg_*|g'g'_*]\dd\sigma\dd w\dd v\ge\mathsf h[A_j|B_j].
\end{equation}
Since the unit ball is full, $A_j\ge\frac34(1-2^{-j})\,\omega_j\ge\frac38\omega_j$ for $j\ge1$.

\emph{Upper bound for $B_j$.} We exchange the velocities before and after the collision. So $B_j$ is the integral of $|v-w|gg_*$ over all $(v,w,\sigma)$ with $|v'|\le1$ and $2^j\le|w'|<2^{j+1}$. For these we have $|v-w|=|v'-w'|\ge2^{j-1}$, and since $|v|^2+|w|^2=|v'|^2+|w'|^2$ the larger one of $|v|$ and $|w|$ is between $2^{j-1}$ and $2^{j+2}$. The velocity $v'$ is uniformly distributed on a sphere with the radius $\frac12|v-w|$. If this radius is larger than one, the part of the sphere in the unit ball is a cap that is smaller than a half sphere, and its area is at most $2\pi$. So for fixed $v$ and $w$ the probability of $|v'|\le1$ is at most $2|v-w|^{-2}$. Hence for $j\ge3$
\begin{align*}
B_j&\le\iint\frac{2\,gg_*}{|v-w|}\,\mathbf 1_{\{|v-w|\ge2^{j-1},\ 2^{j-1}\le\max\{|v|,|w|\}<2^{j+2}\}}\dd w\dd v\\
&\le2^{3-j}\int_{\{2^{j-1}\le|w|<2^{j+2}\}}g\dd w\le C_1\,4^{-j}\,\bar\omega_j .
\end{align*}

\emph{Conclusion.} Either $\omega_j\le2^{-j}\bar\omega_j$, or $B_j\le C_12^{-j}\omega_j\le CA_j2^{-j}$, and then the right side of \eqref{e:eq:Alogsum} is at least $A_j(j\log2-C)\ge c\,j\,\omega_j$ for $j\ge J_0$ with a constant $J_0$. We add these inequalities. With \eqref{e:eq:Ahalf} we get for $X_J=\sum_{j\ge J}j\,\omega_j$ and $J\ge J_0$
\[
X_J\le C\,\mathfrak D(g)+\sum_{j\ge J}j\,2^{-j}\,\bar\omega_j\le C\,\mathfrak D(g)+J\,2^{-J}\,\omega_{J-1}+\tfrac12X_J ,
\]
if $J_0$ is large. The sum $X_J$ is finite, because $\norm g_p<\infty$. So $X_J\le C\mathfrak D(g)+2J2^{-J}\omega_{J-1}$. For $J=J_0$ we use $\omega_{J_0-1}\le2^{J_0}$ and get $X_{J_0}\le C(1+\mathfrak D(g))$. For $J>J_0$ we use $\omega_{J-1}\le X_{J-1}$, and by induction $X_J\le C\mathfrak D(g)+C\prod_{i=J_0+1}^J(2i\,2^{-i})$. The product is smaller than every power of $2^{-J}$.
\end{proof}
\emph{No bound for the density at a point, for the energy or for the regularity of $g$ enters here,} only that most of the particles are in the unit ball. The reason is that a collision of two fast particles rarely gives a slow one.

\subsection{Dense beams}
\begin{lemma}\label{e:lem:Aspike}
For all normal $g$
\[
\int\nu_g\,g\,|\log g|\dd v\le C\,(1+\mathfrak D(g)).
\]
\end{lemma}
\begin{proof}
\emph{Step 1: small values.} Let $g<1$. For $|v|\le K_0$ we use $g|\log g|\le1$ and $\nu_g\le K_0+m_1$. Let $|v|>K_0$. Where $g\ge|v|^{-6}$, we have $|\log g|\le6\log|v|$. Where $g<|v|^{-6}$, we have $g|\log g|\le6|v|^{-6}\log|v|$. So
\begin{equation}\label{e:eq:Asmall}
\int_{\{g<1\}}\nu_g\,g\,|\log g|\dd v\le C(1+m_1)+6\int_{\{|v|>K_0\}}(|v|+m_1)\log|v|\,g\dd v\le C(1+\mathfrak D(g)).
\end{equation}
For the last step we use Lemma~\ref{e:lem:Atail} and $m_1\int g\log^+|v|\dd v\le\int|v|\log^+|v|\,g\dd v$. This is Chebyshev's inequality for two increasing functions of $|v|$, because the mass is one.

\emph{Step 2: a lower bound for the entropy production.} Let $G=\max\{g,e^{-|v|^2}\}$ and $\lambda=\log(GG_*)-\log(G'G'_*)$. For all $a,b\ge0$ and $\lambda\in\R$ we have $\mathsf h[a|b]\ge\lambda a-(e^\lambda-1)b$. With $a=gg_*$ and $b=g'g'_*\le G'G'_*$ we get $\mathsf h[a|b]\ge\lambda a-GG_*+b$. We insert this in \eqref{e:eq:Ahalf}. The integrals of $|v-w|g'g'_*$ and of $|v-w|gg_*$ are equal, and $0\le G-g\le e^{-|v|^2}$. So
\begin{equation}\label{e:eq:Alower}
\mathfrak D(g)\ge\int\nu_g\,g\log G\dd v-\int Q^+(g,g)\log G\dd v-C(1+m_1).
\end{equation}
All integrals converge absolutely, since $|\log G|\le|v|^2+\log^+\sup g$ and since the third moment of $g$ is finite. By \eqref{e:eq:Asmall} the first one is at least $\int\nu_gg\log^+g\dd v-C(1+\mathfrak D(g))$, because $|\log G|\le|\log g|$ for $g<1$. Let $\mathsf q=Q^+(g,g)$. Its integral is the one of $\nu_gg$, and by \eqref{e:eq:Anu} it is at least $\frac18$ and at most $2m_1$. So Jensen's inequality gives
\[
\int\mathsf q\log\frac G{\mathsf q}\dd v\le\Bigl(\int\mathsf q\dd v\Bigr)\log\Bigl(8\int G\dd v\Bigr)\le C(1+m_1).
\]
Altogether
\begin{equation}\label{e:eq:AG}
\int\nu_g\,g\log^+g\dd v\le\int\mathsf q\log^+\mathsf q\dd v+C(1+\mathfrak D(g)).
\end{equation}

\emph{Step 3: the gain term is less singular than $g$.} For $w\in\R^3$ let $\mathsf T_wk(z)$ be the function with $\int\zeta\,\mathsf T_wk\dd z=\iint|v-w|\,\zeta(v')\,k(v)\dd\sigma\dd v$ for all test functions $\zeta$. So $\mathsf q=\int g(w)\,\mathsf T_wg\dd w$. The point $z=v'$ lies on the sphere with the diameter $[w,v]$ if and only if $v-z$ is orthogonal to $z-w$, and
\[
\mathsf T_wk(z)=\frac1{\pi|z-w|}\int_{(z-w)^\perp}k(z+y)\dd y .
\]
(For $w=0$ and $z=se$ with $|e|=1$ the integral of $\zeta(z)\,\mathsf T_0k(z)$ over $z$ is $\frac1\pi\iint\mathbf 1_{\{v\cdot e>0\}}(v\cdot e)\,\zeta((v\cdot e)e)\,k(v)\dd v\dd e$. The point $(v\cdot e)e$ is on the sphere with the diameter $[0,v]$, and if $\alpha$ is the angle between $e$ and $v$, the density $\frac1\pi|v|\cos\alpha\cdot2\pi\sin\alpha\dd\alpha=|v|\,\frac12\sin(2\alpha)\dd(2\alpha)$ is $|v|$ times the uniform one.) \emph{The norm of $\mathsf T_wk$ in $L^2$ does not depend on $w$:}
\begin{equation}\label{e:eq:ACoulomb}
\int|\mathsf T_wk|^2\dd z=\frac1\pi\iint\frac{k(v)\,k(\tilde v)}{|v-\tilde v|}\dd v\dd\tilde v .
\end{equation}
For, let $w=0$, $z=se$ and $\dd z=s^2\dd s\dd e$. The factor $s^2$ cancels, and the left side is
\[
\frac1{\pi^2}\int_{\Sph}\int_0^\infty\Bigl(\int_{e^\perp}k(se+y)\dd y\Bigr)^2\dd s\dd e=\frac1{2\pi^2}\int_{\Sph}\iint k(v)\,k(\tilde v)\,\delta\bigl((v-\tilde v)\cdot e\bigr)\dd v\dd\tilde v\dd e ,
\]
where $\dd e$ is the area on $\Sph$, and the integral of $\delta((v-\tilde v)\cdot e)$ over $e\in\Sph$ is $2\pi/|v-\tilde v|$.

\emph{Step 4: levels.} Let $g_0=g\,\mathbf 1_{\{g<2\}}$, $g_k=g\,\mathbf 1_{\{2^k\le g<2^{k+1}\}}$ for $k\ge1$, and for fixed $w$ let $\phi_k=\mathsf T_wg_k$ and $\mathsf M_k(w)=\int\phi_k\dd z=\int|v-w|\,g_k\dd v$. The potential $\int g_k(\tilde v)|v-\tilde v|^{-1}\dd\tilde v$ is at most $C2^{k/3}$, because the mass of $g_k$ is at most one. So $\norm{\phi_k}_{L^2}^2\le C2^{k/3}$ by \eqref{e:eq:ACoulomb}. Let $k\ge1$, and let $x$ be the integral of $\phi_k$ over $\{\phi_k>1\}$. By Jensen's inequality and since $x\log\frac Cx\le\eta kx+Ce^{-\eta k}$ for all $x>0$ and $\eta>0$,
\[
\int\phi_k\log^+\phi_k\dd z\le x\log\frac{\norm{\phi_k}_{L^2}^2}x\le\Bigl(\frac{\log2}3+\eta\Bigr)k\,\mathsf M_k(w)+Ce^{-\eta k}.
\]
For $k=0$ the left side is at most $\norm{\phi_0}_{L^2}^2\le C$. The function $\Phi(x)=x\log^+x$ is convex and does not decrease. Let $p_k=c_*(1+k)^{-2}$ with $\sum_{k\ge0}p_k=1$. Then
\[
\Phi\Bigl(\sum_k\phi_k\Bigr)\le\sum_kp_k\,\Phi\Bigl(\frac{\phi_k}{p_k}\Bigr)\le\sum_k\phi_k\Bigl(\log^+\phi_k+\log\frac1{p_k}\Bigr).
\]
We take a small constant $\eta$ and use $\log\frac1{p_k}\le\eta k+C$. So
\[
\int\Phi(\mathsf T_wg)\dd z\le\tfrac12\log2\sum_{k\ge1}k\,\mathsf M_k(w)+C\int|v-w|\,g(v)\dd v+C .
\]
Since $\int g\dd w=1$, Jensen's inequality gives $\int\Phi(\mathsf q)\dd z\le\int g(w)\int\Phi(\mathsf T_wg)\dd z\dd w$. For $k\ge1$ we have $k\log2\le\log g$ where $g_k\ne0$, and so
\[
\int\mathsf q\log^+\mathsf q\dd z\le\frac12\int\nu_g\,g\log^+g\dd v+C(1+m_1).
\]
We insert this in \eqref{e:eq:AG}. The integral of $\nu_gg\log^+g$ is finite, because $g$ is bounded and $m_1<\infty$. So it is at most $C(1+\mathfrak D(g))$. With \eqref{e:eq:Asmall} the lemma is proved.
\end{proof}
\begin{corollary}\label{e:cor:Aflux}
Let $u$ be the first component of the mean velocity of $f$. Then
\[
\rho\,\Bigl|\int(v_1-u)f\log f\dd v\Bigr|\le C\bigl(\mathfrak D(f)+\rho^2\theta_b^{1/2}\bigr).
\]
\end{corollary}
\begin{proof}
Both sides are the ones for $g$, multiplied by $\rho^2\theta_b^{1/2}$. Indeed, the constant $\log(\rho\,r_b^{-3})$ in $\log f$ drops out, because the integral of $(v_1-u)f$ is zero. For $g$ with the mean velocity $U$ we have $|v-U|=|\int(v-w)g(w)\dd w|\le\nu_g(v)$, and we use Lemma~\ref{e:lem:Aspike}.
\end{proof}
\emph{The factor $\rho$ on the left side comes from the mass coordinate, and it is just what we need:} $\rho|v-U|$ is at most the frequency of the collisions.

\subsection{Little entropy production}
Let $M^\natural$ be the Maxwellian with the density one and the mean velocity zero for which the unit ball contains exactly $\frac34$ of the mass.
\begin{lemma}\label{e:lem:Aclose}
For every $\kappa>0$ there is $\delta>0$ such that $\int\ang v|g-M^\natural|\dd v\le\kappa$ for all normal $g$ with $\mathfrak D(g)\le\delta$.
\end{lemma}
\begin{proof}
Let $g_n$ be normal functions with $\mathfrak D(g_n)\to0$. By Lemma~\ref{e:lem:Atail} the integrals of $|v|g_n$ over $\{|v|\ge K\}$ are at most $o(1)+C_NK^{-N}$, and by Lemma~\ref{e:lem:Aspike} and \eqref{e:eq:Anu} the integrals of $g_n\log^+g_n$ are bounded. So the functions $\ang vg_n$ are uniformly integrable, and a subsequence of $g_n$ converges weakly in $L^1$ to a function $g$, also against continuous functions that grow at most like $\ang v$. As in the proof of Lemma~\ref{lem:Eclose} $Q(g_n,g_n)\to0$ in $L^1$, because the integral of $|v-w|g_ng_{n*}$ is bounded. The functions $\nu_{g_n}\ge\frac18$ converge to $\nu_g$, uniformly on bounded sets. If we replace $g_n$ by $k_n=\min\{g_n,A\}\mathbf 1_{\{|v|\le A\}}$, then $Q^+(g_n,g_n)$ changes in $L^1$ by a number that is small for large $A$, uniformly in $n$. \emph{For fixed $A$ the gain terms of $k_n$ are compact.} A subsequence of $k_n$ converges weakly in $L^2$ to a function $k$. The function $|v-\tilde v|^{-1}$ is in $L^2$ on bounded subsets of $\R^3\times\R^3$, and so it is the kernel of a compact operator there. Hence the right side of \eqref{e:eq:ACoulomb}, which holds for functions with both signs too, tends to zero for $k_n-k$, and $\mathsf T_w(k_n-k)\to0$ in $L^2$, uniformly in $w$. Since $Q^+$ is symmetric,
\[
Q^+(k_n,k_n)-Q^+(k,k)=\int(k_n+k)(w)\,\mathsf T_w(k_n-k)\dd w\to0\quad\text{in }L^2 .
\]
So for a diagonal subsequence the gain terms converge in $L^1$ on bounded sets for every integer $A$. (The limits depend on $A$.) Hence the functions $Q^+(g_n,g_n)$ themselves form a Cauchy sequence there, and $g_n$ converges to $g$, first on bounded sets and then in the norm with the weight $\ang v$. By Fatou's lemma $\mathfrak D(g)=0$. The bounds of Lemma~\ref{e:lem:Atail} for $g_n$ hold for $g$ too, by Fatou's lemma, and so all moments of $g$ are finite. So $g$ is a Maxwellian with the density one. The unit ball is full for $g$, and a ball with a radius less than one contains at most $\frac34$ of its mass. For a Maxwellian the smallest full ball is unique, its center is the mean velocity, and it contains exactly $\frac34$ of the mass. If its radius were less than one, a slightly larger ball would contain more. So it is the unit ball, and $g=M^\natural$.
\end{proof}
\begin{lemma}\label{e:lem:Abig}
There are $\delta_0>0$ and $A_1\ge2$ such that for all normal $g$ with $\mathfrak D(g)\le\delta_0$ and for all $K\ge K_0$ and $N\ge1$
\[
\int_{\{g\ge A_1\}}\ang v\,g\log g\dd v\le C\,\mathfrak D(g),\qquad\int_{\{|v|\ge K\}}\ang v\,g\,\bigl(\log\ang v+|\log g|\bigr)\dd v\le C_N\bigl(\mathfrak D(g)+K^{-N}\bigr).
\]
\end{lemma}
\begin{proof}
Let $B'$ be the set of all $w\in B$ with $g(w)\ge\frac12M^\natural(w)$. By Lemma~\ref{e:lem:Aclose} $B\setminus B'$ has a small measure if $\delta_0$ is small. We fix $v$ with $g(v)\ge A_1$, and let $w$ and $\sigma$ be uniformly distributed in $B\times\Sph$. By the formula for $\mathsf T_v$, with $k=\mathbf 1_B$, and since $|w-v|\ge|z-v|$ in it, the density of $v'$ at the point $z$ is at most $C|z-v|^{-2}$. The set $\{g>s\}$ has at most the measure $1/s$. So the probability of $g(v')>s$ is at most the integral of $C|z-v|^{-2}$ over a set of the measure $1/s$, and this is at most $Cs^{-1/3}$. The same is true for $w'$. We choose a constant $s_0$ such that $g(v')\le s_0$ and $g(w')\le s_0$ hold with a probability of at least $\frac9{10}$. For these $\sigma$ and $w\in B'$ we have $gg_*\ge c\,g(v)$ and $g'g'_*\le s_0^2$, and hence $\mathsf h[gg_*|g'g'_*]\ge c\,g(v)\log g(v)$, if $A_1$ is large. Moreover $|v-w|\ge c\ang v$ with a probability of at least $\frac9{10}$. Now \eqref{e:eq:Ahalf} gives the first claim.

For the second one we use Lemma~\ref{e:lem:Atail} where $\ang v^{-N-5}\le g\le A_1$. There $|\log g|\le C_N\log\ang v$. Where $g<\ang v^{-N-5}$, the integrand is at most $C_N\ang v^{-N-4}\log\ang v$, and its integral over $\{|v|\ge K\}$ is at most $C_NK^{-N}$. For $g\ge A_1$ we use the first claim and, for the term with $\log\ang v$, Lemma~\ref{e:lem:Atail}.
\end{proof}

\subsection{Near equilibrium}
For $|v|\le R$ we now allow constants that are powers of $R$. In the proofs $R$ will be a small negative power of the size of the slope of the flow, and it does not depend on $x$.
\begin{lemma}\label{e:lem:Anear}
There are $R_0\ge2K_0$ and for every $N$ a number $C_N$ such that the following holds for $R\ge R_0$ and for all normal $g$ with $\mathfrak D=\mathfrak D(g)\le R^{-16}$. There is exactly one Maxwellian $M$ near $M^\natural$ with
\begin{equation}\label{e:eq:Aorth}
\int_{\{|v|\le R\}}(g-M)\,(1,\,v,\,|v|^2)\dd v=0 ,
\end{equation}
and
\begin{align}
\int_{\{|v|\le R\}}\ang v^4\,|g-M|\dd v&\le C\,R^3\,\mathfrak D^{1/2}+C_N\,R^{-N},\label{e:eq:Ai}\\
\int_{\{|v|\le R\}}\ang v\,\mathsf h[g|M]\dd v&\le C\,R^{12}\,\mathfrak D+C_N\,R^{-N}.\label{e:eq:Aii}
\end{align}
Let $U_M$ and $\theta_M$ be the mean velocity and the temperature of $M$, $\mathsf c=v-U_M$, and let $u$ be the first component of the mean velocity of $g$. Then
\begin{equation}\label{e:eq:Aiii}
\Bigl|\int(v_1-u)\,g\log g\dd v+\frac1{2\theta_M}\int_{\{|v|\le R\}}\mathsf c_1|\mathsf c|^2g\dd v\Bigr|\le C\,R^{12}\,\mathfrak D+C_N\,R^{-N}.
\end{equation}
The linear parts of the heat flux and of the stress have a bound \emph{without a power of $R$}:
\begin{equation}\label{e:eq:Aiv}
\Bigl|\int_{\{|v|\le R\}}\mathsf c_1|\mathsf c|^2g\dd v\Bigr|+\Bigl|\int_{\{|v|\le R\}}\bigl(\mathsf c_1^2-\tfrac13|\mathsf c|^2\bigr)g\dd v\Bigr|+\sum_{i=2,3}\Bigl|\int_{\{|v|\le R\}}\mathsf c_1\mathsf c_i\,g\dd v\Bigr|\le C\,\mathfrak D^{1/2}+C_N\,R^{-N}.
\end{equation}
\end{lemma}
\begin{proof}
We write $\mathsf N$ for numbers that are at most $C_NR^{-N}$ for every $N$, and $\mathsf t=\mathfrak D+\mathsf N$. By Lemma~\ref{e:lem:Atail} the integral of $\ang vg$ over $\{|v|\ge\frac R2\}$ is at most $C\mathsf t$ with an absolute constant $C$.

\emph{The Maxwellian.} For $1\le l\le4$ and $K_0\le L\le R$ we have by Lemma~\ref{e:lem:Atail}
\[
\int_{\{|v|\le R\}}\ang v^l|g-M^\natural|\dd v\le CL^{l-1}\int\ang v|g-M^\natural|\dd v+C\,R^{l-1}\,\mathfrak D+C_NL^{-N},
\]
where we have divided $\{L\le|v|\le R\}$ into shells. This is as small as we like, if first $L$ and then $R_0$ is large, by Lemma~\ref{e:lem:Aclose} and since $\mathfrak D\le R^{-16}$. The derivative of the moments of $M\,\mathbf 1_{\{|v|\le R\}}$ with respect to the parameters of $M$ is invertible near $M^\natural$, uniformly for large $R$. So $M$ exists by the implicit function theorem, and
\[
\kappa=\int\ang v|g-M|\dd v\qquad\text{and}\qquad\mathsf y=\int_{\{|v|\le R\}}\ang v^4|g-M|\dd v
\]
are as small as we need. Let $G=g-M$.

\emph{Duality.} Let $|\psi|\le\ang v^4$ and $\psi=0$ for $|v|>R$. Let $\mathcal L_M$ be the linear operator with $2Q(M,Mk)=-M\mathcal L_Mk$. It is symmetric in $L^2(M\dd v)$, and its null space is spanned by $1$, $v$ and $|v|^2$. Let $\mathbf\Pi$ be the orthogonal projection to the null space, and let $\varphi$ be the solution of $\mathcal L_M\varphi=(1-\mathbf\Pi)\psi$ that is orthogonal to it. Lemma~\ref{e:lem:Linv} with $m=3$ gives $|\varphi|\le C\ang v^3$, and since $\mathcal L_M$ is coercive,
\begin{equation}\label{e:eq:Aphi}
\int\nu_M\,M\varphi^2\dd v\le C\int\nu_M^{-1}M\psi^2\dd v .
\end{equation} Let $\varphi_R=\varphi\,\mathbf 1_{\{|v|\le R\}}$ and $\ang v_R=\min\{\ang v,\ang R\}$. By \eqref{e:eq:Aorth} the function $\mathbf\Pi\psi$ contributes nothing, and
\[
\int G\,\psi\dd v=\int_{\{|v|\le R\}}G\,\mathcal L_M\varphi\dd v=\int G\,\mathcal L_M\varphi_R\dd v+O(R^3\,\mathsf t).
\]
Indeed, for $|v|>R$ we have $|\mathcal L_M\varphi_R|\le C\ang vR^3$, and for $|v|\le R$ the function $\mathcal L_M(\varphi-\varphi_R)$ is at most $C\ang vR^3$ for $|v|\ge\frac R2$ and at most $\mathsf N$ for $|v|\le\frac R2$. Since $Q(M,M)=0$, the first integral on the right side is $-2\int Q(M,G)\varphi_R=-\int Q(g,g)\varphi_R+\int Q(G,G)\varphi_R$. Since $\ang{v'}_R\le\ang v_R+\ang w_R$, the sum of the four values of $|\varphi_R|$ in a collision is at most $C(\ang v_R^3+\ang w_R^3)$. Let $\Delta\varphi_R=\varphi_R(v')+\varphi_R(w')-\varphi_R(v)-\varphi_R(w)$ and $\mathsf X=g'g'_*-gg_*$. Then $-\int Q(g,g)\varphi_R\dd v=\frac14\int|v-w|\,\mathsf X\,\Delta\varphi_R$. We use the Cauchy--Schwarz inequality with the logarithmic mean $\Lambda\le\frac12(gg_*+g'g'_*)$ of $gg_*$ and $g'g'_*$ as a weight. The integral of $|v-w|\mathsf X^2/\Lambda$ is $4\mathfrak D$, and by the symmetry of the collisions we may replace $\Lambda$ by $gg_*$ in the other integral. So
\begin{equation}\label{e:eq:Adual}
\Bigl|\int G\,\psi\dd v\Bigr|\le\mathfrak D^{1/2}\Bigl(\int|v-w|\,gg_*\,(\Delta\varphi_R)^2\dd\sigma\dd w\dd v\Bigr)^{1/2}+C(\mathsf y+R^3\,\mathsf t)\min\{\kappa,\,\mathsf y+\mathsf t\}+C\,R^3\,\mathsf t .
\end{equation}

\emph{Proof of} \eqref{e:eq:Ai}. Let $\psi=\ang v^4\operatorname{sgn}(G)\,\mathbf 1_{\{|v|\le R\}}$. The integral in the bracket is at most $CR^6$. So $\mathsf y\le CR^3\mathfrak D^{1/2}+C\kappa\,\mathsf y+CR^3\mathsf t$, and the second term is absorbed.

\emph{Proof of} \eqref{e:eq:Aii}. By \eqref{e:eq:Ai} the second term on the right side of \eqref{e:eq:Adual} is at most $CR^6\mathfrak D+\mathsf N$. Let $\mathsf A=\{v:|v|\le R,\ g\ge2M\}$ and $\mathsf j=\int_{\mathsf A}\ang v^4G\dd v$. Where $g\ge2M$ we have $g\le2G$, and so $g\le2M+2G\,\mathbf 1_{\{g\ge2M\}}$ everywhere. The integral of $\ang vG$ over the set $\{g\ge2M\}$ is at most $\mathsf j+C\mathsf t$. Hence for every $\psi$ as above
\begin{equation}\label{e:eq:Abracket}
\int|v-w|\,gg_*\,(\Delta\varphi_R)^2\le C\int\nu_M^{-1}M\psi^2\dd v+C\,R^6\,(\mathsf j+\mathsf t),
\end{equation}
where for the products $MM_*$ we use $|\varphi_R|\le|\varphi|$ and \eqref{e:eq:Aphi}. Now let $\psi=\ang v^4\mathbf 1_{\mathsf A}$. Since $M\le G$ in $\mathsf A$, the first term is at most $CR^3\mathsf j$. So $\mathsf j\le CR^3\mathfrak D^{1/2}(\mathsf j+\mathsf t)^{1/2}+CR^6\mathfrak D+\mathsf N$, and therefore $\mathsf j\le CR^6\mathfrak D+\mathsf N$. In $\mathsf A$ we have $\mathsf h[g|M]\le g\log\frac gM\le CG\,(\ang v^2+\log^+g)$. Where $g\le A_1$ this contributes at most $C\mathsf j$, and where $g\ge A_1$ we use Lemma~\ref{e:lem:Abig} for the logarithm. So the part of the integral in \eqref{e:eq:Aii} over $\mathsf A$ is at most $CR^6\mathfrak D+\mathsf N$. For the other $v$ with $|v|\le R$ we have $|G|\le M$ and $\mathsf h[g|M]\le G^2/M$. Let $\psi=\ang v\,\frac GM$ for these $v$ and $\psi=0$ else, and $\mathsf y_2=\int G\psi\dd v$. Then $|\psi|\le\ang v$ and $\int\nu_M^{-1}M\psi^2\le C\mathsf y_2$, and \eqref{e:eq:Adual} and \eqref{e:eq:Abracket} give
\[
\mathsf y_2\le C\,\mathfrak D^{1/2}\bigl(\mathsf y_2+R^{12}\,\mathfrak D+\mathsf N\bigr)^{1/2}+C\,R^6\,\mathfrak D+\mathsf N .
\]
So $\mathsf y_2\le CR^{12}\mathfrak D+\mathsf N$.

\emph{Proof of} \eqref{e:eq:Aiii}. By Lemma~\ref{e:lem:Abig} the part of the first integral with $|v|>R$ is at most $C_N(\mathfrak D+R^{-N})$, because $|u|\le C$. If $R^{12}\ge C_N$, this is at most $R^{12}\mathfrak D+C_NR^{-N}$. If not, $R$ is bounded by a number that depends on $N$, and it is at most $C_N'R^{-N}$. For $|v|\le R$ we have
\[
g\log g=M\log M+G\,(\log M+1)+\mathsf h[g|M] .
\]
The mean velocity of $g$ differs from $U_M$ by at most $C\mathsf t$, by \eqref{e:eq:Aorth} and the bound for the tails. The integral of $g|\log g|$ is at most $C$ by Lemma~\ref{e:lem:Aspike}. So we may replace $v_1-u$ by $\mathsf c_1$. The integral of $\mathsf c_1M\log M$ over the ball is at most $\mathsf N$, because the integral over $\R^3$ is zero. By \eqref{e:eq:Aorth} the constants in $\log M+1$ contribute nothing, and there remains $-\frac1{2\theta_M}\int_{\{|v|\le R\}}\mathsf c_1|\mathsf c|^2G$. Here we may replace $G$ by $g$, up to $\mathsf N$. The term with $\mathsf h[g|M]$ is bounded by \eqref{e:eq:Aii}, because $|\mathsf c_1|\le C\ang v$.

\emph{Proof of} \eqref{e:eq:Aiv}. We may replace $g$ by $G$, up to $\mathsf N$. Let $\psi$ be a small constant times $\mathsf c_1|\mathsf c|^2$, $\mathsf c_1^2-\frac13|\mathsf c|^2$ or $\mathsf c_1\mathsf c_i$ for $|v|\le R$, and zero else. In \eqref{e:eq:Abracket} the first term is at most $C$, and the second one is at most $CR^6(R^6\mathfrak D+\mathsf N)\le C$, because $\mathfrak D\le R^{-16}$. The other terms in \eqref{e:eq:Adual} are at most $CR^6\mathfrak D+\mathsf N\le C\mathfrak D^{1/2}+\mathsf N$.
\end{proof}
(The proof gives $R^6$ in place of $R^{12}$ in \eqref{e:eq:Aii} and \eqref{e:eq:Aiii}, but we do not need this.)

\emph{How we shall use this.} We show the idea at one point. (In the proofs $R$ is a smaller power and does not depend on $x$.) Let $\mathsf a$ be a small number and $R=\mathsf a^{-1/40}$. If $\mathfrak D(g)\ge R^{-16}$, then by Corollary~\ref{e:cor:Aflux} the flux term is at most
\[
\mathsf a\,\rho\,\Bigl|\int(v_1-u)f\log f\dd v\Bigr|\le C\,\mathsf a\,(1+R^{16})\,\mathfrak D(f)\le C\,\mathsf a^{1/2}\,\mathfrak D(f),
\]
and it is absorbed by the entropy production, \emph{whatever the density, the velocity and the temperature are.} If $\mathfrak D(g)\le R^{-16}$, then by Lemma~\ref{e:lem:Anear} it is, up to $C\mathsf a^{1/2}\,\mathfrak D(f)$ and an error of at most $\mathsf a^{10}\rho^2\theta_b^{1/2}$, linear in $f$ if the parameters of $M$ are held fixed, and by \eqref{e:eq:Aiv} the linear part is at most $C\mathsf a\,(\rho^2\theta_b^{1/2})^{1/2}\,\mathfrak D(f)^{1/2}$ plus such an error.

\subsection{Dense gas has few collisions}\label{e:sec:Adense}
The next lemma holds for every solution. No norm of $f$ and no bound for its density enter. Let $\beta>0$, $u_0\in\R^3$ and $\Lambda\ge1$, and let
\[
G(v)=\Lambda\,e^{-\beta|v-u_0|^2},\qquad F=(f-G)_+,\qquad\tilde F=(f-\tfrac12G)_+ .
\]
\begin{lemma}\label{e:lem:Adense}
Let $f$ be a solution on a time interval $I$, bounded in $\norm\cdot_p$ with some $p>5$. Let $m$ be the supremum over $t\in I$ of the mass $\iint F\dd v\dd x$, let $m_1(t)=\iint(1+|v|)\tilde F\dd v\dd x$, and suppose that these numbers are bounded on $I$. Let $\mathsf D=\int_I\int\mathfrak D\dd x\dd t$. Then
\begin{equation}\label{e:eq:Adense}
\int_I\int\!\!\int\!\!\int|v-w|\,F(t,x,v)F(t,x,w)\dd v\dd w\dd x\dd t\le C\Bigl(m^2+(1+m)^2\,\mathsf D+\Lambda\int_Im_1\dd t\Bigr),
\end{equation}
where $C$ depends only on $\beta$ and $u_0$.
\end{lemma}
\begin{proof}
We may suppose that $\mathsf D<\infty$. Let $N$ be the left side, $\mathsf X=ff_*$, $\mathsf X'=f'f'_*$ and
\[
K=\int_I\int|v-w|\,|\mathsf X'-\mathsf X|\,\mathbf 1_{\{f>G\}}\dd\sigma\dd w\dd v\dd x\dd t .
\]
\emph{Along one direction.} The function $G$ does not depend on $t$ and $x$. So $\partial_tF+v_1\partial_xF=\mathbf 1_{\{f>G\}}Q(f,f)$ along the free paths. As in \cite[Lemma 3.2]{Zhu} we differentiate
\[
\frac12\int\operatorname{sgn}(y-x)\operatorname{sgn}(w_1-v_1)\,F(t,x,v)F(t,y,w)\dd v\dd w\dd x\dd y .
\]
(For the sign functions see \cite[Section 8.2]{G2}: one first takes smooth functions and passes to the limit.) This function is at most $\frac12m^2$. The free motion contributes the integral of $|v_1-w_1|FF_*$, and the collisions at most $m$ times the integral of $|Q(f,f)|\,\mathbf 1_{\{f>G\}}$. So
\begin{equation}\label{e:eq:Adone}
\int_I\int|v_1-w_1|\,FF_*\dd w\dd v\dd x\dd t\le m^2+mK .
\end{equation}
\emph{All directions.} The mean of $|\sigma_1|$ over the sphere is $\frac12$, and $|v-w||\sigma_1|=|v_1'-w_1'|$. We exchange the velocities before and after the collision and get
\[
N=2\int_I\int|v_1-w_1|\,F'F'_*\dd\sigma\dd w\dd v\dd x\dd t .
\]
\emph{Since the energy and the momentum are conserved, $G'G'_*=GG_*$.} Where $F'F'_*>0$, we have $f'>G'$ and $f'_*>G'_*$, and so $F'F'_*=\mathsf X'-G'f'_*-f'G'_*+G'G'_*\le\mathsf X'-GG_*$. Moreover, if $\mathsf X>GG_*$, then $\mathsf X-GG_*\le\mathsf X-(f\wedge G)(f_*\wedge G_*)$, and the right side is never negative. With $f=F+f\wedge G$ this gives
\[
F'F'_*\le|\mathsf X'-\mathsf X|\,\mathbf 1_{\{f'>G'\}}+FF_*+F\,(f\wedge G)_*+(f\wedge G)\,F_* .
\]
In the first term we exchange the velocities back. The integral of $|v-w|G(w)$ over $w$ is at most $C\Lambda(1+|v|)$. Hence with \eqref{e:eq:Adone}
\begin{equation}\label{e:eq:Adall}
N\le2(m^2+mK)+2K+C\Lambda\int_Im_1\dd t .
\end{equation}
\emph{The dissipation.} By $2(\mathsf X'-\mathsf X)^2\le(\mathsf X'+\mathsf X)(\mathsf X'-\mathsf X)\log(\mathsf X'/\mathsf X)$ and the Cauchy--Schwarz inequality
\[
K^2\le2\,\mathsf D\int_I\int|v-w|\,(\mathsf X'+\mathsf X)\,\mathbf 1_{\{f>G\}}\le2\,\mathsf D\Bigl(2\int_I\int|v-w|\,\mathsf X\,\mathbf 1_{\{f>G\}}+K\Bigr).
\]
Where $f>G$, we have $f=F+G$ and $G\le2\tilde F$. So there $\mathsf X\le FF_*+F\,G_*+G\,F_*+2\tilde F\,G_*$, and the integral on the right side is at most $N+C\Lambda\int_Im_1\dd t$. Therefore
\[
K\le C\,\mathsf D+C\Bigl(\mathsf D\Bigl(N+\Lambda\int_Im_1\dd t\Bigr)\Bigr)^{1/2} .
\]
We insert this in \eqref{e:eq:Adall} and use $C(1+m)(\mathsf DN)^{1/2}\le\frac12N+C(1+m)^2\mathsf D$. We may do this, because $N$ and $K$ are finite on compact parts of $I$, and the bounds do not depend on this part. For $K$ note that $|\mathsf X'-\mathsf X|\le\mathsf X$ where $\mathsf X'\le2\mathsf X$, and that $|\mathsf X'-\mathsf X|\le(\mathsf X'-\mathsf X)\log(\mathsf X'/\mathsf X)/\log2$ else. So $K$ is at most the integral of $|v-w|\mathsf X$ over $\{f>G\}$ plus $C\mathsf D$.
\end{proof}
Zhu \cite[Lemma 3.2]{Zhu} uses this functional for $(f-G)_+$ with a fixed Gaussian and goes back to all directions in the same way. His bound is a constant times $1+|I|$. \emph{Here the level $\Lambda$ may be high, and the mass $m$ above it stays in the bound.} This is important, because $m$ is small in comparison with the entropy if $\Lambda$ is large.

\emph{How we use it.} Let $E\ge1$ be a bound for the entropy relative to the wave on $I$, and let $\mathsf a\le CA$ there. We take $\Lambda=A^{-c}$ with a small $c>0$ and a $\beta$ such that $\bar M\le C\,e^{-2\beta|v-u_0|^2}$ for all states of the wave. Where $f\ge\frac12G$, we have $\log(f/\bar M)\ge c'(\log\frac1A+|v|^2)$ for small $A$, and so
\[
m\le\frac{C\,E}{\log(1/A)},\qquad m_1\le\frac{C\,E}{(\log(1/A))^{1/2}} .
\]
\emph{All gas with $\rho\ge C\Lambda$ is counted in $N$.} Let $r_b$ be the radius of the smallest ball that contains $\frac34$ of the mass $\rho$ of $f(t,x,\cdot)$. Since $\int(f\wedge G)\dd v\le C\Lambda\le\frac18\rho$, the mass of $F$ is at least $\frac78\rho$. For each $v$ the ball with the center $v$ and the radius $\frac12r_b$ contains at most $\frac34\rho$ of the mass of $f$, and so there is at least the mass $\frac18\rho$ of $F$ outside of it. Hence
\begin{equation}\label{e:eq:Adlow}
\int\!\!\int|v-w|\,FF_*\dd w\dd v\ge\tfrac7{128}\,\rho^2\,r_b .
\end{equation}
So for a time interval $I$ of the length $T$ with $AT\le C$ (one interval $[0,1/\epsilon]$, where $\epsilon$ is the slope of the reference at the beginning, and then dyadic ones) the error in question satisfies
\[
\int_I\int_{\{\rho\ge C\Lambda\}}\mathsf a^2\rho^2\,r_b\dd x\dd t\le C\Bigl(\frac{(AE)^2}{\log^2(1/A)}+\Bigl(A+\frac{AE}{\log(1/A)}\Bigr)^2\,\mathsf D+A^{1-c}E\Bigr).
\]

\section{Smooth flows and small entropy}\label{e:sec:Flow}
In this section we prove Theorem~\ref{e:thm:Flow} with the power one of $\varepsilon$. Section~\ref{e:sec:Rate} rests on this and gives the power two. Let $(\rho^{\mathrm E},u^{\mathrm E},\theta^{\mathrm E})$ be a smooth flow on $[0,T]$ as in Section~\ref{sec:flows}.
\begin{proposition}\label{e:prop:Flow}
There is a constant $C$, depending only on the flow and on $T$, such that for all $\varepsilon$ and $f_0$ as in Theorem~\ref{e:thm:Flow} there is exactly one solution of \eqref{eq:Seps} on $[0,T]$ with $f(0)=f_0$, and
\begin{equation}\label{e:eq:Flowone}
H\bigl(f(t)\,|\,M^{\mathrm E}(t)\bigr)\le C\,\bigl(H(f_0\,|\,M^{\mathrm E}(0))+\varepsilon\bigr)\qquad(0\le t\le T).
\end{equation}
\end{proposition}
\emph{The flow may be compressed, and its entropy need not be constant.} We begin with this case, because the proof is short, and because it shows how the inequalities of Section~\ref{e:sec:Aprod} are used.

\subsection{A mixed reference}\label{e:sec:Fref}
We use the units of the mean free path. So $f$ solves \eqref{eq:Bz} on $[0,T/\varepsilon]$, the flow is a function of $(\varepsilon t,\varepsilon x)$, for which we write again $(\rho^{\mathrm E},u^{\mathrm E},\theta^{\mathrm E})(t,x)$, and entropies are divided by $\varepsilon$. Constants $C\ge1$ and $c>0$ depend only on the flow in the original units and on $T$. Let $y^{\mathrm E}(t,x)$ be the mass coordinate of the flow with $y^{\mathrm E}(0,0)=0$, let $\bar p(t,y)$ be the pressure of the flow as a function of the mass coordinate, and $\pi=\partial_y\bar p$. Let $\mathsf b(t,y)$ be the function with $\mathsf b(t,y^{\mathrm E}(t,x))=\partial_xu^{\mathrm E}(t,x)$. \emph{It may have both signs now.} The equations of Euler give
\begin{equation}\label{e:eq:FEuler}
\partial_t\bar p=-\tfrac53\,\bar p\,\mathsf b,\qquad\partial_tu^{\mathrm E}+u^{\mathrm E}\,\partial_xu^{\mathrm E}=-\pi^{\mathrm E},\qquad\pi^{\mathrm E}(t,x)=\pi(t,y^{\mathrm E}(t,x)).
\end{equation}
Let $\bar s(y)$ be a function that does not depend on $t$, and let $\bar\rho$ and $\bar\theta$ be the density and the temperature with the pressure $\bar p$ and the entropy $\bar s$, that is, $\bar\theta=\bar p^{2/5}e^{2\bar s/5}$ and $\bar\rho=\bar p/\bar\theta$. \emph{Here we take the entropy of the flow in its mass coordinate for $\bar s$.} But the next two lemmas hold for every bounded Lipschitz continuous function $\bar s(y)$ that is constant for large $y$ and for large $-y$, with constants that depend on a bound for $|\bar s|$, and we use this in Section~\ref{e:sec:Kflows}. For all these functions
\begin{equation}\label{e:eq:Ftheta}
\partial_t\bar\theta=-\tfrac23\,\bar\theta\,\mathsf b .
\end{equation}
The functions $\mathsf b$ and $\pi$ are at most $C\varepsilon$, and their derivatives in $y$ are at most $C\varepsilon^2$. For the entropy of the flow $\partial_y\bar\theta$ and $\partial_y\bar\rho$ are at most $C\varepsilon$. All these functions are zero for $|y|\ge C_0/\varepsilon$, and $\partial_xu^{\mathrm E}$ and $\pi^{\mathrm E}$ for $|x|\ge C_0/\varepsilon$, with a constant $C_0$.

Let $y(t,x)$ be the mass coordinate of the gas, $\partial_xy=\rho$, $\partial_ty=-\rho u$ and $y(0,0)=0$. \emph{We take the density and the temperature of the reference at the point $(t,y(t,x))$, but its velocity at the point $(t,x)$ itself:}
\begin{equation}\label{e:eq:Fhat}
\begin{gathered}
\hat M(t,x,v)=\frac{\bar\rho}{(2\pi\bar\theta)^{3/2}}\exp\Bigl(-\frac{|v-u^{\mathrm E}(t,x)e_1|^2}{2\bar\theta}\Bigr)\quad\text{with }\bar\rho\text{ and }\bar\theta\text{ at }(t,y(t,x)),\\
\mathcal E(t)=\iint\bar\theta\,\mathsf h[f|\hat M]\dd v\dd x .
\end{gathered}
\end{equation}
Let $\mathsf Y(t,x)=y(t,x)-y^{\mathrm E}(t,x)$ be the displacement. In the next lemma the functions with a bar, $\mathsf b$ and $\pi$ are taken at $(t,y(t,x))$. The other notation is the one of Section~\ref{e:sec:identity}.
\begin{lemma}\label{e:lem:Fidentity}
Let $f$ be a solution on $[0,T')$, $T'\le T/\varepsilon$, that is bounded in $\norm\cdot_p$ on compact subintervals, $p>6$, with $\mathcal E(0)<\infty$. Then for $0\le t'\le t<T'$
\[
\mathcal E(t)-\mathcal E(t')\le\int_{t'}^t\!\int\Bigl(-\bar\theta\,\mathfrak D+\rho\,\partial_y\bar\theta\int(v_1-u)f\log f\dd v+\mathsf B\Bigr)\dd x\dd s
\]
with
\begin{equation}\label{e:eq:FB}
\mathsf B=-(P-\bar p)\,\partial_xu^{\mathrm E}-\rho\,(u-u^{\mathrm E})^2\,\partial_xu^{\mathrm E}+\bar\theta\,\mathsf b\,\bigl(\tfrac23\,\rho\,(s_f-\bar s)+\tfrac53\,(\rho-\bar\rho)\bigr)+\rho\,(u-u^{\mathrm E})(\pi^{\mathrm E}-\pi).
\end{equation}
Where $\rho=0$, the terms with the factor $\rho$ are zero.
\end{lemma}
\begin{proof}
Let first $f$ be smooth, positive and with rapid decay. Let $\mathcal T=\partial_t+v_1\partial_x$. We compute the integral of $\mathcal T(\bar\theta\,\mathsf h[f|\hat M])$ over $v$, where $\bar\theta\,\mathsf h[f|\hat M]=\bar\theta f\log f-f\,(\bar\theta\log\hat M+\bar\theta)+\bar\theta\hat M$. By \eqref{e:eq:transport} $\mathcal T$ of a function $k(t,y(t,x))$ is $\partial_tk+\rho(v_1-u)\partial_yk$.

\emph{First part.} By \eqref{e:eq:sf} the integral of $\mathcal T(\bar\theta f\log f)$ is
\[
-\bar\theta\,\mathfrak D-\rho\,(s_f+c_0)\,\partial_t\bar\theta+\rho\,\partial_y\bar\theta\int(v_1-u)f\log f\dd v .
\]
\emph{Second part.} Since $\bar s=-\log\bar\rho+\frac32\log\bar\theta$, we have $\bar\theta\log\hat M+\bar\theta=-\bar\theta\,(\bar s+c_0-\frac52)-\frac12|v-u^{\mathrm E}e_1|^2$. This is a collision invariant, and the integral of $\rho(v_1-u)f$ over $v$ is zero. So the second part gives
\[
\rho\,\bigl(\bar s+c_0-\tfrac52\bigr)\,\partial_t\bar\theta-\int f\,(v_1-u^{\mathrm E})\,(\partial_tu^{\mathrm E}+v_1\,\partial_xu^{\mathrm E})\dd v ,
\]
and the last integral is $\rho(u-u^{\mathrm E})(\partial_tu^{\mathrm E}+u\,\partial_xu^{\mathrm E})+P\,\partial_xu^{\mathrm E}$.

\emph{Third part.} It is $\partial_t[\bar p(t,y(t,x))]+\partial_x[\bar p(t,y(t,x))\,u^{\mathrm E}]=\partial_t\bar p-\rho\,(u-u^{\mathrm E})\,\pi+\bar p\,\partial_xu^{\mathrm E}$.

We add the three parts and use \eqref{e:eq:FEuler} and \eqref{e:eq:Ftheta}. The terms with $\partial_t\bar\theta$ are $-\rho\,(s_f-\bar s+\frac52)\,\partial_t\bar\theta=\bar\theta\,\mathsf b\,(\frac23\rho(s_f-\bar s)+\frac53\rho)$, and $\partial_t\bar p$ gives $-\frac53\bar\theta\,\bar\rho\,\mathsf b$. Moreover $\partial_tu^{\mathrm E}+u\,\partial_xu^{\mathrm E}+\pi=(u-u^{\mathrm E})\,\partial_xu^{\mathrm E}-\pi^{\mathrm E}+\pi$. So the sum is the bracket in the lemma, \emph{at each point $(t,x)$}.

For the other solutions we multiply by a cut-off function $\chi_L(x)$ as in \eqref{e:eq:cutoff} and approximate as in the proof of Lemma~\ref{lem:identity}. Then the inequality of the lemma holds with the factor $\chi_L$ in all integrals, up to the flux $\int\!\int v_1\chi_L'\,\bar\theta\,\mathsf h[f|\hat M]\dd v\dd x$. The parameters of $\hat M$ are bounded and Lipschitz continuous, and on each compact time interval they are constant for large $|x|$. Let $\mathcal E_L$ be the integral with the factor $\chi_L$. We consider a compact time interval. There $\norm f_p$ is bounded, and in this paragraph constants may depend on this bound and on $\varepsilon$. Let $\mathsf e=\int\mathsf h[f|\hat M]\dd v$, and let $S$ be the set in Lemma~\ref{e:lem:FB} below. By the first lines of the proof of this lemma $|\mathsf B|\le C(\mathsf e+\mathbf 1_S)$. The term with the entropy flux is at most $C$, and it is zero where $\partial_y\bar\theta=0$. At each of these times $S$ and the set with $\partial_y\bar\theta\ne0$ lie in one bounded interval of $x$, because $\mathcal E(0)<\infty$ and $\rho u$ is bounded. So Gronwall's inequality bounds $\mathcal E_L$ uniformly in $L$. Hence $\mathcal E$ is finite, the flux tends to zero for $L\to\infty$ since $p>6$, and the lemma follows.
\end{proof}
\emph{The pressure $P$ stands without the factor $\rho$ in \eqref{e:eq:FB}.} If one takes the velocity of the reference in the mass coordinate too, this factor appears, and then a hot dense gas in a compression wave is dangerous. If one takes the temperature at the point $x$, the heat flux loses its factor $\rho$, and then the entropy production does not control it. \emph{The mixed reference has neither problem.}

\subsection{The macroscopic terms}\label{e:sec:Fmacro}
Let $\mathsf e(t,x)=\int\mathsf h[f|\hat M]\dd v$. For $\bar M=\hat M$ and $s=c\ang v^2$ or $s=c\min\{1,\mathsf e^{1/2}\}\ang v^2$ the inequality \eqref{e:eq:Cyoung} gives
\begin{equation}\label{e:eq:Fmom}
\int\ang v^2\,|f-\hat M|\dd v\le C\,(\mathsf e+\mathsf e^{1/2}),\qquad\int\ang v^2f\dd v\le C\,(1+\mathsf e),\qquad\int_{\{|v|\ge R\}}\ang v^2f\dd v\le C\,\mathsf e+C\,e^{-cR^2},
\end{equation}
where for the last one we take $s=c\ang v^2\,\mathbf 1_{\{|v|\ge R\}}$. By definition $\int f\log f\dd v=\mathsf e+\int f\log\hat M\dd v+\rho-\bar\rho$, and so with \eqref{e:eq:sf}
\begin{equation}\label{e:eq:Fsf}
\rho\,|s_f-\bar s|\le C\,(\mathsf e+\mathsf e^{1/2}),\qquad\int\mathsf h[f|M_f]\dd v\le\mathsf e .
\end{equation}
(For the first one insert $\log\hat M=-\bar s-c_0+\frac32-\frac1{2\bar\theta}|v-u^{\mathrm E}e_1|^2$, and note that the integral of $(\frac32-\frac1{2\bar\theta}|v-u^{\mathrm E}e_1|^2)\hat M$ is zero.)

Let $r_b$ and $g$ be the radius of the bulk and the normal function that belong to $f(t,x,\cdot)$, see Section~\ref{e:sec:Abulk}, with $\rho^2r_b=0$ where $\rho=0$, and let
\[
R=\varepsilon^{-1/40},\qquad\mathsf z(t,x)=\min\{1,\,\varepsilon\,|\mathsf Y(t,x)|\} .
\]
\begin{lemma}\label{e:lem:FB}
There is $\kappa_0\in(0,1)$ such that for small $\varepsilon$ the following holds at each point $(t,x)$. If $\mathsf e\ge\kappa_0$, then $|\mathsf B|\le C\varepsilon\,\mathsf e$. If $\mathsf e<\kappa_0$, then $c\le\rho\le C$, $c\le r_b\le C$, and for every $\delta\in(0,1)$
\[
\mathsf B\le\delta\,\mathfrak D+C\,\varepsilon\,\mathsf e+\bigl(C\,\varepsilon\,\mathsf z^2+C(\delta)\,\varepsilon^2\bigr)\,\mathbf 1_{S},
\]
where $S$ is the set of all $(t,x)$ with
\begin{equation}\label{e:eq:FS}
|x|\le\frac{C_0}\varepsilon,\quad\text{or}\quad x>0\text{ and }y(t,x)\le\frac{C_0}\varepsilon,\quad\text{or}\quad x<0\text{ and }y(t,x)\ge-\frac{C_0}\varepsilon .
\end{equation}
\end{lemma}
\emph{So outside of $S$ the points $x$ and $y(t,x)$ lie on the same side of the region where the flow varies.}
\begin{proof}
\emph{All gases.} We have $P+\rho(u-u^{\mathrm E})^2=\int(v_1-u^{\mathrm E})^2f\dd v$. By \eqref{e:eq:Fmom} and \eqref{e:eq:Fsf} each term in \eqref{e:eq:FB} is at most $C\varepsilon(1+\mathsf e)$ in absolute value. This is the first claim. \emph{It holds for each $\kappa_0>0$, with $C$ depending on $\kappa_0$, however dense, thin, hot or cold the gas is.}

\emph{Near the reference.} Let $\mathsf e<\kappa_0$ with a small $\kappa_0$. By \eqref{e:eq:Fmom} $\rho$, $U$ and $\theta$ differ from $\bar\rho$, $u^{\mathrm E}e_1$ and $\bar\theta$ at most by $C\mathsf e^{1/2}$, and $r_b$ is between two positive constants. If $(t,x)\notin S$, then $|x|$ and $|y(t,x)|$ are larger than $C_0/\varepsilon$ and $\mathsf B=0$. Let $(t,x)\in S$. For $\varepsilon\ge\varepsilon(\delta)>0$ the claim follows from $|\mathsf B|\le C\varepsilon$ with $C(\delta)=C/\varepsilon(\delta)$. So we may suppose $\varepsilon\le\varepsilon(\delta)$ with a small number $\varepsilon(\delta)$, and the bound for $\varepsilon$ in the lemma does not depend on $\delta$. The differences $\partial_xu^{\mathrm E}-\mathsf b$ and $\pi^{\mathrm E}-\pi$ are differences of the values of one function at the points $y^{\mathrm E}$ and $y$, and so they are at most $C\varepsilon\,\mathsf z$. \emph{The density and the temperature of the flow do not occur in such a difference.} So
\[
\mathsf B\le-\mathsf b\,\Bigl(P-\bar p-\tfrac23\,\bar\theta\,\rho\,(s_f-\bar s)-\tfrac53\,\bar\theta\,(\rho-\bar\rho)\Bigr)+C\varepsilon\,(\mathsf e+\mathsf e^{1/2}\mathsf z).
\]
Let $p=\rho\,\theta$, $\sigma=P-p$ and $s=-\log\rho+\frac32\log\theta$. We have $\log\frac p{\bar p}=\frac53\log\frac\rho{\bar\rho}+\frac23(s-\bar s)$. Hence $p-\bar p=\frac53\bar\theta(\rho-\bar\rho)+\frac23\bar\theta\,\rho(s-\bar s)$ up to $C\mathsf e$, and $0\le\rho(s-s_f)\le\mathsf e$ by \eqref{e:eq:sf} and \eqref{e:eq:Fsf}. \emph{So the linear terms cancel,} except for the stress:
\begin{equation}\label{e:eq:Fsigma}
\mathsf B\le C\,\varepsilon\,|\sigma|+C\varepsilon\,(\mathsf e+\mathsf z^2).
\end{equation}

\emph{The stress.} If $\mathfrak D(g)\ge R^{-16}$, then $|\sigma|\le C\le CR^{16}\,\mathfrak D(g)\le CR^{16}\,\mathfrak D(f)$, and $C\varepsilon R^{16}\le C\varepsilon^{1/2}\le\delta$. If $\mathfrak D(g)\le R^{-16}$, we use \eqref{e:eq:Aiv}, where the velocities are measured in the units of $g$, and there $M$ is the Maxwellian of Lemma~\ref{e:lem:Anear}. The center and the radius of the bulk are bounded here, so $|w|>R$ in these units implies $|v|\ge cR$. By \eqref{e:eq:Aorth} and the last inequality in \eqref{e:eq:Fmom} the mean velocity of $g$ differs from $U_M$ at most by $C\mathsf e+Ce^{-cR^2}$, and the velocities outside of the ball in \eqref{e:eq:Aiv} contribute at most as much to $\sigma$. \emph{Here we need the entropy, since the entropy production does not control the energy of the fast particles.} So
\[
|\sigma|\le C\,\mathfrak D(g)^{1/2}+C_N\,R^{-N}+C\,\mathsf e .
\]
We take $N=40$, so that $\varepsilon R^{-N}=\varepsilon^2$, and $\varepsilon\,\mathfrak D(g)^{1/2}\le\frac\delta C\mathfrak D(f)+C(\delta)\varepsilon^2$.
\end{proof}

\subsection{The flux of entropy and dense gas}\label{e:sec:Fflux}
\begin{lemma}\label{e:lem:Fflux}
For every $\delta\in(0,1)$ and all $\varepsilon\le\varepsilon(\delta)$ we have at each point $(t,x)$
\[
\rho\,|\partial_y\bar\theta|\,\Bigl|\int(v_1-u)f\log f\dd v\Bigr|\le\delta\,\mathfrak D+C(\delta)\,\varepsilon^2\,\rho^2\,r_b\,\mathbf 1_{\{|y(t,x)|\le C_0/\varepsilon\}} .
\]
\end{lemma}
\begin{proof}
We have $|\partial_y\bar\theta|\le C\varepsilon$ and $\mathfrak D(f)=\rho^2r_b\,\mathfrak D(g)$. If $\mathfrak D(g)\ge R^{-16}$, then by Corollary~\ref{e:cor:Aflux} the left side is at most $C\varepsilon(1+R^{16})\,\mathfrak D(f)\le C\varepsilon^{1/2}\,\mathfrak D(f)$. If $\mathfrak D(g)\le R^{-16}$, then by \eqref{e:eq:Aiii} and \eqref{e:eq:Aiv}
\[
\rho\,\Bigl|\int(v_1-u)f\log f\dd v\Bigr|=\rho^2\,r_b\,\Bigl|\int(w_1-u_g)\,g\log g\dd w\Bigr|\le C\rho^2\,r_b\,\bigl(\mathfrak D(g)^{1/2}+R^{12}\,\mathfrak D(g)+R^{-40}\bigr),
\]
where $u_g$ is the first component of the mean velocity of $g$. We multiply by $C\varepsilon$. The first term is at most $\frac\delta2\mathfrak D(f)+C(\delta)\varepsilon^2\rho^2r_b$, the second one at most $C\varepsilon^{1/2}\,\mathfrak D(f)$ and the third one $C\varepsilon^2\rho^2r_b$.
\end{proof}
Let $0\le t<T'$, let $\mathcal E_*$ be the supremum of $\mathcal E$ on $[0,t]$ and $\mathsf D=\int_0^t\int\mathfrak D\dd x\dd s$.
\begin{lemma}\label{e:lem:Fdense}
For small $\varepsilon$
\[
\varepsilon^2\int_0^t\!\int_{\{|y(s,x)|\le C_0/\varepsilon\}}\rho^2\,r_b\dd x\dd s\le C+C\,\varepsilon\int_0^t\mathcal E\dd s+C\Bigl(\frac{\varepsilon\,\mathcal E_*}{\log(1/\varepsilon)}\Bigr)^2+C\Bigl(\varepsilon+\frac{\varepsilon\,\mathcal E_*}{\log(1/\varepsilon)}\Bigr)^2\,\mathsf D .
\]
\end{lemma}
\begin{proof}
Let $\Lambda=\varepsilon^{-1/2}$.

\emph{Near the reference,} $\mathsf e<\kappa_0$, we have $\rho^2r_b\le C$ and $\rho\ge c$. So the length of the set is at most $C/\varepsilon$, and this part is at most $C\varepsilon^2\cdot\varepsilon^{-1}\cdot T/\varepsilon\le C$.

\emph{Gas that is not very dense,} $\mathsf e\ge\kappa_0$ and $\rho\le C_1\Lambda$, where $C_1$ is chosen below. By Chebyshev's inequality the ball with the center $u^{\mathrm E}e_1$ and the radius $2(\rho^{-1}\int|v-u^{\mathrm E}e_1|^2f\dd v)^{1/2}$ is full. So $\rho\,r_b\le C(\rho\int|v-u^{\mathrm E}e_1|^2f\dd v)^{1/2}\le C\int\ang v^2f\dd v\le C(1+\mathsf e)\le C\mathsf e$, and $\varepsilon^2\rho^2r_b\le C\varepsilon^2\Lambda\,\mathsf e\le C\varepsilon\,\mathsf e$.

\emph{Dense gas,} $\rho\ge C_1\Lambda$. Let $\beta>0$ be a constant with $\hat M\le Ce^{-2\beta|v|^2}$. We use Lemma~\ref{e:lem:Adense} on $[0,t]$ for $G=\Lambda e^{-\beta|v|^2}$. Where $f\ge\frac12G$, we have $\log(f/\hat M)\ge\frac12\log\frac1\varepsilon+\beta|v|^2-C$. For small $\varepsilon$ this is at least $2$, and then $\mathsf h[f|\hat M]\ge\frac12f\log(f/\hat M)$. So the numbers in this lemma satisfy
\begin{equation}\label{e:eq:Fm}
m\le\frac{C\,\mathcal E_*}{\log(1/\varepsilon)},\qquad m_1(s)\le C\,\mathcal E(s).
\end{equation}
If $C_1$ is large, depending on $\beta$, then $\int(f\wedge G)\dd v\le\frac18\rho$, and \eqref{e:eq:Adlow} holds, as in Section~\ref{e:sec:Adense}. So this part is at most $C\varepsilon^2(m^2+(1+m)^2\,\mathsf D+\Lambda\int_0^tm_1\dd s)$.
\end{proof}

\subsection{The displacement}\label{e:sec:Fdisp}
\begin{lemma}\label{e:lem:FZ}
For $0\le s\le t$ we have $\int_{S(s)}\mathsf z(s,x)^2\dd x\le C\,\mathcal E_*$, where $S(s)=\{x:(s,x)\in S\}$ with the set $S$ in \eqref{e:eq:FS}. The distance between the parameters of $\hat M(s,x,\cdot)$ and $M^{\mathrm E}(s,x,\cdot)$ is at most $C\,\mathsf z(s,x)\mathbf 1_S$. At the time $s=0$ the first claim holds also with $C\varepsilon^{-1}H(f_0|M^{\mathrm E}(0))$ (in the original units) on the right side.
\end{lemma}
\begin{proof}
In this lemma $\bar s$ is the entropy of the flow. The second claim is clear. For, $\bar\rho$ and $\bar\theta$ are bounded and have derivatives of at most $C\varepsilon$ in $y$. And if $(s,x)\notin S$ and, for example, $x>0$, then $x>C_0/\varepsilon$ and $y(s,x)>C_0/\varepsilon$, and the parameters of both Maxwellians are those of the constant state on the right. (It is not enough to ask here that $|x|$ and $|y|$ are large. A gas that moves through the region where the flow varies can have $y<-C_0/\varepsilon$ at a point $x>C_0/\varepsilon$.)

For a bounded interval $B$ of $x$ and $\mathsf m=\int_B\int\mathsf h[f|\hat M]\dd v\dd x$ we take $s=c\min\{1,(\mathsf m/|B|)^{1/2}\}\ang v$ in \eqref{e:eq:Cyoung} and get
\begin{equation}\label{e:eq:Fmass}
\int_B\int\ang v\,|f-\hat M|\dd v\dd x\le C\bigl(\mathcal E_*+(\mathcal E_*\,|B|)^{1/2}\bigr)=:C\,\mathsf m_B .
\end{equation}
We have $\partial_x\mathsf Y=\rho-\rho^{\mathrm E}$ and $\partial_t\mathsf Y=-\rho u+\rho^{\mathrm E}u^{\mathrm E}$. Since $|\bar\rho-\rho^{\mathrm E}|\le C\varepsilon|\mathsf Y|$, both are at most $\int\ang v|f-\hat M|\dd v+C\varepsilon|\mathsf Y|$. Let $K\ge1$ be a constant and $B=[-K/\varepsilon,K/\varepsilon]$. By Gronwall's inequality in $x$
\[
|\mathsf Y(s,x)|\le C(K)\bigl(|\mathsf Y(s,x')|+\mathsf m_B\bigr)\qquad(x,x'\in B).
\]
Let $\mathsf Y_1(s)$ be the mean of $\mathsf Y(s,\cdot)$ over $B$. The continuous function $\mathsf Y(s,\cdot)$ takes this value at a point $x'\in B$. So $|\mathsf Y_1'|\le C(K)\,\varepsilon\,(\mathsf m_B+|\mathsf Y_1|)$, and $|\mathsf Y_1(0)|\le C(K)\,\mathsf m_B$, because $\mathsf Y(0,0)=0$. Since $s\le T/\varepsilon$, Gronwall's inequality in time gives
\begin{equation}\label{e:eq:FZ}
|\mathsf Y(s,x)|\le C(K)\,\mathsf m_B\le C(K)\bigl(\mathcal E_*+(\mathcal E_*/\varepsilon)^{1/2}\bigr)\qquad(|x|\le K/\varepsilon).
\end{equation}
\emph{The set $S$.} Let $x>0$ and $y(s,x)\le C_0/\varepsilon$. By \eqref{e:eq:Fmass} the mass $y(s,x)-y(s,0)$ of the gas between $0$ and $x$ is at least $c|x|-C\mathcal E_*$, and by \eqref{e:eq:FZ} it is at most $C_0/\varepsilon+|y(s,0)|\le C/\varepsilon+C\,\mathcal E_*$. For $x<0$ and $y(s,x)\ge-C_0/\varepsilon$ the same holds for the mass $y(s,0)-y(s,x)$. So $S(s)\subset\{|x|\le C_2(1/\varepsilon+\mathcal E_*)\}$. If $\varepsilon\,\mathcal E_*\ge1$, the length of this interval is at most $C\mathcal E_*$, and $\mathsf z\le1$. If $\varepsilon\,\mathcal E_*\le1$, we take $K=2C_2$, and by \eqref{e:eq:FZ} the integral of $\varepsilon^2\mathsf Y^2$ over $S(s)$ is at most $C\varepsilon^{-1}\cdot\varepsilon^2(\mathcal E_*^2+\mathcal E_*/\varepsilon)\le C\,\mathcal E_*$.

At the time zero we use \eqref{e:eq:Cyoung} with $M^{\mathrm E}(0)$ in place of $\hat M$. Then $|\mathsf Y(0,x)|\le C\mathsf m_B$ follows from $\mathsf Y(0,0)=0$ alone, now with $\varepsilon^{-1}H(f_0|M^{\mathrm E}(0))$ in place of $\mathcal E_*$, and the rest is the same.
\end{proof}

\subsection{Proof of Proposition~\ref{e:prop:Flow}}\label{e:sec:Fproof}
Let $h$ be the entropy of the datum relative to the flow in the units of the mean free path, that is, $h=\varepsilon^{-1}H(f_0|M^{\mathrm E}(0))$ in the original units. By \eqref{e:eq:Cthree} and Lemma~\ref{e:lem:FZ} we have $\mathcal E(0)\le Ch$.

\emph{Step 1: the entropy, for $\varepsilon h\le1$ and small $\varepsilon$.} Let $f$ be a solution on $[0,T')$, $T'\le T/\varepsilon$, that is bounded in $\norm\cdot_p$ on compact subintervals. The number $\mathsf D(t)$ is finite for $t<T'$, since the norm is bounded on $[0,t]$ and all other terms in Lemma~\ref{e:lem:Fidentity} are finite. We insert Lemmas~\ref{e:lem:FB}, \ref{e:lem:Fflux}, \ref{e:lem:Fdense} and~\ref{e:lem:FZ} into this lemma, with a constant $\delta$ that is small in comparison with $\min\bar\theta$. The set where $\mathsf e<\kappa_0$ and $1_S\ne0$ has at most the length $C(\varepsilon^{-1}+\mathcal E_*)$, and so the term $C(\delta)\varepsilon^2\mathbf 1_S$ contributes at most $C+C\varepsilon\int_0^t\mathcal E_*\dd s$. We get for $0\le t<T'$, where $\mathcal E_*(t)=\sup_{[0,t]}\mathcal E$,
\begin{equation}\label{e:eq:Fgron}
\mathcal E(t)+2c\,\mathsf D(t)\le\mathcal E(0)+C_3+C_3\,\varepsilon\int_0^t\mathcal E_*(s)\dd s+C_3\Bigl(\frac{\varepsilon\,\mathcal E_*(t)}{\log(1/\varepsilon)}\Bigr)^2+C_3\Bigl(\varepsilon+\frac{\varepsilon\,\mathcal E_*(t)}{\log(1/\varepsilon)}\Bigr)^2\,\mathsf D(t).
\end{equation}
Let $K_1\ge1$ be a constant, and suppose that $\varepsilon\,\mathcal E_*(t)\le K_1$. If $\varepsilon\le\varepsilon_1(K_1)$, the last term is at most $c\,\mathsf D(t)$, and the one before it at most $\frac14\mathcal E_*(t)$. So $\mathcal E_*(t)\le2(\mathcal E(0)+C_3)+2C_3\,\varepsilon\int_0^t\mathcal E_*\dd s$, and by Gronwall's inequality, since $\varepsilon t\le T$,
\begin{equation}\label{e:eq:Fend}
\mathcal E(t)+c\,\mathsf D(t)\le C_4\,(h+1),
\end{equation}
\emph{where $C_4$ does not depend on $K_1$.} Hence $\varepsilon\,\mathcal E_*(t)\le C_4(\varepsilon h+\varepsilon)\le2C_4$. We choose $K_1=4C_4$. By Lemma~\ref{e:lem:Fidentity} $\mathcal E$ does not jump upwards. So the inequality $\varepsilon\,\mathcal E_*\le K_1$ is never violated, and \eqref{e:eq:Fend} holds on $[0,T')$. (If $f$ is a solution that is bounded in $\norm\cdot_p$ on $[0,T/\varepsilon]$, then it holds at the time $T/\varepsilon$ too, by Lemma~\ref{e:lem:Fidentity} on the closed interval.)

\emph{Step 2: existence.} On $[0,T')$ the entropy relative to $\hat M$ and the total dissipation are bounded. So \eqref{e:eq:Chyp} holds with a number $H_1$ that depends on $\varepsilon$ and $h$, and for given $T_1$ and $\delta$ only a bounded number of the overlapping intervals in Proposition~\ref{e:prop:Cbound} have a dissipation larger than $\delta$. Proposition~\ref{e:prop:Cbound}, which holds for every measurable reference with parameters in a compact set, bounds $\norm{f(t)}_p$ on $[0,T')$. By the local existence and uniqueness in the proof of Proposition~\ref{prop:Cglobal} there is exactly one solution on $[0,T/\varepsilon]$.

\emph{Step 3: back to the flow.} By Lemma~\ref{e:lem:FZ} the square of the distance between the parameters of $\hat M$ and $M^{\mathrm E}$ has an integral of at most $C\mathcal E_*\le C(h+1)$, and \eqref{e:eq:Cthree} gives $H(f(t)|M^{\mathrm E}(t))\le C(h+1)$. We multiply by $\varepsilon$, and \eqref{e:eq:Flowone} is proved for $H(f_0|M^{\mathrm E}(0))\le1$ and $\varepsilon\le\varepsilon_1$.

\emph{Step 4: all other data.} Now let $\mathsf H=H(f_0|M^{\mathrm E}(0))>1$ or $\varepsilon>\varepsilon_1$. We compare with another flow that is much wider. Let $w$ be a smooth flow on a time interval $[0,T_w]$ that connects the same constant states. It exists, because for smooth data without vacuum the equations of Euler have a smooth solution for a short time. We choose it first, depending only on the two states. For $\ell\ge1$ the functions $w(t/\ell,x/\ell)$ are a smooth flow on $[0,\ell T_w]$. We take $\ell=C_5(1+\mathsf H)$ with a large constant $C_5\ge1+T/T_w$ that is chosen last. In the units of the mean free path this is the flow $w$ with $\varepsilon'=\varepsilon/\ell$ in place of $\varepsilon$, and we need it on a time interval of the length $T/\varepsilon\le T_w/\varepsilon'$. At the time zero the two flows differ on an interval of a length of at most $C\ell$. So by \eqref{e:eq:Cthree} the entropy of $f_0$ relative to the wide flow is at most $C(\mathsf H+\ell)\le C\ell$ in the original units, and $h'\le C\ell/\varepsilon=C/\varepsilon'$ in the units of the mean free path. So $\varepsilon'h'\le C_6$, \emph{where $C_6$ depends only on the two flows and not on $C_5$}, since $\ell\ge1+\mathsf H$. And $\varepsilon'\le1/C_5$ is as small as we need. (In Step 1 we supposed $\varepsilon h\le1$. With $C_6$ in place of $1$ only $K_1$ and $\varepsilon_1$ change. So the order of the choices is $w$, $C_6$, $K_1$, $\varepsilon_1$ and $C_5$.) Steps 1 to 3 give the solution, and its entropy relative to the wide flow is at most $C\varepsilon(h'+1)\le C\ell$ in the original units, for $0\le t\le T$. The two flows differ only on an interval of a length of at most $C\ell$ at these times too, because outside of it both are equal to the same constant states. So \eqref{e:eq:Cthree} gives $H(f(t)|M^{\mathrm E}(t))\le C\ell\le C(1+\mathsf H)$, and since $\mathsf H+\varepsilon\ge\min\{1,\varepsilon_1\}$, this is \eqref{e:eq:Flowone}.\hfill\qed

\section{The reference}\label{e:sec:Aref}
In this section and in the next one the mean free path is one, as in \eqref{eq:Bz}. For $\epsilon\in(0,1]$ let
\[
A(t)=\min\{\epsilon,1/t\}\qquad(t\ge0).
\]
\subsection{A smooth wave with a small slope}\label{e:sec:Awave}
Let $\mathsf K_0$ be a compact set of states with positive densities and temperatures that contains all states in the waves. Constants $C\ge1$ and $c>0$ depend only on $\mathsf K_0$, unless another dependence is shown. As in Section~\ref{e:sec:wave} we use smooth solutions $w(t,y)$ of $\partial_tw+w\,\partial_yw=0$, one for each family, but \emph{with a small number $\epsilon\in(0,1]$ that does not depend on $t_0$}. The strength of the wave is measured by $\beta=w_+-w_-$. For $\beta>0$ let
\begin{equation}\label{e:eq:Aprofile}
w(0,y)=\tfrac12(w_-+w_+)+\tfrac\beta\pi\arctan(\epsilon\beta y\pm K_2),
\end{equation}
with the sign $+$ for the first family and $-$ for the third one. Here $K_2\ge1$ is a constant, which we choose below. \emph{So the two waves have some distance already at the time zero, and a weak wave is wide.} Let $(\bar\tau,\bar u,\bar\theta)$ be as in \eqref{e:eq:twowaves} and $\mathsf a=\partial_y\bar u$. Let $\mathsf r$ be the sum of $\mathsf a^2$ and of the absolute values of the second derivatives of $\bar\tau$, $\bar u$ and $\bar\theta$ in $(t,y)$. The function $\mathsf r_0$ in \eqref{e:eq:Euler} is not a part of $\mathsf r$.
\begin{lemma}\label{e:lem:Awave}
There are a constant $K_*$ and a compact set $\mathsf K$ of states with positive densities and temperatures, both depending only on $\mathsf K_0$, such that for all $K_2\ge K_*$, $\epsilon\in(0,1]$ and $t\ge0$ the values of $(\bar\tau,\bar u,\bar\theta)$ are in $\mathsf K$, and with constants that do not depend on $K_2$ and on the strengths of the waves
\begin{gather}
0\le\mathsf a\le C\,A(t),\qquad|\partial_y\bar\tau|+|\partial_y\bar\theta|+|\mathsf r_0|\le C\,\mathsf a,\qquad\int\mathsf a^l\dd y\le C_l\,A(t)^{l-1}\quad(l\ge1),\label{e:eq:Aw1}\\
\mathsf r\le C\,\epsilon\,\mathsf a,\qquad\sup_y\mathsf r\le C\,A(t)^{3/2},\qquad\norm{\mathsf r(t)}_{L^2}\le C\,A(t)^{5/4},\label{e:eq:Aw2}\\
\int_0^\infty\norm{\mathsf r_0(t)}_{L^2}\dd t\le C\,\epsilon^{-1/2},\qquad\int_0^\infty\sup_y|\mathsf r_0|\dd t\le C\,K_2^{-1/2}.\label{e:eq:Aw3}
\end{gather}
\end{lemma}
\begin{proof}
\emph{One wave.} Let $w_0=w(0,\cdot)$ and $\xi=\epsilon\beta y_0\pm K_2$. We have
\[
w_0'(y_0)=\frac{\epsilon\beta^2}{\pi\,(1+\xi^2)},\qquad|w_0''(y_0)|=\frac{2\,\epsilon^2\beta^3\,|\xi|}{\pi\,(1+\xi^2)^2}\le C\min\bigl\{\epsilon\,w_0',\ \epsilon^{1/2}(w_0')^{3/2}\bigr\}.
\]
Along $y=y_0+tw_0(y_0)$ we have $\partial_yw=w_0'/(1+tw_0')$ and $\partial_y^2w=w_0''/(1+tw_0')^3$. So for all $t\ge0$
\begin{equation}\label{e:eq:Awyy}
0\le\partial_yw\le C A(t),\qquad|\partial_y^2w|\le C\,\epsilon\,\partial_yw,\qquad|\partial_y^2w|\le C\,\epsilon^{1/2}\,(\partial_yw)^{3/2}.
\end{equation}
\emph{No constant here depends on the strength.} The integral of $\partial_yw$ is $\beta\le C$. At each time $\partial_y^2w$ changes its sign once, and so the integral of $|\partial_y^2w|$ is twice the supremum of $\partial_yw$, at most $CA$. Hence the norm of $\partial_y^2w$ in $L^2$ is at most $C(A^{3/2}A)^{1/2}$. Also $(\partial_yw)^2\le C\epsilon\,\partial_yw$, and its supremum and its norm in $L^2$ are at most $CA^2$ and $CA^{3/2}$. Derivatives in $t$ are given by the equations of the two waves, and so $\mathsf r\le C(|\partial_y^2w|+|\partial_yw|^2)$, with the sum over both waves. This proves \eqref{e:eq:Aw1} and \eqref{e:eq:Aw2} except for the claims about $\mathsf K$ and $\mathsf r_0$. If there is only one wave, $\mathsf r_0=0$, and the state is always a state of this wave. (The inequalities \eqref{e:eq:Aapart} below hold for one wave too, with the same proof.)

\emph{Two waves.} Let $\beta_1$ and $\beta_3$ be their strengths. There is $c_0>0$ with $w\le-c_0$ for the first one and $w\ge c_0$ for the third one. Let $y\le0$. The point $(t,y)$ lies on a characteristic of the third wave that starts at a point $y_0\le y-c_0t$, and there $\xi\le-K_2-\epsilon\beta_3|y_0|$. Since $\frac\pi2+\arctan\xi\le C/|\xi|$ for $\xi<0$, we have for $y\le0$
\begin{equation}\label{e:eq:Aapart}
|\tau_3-\tau_m|+|u_3-u_m|\le\frac{C\,\beta_3}{K_2+\epsilon\beta_3(|y|+t)},\qquad\partial_yu_3\le\frac{C\,\epsilon\,\beta_3^2}{(K_2+\epsilon\beta_3(|y|+t))^2} ,
\end{equation}
and for $y\ge0$ the same holds for the first wave with $\beta_1$. So the state $(\bar\tau,\bar u,\bar\theta)$ differs at most by $C/K_2$ from a state of one of the two waves, and this gives $K_*$ and $\mathsf K$. As in the proof of Lemma~\ref{lem:wave}
\[
|\mathsf r_0|\le C\bigl(\partial_yu_1\,|\tau_3-\tau_m|+\partial_yu_3\,|\tau_1-\tau_m|\bigr)\le C\,\mathsf a .
\]
Let $y\le0$, and let $s=K_2+\epsilon\beta_3t$. The first product is at most $C\beta_3s^{-1}\,\partial_yu_1$. Its norm in $L^2$ is at most $C\beta_3s^{-1}A^{1/2}$, and the integral of this over $t$ is at most
\[
C\epsilon^{1/2}\cdot\epsilon^{-1}+C\,\beta_3\int_0^\infty\frac{t^{-1/2}}{1+\epsilon\beta_3t}\dd t\le C\,\epsilon^{-1/2}\,(1+\beta_3^{1/2}).
\]
Its supremum is at most $C\beta_3s^{-1}A$. The integral of this over $t\le1/\epsilon$ is at most $C/K_2$, and the one over $t\ge1/\epsilon$ is at most
\[
C\,\beta_3\int_1^\infty\frac{\dd s'}{s'\,(K_2+\beta_3s')}=\frac{C\,\beta_3}{K_2}\log\Bigl(1+\frac{K_2}{\beta_3}\Bigr)\le C\,K_2^{-1/2}.
\]
The second product is at most $C\beta_1\,\partial_yu_3$. By \eqref{e:eq:Aapart} its norm in $L^2$ on $\{y\le0\}$ is at most $C\epsilon\beta_3^2(\epsilon\beta_3)^{-1/2}(1+\epsilon\beta_3t)^{-3/2}$, and the integral of this over $t$ is at most $C\epsilon^{-1/2}\beta_3^{1/2}$. The integral of its supremum is at most $C\beta_3/K_2$. For $y\ge0$ it is the same with $\beta_1$.
\end{proof}
\begin{lemma}\label{e:lem:Afan}
Let $\mathsf l(t,y)$ be the distance between $(\bar\tau,\bar u,\bar\theta)(t,y)$ and $(\tau^{\mathrm R},u^{\mathrm R},\theta^{\mathrm R})(y/t)$, where for $t=0$ these are the constant states at $-\infty$ for $y<0$ and at $+\infty$ for $y>0$. Then $\int\mathsf l(t,y)^2\dd y\le C(K_2)/\epsilon$ for all $t\ge0$.
\end{lemma}
\begin{proof}
It is enough to consider one wave with $\beta>0$, and $w$ and $w^{\mathrm R}(y/t)$ in place of the states. Constants may depend on $K_2$. Let $w_0$ be the function \eqref{e:eq:Aprofile} and $\epsilon'=\epsilon\beta$. Then $|w_0(z)-w_\pm|\le C\beta(1+\epsilon'|z|)^{-1}$ for $\pm z>0$ and $w_0'(z)\le C\beta\epsilon'(1+\epsilon'^2z^2)^{-1}$. Let $y=z+tw_0(z)$. For $z>0$ the numbers $w(t,y)=w_0(z)$ and $w^{\mathrm R}(w_0(z)+z/t)$ are both between $w_0(z)$ and $w_+$. So the difference is at most $C\beta(1+\epsilon'|z|)^{-1}$, and for $z<0$ it is the same. It is also at most $|z|/t$. We have $\dd y=(1+tw_0'(z))\dd z$. For $t\le1/(\beta\epsilon')$ the factor $1+tw_0'$ is bounded, and the integral of the square is at most $C\beta^2/\epsilon'$. For $t\ge1/(\beta\epsilon')$ let $Z=(\beta t/\epsilon')^{1/2}$. The integral is at most
\[
\frac{C\beta^2}{\epsilon'}+C\int_{\{|z|\le Z\}}\frac{z^2}{t^2}\cdot\frac{t\,\beta\epsilon'}{1+\epsilon'^2z^2}\dd z+C\int_{\{|z|\ge Z\}}\frac{\beta^2}{\epsilon'^2z^2}\cdot\frac{t\,\beta}{\epsilon'z^2}\dd z\le\frac{C\beta^2}{\epsilon'}+\frac{C\,\beta^{3/2}}{\epsilon'^{3/2}\,t^{1/2}}\le\frac{C\beta^2}{\epsilon'}=\frac{C\beta}\epsilon . \qedhere
\]
\end{proof}

\subsection{The datum}\label{e:sec:Adatum}
Let $x_0=t_0u^{\mathrm R}(0)$, let $y(t,x)$ be the mass coordinate of the gas as in \eqref{e:eq:ycoord} with $y(t_0,x_0)=0$, $\bar M$ the function \eqref{e:eq:Mbar} and $\mathcal E(t)=\iint\bar\theta\,\mathsf h[f|\bar M]\dd v\dd x$.
\begin{lemma}\label{e:lem:Astart}
If $H(f_0|M^{\mathrm R}(\cdot/t_0,\cdot))\le h$, then $\mathcal E(t_0)\le C(K_2)\,(h+\epsilon^{-1})$. This holds for all $t_0\ge0$.
\end{lemma}
\begin{proof}
This is the proof of Lemma~\ref{lem:Cstart} with the following changes. We use the notation there. The function $\varsigma_1$ is bounded, and it is zero for $|z|\ge C(t_0+h+1)$. For $t_0\ge h+1$ we have $\int\varsigma_1^2\dd x\le Ch$ by \eqref{eq:Cvar}, and for $t_0<h+1$ the integral is at most $C(h+1)$. (For $t_0=0$ we have $z'\ge0$ for $x>0$ and $z'\le0$ for $x<0$. If the gas has a vacuum beside the point $x=0$, then $z'=0$ on an interval. We give the jump at $z'=0$ one of its two states. So $\varsigma_1$ is zero except on this interval. There the density is zero, and so its length is at most $Ch$.) The integral of $\varsigma_2^2=\mathsf l(t_0,z')^2$ is at most $C(h+\epsilon^{-1})$, by Lemma~\ref{e:lem:Afan} in place of Lemma~\ref{lem:Cfan}. So \eqref{e:eq:Cthree} gives the claim.
\end{proof}

\subsection{Admissible references}\label{e:sec:Abal}
We want to use other references too. Let $\mathsf K$ be a compact set of states with positive densities and temperatures, let $\varpi\in(0,1]$, and let $C_*$ and $C_{*,l}$, $l\ge1$, be positive numbers. We call all this together \emph{the list}. Let $\delta_1>0$. An \emph{admissible reference} with the slope $\epsilon\in(0,1]$ on a time interval $[0,T_{\mathrm r})$, $T_{\mathrm r}\le\infty$, is a smooth function $(\bar\tau,\bar u,\bar\theta)(t,y)$ with values in $\mathsf K$ and with a constant entropy $\bar s$ that satisfies \eqref{e:eq:Euler} with some function $\mathsf r_0$ and has the following properties, with $\mathsf a=\partial_y\bar u$ and $\mathsf r$ as above:
\begin{itemize}
\item[(a)] $0\le\mathsf a\le C_*A(t)$, $|\partial_y\bar\tau|+|\partial_y\bar\theta|+|\mathsf r_0|\le C_*\mathsf a$, and $\int\mathsf a^l\dd y\le C_{*,l}\,A(t)^{l-1}$ for all $l\ge1$.
\item[(b)] $\sup_y\mathsf r+\int\mathsf r\dd y\le C_*$, and one of the following two conditions holds.
\begin{itemize}
\item[(H1)] $\mathsf r\le C_*\,\epsilon\,\mathsf a$, $\sup_y\mathsf r\le C_*A^{3/2}$ and $\norm{\mathsf r}_{L^2}\le C_*A^{5/4}$ at each time.
\item[(H2)] $\mathsf r^2\le C_*\,\epsilon^3\,\mathsf a$, $T_{\mathrm r}\le\epsilon^{-2}$, and $\int_0^{T_{\mathrm r}}(\sup_y\mathsf r+\norm{\mathsf r}_{L^2})\dd t\le C_*\,\epsilon^{\varpi/2}$.
\end{itemize}
\item[(c)] $\int_0^{T_{\mathrm r}}\norm{\mathsf r_0}_{L^2}\dd t\le C_*\,\epsilon^{-1/2}$ and $\int_0^{T_{\mathrm r}}\sup_y|\mathsf r_0|\dd t\le\delta_1$.
\end{itemize}
By Lemma~\ref{e:lem:Awave} there is a list that depends only on $\mathsf K_0$ such that the smooth wave of Section~\ref{e:sec:Awave} is an admissible reference with (H1) and $T_{\mathrm r}=\infty$, for every $\delta_1>0$, if $K_2$ is large, depending on $\delta_1$ and $\mathsf K_0$.
\begin{lemma}\label{e:lem:Aflow}
For every expanding flow there is a list with $\varpi=\frac14$ such that for all $\epsilon\in(0,1]$ the flow in the units of the mean free path $\epsilon$ and in the mass coordinate, that is $(\bar\tau,\bar u,\bar\theta)(\epsilon t,\epsilon y)$ with the functions in Lemma~\ref{e:lem:Xflow}, is an admissible reference with (H2), $T_{\mathrm r}=\epsilon^{-2}$ and $\mathsf r_0=0$.
\end{lemma}
\begin{proof}
Let $s=\epsilon t$, and let $\mathsf a_0(s,y)$ and $\mathsf d_0(s,y)$ be the derivative $\partial_y\bar u$ and the function that is called $\mathsf d$ in Lemma~\ref{e:lem:Xflow}(ii), in the original units. So $\mathsf a(t,y)=\epsilon\,\mathsf a_0(\epsilon t,\epsilon y)$ and $\mathsf r(t,y)=\epsilon^2\,\mathsf d_0(\epsilon t,\epsilon y)$. We have $\mathsf a_0\le C(1+s)^{-1}$ and $\epsilon(1+\epsilon t)^{-1}\le A(t)$. So (a) follows from Lemma~\ref{e:lem:Xflow}(i), and the first bound in (b) from (ii).

\emph{The inequality $\mathsf d_0^2\le C\mathsf a_0$.} Let $r_\pm=u\pm3c$ be the Riemann invariants. We have $\mathsf a_0=\frac12(\partial_yr_++\partial_yr_-)$, both terms are not negative, and $\mathsf d_0\le C(\mathsf a_0^2+|\partial_y^2r_+|+|\partial_y^2r_-|)$. A function $g\ge0$ with a bounded second derivative satisfies $g'^2\le2g\sup|g''|$. So it is enough that the third derivatives of $r_\pm$ in $y$ are bounded, uniformly in $s$. On bounded time intervals this is clear. For $s\ge T_3$, with the time $T_3$ of Section~\ref{e:sec:wave}, $r_\pm$ are smooth functions of solutions $w$ of $\partial_sw+w\,\partial_yw=0$. Let $g\ge0$ be the slope of $w$ at the time $T_3$ and $s'=s-T_3$. Along the characteristics
\[
\partial_yw=\frac g{1+s'g},\qquad\partial_y^2w=\frac{g'}{(1+s'g)^3},\qquad\partial_y^3w=\frac{g''}{(1+s'g)^4}-\frac{3\,s'g'^2}{(1+s'g)^5} .
\]
Since $g'^2\le Cg$, all three are bounded.

\emph{The integrals in} (H2). By Lemma~\ref{e:lem:Xflow}(ii) with $k=8$ the supremum of $\mathsf d_0(s,\cdot)$ is at most $C(1+s)^{-1/2}$ and its norm in $L^2$ at most $C(1+s)^{-\frac14-\frac7{16}}$. So
\[
\int_0^{\epsilon^{-2}}\!\bigl(\sup_y\mathsf r+\norm{\mathsf r}_{L^2}\bigr)\dd t=\int_0^{1/\epsilon}\bigl(\epsilon\,\sup_y\mathsf d_0+\epsilon^{1/2}\norm{\mathsf d_0}_{L^2}\bigr)\dd s\le C\,\bigl(\epsilon^{1/2}+\epsilon^{1/2-5/16}\bigr)\le C\,\epsilon^{1/8}. \qedhere
\]
\end{proof}
For a solution $f$ on $[t_0,T)$ and an admissible reference let $y(t,x)$ be a function with $\partial_xy=\rho$ and $\partial_ty=-\rho u$. The additive constant is arbitrary. Let $\bar M$ and $\mathcal E(t)$ be defined with it as in Section~\ref{e:sec:Adatum}. \emph{In the next proposition no bound for the norm occurs.}
\begin{proposition}\label{e:prop:Abalance}
There is $\delta_1>0$, depending only on the list, and for every $C_0\ge1$ there are $\epsilon_1\in(0,1]$ and $C$, depending only on $C_0$ and on the list, with the following property. Let $(\bar\tau,\bar u,\bar\theta)$ be an admissible reference with this $\delta_1$ and with a slope $\epsilon\le\epsilon_1$ on $[0,T_{\mathrm r})$, let $0\le t_0<T\le T_{\mathrm r}$, and let $f$ be a solution on $[t_0,T)$ that is bounded in $\norm\cdot_p$ on compact subintervals for some $p>6$. Suppose that $\mathcal E(t_0)\le h_0$ and $\epsilon h_0\le C_0$. Then there is a measurable function $\mathsf d(t)\in[0,\infty]$ such that the first of the following inequalities holds for $t_0\le t<T$ and the second one for almost all of these $t$:
\begin{equation}\label{e:eq:Abalance}
\mathcal E(t)+\int_{t_0}^t\mathsf d(s)\dd s\le C\,(h_0+\epsilon^{-1}),\qquad\int\mathfrak D(t,x)\dd x\le2\,\mathsf d(t)+C\,A(t).
\end{equation}
If $\mathsf r_0=0$, then $C(h_0+1)$ can take the place of $C(h_0+\epsilon^{-1})$.
\end{proposition}
The gas follows the wave, and so it produces entropy at the rate $CA(t)$. The integral of this is not bounded, but it does not appear in the first inequality. We prove the proposition in Section~\ref{e:sec:Bal}.

\section{The entropy stays bounded}\label{e:sec:Bal}
In this section we prove Proposition~\ref{e:prop:Abalance}. \emph{No bound for the norm is used,} except that some norm is finite on compact time intervals, so that all integrals converge. Constants $C\ge1$ and $c>0$ depend only on $\mathsf K$, on $\varpi$ and on the constants in the bounds for the reference, unless another dependence is shown. \emph{They do not depend on $C_0$.} Only the numbers $K_1$, $C_5$ and $\epsilon_1$, which are chosen at the end, do.

\subsection{What we use about the reference}\label{e:sec:Bref}
Let $\mathsf r_*=\mathsf r+\mathsf a\,A$. In addition to the property (a) of an admissible reference in Section~\ref{e:sec:Abal} we use that $\sup_y\mathsf r+\int\mathsf r\dd y\le C$ and that one of the following two conditions holds:
\begin{equation}\label{e:eq:Bref}
\begin{aligned}
\text{(H1)}\quad&\mathsf r\le C\,\epsilon\,\mathsf a,\qquad\sup_y\mathsf r\le C A^{3/2},\qquad\norm{\mathsf r}_{L^2}\le C A^{5/4},\\
\text{(H2)}\quad&\mathsf r^2\le C\,\epsilon^3\,\mathsf a,\qquad T_{\mathrm r}\le\epsilon^{-2},\qquad\int_0^{T_{\mathrm r}}\bigl(\sup_y\mathsf r+\norm{\mathsf r}_{L^2}\bigr)\dd t\le C\,\epsilon^{\varpi/2} .
\end{aligned}
\end{equation}
These conditions belong to the definition of an admissible reference in Section~\ref{e:sec:Abal}, and we repeat them here, because we use them often. The first one holds for the smooth wave and the second one for expanding flows. For $\mathsf r_0$ we use $|\mathsf r_0|\le C\mathsf a$, $\int\norm{\mathsf r_0}_{L^2}\dd t\le C\epsilon^{-1/2}$ and
\begin{equation}\label{e:eq:Brzero}
\int_0^{T_{\mathrm r}}\sup_y|\mathsf r_0|\dd t\le\delta_1
\end{equation}
with a small number $\delta_1$ that depends on the same numbers as the constants $C$, and so not on $C_0$. (This is important, because $C_0$ may depend on the distance of the two waves at the time zero, and this distance makes the integral small.) Let $b\in(0,\frac1{400}]$ be so small that $100\,b\le\varpi$, and let
\begin{equation}\label{e:eq:BR}
R(t)=A(t)^{-b},\qquad\mathsf b(t)=\sup_y\frac{\mathsf r^2}{\mathsf a}\le\begin{cases}C\,\epsilon\,A^{3/2}&\text{for (H1)},\\C\,\epsilon^3&\text{for (H2)}.\end{cases}
\end{equation}
We suppose that $\epsilon\le\epsilon_1$ with a small number $\epsilon_1$, and so $A$ is small and $R$ is large at all times. For (H2) we have $A\ge\epsilon^2$ and $R\le\epsilon^{-2b}$. In both cases
\begin{equation}\label{e:eq:Btime}
\int_0^{T_{\mathrm r}}\bigl(A^{5/4}+R^6\sup_y\mathsf r_*+R^6\norm{\mathsf r_*}_{L^2}\bigr)\dd t\le C\,\epsilon^{c}.
\end{equation}
(Where $\mathsf a=0$ we have $\mathsf r=0$ too, and the quotient is meant to be zero.) By $\mathsf N$ we denote numbers that are at most $C_NR^{-N}$ for every $N$, as the errors in Section~\ref{e:sec:Aprod}. They may be different at each place, and a power of $R$ times $\mathsf N$ is a number of this kind too. If we take $N$ large, depending on $b$, and $\epsilon_1$ small, all of them are at most $A(t)^3$. Let $f$ be the solution, $\mathsf e(t,x)=\int\mathsf h[f|\bar M]\dd v$, and let $\rho$, $r_b$, $U_b$, $\theta_b=r_b^2$ and $g$ be as in Section~\ref{e:sec:Abulk}, so that $\mathfrak D=\rho^2r_b\,\mathfrak D(g)$. We often use
\begin{equation}\label{e:eq:Bent}
\rho\,(1+\theta)+\rho\,|u-\bar u|\le C\,(1+\mathsf e),\qquad r_b\le C\,\theta^{1/2},\qquad\int\ang v^2|f-\bar M|\dd v\le C\,\mathsf e^{1/2}\quad\text{if }\mathsf e\le1 .
\end{equation}
The first inequality follows from $rs\le(r\log r-r+1)+e^s-1$ with $r=f/\bar M$ and a small multiple of $1+|v|^2$ for $s$, the second one from Chebyshev's inequality, and the third one is proved as the first claim in \eqref{eq:Fe}. That proof uses only $\mathsf e\le1$ and no bound for the norm.

\emph{The correction.} Let $\vartheta_0:[0,\infty)\to[0,1]$ be smooth, equal to one on $[0,1]$ and zero on $[2,\infty)$, and let $\varphi$ be the function \eqref{e:eq:phi} with $\vartheta_0(|v|/(\delta_2R(t)))\,\chi_i(v)$ in place of $\chi_i(v)$, where $\delta_2\in(0,1)$ is a small constant. So $|\tilde c|\le2\delta_2R$ where $\varphi\ne0$. The formulas \eqref{e:eq:Lphi} and \eqref{e:eq:cancel} hold for this cut-off with constants that depend on $\delta_2$. By Lemma~\ref{e:lem:Linv} with $m=3$
\begin{equation}\label{e:eq:Bphi}
|\varphi|+|\nabla_v\varphi|+|\nabla_v^2\varphi|\le C\,\mathsf a\ang v_R^3,\qquad|\partial_y\varphi|\le C\,\mathsf r\ang v_R^3,\qquad|\nabla_v\partial_y\varphi|\le C\,\mathsf r\,R^4,\qquad|\partial_t\varphi|\le C\,\mathsf r_*\ang v_R^3 .
\end{equation}
The function $R$ is Lipschitz continuous, its derivative is at most $CAR$, and this gives the part $\mathsf aA$ of $\mathsf r_*$. (In the third inequality there is one more factor $R$, because $\tilde c$ contains $\bar\theta^{-1/2}$, and the lemma bounds $v\cdot\nabla\chi_i$ but not its derivatives.) A linear function of $v$ is a collision invariant, and so
\begin{equation}\label{e:eq:BDelta}
|\Delta\varphi|\le C\,\mathsf a\,R^3\min\{1,|v-w|^2\} .
\end{equation}
Let $\mathcal C(t)=\iint f\varphi\dd v\dd x$. As for \eqref{eq:balance} we have in the sense of integrals over time intervals
\begin{equation}\label{e:eq:Bbal}
\frac{\mathrm d}{\mathrm dt}(\mathcal E-\mathcal C)\le\int\mathsf T\dd x,\qquad\mathsf T=\mathsf I-\int Q(f,f)\,\varphi\dd v-\int f\bigl(\partial_t\varphi+\rho\,(v_1-u)\,\partial_y\varphi\bigr)\dd v ,
\end{equation}
with $\mathsf I$ as in \eqref{e:eq:identity}. We look for an upper bound for $\mathsf T$ at each point $(t,x)$.

\subsection{The pressure}\label{e:sec:Bpress}
In \eqref{e:eq:identity} we put the pressure and the stress together again. Let $s_f$ be the entropy \eqref{e:eq:sf} of the gas per mass, $p_*=\rho^{5/3}e^{2s_f/3}$ and $\Psi(z)=z-1-\log z\ge0$. By \eqref{e:eq:Ppos}, see also the last formula in the proof of Lemma~\ref{lem:identity}, and since $\frac23(s_f-\bar s)=\log\frac{p_*}{\bar p}+\frac53\log\frac{\bar\rho}\rho$ we have $\mathsf a\mathsf P+\rho\mathsf a\sigma=\mathsf a\mathsf Z$ with
\begin{equation}\label{e:eq:BZ}
\mathsf Z=\rho\,\Bigl(P-\bar p-\tfrac23\bar p\,(s_f-\bar s)+\tfrac53\bar p\,\Bigl(\frac{\bar\rho}\rho-1\Bigr)\Bigr)=\rho\,(P-p_*)+\rho\,\bar p\,\Bigl(\Psi\Bigl(\frac{p_*}{\bar p}\Bigr)+\frac53\Psi\Bigl(\frac{\bar\rho}\rho\Bigr)\Bigr).
\end{equation}
\emph{So the only danger is a gas whose pressure $P\ge0$ in the direction of $x$ is smaller than the pressure $p_*$ that belongs to its entropy.} In particular $\mathsf Z\ge-\rho\,\bar p\log^+(e\,p_*/\bar p)$.
\begin{lemma}\label{e:lem:Bpress}
\textup{(i)} We have $p_*\le C\rho\,r_b^{3/2}\theta^{1/4}$. If $\mathfrak D(g)\ge R^{-16}$, then
\[
-\mathsf a\,\mathsf Z\le A^{1/4}\,\mathfrak D+C A^{3/2}\,\mathsf e .
\]
\textup{(ii)} Let $\mathfrak D(g)\le R^{-16}$, let $\theta_M$ be the temperature of the Maxwellian in Lemma~\ref{e:lem:Anear}, and $p_b=\rho\,r_b^2\,\theta_M$. Then
\[
\mathsf Z\ge\rho\,\bar p\,\Bigl(\Psi\Bigl(\frac{p_b}{\bar p}\Bigr)+\frac53\Psi\Bigl(\frac{\bar\rho}\rho\Bigr)\Bigr)+\rho\,\sigma_b-C\rho\,(1+\rho\,r_b^2)\,(\mathfrak D(g)+\mathsf N),
\]
where $\sigma_b$ is the integral of $(c_1^2-\frac13|c|^2)f$ over $\mathsf B_0=\{|v-U_b|\le Rr_b\}$, and $c$ is the difference of $v$ and the mean velocity of that Maxwellian, in the units of $f$. We have $|\sigma_b|\le C\rho\,r_b^2(\mathfrak D(g)^{1/2}+\mathsf N)$.
\end{lemma}
\begin{proof}
(i) Let $\alpha\rho$ with $\alpha\ge\frac34$ be the mass in the ball with the center $U_b$ and the radius $r_b$. Among all functions with this mass on the ball the constant has the largest entropy, and for the rest we use that $\int|v-U|^2f\dd v=3\rho\theta$. So
\[
-\frac1\rho\int f\log f\dd v\le\log\frac1\rho+3\alpha\log r_b+\tfrac32(1-\alpha)\log\theta+C\le\log\frac1\rho+\tfrac94\log r_b+\tfrac38\log\theta+C ,
\]
because $\log(r_b\,\theta^{-1/2})\le C$. This is the bound for $s_f$, and it gives the one for $p_*$. Since $r_b\le C\theta^{1/2}$, also $p_*\le C\rho\,r_b\,\theta^{1/2}$.

Let $\mathfrak D(g)\ge R^{-16}$, that is, $\rho^2r_b\le R^{16}\mathfrak D$. If $\theta\ge c'/A$ for a constant $c'$, then $1\le C\mathsf e$, for small $\rho$ by Jensen's inequality and else because $\rho\theta$ is large. So $\rho\log\theta\le CA^{1/2}\rho\theta\le CA^{1/2}\mathsf e$ by \eqref{e:eq:Bent}. Let first $\rho\,r_b\ge A^{1/2}$. Then
\[
-\mathsf a\,\mathsf Z\le CA\rho\,\bigl(\log^+(C\rho\,r_b)+\log^+\theta\bigr),\qquad\log^+(C\rho\,r_b)\le C\rho\,r_b .
\]
The first term is at most $CA\rho^2r_b\le CAR^{16}\mathfrak D$. For $\theta\le1/A$ the second one is at most $CA\log\frac1A\cdot A^{-1/2}\rho^2r_b$, and for $\theta\ge1/A$ at most $CA^{3/2}\mathsf e$. Now let $\rho\,r_b\le A^{1/2}$. Then $p_*\le CA^{1/2}\theta^{1/2}$. If $\theta\le c'/A$ with a small $c'$, then $p_*\le\bar p/e$ and $\mathsf Z\ge0$. If $\theta\ge c'/A$, then $-\mathsf a\mathsf Z\le CA\rho\log^+(C\theta)\le CA^{3/2}\mathsf e$.

(ii) We use the units of $g$ and write $\mathsf t=\mathfrak D(g)+\mathsf N$, and $M$ for the Maxwellian in Lemma~\ref{e:lem:Anear}, with the mean velocity $U_M$. By Lemma~\ref{e:lem:Atail} and \eqref{e:eq:Aorth} its density differs from one at most by $C\mathsf t$, and so does $U_M$ from the mean velocity of $g$. For $|v|\le R$ we have $g\log g=M\log M+(g-M)(\log M+1)+\mathsf h[g|M]$. By \eqref{e:eq:Aorth} the second term contributes nothing to the integral over $\{|v|\le R\}$, and the third one is not negative. For $|v|\ge R$ we have $-g\log g\le|v|\,g$ where $g\ge e^{-|v|}$, and $-g\log g\le|v|\,e^{-|v|}$ where $g<e^{-|v|}$. So by Lemma~\ref{e:lem:Atail} the integral of $-g\log g$ over $\{|v|\ge R\}$ is at most $C\,\mathfrak D(g)+\mathsf N$. Hence $-\int g\log g\le-\int M\log M+C\mathsf t$, that is, $s_f\le s_b+C\mathsf t$, where $s_b=\log\frac1\rho+\frac32\log(r_b^2\theta_M)$. This is the entropy per mass of a Maxwellian with the density $\rho$ and the pressure $p_b$. In the same way the pressure $P$ is at least the integral over $\mathsf B_0$, and by \eqref{e:eq:Aorth}
\[
\int_{\mathsf B_0}(v_1-u)^2f\dd v\ge\int_{\mathsf B_0}c_1^2f\dd v-C\rho\,r_b^2\,\mathsf t\ge\sigma_b+p_b-C\rho\,r_b^2\,\mathsf t .
\]
We insert the two inequalities in the first formula in \eqref{e:eq:BZ}. For the entropy $s_b$ and the pressure $p_b$ in place of $s_f$ and $P$ the second formula holds with $P-p_*=0$. The bound for $\sigma_b$ is \eqref{e:eq:Aiv}.
\end{proof}

\subsection{The pointwise bound}\label{e:sec:Bpoint}
Let $\kappa_0\in(0,1]$ be a small constant. We say that the gas is \emph{near} the wave at the point $(t,x)$ if $\mathsf e\le\kappa_0$. Then by \eqref{e:eq:Bent} $\rho$, $r_b$, $U_b$ and $\theta$ are in a compact set of positive densities, radii and temperatures and of velocities. If it is not near, then $1\le C\mathsf e$, and the first inequality in \eqref{e:eq:Bent} has the right side $C\mathsf e$. Let
\[
\mathfrak D^\sharp=\begin{cases}\mathfrak D_\varphi&\text{if }\mathsf e\le\kappa_0\text{ and }\mathfrak D(g)\le R^{-16},\\\mathfrak D&\text{else},\end{cases}
\]
with $\mathfrak D_\varphi$ as in \eqref{e:eq:squareex}. Where $\rho=0$, we set $\rho^2r_b=0$ and $\mathfrak D^\sharp=\mathfrak D=0$. For $g(v)\ge0$ let $\mathsf A_g=\frac1{4\bar\theta}\int|v-w|\,gg_*\,(\Delta\varphi)^2$.
\begin{proposition}\label{e:prop:Bpoint}
If $\epsilon_1$ is small, then at almost every point $\mathsf T\le-c\,\mathfrak D^\sharp+\mathsf E_1+\mathsf E_2+\mathsf E_3$, where
\begin{align*}
\mathsf E_1&=C\bigl(A^{3/2}+R^6\sup_y\mathsf r_*+\sup_y|\mathsf r_0|\bigr)\,\mathsf e,\qquad\mathsf E_2=C\,(A^2+R^8\,\mathsf b)\,\rho^2\,r_b\,\mathbf 1_{\{\mathsf e>\kappa_0\}},\\
\mathsf E_3&=C\Bigl(\bigl(\mathsf a^2R^6+\mathsf r_*+|\mathsf r_0|\bigr)\,\mathsf e^{1/2}+\mathsf a^3R^{12}+\mathsf r_*^2R^6+\mathsf r_*\,\mathsf a\,R^3+A^2(\mathsf a+\mathsf r_*)\Bigr)\mathbf 1_{\{\mathsf e\le\kappa_0\}} .
\end{align*}
Moreover $\mathfrak D\le2\,\mathfrak D^\sharp+C\,\mathsf a^2\,\mathbf 1_{\{\mathsf e\le\kappa_0\}}$.
\end{proposition}
\begin{proof}
For $\rho=0$ we have $\mathsf T=-\frac53\mathsf a\,\bar p\,\bar\rho\le0$. Let $\rho>0$. We write
\[
\mathsf T=-\bar\theta\,\mathfrak D-\mathsf a\,\mathsf Z+\mathsf T_1+\mathsf T_2+\mathsf T_3+\mathsf T_4,
\]
\begin{align*}
\mathsf T_1&=\rho\,\partial_y\bar\theta\int(v_1-u)f\log f\dd v,&\mathsf T_2&=-\int Q(f,f)\,\varphi\dd v,\\
\mathsf T_3&=-\int f\bigl(\partial_t\varphi+\rho\,(v_1-u)\,\partial_y\varphi\bigr)\dd v,&\mathsf T_4&=-\rho\,(u-\bar u)\,\mathsf r_0 .
\end{align*}
By \eqref{e:eq:Bent} $|\mathsf T_4|\le C|\mathsf r_0|\,\mathsf e^{1/2}$ if the gas is near, and $|\mathsf T_4|\le C|\mathsf r_0|\,\mathsf e$ else. By \eqref{e:eq:weak}, the Cauchy--Schwarz inequality and since the logarithmic mean is at most the arithmetic one,
\begin{equation}\label{e:eq:BT2}
|\mathsf T_2|\le\tfrac14\bar\theta\,\mathfrak D+C\int|v-w|\,ff_*\,(\Delta\varphi)^2 .
\end{equation}

\emph{Case 1: $\mathfrak D(g)>R^{-16}$.} So $\rho^2r_b\le R^{16}\mathfrak D$. The pressure is bounded by Lemma~\ref{e:lem:Bpress}(i). By Corollary~\ref{e:cor:Aflux} $|\mathsf T_1|\le CA(1+R^{16})\,\mathfrak D$. The integral of $|v-w|ff_*$ is at most $C\rho^2r_b(1+\mathfrak D(g))$ by Lemma~\ref{e:lem:Atail}. So the last term in \eqref{e:eq:BT2} is at most $CA^2R^{22}\mathfrak D$. In the same way the part of $\mathsf T_3$ with $\partial_y\varphi$ is at most $C\mathsf rR^3\rho^2r_b(1+\mathfrak D(g))\le C\mathsf rR^{19}\mathfrak D$, and $\mathsf rR^{19}\le C\epsilon^{1/2}$ by \eqref{e:eq:BR} and since $\mathsf r\le(\mathsf b\,\mathsf a)^{1/2}$. The part with $\partial_t\varphi$ is at most $C\mathsf r_*R^3\rho$. If the gas is not near, this is at most $C\mathsf r_*R^3\mathsf e$. If it is near, then $\rho\le C\rho^2r_b$, and we get $C\mathsf r_*R^{19}\mathfrak D$. For small $\epsilon_1$ all multiples of $\mathfrak D$ together, without the one in \eqref{e:eq:BT2}, are at most $\frac14\bar\theta\,\mathfrak D$, and $\mathsf T_4$ is contained in $\mathsf E_1+\mathsf E_3$.

\emph{Case 2: $\mathfrak D(g)\le R^{-16}$, and the gas is not near.} Let $\mathsf B_0$ be as in Lemma~\ref{e:lem:Bpress}(ii), $\mathsf t=\mathfrak D(g)+\mathsf N$ and $\delta\in(0,1)$ a small constant.

\emph{The good term.} For $\rho\to0$ the function $\rho\,\Psi(\bar\rho/\rho)$ tends to $\bar\rho$, for $\rho\to\infty$ it grows faster than $\rho$, and $\Psi(z)\ge\frac z2-C$. Moreover $\Psi(z)\to\infty$ for $z\to0$. So for each $\kappa_1>0$ there is $c(\kappa_1)$ such that
\begin{equation}\label{e:eq:Bgood}
\rho\,\bar p\,\Bigl(\Psi\Bigl(\frac{p_b}{\bar p}\Bigr)+\frac53\Psi\Bigl(\frac{\bar\rho}\rho\Bigr)\Bigr)\ge c(\kappa_1)\,(1+\rho+\rho^2r_b^2)\qquad\text{if }|p_b-\bar p|+|\rho-\bar\rho|\ge\kappa_1 .
\end{equation}
We fix a small constant $\kappa_1$. In Case 2a the condition in \eqref{e:eq:Bgood} holds. Since $\mathfrak D(g)^{1/2}+\mathsf N\le2R^{-8}$, Lemma~\ref{e:lem:Bpress}(ii) gives $\mathsf Z\ge c\,(1+\rho+\rho^2r_b^2)$. \emph{So the linear stress, which is of the order $\rho^2r_b^2\,\mathfrak D(g)^{1/2}$, does no harm, also if the gas is dense and hot.} In Case 2b the condition does not hold. Then $\rho$ and $r_b$ are between two positive constants (for example, only the velocity or a few fast particles may be far from the wave), and $-\mathsf a\mathsf Z\le C\mathsf a(\mathfrak D^{1/2}+\mathsf N)\le\delta\,\mathfrak D+C_\delta A^2\mathsf e$.

\emph{The flux} $\mathsf T_1$. In the units of $g$ the constant in the logarithm drops out, and by \eqref{e:eq:Aiii} and \eqref{e:eq:Aiv}
\begin{equation}\label{e:eq:BT1}
|\mathsf T_1|\le C\,\mathsf a\,\rho^2r_b\bigl(\mathfrak D(g)^{1/2}+R^{12}\,\mathfrak D(g)+\mathsf N\bigr)\le(\delta+CAR^{12})\,\mathfrak D+C_\delta\,A^2\rho^2r_b .
\end{equation}

\emph{The collisions} $\mathsf T_2$. By \eqref{e:eq:Ai} the fourth moment of $g$ over $\{|v|\le R\}$ is bounded. By \eqref{e:eq:BDelta} the last term in \eqref{e:eq:BT2} is at most
\begin{equation}\label{e:eq:BT2far}
C\,\mathsf a^2R^6\,\rho^2r_b\iint|v-w|\min\{1,r_b|v-w|\}^4\,gg_*\dd w\dd v\le C\,\mathsf a^2R^6\,\rho^2r_b\,(R\,\min\{1,r_b^4\}+\mathsf t).
\end{equation}
Since $r_b\min\{1,r_b^4\}\le r_b^2$, this is at most $C\mathsf a^2R^7\rho^2r_b^2+CA^2R^6\mathfrak D+A^2\rho^2r_b$. In Case 2a the first term is at most $CAR^7\,\mathsf a\mathsf Z$, and in Case 2b it is at most $CA^2R^7\mathsf e$.

\emph{The derivatives of $\varphi$.} The part of $\mathsf T_3$ with $\partial_t\varphi$ is at most $C\mathsf r_*R^3\rho\le C\mathsf r_*R^3\mathsf e$. In the other part we may subtract from $\partial_y\varphi(v)$ its value at $v=U_b$, because the integral of $(v_1-u)f$ is zero. The difference is at most $C\mathsf rR^4\min\{1,|v-U_b|\}$. So this part is at most
\begin{equation}\label{e:eq:BT3far}
C\,\mathsf r\,R^4\,\rho^2r_b\int|v-u_g|\min\{1,r_b|v|\}\,g\dd v\le C\,\mathsf r\,R^4\,\rho^2r_b\,(\min\{1,r_b\}+\mathsf t),
\end{equation}
where $u_g$ is the mean velocity of $g$. The term with $\mathsf t$ is at most $C\mathsf rR^4\mathfrak D+A^2\rho^2r_b$. In Case 2b the other one is at most $C\mathsf rR^4\mathsf e$. \emph{In Case 2a we use $\mathsf r\le(\mathsf b\,\mathsf a)^{1/2}$ and the good term:}
\[
C\,\mathsf r\,R^4\,\rho^2\,r_b\min\{1,r_b\}\le\delta\,\mathsf a\,\rho^2r_b^2+C_\delta\,\mathsf b\,R^8\,\rho^2\min\{1,r_b^2\}\le C\delta\,\mathsf a\,\mathsf Z+C_\delta\,\mathsf b\,R^8\,\rho^2r_b .
\]
We choose $\delta$ small, depending on $c(\kappa_1)$, and then $\epsilon_1$ small. Then all multiples of $\mathsf a\mathsf Z$ and of $\mathfrak D$ are absorbed, and $\mathsf T\le-c\,\mathfrak D+\mathsf E_1+\mathsf E_2$.

\emph{Case 3: $\mathfrak D(g)\le R^{-16}$, and the gas is near.} Now $\rho$ and $r_b$ are between two constants, and $\mathfrak D$ and $\mathfrak D(g)$ are equivalent. If $\delta_2$ is small, $\varphi=0$ outside of $\mathsf B_0$. Let $M_b$ be the Maxwellian in Lemma~\ref{e:lem:Anear}, in the units of $f$, with the density $\rho_b$, the mean velocity $U'$ and the temperature $\theta'$, and let $G=f-M_b$ and $c=v-U'$. By \eqref{e:eq:Ai} and Lemma~\ref{e:lem:Atail}
\begin{equation}\label{e:eq:BG}
\int_{\mathsf B_0}\ang v^4|G|\dd v\le C\bigl(R^3\,\mathfrak D^{1/2}+\mathsf N\bigr),\qquad\int_{\{|v-U_b|\ge cR\}}\ang v\,(f+|G|)\dd v\le C\,(\mathfrak D+\mathsf N).
\end{equation}
The functions $f$ and $M_b$ have the same moments with $1$, $v$ and $|v|^2$ over $\mathsf B_0$. So by \eqref{e:eq:Bent}
\begin{equation}\label{e:eq:Bpar}
|\rho_b-\bar\rho|+|\rho-\bar\rho|+|U'-\bar ue_1|+|\theta'-\bar\theta|\le C\,(\mathsf e^{1/2}+\mathsf N).
\end{equation}

\emph{The square.} By \eqref{e:eq:squareex}, and since the logarithmic mean is at most the arithmetic one, $-\bar\theta\mathfrak D+2\mathsf T_2\le-\bar\theta\mathfrak D_\varphi+\mathsf A_f$. From $f\le M_b+|G|$ and \eqref{e:eq:BG} we get $\int\ang v\ang v_R^6f\dd v\le C(1+R^6\mathfrak D^{1/2})\le C$, because $\mathfrak D\le CR^{-16}$. So
\begin{equation}\label{e:eq:BDphi}
\mathsf A_f\le C\,\mathsf a^2,\qquad\mathfrak D\le2\,\mathfrak D_\varphi+C\,\mathsf a^2,\qquad\mathfrak D^{1/2}\le C\,(\mathfrak D_\varphi^{1/2}+\mathsf a).
\end{equation}
\emph{Here no power of $R$ appears.} We write
\[
\mathsf T=\bigl(-\bar\theta\,\mathfrak D+2\mathsf T_2\bigr)+\bigl(-\mathsf T_2-\mathsf a\,\mathsf Z+\mathsf T_1\bigr)+\mathsf T_3+\mathsf T_4 ,
\]
and by \eqref{e:eq:cancel} the integral of $\bar M(\partial_t\varphi+\bar\rho\,\bar c_1\partial_y\varphi)$ is $\mathsf A_{\bar M}+O((\mathsf a+\mathsf r)\,\mathsf N)$. Hence
\begin{equation}\label{e:eq:BT}
\mathsf T\le-\bar\theta\,\mathfrak D_\varphi+\mathsf R_1+\bigl(-\mathsf T_2-\mathsf a\,\mathsf Z+\mathsf T_1\bigr)+\mathsf T_4+C\,(\mathsf a+\mathsf r)\,\mathsf N,
\end{equation}
where $\mathsf R_1$ is as in \eqref{eq:balance}, that is, it consists of $\mathsf A_f-\mathsf A_{\bar M}$ and of the difference of the integrals with $f$ and with $\bar M$ of the derivatives of $\varphi$.

\emph{The linear errors.} We have $f-\bar M=(M_b-\bar M)+G$, and so by \eqref{e:eq:BG} and \eqref{e:eq:Bpar}
\[
|\mathsf R_1|\le C\,\mathsf a^2\bigl(\mathsf e^{1/2}+R^6\,\mathfrak D^{1/2}+\mathsf N\bigr)+C\,\mathsf r_*\bigl(\mathsf e^{1/2}+R^3\,\mathfrak D^{1/2}+\mathsf N\bigr).
\]
For the terms with $\mathfrak D^{1/2}$ we use \eqref{e:eq:BDphi} and $2rs\le\kappa r^2+\kappa^{-1}s^2$. They are at most $\kappa\,\mathfrak D_\varphi+C_\kappa(\mathsf a^4R^{12}+\mathsf r_*^2R^6)+C(\mathsf a^3R^6+\mathsf r_*\mathsf aR^3)$. The first term is absorbed at the end, and the other ones are contained in $\mathsf E_3$.

\emph{The quadratic errors.} By Lemma~\ref{e:lem:Bpress}(ii) $-\mathsf a\mathsf Z\le-\rho\,\mathsf a\,\sigma_b+C\mathsf a(\mathfrak D+\mathsf N)$, and by \eqref{e:eq:Aiii}
\[
\mathsf T_1=-\frac{\rho\,\partial_y\bar\theta}{\theta'}\,\mathsf q_b+O\bigl(\mathsf a\,(R^{12}\,\mathfrak D+\mathsf N)\bigr),\qquad\mathsf q_b=\int_{\mathsf B_0}\tfrac12c_1|c|^2f\dd v .
\]
Since $Q(M_b,M_b)=0$, we have
\[
-\mathsf T_2=2\int Q(\bar M,G)\,\varphi\dd v+2\int Q(M_b-\bar M,G)\,\varphi\dd v+\int Q(G,G)\,\varphi\dd v .
\]
The first integral is $-\int G\,\mathcal L_{\bar M}\varphi\dd v$. By \eqref{e:eq:Lphi} $-\mathcal L_{\bar M}\varphi$ is equal to $\mathsf b_1$ for $|v-U_b|\le cR$ up to $C\mathsf a\ang v^4e^{-cR^2}$, where $\mathsf b_1$ is the function that is called $\mathsf b$ there, and for all other $v$ it is at most $C\mathsf a\ang vR^3$. In $\mathsf B_0$ we have $|\mathsf b_1|\le C\mathsf a\ang vR^2$ for these other $v$. So with \eqref{e:eq:BG} the integral is $\int_{\mathsf B_0}G\,\mathsf b_1\dd v+O(\mathsf a(R^3\mathfrak D+\mathsf N))$. The function $G$ is orthogonal to $1$, $v$ and $|v|^2$ on $\mathsf B_0$, and the integrals of $M_b\,(c_1^2-\frac13|c|^2)$, $M_bc_1|c|^2$ and $M_bc_1c_i$, $i\ge2$, over $\mathsf B_0$ are at most $\mathsf N$. (They need not be zero, because the center of $\mathsf B_0$ is $U_b$ and not $U'$.) As in the proof of Proposition~\ref{prop:entropy} this gives
\[
\int_{\mathsf B_0}G\,\mathsf b_1\dd v=\bar\rho\,\mathsf a\,\sigma_b+\frac{\bar\rho\,\partial_y\bar\theta}{\bar\theta}\bigl(\mathsf q_b+(U'_1-\bar u)\,\sigma_b+U'_2\Pi_2+U'_3\Pi_3\bigr)+O(\mathsf a\,\mathsf N),\quad\Pi_i=\int_{\mathsf B_0}\!c_1c_if\dd v\ (i\ge2).
\]
\emph{So the terms $\rho\,\mathsf a\,\sigma_b$ and $\rho\,\partial_y\bar\theta\,\mathsf q_b/\theta'$ cancel up to the differences of the parameters.} By \eqref{e:eq:Aiv}, which holds with the same proof for $c_1c_i$ too, $|\sigma_b|+|\mathsf q_b|+|\Pi_i|\le C(\mathfrak D^{1/2}+\mathsf N)$. The second and the third integral in $-\mathsf T_2$ are by \eqref{e:eq:BG} and \eqref{e:eq:Bpar} at most $C\mathsf a(\mathsf e^{1/2}+\mathsf N)(R^3\mathfrak D^{1/2}+\mathsf N)$ and $C\mathsf a(R^3\mathfrak D^{1/2}+\mathsf N)^2$. Altogether
\begin{align*}
\bigl|{-\mathsf T_2}+\mathsf T_1-\rho\,\mathsf a\,\sigma_b\bigr|&\le C\,\mathsf a\,\mathsf e^{1/2}R^3\,\mathfrak D^{1/2}+C\,\mathsf a\,R^{12}\,\mathfrak D+C\,\mathsf a\,\mathsf N\\
&\le(\kappa+C\mathsf aR^{12})\,\mathfrak D_\varphi+C_\kappa\,\mathsf a^2R^6\,\mathsf e+C\,\mathsf a^2R^3\,\mathsf e^{1/2}+C\,\mathsf a^3R^{12}+C\,\mathsf a\,\mathsf N .
\end{align*}
We insert this in \eqref{e:eq:BT}, take $\kappa$ small and use $\mathsf e\le\mathsf e^{1/2}$ and $\mathsf N\le A^2$. This proves the bound for $\mathsf T$. The last claim is \eqref{e:eq:BDphi} in Case 3 and trivial else.
\end{proof}
\emph{Why no norm is needed.} In Case 1 the collisions pay for everything, because every error is at most a small multiple of the number of collisions $\rho^2r_b(1+\mathfrak D(g))$ or belongs to a gas with a large energy. In Case 2 the gas is near \emph{some} Maxwellian, and the good term $\mathsf a\mathsf Z$ of the wave pays for the pressure and for the correction. For a very dense and cold gas the heat flux and the derivatives of the correction are left. This is $\mathsf E_2$.

\subsection{Proof of Proposition \ref{e:prop:Abalance}}\label{e:sec:Bproof}
Let $t_0\le t<T$. Let $E=1+\sup_{[t_0,t]}\mathcal E$ and $\mathsf d(s)=\int\mathfrak D^\sharp(s,x)\dd x$, and let $\mathsf d_t$ be the integral of $\mathsf d$ over $[t_0,t]$. By the proof of Lemma~\ref{lem:crude} $\mathcal E$ and the integral of $\mathfrak D$ over $[t_0,t]$ and $x$ are finite, with bounds that depend on the norm of the solution on $[t_0,t]$. (There $\mathsf r\le C\mathsf a$ is supposed. The proof uses only that $|\mathsf r_0|\le C\mathsf a$ and that $\mathsf a$ is bounded and integrable in $y$, and this holds here.) We use these bounds only to know that $E$ and $\mathsf d_t$ are finite. (In the set where $\mathfrak D^\sharp=\mathfrak D_\varphi$ we have $\mathfrak D_\varphi\le2\,\mathfrak D+C\,\mathsf a^2$, as in \eqref{e:eq:BDphi}.) Let $K_1\ge1$ be a constant, which we choose below. It may depend on $C_0$. The other constants do not depend on it, and where it enters we write $C(K_1)$. First we suppose that
\begin{equation}\label{e:eq:Bboot}
\epsilon\,E\le K_1 .
\end{equation}
Let $L=\log\frac1\epsilon$. Constants may not depend on $K_1$, unless this is shown.

\emph{The terms $\mathsf E_1$ and $\mathsf E_3$.} Since $\bar\theta\ge c$, the integral of $\mathsf e$ over $x$ is at most $CE$. By \eqref{e:eq:Btime} and \eqref{e:eq:Brzero} the integral of $\mathsf E_1$ over $x$ and $[t_0,t]$ is at most $C(\epsilon^c+\delta_1)E$. Where the gas is near, $\rho\ge c$ and $\dd x\le C\dd y$. So the Cauchy--Schwarz inequality gives at each time
\[
\int\mathsf E_3\dd x\le C\bigl(R^6A^{3/2}+\norm{\mathsf r_*}_{L^2}+\norm{\mathsf r_0}_{L^2}\bigr)E^{1/2}+C\bigl(R^{12}A^2+R^6\norm{\mathsf r_*}_{L^2}^2+R^3\sup_y\mathsf r_*+A^2\bigr).
\]
The norm of $\mathsf r_*$ in $L^2$ is bounded. By \eqref{e:eq:Btime} the integral over $[t_0,t]$ is at most $C\epsilon^c E+C\,\mathsf n_0E^{1/2}$ with $\mathsf n_0=\int\norm{\mathsf r_0}_{L^2}\dd s\le C\epsilon^{-1/2}$.

\emph{Dense gas.} Let $I_0=[0,\epsilon^{-1}]$ and $I_j=[2^{j-1}\epsilon^{-1},2^j\epsilon^{-1}]$ for $j\ge1$, all intersected with $[t_0,t]$. Let $A_j=2^{-j}\epsilon$ and $\Lambda_j=A_j^{-1/8}$. On $I_j$ we have $A_j\le A\le2A_j$, and $|I_j|\le A_j^{-1}$. We use Lemma~\ref{e:lem:Adense} on $I_j$ with $\Lambda_j$ and with $\beta$ and $u_0$ as in the text after it. So the mass of $F$ is at most $CE/L$, and $m_1\le CE$. The dissipation on $I_j$ is at most $2\int_{I_j}\mathsf d+C$, by the last claim of Proposition~\ref{e:prop:Bpoint} and since $\int\mathsf a^2\dd y\le CA$. By \eqref{e:eq:Adlow} the integral of $\rho^2r_b$ over the set of all $(s,x)$ with $s\in I_j$ and $\rho\ge C\Lambda_j$ is at most
\[
C\Bigl(\frac{E^2}{L^2}+\Bigl(1+\frac EL\Bigr)^2\Bigl(1+\int_{I_j}\mathsf d\Bigr)+A_j^{-9/8}E\Bigr).
\]
Where $\rho\le C\Lambda_j$ and the gas is not near, \eqref{e:eq:Bent} gives $\rho^2r_b\le C\Lambda_j\,\rho(1+\theta)\le C\Lambda_j\,\mathsf e$, and the integral of this is at most $CA_j^{-9/8}E$. The numbers
\[
\mathsf m_j=A_j^2+\sup_{I_j}R^8\,\mathsf b\qquad\text{satisfy}\qquad\sum_j\mathsf m_jA_j^{-9/8}\le C\epsilon^{1/2},\qquad\sum_j\mathsf m_j\le C\epsilon^2 .
\]
Indeed, for (H1) $R^8\mathsf b\le C\epsilon A^{3/2-8b}$, and for (H2) $R^8\mathsf b\le C\epsilon^{3-16b}$, while $A_j\ge\frac12\epsilon^2$ and the number of the intervals is at most $C\log\frac1\epsilon$. Moreover the part of the second sum with $\mathsf b$ is at most $C\epsilon^{9/4}$. So with \eqref{e:eq:Bboot}
\begin{align*}
\int_{t_0}^t\!\int\mathsf E_2\dd x\dd s&\le C\Bigl(\frac{(\epsilon E)^2}{L^2}+\epsilon^2+\epsilon^{9/4}E^2\Bigr)(1+\mathsf d_t)+C\epsilon^{1/2}E\\
&\le C(K_1)\,L^{-2}\,(1+\mathsf d_t)+C\epsilon^{1/2}E .
\end{align*}
\emph{This is the place where the logarithm is needed.} The mass of a dense gas is at most $CE/L$, and the slope $\mathsf a$ is so small that $\mathsf aE$ is bounded, but not small.

\emph{The correction.} If the gas is near, then $\int f\varphi\dd v$ is at most $C\mathsf aR\int\ang v^2|f-\bar M|\dd v+\mathsf a\mathsf N\le C\mathsf aR\,\mathsf e^{1/2}+\mathsf a\mathsf N$, because without the cut-off $\int\bar M\varphi\dd v=0$. Else it is at most $C\mathsf aR^3\rho\le CAR^3\mathsf e$. So $|\mathcal C|\le C(RA^{1/2}E^{1/2}+AR^3E+A^2)\le C\epsilon^{1/4}E$ on $[t_0,t]$.

\emph{Conclusion.} We integrate \eqref{e:eq:Bbal}. With $c_3>0$ from Proposition~\ref{e:prop:Bpoint} and for every $t'\in[t_0,t]$
\[
\mathcal E(t')+c_3\,\mathsf d_{t'}\le\mathcal E(t_0)+C\,(\epsilon^c+\delta_1)\,E+C\,\mathsf n_0\,E^{1/2}+C(K_1)\,L^{-2}\,(1+\mathsf d_{t'}) .
\]
Now we choose $\delta_1$ with $C\delta_1\le\frac18$ and then $\epsilon_1$, depending on $K_1$. So
\[
\mathcal E(t')+\tfrac12c_3\,\mathsf d_{t'}\le h_0+1+\tfrac14E+C\,\mathsf n_0E^{1/2}\le h_0+1+\tfrac12E+C\,\mathsf n_0^2 .
\]
We take the supremum over $t'$ and get $E\le C_4(h_0+1+\mathsf n_0^2)$ and the same bound for $\mathsf d_t$. Here $\mathsf n_0^2\le C\epsilon^{-1}$, and $\mathsf n_0=0$ if $\mathsf r_0=0$. Since $\epsilon h_0\le C_0$, this gives $\epsilon E\le C_5$ with a constant $C_5\ge C_0+1$ that does not depend on $K_1$. Let $K_1=4C_5$. \emph{So \eqref{e:eq:Bboot} implies the better inequality $\epsilon E\le\frac14K_1$.} At $t=t_0$ we have $\epsilon E\le C_0+1\le\frac14K_1$. We use \eqref{eq:Ecrude} on compact subintervals of $[t_0,T)$, where its constant may depend on the norm of $f$. It shows that $\mathcal E$ does not jump upwards. So there is no last time at which \eqref{e:eq:Bboot} holds, and it holds for all $t<T$. This proves the first inequality in \eqref{e:eq:Abalance}. The second one is the last claim of Proposition~\ref{e:prop:Bpoint}, since $\int\mathsf a^2\dd x\le CA$ over the set where the gas is near.\hfill\qed

\section{Rarefaction waves of every age, and expanding flows}\label{e:sec:Age}
In this section we prove Theorems~\ref{e:thm:Aage} and~\ref{e:thm:AEuler}. Except in Section~\ref{e:sec:AEuler} the mean free path is one, as in \eqref{eq:Bz}. This is no restriction for Theorem~\ref{e:thm:Aage}, since the jump and the centered wave do not change if $x$ and $t$ are multiplied by the same number.

In the proof of Theorem~\ref{thm:main} the constants of the errors depended on the bound $W$ for the norm, which depends on the entropy. We compensated this by a large $t_0$. The inequalities in Section~\ref{e:sec:Aprod} have constants that do not depend on any norm. So the bound for the entropy comes first, and $W$ is not needed for it. We begin with Theorem~\ref{e:thm:Aage}. Constants $C\ge1$ and $c>0$ depend only on $\mathsf K_0$. \emph{They do not depend on $p$.} (The proofs of \eqref{eq:Cvar}, \eqref{eq:Cthree}, \eqref{eq:Xmass} and Lemma~\ref{lem:Sstart}, which we use below, contain only entropies and not the norm.) Constants $C'$ may depend on the datum and on $p$ too.

\subsection{The norm}\label{e:sec:Anorm}
In Proposition~\ref{e:prop:Cbound} the number $\kappa_1$ depends on $H_1$, and $H_1$ bounds the entropy and also the dissipation. Here the bound for the dissipation will depend on $\kappa_1$. So we need the following form.
\begin{lemma}\label{e:lem:Anorm}
Let $p>6$, let $\mathsf K$ be a compact set of states with positive densities and temperatures, and let $H_e\ge1$. There is $\kappa_1\in(0,1)$, depending only on $p$, $\mathsf K$ and $H_e$, and for every $H_d\ge1$ there are $\delta\in(0,1)$, $T_1\ge1$ and $\Gamma\ge1$, depending only on $p$, $\mathsf K$, $H_e$ and $H_d$, with the following property. Let $0\le t_0<T\le\infty$, let $f$ be a solution on $[t_0,T)$ that is bounded in $\norm\cdot_p$ on compact subintervals, and let $\bar M(t,x,\cdot)$ be Maxwellians with parameters in $\mathsf K$ that depend measurably on $(t,x)$. Suppose that for all $t\in[t_0,T)$ and all intervals $I\subset[t_0,T)$
\[
\iint\mathsf h[f|\bar M](t)\dd v\dd x\le H_e,\qquad\mathsf D(I)\le H_d+\kappa_1|I| .
\]
If $\mathsf D([t_0+kT_1,t_0+(k+2)T_1]\cap[t_0,T))>\delta$ for at most $n$ integers $k\ge0$, then $\norm{f(t)}_p\le\Gamma^{\,n+2}(\norm{f_0}_p+1)$ for $t_0\le t<T$.
\end{lemma}
\begin{proof}
This is the proof of Proposition~\ref{prop:Cbound} with one change. That proof does not use the position of $t_0$, and of $\bar M$ it uses only that the parameters are in $\mathsf K$. The two inequalities in the proof of \eqref{eq:Cstrip} for $K$ and for $\int_IA\dd t$ (where $A$ is the function in \cite{Zhu}) have constants that depend on $\mathsf K$ and $H_e$ only,
\[
K^2\le C(H_e)\,\mathsf D(I)\int_I(1+A)\dd t,\qquad\int_IA\dd t\le C(H_e)\,(1+|I|+K).
\]
For, their proofs use only the mass above a Gaussian, the momentum in a strip and the Cauchy--Schwarz inequality. We insert the second one in the first one. If we keep $\mathsf D(I)$ and do not insert its bound, we get in place of \eqref{eq:Cstrip}
\[
K\le C(H_e)\Bigl(\bigl((1+|I|)\,\mathsf D(I)\bigr)^{1/2}+\mathsf D(I)\Bigr).
\]
\emph{So the constant depends only on $H_e$, but $\mathsf D(I)$ occurs in one more term.} In the same way the numbers $N(\mathcal S)$ and $K(\mathcal S)$ for a strip are at most $C(H_e)(1+|I|+\mathsf D(I))$ and the right side of this inequality. (The function $\omega$ for $|I|\le1$, and so the growth in short times and the contraction, may depend on $H_d$ too. They enter only $\delta$, $T_1$ and $\Gamma$.) So on an interval of the length $T'$ the flux along a path is at least $c\ang{v_1}T'-C(H_e)\bigl(1+(T'H_d)^{1/2}+H_d+\kappa_1^{1/2}T'\bigr)$. First we choose $\kappa_1$, depending on $H_e$, and then $T_1$, depending on $H_d$ too. The rest of the proof is the same.
\end{proof}

\subsection{Proof of Theorem~\ref{e:thm:Aage}}\label{e:sec:Aproof}
Let $\norm{f_0}_p\le P$, $H(f_0|M^{\mathrm R}(\cdot/t_0,\cdot))\le h$ and $h_2=h+1$. We take the smooth wave of Section~\ref{e:sec:Awave} with the slope $\epsilon=c_2/h_2$ as reference, and choose the numbers in the following order. The list for this wave depends only on $\mathsf K_0$. It gives $\delta_1$ in Proposition~\ref{e:prop:Abalance}, and this gives the constant $K_2$. By Lemma~\ref{e:lem:Astart} $\mathcal E(t_0)\le C(h+\epsilon^{-1})$, where $C$ depends on $K_2$ but not on $c_2$. Let $h_0$ be this number. If $c_2\le1$, then $\epsilon h_0\le2C$, and this is $C_0$. It gives $\epsilon_1$, and then we choose $c_2\le\epsilon_1$. Hence \eqref{e:eq:Abalance} holds with $H_2=Ch_2$ on the right side. Constants $C'$ may depend on $p$, $h$ and $P$, but not on $t_0$ and $T$.

\emph{Step 1: the norm.} Let $f$ be a solution on $[t_0,T)$ that is bounded in $\norm\cdot_p$ on compact subintervals. By \eqref{e:eq:Abalance} the first hypothesis of Lemma~\ref{e:lem:Anorm} holds with $H_e=H_2/\min\bar\theta$, and for every interval $I\subset[t_0,T)$ and $\kappa_1\in(0,1)$
\begin{equation}\label{e:eq:ADI}
\mathsf D(I)\le2H_2+C\int_IA\dd t\le2H_2+C(\kappa_1)+\kappa_1|I| ,
\end{equation}
because $A(t)\le\min\{1,1/t\}$. We take the number $\kappa_1$ of Lemma~\ref{e:lem:Anorm}, which depends on $H_e$, and then $H_d=2H_2+C(\kappa_1)$. \emph{There is no circle,} and we get $\delta$, $T_1$ and $\Gamma$.

Let $I=[t_0+kT_1,t_0+(k+2)T_1]\cap[t_0,T)$ with $\mathsf D(I)>\delta$. By \eqref{e:eq:Abalance} $2\int_I\mathsf d+2CT_1\sup_IA>\delta$. So either $\int_I\mathsf d\ge\frac14\delta$, or $A(s)\ge c\,\delta/T_1$ for some $s\in I$, and then $s\le C'$. The number of these $k$ is at most $C'$, since each time belongs to at most three of the intervals. Lemma~\ref{e:lem:Anorm} gives $\norm{f(t)}_p\le\Psi$ on $[t_0,T)$, and $\Psi$ depends only on $p$, $\mathsf K_0$, $P$ and $h$.

\emph{Step 2: existence.} By the local existence in the proof of Proposition~\ref{prop:Cglobal} there is a solution on a short time interval, solutions are unique, and a solution on $[t_0,T)$ with $T<\infty$ and with $\norm{f(t)}_p\le\Psi$ can be continued. So the solution exists for all times $t\ge t_0$, and $\norm{f(t)}_p\le\Psi$. \emph{Here we do not have to suppose a bound and to improve it}, since no bound for the norm enters Proposition~\ref{e:prop:Abalance}.

\emph{Step 3: proof of} \eqref{e:eq:Alinear}. We follow the proof of Proposition~\ref{prop:Xmean}. In this step constants depend only on $\mathsf K_0$. We have $\mathcal E(t)\le Ch_2$ and $\epsilon^{-1}\le Ch_2$. As in \eqref{eq:Xmass} we have for every interval $B$ and $t\ge t_0$
\begin{equation}\label{e:eq:Amass}
\int_B\int\ang v\,|f-\bar M|\dd v\dd x\le C\bigl(h_2+(h_2|B|)^{1/2}\bigr).
\end{equation}
Let $\bar X$ be as in the proof of Lemma~\ref{lem:Cspace}, and $\mathsf Y(t,x)=\bar X(t,y(t,x))-x$. So $|\mathsf Y(t,x)-\mathsf Y(t,x')|\le C(h_2+(h_2|x-x'|)^{1/2})$ and $\mathsf Y(t_0,x_0)=0$. We take the mean over $x'\in B=[x_0,x_0+t+h_2]$. As there, the change of $\mathsf Y(\cdot,x')$ from $t_0$ to $t$ is in the mean at most $Ct|B|^{-1}(h_2|B|)^{1/2}\le C(h_2|B|)^{1/2}$. Since $|x_0|\le Ct$, this gives
\begin{equation}\label{e:eq:AZ}
|\mathsf Y(t,x)|\le C\bigl(h_2\,(t+h_2+|x|)\bigr)^{1/2}.
\end{equation}
Let $\Xi(\eta)=u^{\mathrm R}(0)+\int_0^\eta\tau^{\mathrm R}(\eta')\dd\eta'$ as in Section~\ref{sec:start}. Next we show that for $t\ge t_0$, $t>0$, and $y\in\R$
\begin{equation}\label{e:eq:AXX}
|\bar X(t,y)-t\,\Xi(y/t)|\le C\bigl(h_2\,(t+|y|)\bigr)^{1/2}.
\end{equation}
The derivative of the difference in $y$ is at most $\mathsf l(t,y)$, and by Lemma~\ref{e:lem:Afan} its integral over an interval of the length $|y|$ is at most $C(|y|/\epsilon)^{1/2}$. At $y=0$ the difference is the integral of $\bar u(s,0)-u^{\mathrm R}(0)$ over $[t_0,t]$. By \eqref{e:eq:Aapart} for both waves this function is at most $C\beta(1+\epsilon\beta s)^{-1}$ with the strengths $\beta$, also if there is only one wave. So the integral is at most $C\epsilon^{-1}\log(1+C\epsilon t)\le C(t/\epsilon)^{1/2}$.

Let $\varsigma(x)$ be the distance between the parameters of $\bar M(t,x,\cdot)$ and $M^{\mathrm R}(x/t,\cdot)$, and $y=y(t,x)$. As in Step 4 there $|y|\le C(t+h_2+|x|)$, and
\[
\varsigma(x)\le\mathsf l(t,y)+C\min\Bigl\{1,\Bigl|\Xi\Bigl(\frac yt\Bigr)-\frac xt\Bigr|\Bigr\},\qquad t\,\Bigl|\Xi\Bigl(\frac yt\Bigr)-\frac xt\Bigr|\le C\bigl(h_2\,(t+h_2+|x|)\bigr)^{1/2}.
\]
For $|x|\ge C(t+h_2)$ with a large constant the right side is at most $\frac12|x|$. Then the points $t\,\Xi(y/t)$ and $x$ are on the same side outside of the wave, and the second term in the bound for $\varsigma$ can be left out. So the integral of its square is at most $Ch_2$: for $t\le h_2$ because the length is at most $Ch_2$, and for $t\ge h_2$ because it is at most $C\cdot t\cdot h_2t/t^2$. Let $\rho_*$ be half of the smallest density in $\mathsf K$. The set where $\rho(t,x)<\rho_*$ has at most the measure $C\mathcal E(t)\le Ch_2$, and for the other $x$ we have $\dd x\le\rho_*^{-1}\dd y$. So by Lemma~\ref{e:lem:Afan} the integral of $\mathsf l(t,y(t,x))^2$ over $x$ is at most $Ch_2$ too. Now \eqref{e:eq:Cthree}, which holds for every function $f(v)\ge0$ in place of $f_0$, gives \eqref{e:eq:Alinear}.

\emph{Step 4: convergence.} If $M_-=M_+$, we use \cite[Theorem 1.1]{G2}. Otherwise Theorem~\ref{e:thm:main} with $\Psi$ in place of $P$ and $Ch_2$ in place of $h$ gives a number $t_*$. We use this theorem for the solution from the time $\max\{t_0,t_*\}$ on. So $f(t,x,\cdot)-M^{\mathrm R}(x/t,\cdot)$ tends to zero in $\norm\cdot_p$, uniformly in $x$.\hfill\qed

\subsection{The limit to the equations of Euler}\label{e:sec:AEuler}
\begin{proof}[Proof of Theorem~\ref{e:thm:AEuler}]
Let $\mathsf H=H(f_0|M^{\mathrm E}(0))$. In the units of the mean free path, $\tilde f(t,x,v)=f(\varepsilon t,\varepsilon x,v)$, we have a solution of \eqref{eq:Bz}, and entropies are divided by $\varepsilon$.

\emph{The centered waves.} By Theorem~\ref{e:thm:Aage} with $t_0=0$ the entropy of $\tilde f(t)$ relative to $M^{\mathrm R}(x/t,\cdot)$ is at most $C(\mathsf H/\varepsilon+1)$. We multiply by $\varepsilon$.

\emph{Expanding flows.} Constants $C$ may depend on the flow. The flow at the time zero and the jump differ only on a bounded interval. So by \eqref{e:eq:Cthree} the entropy of $f_0$ relative to the jump is finite, and Theorem~\ref{e:thm:Aage} gives the solution. If the two states at the ends are equal, then the flow is constant, and the entropy relative to it does not increase. Otherwise let $M^{\mathrm R}$ belong to the rarefaction waves that connect them. We write $\varsigma(x)$ for the distance between the parameters of two Maxwellians that we compare, and use \eqref{e:eq:Cthree}.

\emph{Case 1: $\mathsf H\ge\frac12$ or $\varepsilon\ge c_4$ with a small constant $c_4$.} The flow at the time zero and the jump at $x=0$ differ only on a bounded interval. In the original units $\int\varsigma^2\dd x\le C$ for the flow and the centered wave, at the time zero and also at each time $t>0$: for $t\le1$ the two functions differ only on a bounded interval, and for $t\ge1$ we use Lemma~\ref{e:lem:Xflow}(iii). So the first part gives for the entropy relative to the flow the bound $C(\mathsf H+1+\varepsilon)\le C(\mathsf H+\varepsilon)$.

\emph{Case 2: $\mathsf H\le\frac12$ and $\varepsilon\le c_4$.} Now the reference is the flow in the mass coordinate and in the units of the mean free path, from the time zero on. By Lemma~\ref{e:lem:Aflow} this is an admissible reference with the slope $\epsilon=\varepsilon$ on the time interval $[0,\varepsilon^{-2})$ with $\mathsf r_0=0$. Let $h_2=\mathsf H/\varepsilon+1$, so that $\varepsilon h_2\le1$. Let $y(0,0)=0$. As in Lemma~\ref{lem:Sstart} $\mathcal E(0)\le Ch_2$. (The condition there is $\mathsf H+\varepsilon\le1$.) If $c_4$ is small, Proposition~\ref{e:prop:Abalance} with $C_0=C$ gives $\mathcal E(t)\le Ch_2$ for $t<\varepsilon^{-2}$. The function $\mathsf Y$ is defined as the function $\mathsf Z$ in Section~\ref{sec:Sproof}, with the time zero as origin. As for \eqref{e:eq:AZ}, now with $B=[0,t+1/\varepsilon]$, we get $|\mathsf Y(t,x)|\le C(h_2(t+1/\varepsilon+|x|))^{1/2}$. The parameters of the flow have a derivative in $x$ of at most $C(t+1/\varepsilon)^{-1}$, and are constant for $|x|\ge C(t+1/\varepsilon)$ on each side. So $\varsigma\le C(t+1/\varepsilon)^{-1}|\mathsf Y|$, and $\varsigma=0$ for $|x|\ge C(t+1/\varepsilon)$ with a larger constant. Hence $\int\varsigma^2\dd x\le Ch_2$, and the entropy of $\tilde f(t)$ relative to the flow is at most $Ch_2$ for $t<\varepsilon^{-2}$.

For $t\ge\frac12\varepsilon^{-2}$ the flow and the centered wave are so close that $\int\varsigma^2\dd x\le C$: by Lemma~\ref{e:lem:Xflow}(iii) $\varsigma\le C/(\varepsilon t)$, this is zero for $|x|\ge Ct$, and so the integral is at most $C/(\varepsilon^2t)$. So at the time $\frac12\varepsilon^{-2}$ the entropy relative to $M^{\mathrm R}(x/t,\cdot)$ is at most $Ch_2$. By Theorem~\ref{e:thm:Aage}, with this time as $t_0$, it is at most $Ch_2$ for all later times, and so is the entropy relative to the flow. We multiply by $\varepsilon$.
\end{proof}
\begin{corollary}\label{e:cor:Amirror}
\textup{(i)} Let a gas above a mirror flow away from it as in Corollary~\ref{cor:mirror}, with $0<u_+<3c_+$. Then the conclusions of Theorem~\ref{e:thm:Aage} hold for every $t_0\ge0$ and for all $f_0\ge0$ on the half line with a finite norm and a finite entropy relative to the wave, or for $t_0=0$ relative to $M_+$. The same is true for the part of Theorem~\ref{e:thm:AEuler} on the waves $M^{\mathrm R}(x/t,\cdot)$.

\textup{(ii)} In Theorem~\ref{e:thm:AEuler} every solution is bounded in $\norm\cdot_p$, if $\norm{f_0}_p<\infty$, and $\sup_x\norm{f(t,x,\cdot)-M^{\mathrm E}(t,x,\cdot)}_p\to0$ for $t\to\infty$.
\end{corollary}
\begin{proof}
(i) This is the proof of Corollary~\ref{cor:mirror}. For $t_0=0$ the reflected jump goes from the reflection of $M_+$ to $M_+$, and in the solution of the equations of Euler the velocity between the two waves is zero. The second claim follows by the change of units in the proof of Theorem~\ref{e:thm:AEuler}.

(ii) The entropy of $f_0$ relative to the jump is finite, and we use Theorem~\ref{e:thm:Aage} with $t_0=0$. By Lemma~\ref{e:lem:Xflow}(iii) the flow has the same limit as the centered wave. If the two states at the ends are equal, we use \cite[Theorem 1.1]{G2}.
\end{proof}

\section{Contact discontinuities}\label{e:sec:Kontact}
Two equilibria that rarefaction waves connect have the same entropy per mass. In general the solution of the Riemann problem contains a contact discontinuity too. We now show that the limit to the equations of Euler holds for every Riemann problem with velocities in the direction $x$, without shocks and without vacuum, again by the entropy of the data alone.

\subsection{The theorem}\label{e:sec:Ktheorem}
Let $M_-$ and $M_+$ be Maxwellians with mean velocities in the direction $x$. We suppose that the solution of the Riemann problem for the equations of Euler consists, from the left to the right, of a rarefaction wave of the first family, a contact discontinuity and a rarefaction wave of the third family, without vacuum, where each of the three may be missing. Let $M^{\mathrm R}(x/t,v)$ be the Maxwellian with the density, the velocity and the temperature of this solution, and for $t=0$ the jump from $M_-$ to $M_+$ at $x=0$. Let $u_m$ and $p_m$ be the velocity and the pressure between the two rarefaction waves, and let $M_{m-}$ and $M_{m+}$ be the Maxwellians on the two sides of the contact discontinuity, which is at the point $x=u_mt$. For a number $X$ let $M^{\mathrm R}_X(t,x,\cdot)$ be the profile with the contact discontinuity at $X$, which we use only for a comparison: for $x<X$ it is $M^{\mathrm R}(x/t,\cdot)$ if $x<u_mt$ and $M_{m-}$ else, and for $x>X$ it is $M^{\mathrm R}(x/t,\cdot)$ if $x>u_mt$ and $M_{m+}$ else.
\begin{theorem}\label{e:thm:Kontact}
Let $M_-$ and $M_+$ be as above, $p>6$ and $\varepsilon\in(0,1]$, and let $f_0\ge0$ satisfy $\norm{f_0}_p<\infty$ and $H_0=H(f_0|M^{\mathrm R}(0))<\infty$. Then \eqref{eq:Seps} has exactly one solution $f$ for all $t\ge0$ with $f(0)=f_0$. Let $E(t)=H_0+(\varepsilon t)^{1/2}+\varepsilon$. For all $t>0$
\begin{equation}\label{e:eq:Kmain}
H\bigl(f(t)\,|\,M^{\mathrm R}(\cdot/t,\cdot)\bigr)\le C\,\bigl(E(t)+(t\,E(t))^{1/2}\bigr),
\end{equation}
and there is a number $X(t)$ with
\begin{equation}\label{e:eq:Kshift}
H\bigl(f(t)\,|\,M^{\mathrm R}_{X(t)}(t)\bigr)\le C\,E(t),\qquad|X(t)-u_mt|\le C\,\bigl(E(t)+(t\,E(t))^{1/2}\bigr).
\end{equation}
The constant $C$ depends only on a compact set $\mathsf K_0$ of states with positive density and temperature that contains all states in the solution of the Riemann problem.
\end{theorem}
So if $H_0$ tends to zero with $\varepsilon$, no matter how slowly, then the solutions tend to the solution of the Riemann problem, uniformly on bounded time intervals. By \eqref{e:eq:Lmoments} the density, the momentum and the energy converge in $L^1$ on bounded intervals. \emph{No wave has to be weak, and nothing else is supposed about the data,} except that the norm is finite for each $\varepsilon$. The pairs $(M_-,M_+)$ in Theorem~\ref{e:thm:Aage} have equal entropies per mass. Now all pairs with mean velocities in the direction $x$ are allowed whose Riemann problem has no shock and no vacuum, and among the pairs with such velocities they contain an open set.

\emph{The two terms.} The heat conduction spreads the contact discontinuity over an interval of a length of the order $(\varepsilon t)^{1/2}$, and there the entropy per length is of the order one. So one cannot expect that the term $(\varepsilon t)^{1/2}$ can be improved. The second term in \eqref{e:eq:Kmain} comes from the motion of the contact discontinuity with the gas. A disturbance of the velocity of the size $\delta$ on an interval of the length $l\le t$ around it has an entropy of the order $\delta^2l$, and it moves the contact discontinuity by a distance of the order $\delta l$. For $l=t$ this is $(tH_0)^{1/2}$. In \eqref{e:eq:Kshift} this term is not there. For $t\ge\varepsilon$ the rest of the second term is of the order $\varepsilon^{1/4}t^{3/4}$. It comes from our method, which bounds the motion of the contact discontinuity only by the entropy, and we do not claim that it is sharp.

\emph{Long times.} Let $\varepsilon=1$. For every datum with a finite norm and a finite entropy the right side of \eqref{e:eq:Kmain} is at most $C(H_0)\,t^{3/4}$ for $t\ge1$. So as functions of $x/t$ the density, the momentum and the energy of the gas converge to the ones in the solution of the Riemann problem, in $L^1$ on bounded intervals. \emph{In this sense every disturbance is forgotten.} We do not claim more: we have no bound for $\norm{f(t)}_p$ that is uniform in $t$, and no uniform convergence. If there is no contact discontinuity, Theorem~\ref{e:thm:Aage} says more.

\emph{Earlier work.} Huang, Wang and Yang construct solutions near a weak contact discontinuity for all times \cite{HWYc}, and also together with rarefaction waves that may be strong \cite{HWY}. In \cite{HWY} the contact discontinuity is weak if the estimate is to be uniform in time, and Remark 6 there says that on bounded time intervals this is not needed. Huang, Wang, Wang and Yang \cite{HWWY} and Choe, Kang and Kim \cite{ChKK} have shocks too, and there all waves are weak. In these works the data are special and close to a given profile. For the equations of Navier, Stokes and Fourier Vasseur and Wang \cite{VW} proved the limit to a contact discontinuity of any strength with the method of relative entropy, with the square root of the heat conductivity as rate. They use the entropy with the weight $\bar\theta$ in the mass coordinate, as we do. We know of no earlier result on a contact discontinuity for a kinetic equation in which the only quantitative hypothesis is that the entropy of the data is small.

\emph{Why the contact discontinuity costs so little.} In the mass coordinate it does not move, its pressure and its velocity are constant, and so all macroscopic terms in the identity for the relative entropy vanish. There remains only the flux of entropy, multiplied by the derivative of $\bar\theta$, and Section~\ref{e:sec:Aprod} bounds it for every function $f$. If we replace the jump by a layer of the width $1/\epsilon$, the error at each time is of the order $\epsilon$ for gas of ordinary density, and the layer itself costs $1/\epsilon$. (For dense gas the error at one time may be large. We bound it only after the integration over $t$, by Lemma~\ref{e:lem:Adense}.) For $\epsilon=t^{-1/2}$ both together are of the order $t^{1/2}$.

\subsection{The reference}\label{e:sec:Kref}
From here on $\varepsilon=1$ as in \eqref{eq:Bz}. Constants $C\ge1$ and $c>0$ depend only on $\mathsf K_0$, unless another dependence is shown. Let $s_\pm$ be the entropies per mass of $M_\pm$. The states with the pressure $p_m$, the velocity $u_m$ and an entropy between $s_-$ and $s_+$ lie in a compact set that depends only on $\mathsf K_0$. Let $\gamma:\R\to[0,1]$ be the smooth function with $\gamma=0$ on $(-\infty,0]$, $\gamma=1$ on $[1,\infty)$ and
\[
\gamma'(z)=c_\gamma\exp\Bigl(-\frac1{z(1-z)}\Bigr)\quad(0<z<1),\qquad\text{so that}\quad|\gamma''|\le C\,(\gamma')^{7/8}.
\]
Let $\epsilon\in(0,1]$ be the slope. As in Section~\ref{e:sec:wave} let $w_1<0$ and $w_3>0$ be the solutions of $\partial_tw+w\,\partial_yw=0$ that belong to the two rarefaction waves, now with
\begin{equation}\label{e:eq:Kprofile}
w_1(0,y)=w_{1-}+\beta_1\,\gamma(\epsilon y+3),\qquad w_3(0,y)=w_{3-}+\beta_3\,\gamma(\epsilon y-2),
\end{equation}
where $w_{i-}$ are the values on the left side and $\beta_1,\beta_3\ge0$ are the strengths. We define $(\bar\tau,\bar u,\bar s)(t,y)$ in three parts:
\begin{itemize}
\item[--] for $y\le-1/\epsilon$ it is the wave of the first family that belongs to $w_1$, with the entropy $s_-$,
\item[--] for $|y|\le1/\epsilon$ we have $\bar u=u_m$, the pressure is $p_m$, and $\bar s=s_-+(s_+-s_-)\,\gamma(\frac12(1+\epsilon y))$,
\item[--] for $y\ge1/\epsilon$ it is the wave of the third family that belongs to $w_3$, with the entropy $s_+$.
\end{itemize}
Let $\bar\theta=\bar\tau^{-2/3}e^{2\bar s/3}$, $\bar p=\bar\theta/\bar\tau$, $\mathsf a=\partial_y\bar u$, and let $\mathsf r$ be as in Section~\ref{e:sec:Awave}. Let $(\tau,u,\theta)^{\mathrm R}(y/t)$ be the solution of the Riemann problem in the mass coordinate, in which the contact discontinuity is at $y=0$, and let $t\,\Xi(y/t)$ be the point $x$ that belongs to $y$ in this solution, so that $\Xi'=\tau^{\mathrm R}$ and $\Xi(0)=u_m$.
\begin{lemma}\label{e:lem:Kref}
\textup{(i)} The function $(\bar\tau,\bar u,\bar\theta)$ is smooth, its values are in a compact set $\mathsf K$ of states with positive densities and temperatures that depends only on $\mathsf K_0$, and it is an exact solution: \eqref{e:eq:Euler} holds with $\mathsf r_0=0$, and $\partial_t\bar s=0$.

\textup{(ii)} For $|y|\le1/\epsilon$ and all $t\ge0$ we have $\mathsf a=0$ and $|\partial_y\bar\theta|\le C\epsilon$.

\textup{(iii)} For $|y|\ge1/\epsilon$ the entropy $\bar s$ is constant on each side, and the inequalities in (a) and in (H2) of Section~\ref{e:sec:Abal} hold with $\varpi=\frac14$, $T_{\mathrm r}=\epsilon^{-2}$ and $C_*=C$, and the supremum and the integral over $y$ of $\mathsf r$ are at most $C$.

\textup{(iv)} Let $\mathsf l(t,y)$ be the distance between $(\bar\tau,\bar u,\bar\theta)(t,y)$ and $(\tau,u,\theta)^{\mathrm R}(y/t)$ and $\bar X(t,y)=u_mt+\int_0^y\bar\tau(t,y')\dd y'$. Then $\partial_t\bar X=\bar u$, $\mathsf l=0$ for $|y|\ge C(t+\epsilon^{-1})$, and for all $t>0$
\[
\int\mathsf l(t,y)^2\dd y\le\frac C\epsilon,\qquad\Bigl|\bar X(t,y)-t\,\Xi\Bigl(\frac yt\Bigr)\Bigr|\le C\Bigl(\frac{t+\epsilon^{-1}}\epsilon\Bigr)^{1/2}.
\]
\end{lemma}
\begin{proof}
(i) and (ii). There is $c>0$ with $w_1\le-c$ and $w_3\ge c$. At the time zero the first wave is not constant only for $-3/\epsilon\le y\le-2/\epsilon$, and its characteristics move to the left. So for all $t\ge0$ it is constant for $y\ge-2/\epsilon$. In the same way the third one is constant for $y\le2/\epsilon$. \emph{So the waves never meet the contact discontinuity or each other,} and the three parts fit together smoothly. Each part is a solution, the second one because $\bar u$, $\bar p$ and $\bar s$ do not depend on $t$ and $\bar u$ and $\bar p$ not on $y$. The derivatives of $\bar s$ in $y$ are at most $C\epsilon$.

(iii) Let $w=w_1$, $\beta=\beta_1$, $w_0=w(0,\cdot)$ and $s=\epsilon t$. At the point $y=y_0+tw_0(y_0)$ let $g=\gamma'(\epsilon y_0+3)$. Then
\[
\partial_yw=\frac{\epsilon\beta g}{1+s\beta g},\qquad|\partial_y^2w|\le\frac{C\,\epsilon^2\beta\,g^{7/8}}{(1+s\beta g)^3},\qquad\dd y=(1+s\beta g)\dd y_0 .
\]
The first formula gives (a), because the integral of $\partial_yw$ is $\beta\le C$. Moreover $(\partial_y^2w)^2\le C\epsilon^4\beta^2g(1+s\beta g)^{-6}\le C\epsilon^3\,\partial_yw$, and $(\partial_yw)^4\le C\epsilon^3\,\partial_yw$. Since $\mathsf r\le C(|\partial_y^2w|+(\partial_yw)^2)$, this is the first inequality in (H2). Since $\beta$ and $g$ are bounded, we have $\beta g^{7/8}(1+s\beta g)^{-3}\le C(1+s)^{-7/8}$, and so
\[
\sup_y|\partial_y^2w|\le C\,\epsilon^2(1+s)^{-7/8},\qquad\int|\partial_y^2w|^2\dd y\le C\,\epsilon^4\int_{-3/\epsilon}^{-2/\epsilon}\frac{\beta^2g^{7/4}}{(1+s\beta g)^5}\dd y_0\le C\,\epsilon^3(1+s)^{-7/4} .
\]
The integral over $t\le\epsilon^{-2}$ of the supremum is at most $C\epsilon\,\epsilon^{-1/8}$, and the one of the norm in $L^2$ is at most $C\epsilon^{1/2}\epsilon^{-1/8}$. For $(\partial_yw)^2$ the supremum is at most $CA^2$ and the norm in $L^2$ at most $CA^{3/2}$, and the integrals are at most $C\epsilon^{1/2}$. The other claims in (b) are clear.

(iv) For the first wave let $w^{\mathrm R}(y/t)$ be the centered solution. For $y_0\le-3/\epsilon$ and for $y_0\ge0$ it has the same value as $w$ at the point $y=y_0+tw_0(y_0)$, and for the other $y_0$ the difference is at most $\min\{\beta,3/(\epsilon t)\}$, because $w=(y-y_0)/t$ and $w^{\mathrm R}$ is the number in $[w_{1-},w_{1-}+\beta]$ that is next to $y/t$. So the integral of the square of the difference is at most
\[
\min\Bigl\{\beta,\frac3{\epsilon t}\Bigr\}^2\Bigl(\frac3\epsilon+t\,\beta\Bigr)\le\frac{6\beta^2}\epsilon .
\]
The third wave is treated in the same way, and for $|y|\le1/\epsilon$ we use $\mathsf l\le C$. The formula for $\partial_t\bar X$ follows from $\partial_t\bar\tau=\partial_y\bar u$ and $\bar u(t,0)=u_m$. At $y=0$ the difference $\bar X-t\,\Xi$ is zero, its derivative in $y$ is at most $\mathsf l$, and the last claim follows from the Cauchy--Schwarz inequality.
\end{proof}

\subsection{The balance}\label{e:sec:Kbal}
Let $f$ be a solution of \eqref{eq:Bz} for $0\le t<T$ that is bounded in $\norm\cdot_p$ on compact subintervals for some $p>6$. Let $y(t,x)$ be the mass coordinate of the gas with $\partial_xy=\rho$, $\partial_ty=-\rho u$ and $y(0,0)=0$, and let $\bar M$ and $\mathcal E(t)$ be defined with the reference of Section~\ref{e:sec:Kref}.
\begin{proposition}\label{e:prop:Kbal}
There is $C_4\ge1$, depending only on $\mathsf K_0$, and for every $C_0\ge1$ there is $\lambda\in(0,1]$, depending only on $\mathsf K_0$ and $C_0$, with the following property. Let $\epsilon\le\lambda$, $T\le\lambda\,\epsilon^{-2}$, $\mathcal E(0)\le h_0$ and $\epsilon h_0\le C_0$. Then for $0\le t<T$
\[
\mathcal E(t)+\int_0^t\!\int\mathfrak D\dd x\dd s\le C_4\,(h_0+\epsilon^{-1}).
\]
\end{proposition}
\begin{proof}
\emph{The identity.} Lemma~\ref{e:lem:identity} holds for this reference too, although $\bar s$ depends on $y$. In its proof the only new term is $-\bar\theta\,\partial_y\bar s$ in the derivative of $\bar\theta\log\bar M$, and it is multiplied by $\rho\int(v_1-u)f\dd v=0$ (see also \eqref{eq:Sid}). Let $\varphi$ be as in Section~\ref{e:sec:Bref} for $|y|\ge1/\epsilon$ and zero for $|y|\le1/\epsilon$. It is smooth in $y$, because the waves are constant for $|y|\le2/\epsilon$, and Lipschitz continuous in $t$, which is enough. So \eqref{e:eq:Bbal} holds. \emph{In this proof $\mathsf r$ and $\mathsf r_*$ belong to the two waves only.} They are zero for $|y|\le1/\epsilon$, and all suprema and norms in \eqref{e:eq:Bref} and \eqref{e:eq:BR}, above all the one of $\mathsf r^2/\mathsf a$, are taken over $|y|>1/\epsilon$. (For $|y|\le1/\epsilon$ we have $\mathsf a=0$, but the second derivative of $\bar\theta$ need not be zero. We do not use it.) That $\mathcal E$ and the integral of $\mathfrak D$ are finite and that $\mathcal E$ does not jump upwards is proved as in Lemma~\ref{lem:crude}, with $\mathsf a+|\partial_y\bar\theta|$ in place of $\mathsf a$ in the errors. This function is bounded and integrable in $y$, and nothing else is needed there. Let $\mathcal Z(t)=\{x:|y(t,x)|\le1/\epsilon\}$. For $x\notin\mathcal Z(t)$ the reference has near the point $y(t,x)$ all properties that are used in the proof of Proposition~\ref{e:prop:Bpoint}, by Lemma~\ref{e:lem:Kref}(iii), with $\mathsf r_0=0$. So there this proposition holds.

\emph{The contact discontinuity.} For $x\in\mathcal Z(t)$ we have $\mathsf a=0$, $\varphi=0$ and $\mathsf r_0=0$, and \eqref{e:eq:Bbal} contains only
\[
\mathsf T=-\bar\theta\,\mathfrak D+\rho\,\partial_y\bar\theta\int(v_1-u)f\log f\dd v .
\]
We use the notation of Section~\ref{e:sec:Abulk} and $R=\epsilon^{-1/400}$. If $\mathfrak D(g)\ge R^{-16}$, then $\rho^2r_b\le R^{16}\mathfrak D$, and by Corollary~\ref{e:cor:Aflux} the second term is at most $C\epsilon(1+R^{16})\,\mathfrak D\le\frac12\bar\theta\,\mathfrak D$ for small $\epsilon$. If $\mathfrak D(g)\le R^{-16}$, then by \eqref{e:eq:Aiii} and \eqref{e:eq:Aiv}, as for \eqref{e:eq:BT1}, it is at most
\[
C\,\epsilon\,\rho^2r_b\,\bigl(\mathfrak D(g)^{1/2}+R^{12}\,\mathfrak D(g)+C_NR^{-N}\bigr)\le\tfrac12\bar\theta\,\mathfrak D+C\,\epsilon^2\rho^2\,r_b ,
\]
if $N=400$ and $\epsilon$ is small. With $\mathfrak D^\sharp=\mathfrak D$ on $\mathcal Z(t)$ we have in both cases
\begin{equation}\label{e:eq:Kpoint}
\mathsf T\le-c\,\mathfrak D^\sharp+\mathsf E_4,\qquad\mathsf E_4=C\,\epsilon^2\rho^2\,r_b\,\mathbf 1_{\mathcal Z(t)} .
\end{equation}
\emph{The integral of $\mathsf E_4$.} Let $E=1+\sup_{[0,t]}\mathcal E$, let $\mathsf d(s)$ be the integral of $\mathfrak D^\sharp$ over $x$ and $\mathsf d_t=\int_0^t\mathsf d\dd s$. As in Section~\ref{e:sec:Bproof} we first suppose that $\epsilon E\le K_1$ with a constant $K_1$, which we choose below. Constants $C$ do not depend on $K_1$ and on $\lambda$. Let $\Lambda\ge1$ be a large number that may depend on $K_1$. We divide $\mathcal Z(s)$, $0\le s\le t$, into three parts.

Where $\mathsf e\le\kappa_0$, the numbers $\rho$ and $r_b$ are between two constants, and so $\dd x\le C\dd y$. This part contributes at most $C\epsilon^2\cdot\epsilon^{-1}t\le C\lambda\,\epsilon^{-1}$.

Where $\mathsf e>\kappa_0$ and $\rho\le C\Lambda$, we have $\rho^2r_b\le C\Lambda\rho\,(1+\theta)\le C\Lambda\,\mathsf e$ by \eqref{e:eq:Bent}. This part contributes at most $C\Lambda\,\epsilon^2t\,E\le C\Lambda\,\lambda\,E$.

Where $\rho\ge C\Lambda$, we use Lemma~\ref{e:lem:Adense} on the whole interval $[0,t]$, with $G=\Lambda e^{-\beta|v-u_0|^2}$ and with $\beta$ and $u_0$ such that $\bar M\le Ce^{-2\beta|v-u_0|^2}$. \emph{Now $\Lambda$ is a constant and not a power of $\epsilon^{-1}$, since the time interval may be almost as long as $\epsilon^{-2}$.} Where $f\ge\frac12G$ and $\Lambda$ is large, we have $\log(f/\bar M)\ge c\,(\log\Lambda+|v|^2)$. So $m\le CE/\log\Lambda$ and $m_1\le CE$. By the last claim of Proposition~\ref{e:prop:Bpoint} and since $\int\mathsf a^2\dd y\le CA$, the total dissipation $\mathsf D$ on $[0,t]$ is at most $2\mathsf d_t+C\log(e/\epsilon)$. With \eqref{e:eq:Adlow} the contribution of this part is at most
\begin{align*}
&C\,\epsilon^2\Bigl(\frac{E^2}{\log^2\Lambda}+\Bigl(1+\frac E{\log\Lambda}\Bigr)^2\mathsf D+\Lambda\,t\,E\Bigr)\\
&\qquad\le C\,\Bigl(\epsilon^2+\frac{K_1^2}{\log^2\Lambda}\Bigr)\bigl(1+\mathsf d_t+\log(e/\epsilon)\bigr)+C\Lambda\,\lambda\,E .
\end{align*}

\emph{Conclusion.} The integrals of $\mathsf E_1$, $\mathsf E_2$ and $\mathsf E_3$ are bounded as in Section~\ref{e:sec:Bproof}, with $\delta_1=0$ and $\mathsf n_0=0$ because of $\mathsf r_0=0$, and so is the integral $\mathcal C$ of $f\varphi$. (In $\mathsf E_2$ the factor is $A(t)^2+R^8\mathsf b$ and not $\epsilon^2$. This is why the dyadic intervals and the levels $A_j^{-1/8}$ are possible there.) We get for every $t'\in[0,t]$
\[
\mathcal E(t')+c_3\,\mathsf d_{t'}\le h_0+C\,\bigl(\epsilon^c+\Lambda\lambda\bigr)E+C\lambda\,\epsilon^{-1}+\Bigl(\frac{C(K_1)}{\log^2(1/\epsilon)}+\frac{C\,K_1^2}{\log^2\Lambda}\Bigr)\bigl(1+\mathsf d_{t'}+\log(e/\epsilon)\bigr),
\]
where $c_3>0$ depends only on $\mathsf K_0$. First we choose $\Lambda$, depending on $K_1$, such that $CK_1^2/\log^2\Lambda\le\frac14\min\{c_3,1\}$. Then we choose $\lambda$, depending on $K_1$ and $\Lambda$, such that for $\epsilon\le\lambda$ Proposition~\ref{e:prop:Bpoint} and \eqref{e:eq:Kpoint} hold, the other factor of $\mathsf d_{t'}$ is at most the same number and $C(\epsilon^c+\Lambda\lambda)\le\frac14$. Since $\log(e/\epsilon)\le C/\epsilon$, we get $\mathcal E(t')+\frac12c_3\mathsf d_{t'}\le h_0+\frac14E+C\epsilon^{-1}$, and taking the supremum over $t'$
\[
E+\mathsf d_t\le C_3\,(h_0+\epsilon^{-1})
\]
with a constant $C_3$ that depends only on $\mathsf K_0$. Hence $\epsilon E\le C_3(C_0+1)$. Let $K_1=4C_3(C_0+1)$. At $t=0$ we have $\epsilon E\le C_0+1$. So by the same argument as at the end of Section~\ref{e:sec:Bproof} $\epsilon E\le K_1$ holds for all $t<T$, and with the bound for $\mathsf D$ the proposition is proved. \emph{There is no circle:} $C_3$ is a constant that does not depend on $K_1$, and $K_1$, $\Lambda$ and $\lambda$ are chosen in this order.
\end{proof}

\subsection{Proof of Theorem~\ref{e:thm:Kontact}}\label{e:sec:Kproof}
The jump and the solution of the Riemann problem do not change if $x$ and $t$ are multiplied by the same number. So as in the proof of Theorem~\ref{e:thm:AEuler} it is enough to consider $\varepsilon=1$: the solution $f(\varepsilon t,\varepsilon x,v)$ of \eqref{eq:Bz} has at the time zero the entropy $h=H_0/\varepsilon$, and with $h_t=h+t^{1/2}+1$ we have $\varepsilon h_{t/\varepsilon}=E(t)$ and $\varepsilon(\frac t\varepsilon h_{t/\varepsilon})^{1/2}=(tE(t))^{1/2}$. We fix $T>0$ and prove the claims at the time $T$.

\emph{Step 1: the choice of the reference.} Let $\epsilon=\lambda/h_T$ with the number $\lambda$ of Proposition~\ref{e:prop:Kbal}, where $C_0$ is chosen now. So $\epsilon\le\lambda$ and $\epsilon^2T\le\lambda^2\le\lambda$. At the time zero the parameters of $\bar M(0,x,\cdot)$ and of the jump at $x=0$ are the same if $|y(0,x)|\ge3/\epsilon$, because $y(0,x)$ and $x$ have the same sign. Let $\rho_*>0$ be so small that the entropy relative to the jump per length is at least $c$ where the density of $f_0$ is less than $\rho_*$. The set of these $x$ has at most the measure $Ch$. For the other $x$ with $|y(0,x)|\le3/\epsilon$ we use $\dd x\le\rho_*^{-1}\dd y$. So these $x$ form a set of at most the measure $C(h+\epsilon^{-1})$, and \eqref{e:eq:Cthree} gives $\mathcal E(0)\le C(h+\epsilon^{-1})$. This is $h_0$. Since $\epsilon h\le\lambda\le1$, the number $\epsilon h_0$ is at most a constant that depends only on $\mathsf K_0$, and this is $C_0$. It gives $\lambda$. From here on constants may depend on $\lambda$, that is, on $\mathsf K_0$. So $\epsilon^{-1}\le Ch_T$, and by Proposition~\ref{e:prop:Kbal}
\begin{equation}\label{e:eq:KE}
\mathcal E(t)+\int_0^t\!\int\mathfrak D\dd x\dd s\le C\,h_T
\end{equation}
for every solution on $[0,T')$ with $T'\le T$ that is bounded in $\norm\cdot_p$ on compact subintervals, and all $t<T'$.

\emph{Step 2: existence.} By \eqref{e:eq:KE} the inequalities \eqref{e:eq:Chyp} hold for such a solution, with $H_1=Ch_T$ and every $\kappa_1$. There are at most $T/T_1+1$ integers $k\ge0$ with $kT_1<T$. So Proposition~\ref{e:prop:Cbound} bounds $\norm{f(t)}_p$ on $[0,T')$ by a number that depends on $T$ and on the datum but not on $T'$. As in Step 2 in Section~\ref{e:sec:Aproof} the solution exists on $[0,T]$, it is unique, and \eqref{e:eq:KE} holds for $t=T$ too, since the integrated inequality holds on the closed interval. Here $T$ is arbitrary.

\emph{Step 3: the way back to the coordinate $x$.} As in \eqref{eq:Xmass} we have for every interval $B$ and $t\le T$
\begin{equation}\label{e:eq:Kmass}
\int_B\int\ang v\,|f-\bar M|\dd v\dd x\le C\bigl(h_T+(h_T|B|)^{1/2}\bigr).
\end{equation}
Let $\mathsf Y(t,x)=\bar X(t,y(t,x))-x$. Then $\partial_x\mathsf Y=\bar\tau\,(\rho-\bar\rho)$ and $\partial_t\mathsf Y=-\bar\tau\,(\rho u-\bar\rho\,\bar u)$, and $\mathsf Y(0,0)=0$. So by \eqref{e:eq:Kmass} $|\mathsf Y(t,x)-\mathsf Y(t,x')|\le C(h_T+(h_T|x-x'|)^{1/2})$. We take the mean over $x'\in B=[0,T+h_T]$. The change of $\mathsf Y(\cdot,x')$ from $0$ to $T$ is in the mean at most $CT|B|^{-1}(h_T+(h_T|B|)^{1/2})\le C(h_T|B|)^{1/2}$. Hence
\begin{equation}\label{e:eq:KZ}
|\mathsf Y(T,x)|\le C\,\bigl(h_T\,(T+h_T+|x|)\bigr)^{1/2}.
\end{equation}
Let $y=y(T,x)$. By Lemma~\ref{e:lem:Kref}(iv) and since $\epsilon^{-1}\le Ch_T$, the same bound holds for $|T\,\Xi(y/T)-x|\le|\bar X(T,y)-T\,\Xi(y/T)|+|\mathsf Y(T,x)|$.

\emph{Step 4: proof of \eqref{e:eq:Kshift}.} Let $X$ be a point with $y(T,X)=0$. It exists, because the mass of the gas on both half lines is infinite. Since $\bar X(T,0)=u_mT$, we have $|X-u_mT|=|\mathsf Y(T,X)|$, and \eqref{e:eq:KZ} gives $|X|\le C(T+h_T)$ and
\begin{equation}\label{e:eq:KX}
|X-u_mT|\le C\,\bigl(h_T\,(T+h_T)\bigr)^{1/2}\le C\,\bigl(h_T+(T\,h_T)^{1/2}\bigr).
\end{equation}
Let $\varsigma(x)$ be the distance between the parameters of $\bar M(T,x,\cdot)$ and of $M^{\mathrm R}_X(T,x,\cdot)$. For $x<X$ we have $y(T,x)\le0$. So the state $(\tau,u,\theta)^{\mathrm R}(y/T)$ is the one of the left part of the Riemann solution at the point $\Xi(y/T)\le u_m$, and the parameters of $M^{\mathrm R}_X(T,x,\cdot)$ are the ones of the same left part, continued by $M_{m-}$, at the point $x/T$. \emph{This left part is a Lipschitz continuous function, with a constant $C$. The jump does not appear.} (For $y=0$ we take the state on the left side, and this changes $\mathsf l$ at $y=0$ only by a bounded number.) For $x>X$ it is the same with the right part. So
\[
\varsigma(x)\le\mathsf l(T,y)+C\,\mathbf 1_{\{|x|\le C(T+h_T)\}}\min\Bigl\{1,\Bigl|\Xi\Bigl(\frac yT\Bigr)-\frac xT\Bigr|\Bigr\},
\]
since for larger $|x|$ both points are on the same side outside of the waves. By Step 3 the integral of the square of the second term is at most $Ch_T$: for $T\le h_T$ because of the length, and for $T\ge h_T$ because it is at most $CT\cdot h_TT/T^2$. The density $\rho(T,x)$ is less than $\rho_*$ on a set of at most the measure $C\mathcal E(T)\le Ch_T$, and for the other $x$ we have $\dd x\le\rho_*^{-1}\dd y$. So by Lemma~\ref{e:lem:Kref}(iv) the integral of $\mathsf l(T,y(T,x))^2$ over $x$ is at most $Ch_T$ too. Now \eqref{e:eq:Cthree} gives $H(f(T)|M^{\mathrm R}_X(T))\le Ch_T$.

\emph{Step 5: proof of \eqref{e:eq:Kmain}.} The functions $M^{\mathrm R}_X(T,x,\cdot)$ and $M^{\mathrm R}(x/T,\cdot)$ differ only for $x$ between $X$ and $u_mT$, and there their parameters have a bounded distance. We use \eqref{e:eq:Cthree} once more and \eqref{e:eq:KX}.\hfill\qed

\begin{proof}[Proof of Theorem~\ref{e:thm:Riemann}]
The existence, the uniqueness and the first estimate are contained in Theorem~\ref{e:thm:Kontact}. If there is no contact discontinuity, then the solution of the Riemann problem consists of rarefaction waves only, and \eqref{e:eq:Rlinear} is Theorem~\ref{e:thm:AEuler} for these waves. For $M_-=M_+$ the entropy relative to this Maxwellian does not increase.
\end{proof}

\subsection{Flows with contact discontinuities}\label{e:sec:Kflows}
Theorem~\ref{e:thm:Kontact} is about one contact discontinuity between two waves. Now we prove Theorem~\ref{e:thm:FlowBV}, where the entropy per mass may have any number of jumps. In the mass coordinate the entropy $s^{\mathrm E}$ of such a flow does not depend on $t$, and the pressure and the velocity are continuous at the jumps of $s^{\mathrm E}$. So the exact definition is the following. A \emph{flow with contact discontinuities} on $[0,T]$ consists of functions $p(t,y)>0$, $u(t,y)$ and $s^{\mathrm E}(y)$, where $y$ is the mass coordinate, with
\begin{equation}\label{e:eq:Kflow}
\partial_tu=-\partial_yp,\qquad\partial_yu=\tau^{\mathrm E}\,\mathsf b,\qquad\tau^{\mathrm E}=p^{-3/5}e^{2s^{\mathrm E}/5},\qquad\mathsf b=-\frac35\,\frac{\partial_tp}p .
\end{equation}
We suppose that $s^{\mathrm E}$ has bounded variation, that the first derivatives of $p$ in $(t,y)$ are Lipschitz continuous (so that $u$ is Lipschitz continuous too), and that $p$, $u$ and $s^{\mathrm E}$ are constant for $y\le-L_0$ and for $y\ge L_0$ with some number $L_0$. Since $\partial_t\tau^{\mathrm E}=\tau^{\mathrm E}\,\mathsf b$, these are the equations of Euler. Let $X^{\mathrm E}(t,y)$ be the function with $\partial_yX^{\mathrm E}=\tau^{\mathrm E}$, $\partial_tX^{\mathrm E}=u$ and $X^{\mathrm E}(0,0)=0$, let $y^{\mathrm E}(t,\cdot)$ be its inverse function, $u^{\mathrm E}(t,x)=u(t,y^{\mathrm E}(t,x))$, and let $M^{\mathrm E}(t,x,\cdot)$ be the Maxwellian of the flow at the point $x=X^{\mathrm E}(t,y)$. \emph{The function $\partial_xu^{\mathrm E}=\mathsf b(t,y^{\mathrm E}(t,x))$ is Lipschitz continuous,} although the derivative of $u$ in the mass coordinate may jump where $s^{\mathrm E}$ does.

Let $H_0=H(f_0|M^{\mathrm E}(0))$, so that $E=H_0+\varepsilon^{1/2}$ in Theorem~\ref{e:thm:FlowBV}. The two terms $E$ and $E^{1/2}$ have the same meaning as in Theorem~\ref{e:thm:Kontact}. For smooth flows Theorem~\ref{e:thm:Flow} gives a better bound.

\emph{There are many such flows.} Let $s^{\mathrm E}$ be piecewise constant with finitely many jumps, and let $p(0,\cdot)>0$ and $u(0,\cdot)$ be smooth, constant outside of a bounded interval and constant near each jump. Then there is a flow with these data for a short time. Indeed, let $\kappa(p,y)=\frac53p/\tau^{\mathrm E}$. The equations are $\partial_tu+\partial_yp=0$ and $\kappa^{-1}\partial_tp+\partial_yu=0$. Since $s^{\mathrm E}$ does not depend on $t$, the derivatives $u_k=\partial_t^ku$ and $p_k=\partial_t^kp$ satisfy $\partial_tu_k+\partial_yp_k=0$ and $\kappa^{-1}\partial_tp_k+\partial_yu_k=\mathsf j_k$, where $\mathsf j_k$ is a sum of products of $p_1,\dots,p_k$ with at least two factors and with coefficients that are functions of $p$ and $s^{\mathrm E}$. So for $\mathsf V=\sum_{k=1}^3\int(u_k^2+\kappa^{-1}p_k^2)\dd y$ we have $\mathsf V'\le C(\mathsf V)$ for a short time, because $\partial_yp_k=-u_{k+1}$ and $\partial_yu_k=\mathsf j_k-\kappa^{-1}p_{k+1}$ for $k=1,2$, and so Sobolev's inequality bounds $p_1$, $p_2$, $u_1$ and $u_2$ in the supremum norm. \emph{No derivative of $s^{\mathrm E}$ in $y$ occurs.} So we can approximate $s^{\mathrm E}$ by smooth functions that differ from it only near the jumps. Then $\mathsf V$ at the time zero does not change, and the solutions exist for a common time. The velocities are uniformly Lipschitz continuous, and the second derivatives of the pressures are bounded by $\mathsf V$, as we now see. So a subsequence converges together with the first derivatives of the pressures. The second derivatives $\partial_t^2p=p_2$, $\partial_t\partial_yp=-u_2$ and $\partial_y^2p=-\partial_t\partial_yu=\partial_t(\kappa^{-1}p_1)$ are bounded.

\begin{proof}[Proof of Theorem~\ref{e:thm:FlowBV}]
We use the units of the mean free path as in Section~\ref{e:sec:Flow}. So $p$, $u$ and $s^{\mathrm E}$ are functions of $(\varepsilon t,\varepsilon y)$, for which we write $(t,y)$ again, $0\le t\le T/\varepsilon$. Constants $C\ge1$ and $c>0$ depend only on the flow in the original units and on $T$. The functions $\partial_yp$, $\mathsf b$ and $\partial_yu$ are at most $C\varepsilon$, they are zero for $|y|\ge C_0/\varepsilon$, and $\partial_yp$ and $\mathsf b$ have Lipschitz constants of at most $C\varepsilon^2$. We take the representative of $s^{\mathrm E}$ that is continuous from the left. Its variation is at most $C$, and so
\begin{equation}\label{e:eq:Kshiftbv}
\int\sup_{|z|\le\zeta}|s^{\mathrm E}(y+z)-s^{\mathrm E}(y)|\dd y\le C\,\zeta\qquad(\zeta\ge0).
\end{equation}
Let $h=H_0/\varepsilon$ and $\mathsf n=h+\varepsilon^{-1/2}$. \emph{We suppose first that $H_0\le h_*$ and $\varepsilon\le\varepsilon_1$} with small constants $h_*$ and $\varepsilon_1$. Let $K\ge1$ be a constant and
\[
\mathsf L=K\,\mathsf n .
\]
The constants are chosen in the order $C_4$, $K_1$, $\Lambda$, $K$, $h_*$, $\varepsilon_1$, and $C$ and $C_4$ do not depend on the later ones. We choose $h_*$ and $\varepsilon_1$ so small that $\varepsilon\,\mathsf L=K(H_0+\varepsilon^{1/2})\le1$.

\emph{Step 1: the entropy of the reference.} Let $y(t,x)$ be the mass coordinate of the gas with $y(0,0)=0$. In \eqref{e:eq:Fmass} we take $M^{\mathrm E}(0)$ as the reference. As in Lemma~\ref{e:lem:FZ} we get
\begin{equation}\label{e:eq:Kzeta}
|y(0,x)-y^{\mathrm E}(0,x)|\le C\,\bigl(h+(h\,|x|)^{1/2}\bigr).
\end{equation}
For $|x|\ge C/\varepsilon$ this is at most $\frac12|y^{\mathrm E}(0,x)|$, since $\varepsilon h\le1$. For $y\in\R$ let $x(y)$ be the smallest number with $y(0,x(y))=y$, and $s_*(y)=s^{\mathrm E}(y^{\mathrm E}(0,x(y)))$. \emph{This is the entropy of the flow, as a function of the mass coordinate of the gas at the time zero.} The function $x(y)$ is increasing. So the variation of $s_*$ is at most the one of $s^{\mathrm E}$, and $s_*(y(0,x))=s^{\mathrm E}(y^{\mathrm E}(0,x))$ for almost all $x$ with $\rho(0,x)>0$. By \eqref{e:eq:Kzeta} and \eqref{e:eq:Kshiftbv} $\int|s_*-s^{\mathrm E}|\dd y\le C(h/\varepsilon)^{1/2}$. Let $\bar s$ be the convolution of $s_*$ with a smooth function $\mathsf L^{-1}\eta(y/\mathsf L)\ge0$ with the integral one, where $\eta$ has compact support. So
\begin{equation}\label{e:eq:Ksbar}
|\partial_y\bar s|\le\frac C{\mathsf L},\qquad\int|\partial_y\bar s|\dd y\le C,\qquad\int|\bar s-s_*|\dd y\le C\,\mathsf L,\qquad\int|\bar s-s^{\mathrm E}|\dd y\le C\,\Bigl(\mathsf L+\Bigl(\frac h\varepsilon\Bigr)^{1/2}\Bigr).
\end{equation}

\emph{Step 2: the reference.} Let $\bar p=p$ and $\pi=\partial_y\bar p$, and let $\bar\rho$, $\bar\theta$, $\hat M$ and $\mathcal E$ be defined with $\bar p$ and $\bar s$ as in Section~\ref{e:sec:Fref}, with $\bar\tau=1/\bar\rho=\bar p^{-3/5}e^{2\bar s/5}$. The velocity of the reference is $u^{\mathrm E}(t,x)$. By \eqref{e:eq:Kflow} the equations \eqref{e:eq:FEuler} hold. Lemmas~\ref{e:lem:Fidentity} and~\ref{e:lem:FB} hold for every bounded Lipschitz continuous function $\bar s(y)$ that is constant for large $y$ and for large $-y$, as it is here, and they use only bounds for $\bar p$, $1/\bar p$ and $\bar s$, and that $\mathsf b$ and $\pi$ are bounded by $C\varepsilon$, Lipschitz continuous with the constant $C\varepsilon^2$, and zero for $|y|\ge C_0/\varepsilon$. So they hold here, with $\mathsf Y=y(t,x)-y^{\mathrm E}(t,x)$ and $\mathsf z=\min\{1,\varepsilon|\mathsf Y|\}$. \emph{We have replaced the entropy of the flow by another function, and this gives no error in the identity.}

The parameters of $\hat M(0,x,\cdot)$ and $M^{\mathrm E}(0,x,\cdot)$ differ by the pressure at the points $y(0,x)$ and $y^{\mathrm E}(0,x)$ and, for almost all $x$ with $\rho(0,x)>0$, by $\bar s-s_*$ at the point $y(0,x)$. The square of the first difference has an integral of at most $Ch$ by Lemma~\ref{e:lem:FZ}. For the second one we use \eqref{e:eq:Ksbar} and $\dd x\le C\dd y$ where $\rho(0,x)$ is not small. The other $x$ form a set of at most the measure $Ch$. So \eqref{e:eq:Cthree} gives $\mathcal E(0)\le C(h+\mathsf L)\le C\,\mathsf L$.

\emph{Step 3: the displacement.} Let $\mathcal E_*$ be the supremum of $\mathcal E$ on $[0,t]$ and $S$ as in Lemma~\ref{e:lem:FB}. We claim that for $0\le s\le t$
\begin{equation}\label{e:eq:KFz}
\int_{S(s)}\mathsf z(s,x)^2\dd x\le C\,(\mathcal E_*+\mathsf L).
\end{equation}
In \eqref{e:eq:FZ} the density of the flow was Lipschitz continuous. Here we compare positions. Let
\[
\bar X(t,y)=X^{\mathrm E}(t,0)+\int_0^y\bar\tau(t,y')\dd y',\qquad\mathsf X(t,x)=\bar X(t,y(t,x))-x,\qquad\zeta_0=\mathsf L+\Bigl(\frac h\varepsilon\Bigr)^{1/2}.
\]
Then $\partial_x\mathsf X=\bar\tau\,(\rho-\bar\rho)$, \emph{without any difference of values of $s^{\mathrm E}$ at two points,} and $|\bar X-X^{\mathrm E}|\le C\zeta_0$ by \eqref{e:eq:Ksbar}. Since $X^{\mathrm E}(t,\cdot)$ and its inverse function are Lipschitz continuous and $x=X^{\mathrm E}(t,y^{\mathrm E}(t,x))$, we get
\begin{equation}\label{e:eq:KYX}
|\mathsf Y(t,x)|\le C\,\bigl(|\mathsf X(t,x)|+\zeta_0\bigr).
\end{equation}
Moreover $\partial_t\bar\tau=\bar\tau\,\mathsf b$ and $\partial_yu=\tau^{\mathrm E}\,\mathsf b$. So $\partial_t\bar X(t,y)=u(t,y)+\int_0^y(\bar\tau-\tau^{\mathrm E})\,\mathsf b\dd y'$, and with $u^{\mathrm E}(t,x)=u(t,y^{\mathrm E}(t,x))$
\[
\partial_t\mathsf X=-\bar\tau\,(\rho u-\bar\rho\,u^{\mathrm E})+\bigl(u(t,y(t,x))-u(t,y^{\mathrm E}(t,x))\bigr)+O(\varepsilon\,\zeta_0)=-\bar\tau\,(\rho u-\bar\rho\,u^{\mathrm E})+O\bigl(\varepsilon\,|\mathsf X|+\varepsilon\,\zeta_0\bigr).
\]
By \eqref{e:eq:Fmass} the mean of $|\mathsf X(s,\cdot)|$ over an interval $[-K'/\varepsilon,K'/\varepsilon]$ and Gronwall's inequality in time give, as for \eqref{e:eq:FZ} and with $\mathsf X(0,0)=0$,
\begin{equation}\label{e:eq:KXb}
|\mathsf X(s,x)|\le C(K')\,\bigl(\mathcal E_*+(\mathcal E_*/\varepsilon)^{1/2}+\zeta_0\bigr)\qquad(|x|\le K'/\varepsilon).
\end{equation}
As in the proof of Lemma~\ref{e:lem:FZ} $S(s)$ is contained in an interval of at most the length $C(\varepsilon^{-1}+\mathcal E_*+\zeta_0)$ around zero, and $\varepsilon\,\zeta_0\le2$. If $\varepsilon\,\mathcal E_*\ge1$, this length is at most $C\mathcal E_*$, and \eqref{e:eq:KFz} holds. If $\varepsilon\,\mathcal E_*\le1$, then by \eqref{e:eq:KYX} and \eqref{e:eq:KXb} the left side of \eqref{e:eq:KFz} is at most
\[
C\varepsilon^{-1}\cdot\varepsilon^2\Bigl(\mathcal E_*^2+\frac{\mathcal E_*}\varepsilon+\mathsf L^2+\frac h\varepsilon\Bigr)\le C\,(\mathcal E_*+\mathsf L),
\]
because $\varepsilon\,\mathsf L\le1$ and $h\le\mathsf L$.

\emph{Step 4: the flux of entropy.} We have $\partial_y\bar\theta=\frac25\bar\theta\,(\partial_y\bar p/\bar p+\partial_y\bar s)$. Let $\mathsf q=\varepsilon\,\mathbf 1_{\{|y|\le C_0/\varepsilon\}}+|\partial_y\bar s|$. Since $\varepsilon\le1/\mathsf L$, \eqref{e:eq:Ksbar} gives
\[
|\partial_y\bar\theta|\le C\,\mathsf q,\qquad\mathsf q\le\frac C{\mathsf L}\le\frac{C\,\varepsilon^{1/2}}K,\qquad\int\mathsf q^2\dd y\le\frac C{\mathsf L}.
\]
Let $R=\varepsilon^{-1/40}$. As in the proof of Lemma~\ref{e:lem:Fflux}, where now $\mathsf q\,(1+R^{16})\le C\varepsilon^{1/10}$, we get for $\delta\in(0,1)$ and small $\varepsilon$
\[
\rho\,|\partial_y\bar\theta|\,\Bigl|\int(v_1-u)f\log f\dd v\Bigr|\le\delta\,\mathfrak D+C(\delta)\,\bigl(\mathsf q^2+\mathsf q\,\varepsilon\bigr)\,\rho^2\,r_b .
\]
Here $\mathsf q$ is taken at $y(t,x)$. \emph{We suppose now that $\mathcal E_*\le K_1\mathsf L$,} and estimate the integral of $(\mathsf q^2+\mathsf q\,\varepsilon)\rho^2r_b$ over $[0,t]$ in three parts, as in the proof of Proposition~\ref{e:prop:Kbal}. Where $\mathsf e<\kappa_0$, we have $\dd x\le C\dd y$ and $\rho^2r_b\le C$. The integral of $\mathsf q$ over $y$ is at most $C$, and so the one of $\mathsf q^2+\mathsf q\,\varepsilon$ is at most $C/\mathsf L$. So this part is at most $CT/(\varepsilon\,\mathsf L)\le C\,\mathsf n^2/\mathsf L\le C\,\mathsf L$. Where $\mathsf e\ge\kappa_0$ and $\rho\le C\Lambda$, we have $\rho^2r_b\le C\Lambda\,\mathsf e$, and since $\mathsf q^2+\mathsf q\,\varepsilon\le C\mathsf L^{-2}\le C\varepsilon/K^2$, this part is at most $C\Lambda K^{-2}\,\varepsilon\int_0^t\mathcal E\dd s$. Where $\rho\ge C\Lambda$, we use Lemma~\ref{e:lem:Adense} on $[0,t]$ with the constant level $\Lambda$, so that $m\le C\mathcal E_*/\log\Lambda\le CK_1\mathsf L/\log\Lambda$ and $m_1(s)\le C\mathcal E(s)$. This part is at most
\[
\frac C{\mathsf L^2}\Bigl(m^2+(1+m)^2\,\mathsf D+\Lambda\int_0^t\mathcal E\dd s\Bigr)\le C\,\Bigl(\frac1{\mathsf L^2}+\frac{K_1^2}{\log^2\Lambda}\Bigr)(1+\mathsf D)+\frac{C\Lambda}{K^2}\,\varepsilon\int_0^t\mathcal E\dd s .
\]

\emph{Step 5: the entropy.} We insert this, Lemma~\ref{e:lem:FB} and \eqref{e:eq:KFz} in Lemma~\ref{e:lem:Fidentity}. The terms with $\varepsilon^2\,\mathbf 1_S$ contribute at most $C+C\varepsilon\int_0^t(\mathcal E_*+\mathsf L)\dd s$. Let $K^2\ge\Lambda$, and let $K^{-2}+K_1^2/\log^2\Lambda$ be at most a small constant that depends only on the flow and on $T$. Since $\mathsf L\ge K$, the terms with $\mathsf D$ are then absorbed. So
\[
\mathcal E(t)+c\,\mathsf D(t)\le C\,\mathsf L+C\,\varepsilon\int_0^t(\mathcal E_*(s)+\mathsf L)\dd s .
\]
By Gronwall's inequality and since $\varepsilon t\le T$, this gives $\mathcal E(t)+c\,\mathsf D(t)\le C_4\,\mathsf L$, \emph{where $C_4$ does not depend on $K_1$, $\Lambda$ and $K$.} Now we choose $K_1=4C_4$, then $\Lambda$, then $K$ as we have supposed. As in Section~\ref{e:sec:Fproof} the inequality $\mathcal E_*\le K_1\mathsf L$ is never violated. Existence and uniqueness follow as there. From here on $K$ is a constant, and
\begin{equation}\label{e:eq:KFE}
\mathcal E(t)\le C\,\mathsf n=C\,(h+\varepsilon^{-1/2})\qquad(0\le t\le T/\varepsilon).
\end{equation}

\emph{Step 6: back to the flow.} The velocities of $\hat M$ and $M^{\mathrm E}$ are the same. The square of the difference of the pressures has by \eqref{e:eq:KFz} an integral of at most $C\,\mathsf n$. For the entropies we use
\[
|\bar s(y)-s^{\mathrm E}(y^{\mathrm E})|\le|\bar s(y)-s^{\mathrm E}(y)|+|s^{\mathrm E}(y)-s^{\mathrm E}(y^{\mathrm E})|,\qquad y=y(t,x),\quad y^{\mathrm E}=y^{\mathrm E}(t,x).
\]
Where $\rho(t,x)$ is not small, $\dd x\le C\dd y$, and the integral of the first term is at most $C\zeta_0$ by \eqref{e:eq:Ksbar}. The other $x$ form a set of at most the measure $C\mathcal E(t)$. The second term is zero outside of $S(t)$, which is contained in $\{|x|\le C/\varepsilon\}$. There $|y-y^{\mathrm E}|\le C(\mathsf n/\varepsilon)^{1/2}$ by \eqref{e:eq:KYX}, \eqref{e:eq:KXb} and \eqref{e:eq:KFE}, because $\mathsf n\le C/\varepsilon$. Since $\dd x\le C\dd y^{\mathrm E}$, its integral is at most $C(\mathsf n/\varepsilon)^{1/2}$ by \eqref{e:eq:Kshiftbv}. Altogether \eqref{e:eq:Cthree} gives $H(f(t)|M^{\mathrm E}(t))\le C(\mathsf n+(\mathsf n/\varepsilon)^{1/2})$. We multiply by $\varepsilon$, and since $\varepsilon\,\mathsf n=E$, the theorem is proved for $H_0\le h_*$ and $\varepsilon\le\varepsilon_1$.

\emph{Step 7: all other data.} If $H_0>h_*$ or $\varepsilon>\varepsilon_1$, then $E\ge c$, and it is enough to show that $H(f(t)|M^{\mathrm E}(t))\le C(1+H_0)$. Step 4 in Section~\ref{e:sec:Fproof} gives this, with the solution, because it uses only that the given flow is equal to the two constant states outside of a bounded interval.
\end{proof}

\section{The exact rate for smooth flows}\label{e:sec:Rate}
In this section we prove Theorem~\ref{e:thm:Flow}. Proposition~\ref{e:prop:Flow} gives the solution and the estimate with $\varepsilon$ in place of $\varepsilon^2$. For the solutions that come from Hilbert's expansion one expects an entropy relative to the flow of the order $\varepsilon^2$, because they differ from $M^{\mathrm E}$ by a function of the order $\varepsilon$. A part of this function is the first correction of Chapman and Enskog. We show that \emph{for all data the entropy relative to the flow is at most of the order $H_0+\varepsilon^2$,} where $H_0$ is its value at the time zero, and at the end that no solution is closer to the flow than this, if the flow is not constant.

The proof has two passes. Proposition~\ref{e:prop:Flow} is the first one. After it the entropy is so small that all gas far from the flow is harmless, also if the errors contain powers of a large number $R$. In the second pass we subtract the correction $\varphi$ as in Section~\ref{e:sec:Bal}, now with the mixed reference. The slope of the flow has no sign here. But we need the sign no longer, because in the mixed reference the entropy controls the pressure. \emph{Near the flow we must not lose a power of $R$.} For this we subtract the correction not only in the balance of the entropy but also from the solution itself (Lemma~\ref{e:lem:Rone}).

\subsection{The correction for the mixed reference}\label{e:sec:Rcorr}
We use the notation of Section~\ref{e:sec:Flow} and the units of the mean free path, and $\bar s$ is the entropy of the flow. Constants $C$ and $c>0$ depend only on the flow and on $T$. Let $R=\varepsilon^{-1/400}$. (In Section~\ref{e:sec:Flow} $R$ was another power. Of Lemmas~\ref{e:lem:FB} and~\ref{e:lem:Fflux} we use only the statements and \eqref{e:eq:Fsigma}, which do not contain $R$.) By $\mathsf N$ we denote numbers that are at most $C_N\varepsilon^N$ for every $N$. All numbers that are at most $C_NR^{-N}$ for every $N$ are of this kind, and all numbers $e^{-cR^2}$ too. Let $\vartheta_0$ and the small constant $\delta_2$ be as in Section~\ref{e:sec:Bref}, and let $\chi_i^R(v)=\vartheta_0(|v|/(\delta_2R))\,\chi_i(v)$ with the functions \eqref{e:eq:chi}. For $c\in\R^3$ let
\begin{equation}\label{e:eq:RPhi}
\Phi(t,y,c)=-\bar\theta^{1/2}\,\frac{\mathsf b}{\bar\rho}\,\chi_1^R(\bar\theta^{-1/2}c)-\partial_y\bar\theta\,\chi_4^R(\bar\theta^{-1/2}c),\qquad\varphi(t,x,v)=\Phi\bigl(t,\,y(t,x),\,v-u^{\mathrm E}(t,x)e_1\bigr),
\end{equation}
where $\bar\rho$, $\bar\theta$ and $\mathsf b$ are taken at $(t,y)$. So $\varphi$ is the function \eqref{e:eq:phi} for the parameters of $\hat M$, with $\mathsf b/\bar\rho$ in place of $\mathsf a$. It is zero for $|y(t,x)|\ge C_0/\varepsilon$, and by Lemma~\ref{e:lem:Linv} with $m=3$
\begin{equation}\label{e:eq:Rphi}
|\Phi|+|\nabla_c\Phi|\le C\,\varepsilon\ang c_R^3,\qquad|\partial_t\Phi|+|\partial_y\Phi|\le C\,\varepsilon^2\ang c_R^3,\qquad\ang c_R=\min\{\ang c,\ang R\}.
\end{equation}
Let $\mathcal T=\partial_t+v_1\partial_x$. By \eqref{e:eq:transport}
\begin{equation}\label{e:eq:RTphi}
\mathcal T\varphi=\partial_t\Phi+\rho\,(v_1-u)\,\partial_y\Phi-\bigl(\partial_tu^{\mathrm E}+v_1\,\partial_xu^{\mathrm E}\bigr)\,\partial_{c_1}\Phi,\qquad|\mathcal T\varphi|\le C\,\varepsilon^2\ang v_R^3\bigl(\ang v+\rho\,|v_1-u|\bigr).
\end{equation}
With $\mathcal C(t)=\iint f\varphi\dd v\dd x$ and Lemma~\ref{e:lem:Fidentity} we have in the sense of integrals over time intervals, as for \eqref{e:eq:Bbal},
\begin{equation}\label{e:eq:Rbal}
\frac{\mathrm d}{\mathrm dt}(\mathcal E-\mathcal C)\le\int\mathsf T\dd x,\qquad\mathsf T=-\bar\theta\,\mathfrak D+\mathsf T_1+\mathsf B+\mathsf T_2+\mathsf T_3,
\end{equation}
\[
\mathsf T_1=\rho\,\partial_y\bar\theta\int(v_1-u)f\log f\dd v,\qquad\mathsf T_2=-\int Q(f,f)\,\varphi\dd v,\qquad\mathsf T_3=-\int f\,\mathcal T\varphi\dd v .
\]
For $g(v)\ge0$ let $\mathsf A_g=\frac1{4\bar\theta}\int|v-w|\,gg_*\,(\Delta\varphi)^2$, as in Section~\ref{e:sec:Bpoint}.
\begin{lemma}\label{e:lem:Rcancel}
The integrals of $\hat M\varphi$, $\hat M\varphi v_i$ and $\hat M\varphi|v|^2$ over $v$ are at most $\varepsilon\,\mathsf N$. If the gas is near the reference, that is, $\mathsf e<\kappa_0$, then
\[
\Bigl|\int\hat M\,\mathcal T\varphi\dd v-\mathsf A_{\hat M}\Bigr|\le C\,\varepsilon^2\,(\mathsf e^{1/2}+\mathsf z)+\mathsf N .
\]
\end{lemma}
\begin{proof}
For fixed $(t,y)$ let $\hat M(c)$ be the Maxwellian with the density $\bar\rho$, the temperature $\bar\theta$ and the mean velocity zero. The operator $\mathcal L_M$ commutes with rotations, and the solutions in \eqref{e:eq:chi} are unique. So $\chi_1$ is $v_1^2-\frac13|v|^2$ times a function of $|v|$, and $\chi_4$ is $v_1$ times such a function, and the function $\Phi$ is the sum of a multiple of $(c_1^2-\frac13|c|^2)$ and a multiple of $c_1$, with factors that depend on $|c|$ only. So the integrals of $\hat M\Phi$ and $\hat M\Phi|c|^2$ are zero, and the ones of $\hat M\Phi c_i$ are $\varepsilon\mathsf N$, because without the cut-off they are zero too. The same is true for the derivatives of these integrals in $t$ and $y$. We insert \eqref{e:eq:RTphi} and integrate by parts. Since $\partial_t\hat M$ and $\partial_y\hat M$ are $\hat M$ times a linear combination of $1$ and $|c|^2$, the terms with $\partial_t\Phi$ and with $(u^{\mathrm E}-u)\,\partial_y\Phi$ give zero, and
\[
\rho\int\hat M\,c_1\,\partial_y\Phi\dd c=-\frac{\rho\,\partial_y\bar\theta}{2\bar\theta^2}\int\hat M\,\Phi\,c_1|c|^2\dd c+\mathsf N .
\]
The integral of $\hat M\,\partial_{c_1}\Phi$ is $\bar\theta^{-1}\int\hat M\Phi c_1=\mathsf N$, and
\[
-\partial_xu^{\mathrm E}\int\hat M\,c_1\,\partial_{c_1}\Phi\dd c=-\frac{\partial_xu^{\mathrm E}}{\bar\theta}\int\hat M\,\Phi\,c_1^2\dd c .
\]
Altogether the integral of $\hat M\,\mathcal T\varphi$ is, up to $\mathsf N$,
\[
-\frac1{\bar\theta}\int\hat M\,\Phi\,\Bigl(\partial_xu^{\mathrm E}\,\bigl(c_1^2-\tfrac13|c|^2\bigr)+\rho\,\frac{\partial_y\bar\theta}{\bar\theta}\,c_1\bigl(\tfrac12|c|^2-\tfrac52\bar\theta\bigr)\Bigr)\dd c .
\]
Here we replace $\partial_xu^{\mathrm E}=\mathsf b(t,y^{\mathrm E})$ by $\mathsf b(t,y)$ and $\rho$ by $\bar\rho$. This costs at most $C\varepsilon^2(\mathsf z+\mathsf e^{1/2})$ by \eqref{e:eq:Fmom}. After this the bracket is the function of $v$ that is called $\mathsf b$ in \eqref{e:eq:Lphi} and $\mathsf b_1$ in Section~\ref{e:sec:Bal}, for the parameters of $\hat M$. By \eqref{e:eq:Lphi}, where now $|\mathsf b|+|\partial_y\bar\theta|\le C\varepsilon$ stands in place of $\mathsf a$ in the error, it is equal to $-\mathcal L_{\hat M}\Phi$ up to an error that contributes $\mathsf N$, and by \eqref{e:eq:weak} $\bar\theta^{-1}\int\hat M\,\Phi\,\mathcal L_{\hat M}\Phi\dd c=\mathsf A_{\hat M}$.
\end{proof}

\subsection{The gas after the correction}\label{e:sec:Rone}
Let $\mathcal G$ be the set of all $(t,x)$ with $\mathsf e<\kappa_0$ and $\mathfrak D(g)\le R^{-16}$. In this subsection we consider one point of $\mathcal G$. There $\rho$ and $r_b$ are between two positive constants, $|U_b|\le C$, and $\mathfrak D$ and $\mathfrak D(g)$ are equivalent. Let $M_b$ be the Maxwellian of Lemma~\ref{e:lem:Anear} in the units of $f$, with the density $\rho_b$, the mean velocity $U'$ and the temperature $\theta'$, and let $\mathsf B_0=\{|v-U_b|\le Rr_b\}$, $G=f-M_b$ and $c=v-U'$. So $G$ is orthogonal to $1$, $v$ and $|v|^2$ on $\mathsf B_0$. The inequalities \eqref{e:eq:BG} and \eqref{e:eq:Bpar} hold with $\hat M$ in place of $\bar M$ and with $u^{\mathrm E}$ in place of $\bar u$, with the same proof. If $\delta_2$ is small, then $\varphi=0$ for $|v-U_b|\ge\frac12Rr_b$. We have
\begin{equation}\label{e:eq:Rsix}
\int\ang v\ang v_R^6f\dd v\le C,\qquad\int|v-w|\,ff_*\,(\Delta\varphi)^2\le C\,\varepsilon^2 .
\end{equation}
This is shown as in \eqref{e:eq:BDphi}: By \eqref{e:eq:BG} the first integral is at most $C(1+R^6\mathfrak D^{1/2})+\mathsf N$, and $\mathfrak D\le CR^{-16}$. Since $\Lambda\le\frac12(ff_*+f'f'_*)$, it follows from \eqref{e:eq:squareex} that
\begin{equation}\label{e:eq:RD}
\mathfrak D\le2\,\mathfrak D_\varphi+C\,\varepsilon^2,\qquad\mathfrak D_\varphi\le2\,\mathfrak D+C\,\varepsilon^2\le C\,R^{-16} .
\end{equation}
\emph{So near the flow we expect in $\mathfrak D$ a part of the order $\varepsilon^2$ that belongs to the flow itself.} We show that this part comes only from $M_b\varphi/\bar\theta$, which has a Gaussian weight. Let
\[
G_1=f-M_b-\bar\theta^{-1}M_b\,\varphi,\qquad\mathsf t=\mathfrak D_\varphi+\varepsilon^4 .
\]
So $\mathsf t\le CR^{-16}$ and $\mathsf N\le C\mathsf t$.
\begin{lemma}\label{e:lem:Rtail}
Let $c_2>0$ be a constant. There is a constant $A_1$ such that at the points of $\mathcal G$ for small $\varepsilon$, with $C$ depending on $c_2$,
\[
\int_{\{|v-U_b|\ge c_2R\}}\ang v\,\bigl((1+|\log f|)\,f+M_b\bigr)\dd v\le C\,\mathsf t,\qquad\int_{\{f\ge A_1\}}\ang v\,f\log f\dd v\le C\,\mathsf t .
\]
\end{lemma}
\begin{proof}
For $M_b$ the claim is clear. For $f$ we go through the proofs of Lemmas~\ref{e:lem:Atail} and~\ref{e:lem:Abig}, which give this with $\mathfrak D$ in place of $\mathfrak D_\varphi$. We use the units of $g$, and $\varphi$ is taken at the velocities in the units of $f$ that belong to the ones of $g$. (Where both products are zero, all integrands are zero. The factor $\rho\,r_b^{-3}$ between $f$ and $g$ is between two constants and changes only the constant $A_1$.) Let $\lambda=\log\frac{g'g'_*}{gg_*}$, let $\Lambda$ be the logarithmic mean of $g'g'_*$ and $gg_*$, and $\eta=\sup|\Delta\varphi|/\bar\theta\le C\varepsilon R^3$. The integrand of $\mathfrak D_\varphi$ is $\frac14|v-w|\,\Lambda\,(\lambda-\bar\theta^{-1}\Delta\varphi)^2$. Since $\mathsf h[a|b]\le(a-b)\log\frac ab$,
\[
\mathsf h[gg_*|g'g'_*]\le\Lambda\lambda^2\le2\,\Lambda\,(\lambda-\bar\theta^{-1}\Delta\varphi)^2+\eta^2\,(gg_*+g'g'_*).
\]
\emph{Fast particles.} We integrate this over the set $\mathcal S_j$ in the proof of Lemma~\ref{e:lem:Atail}. By \eqref{e:eq:Alogsum} $\mathsf h[A_j|B_j]$ is at most the part of $8\,\mathfrak D_\varphi$ that belongs to $\mathcal S_j$ plus $\eta^2(A_j+B_j)$. Here $A_j\le2\omega_j$ and $B_j\le C4^{-j}\bar\omega_j$. So the only new terms in that proof are $C\eta^2(\omega_j+4^{-j}\bar\omega_j)$. Their sum over $j\ge J$ is at most $C\eta^2X_J+C\eta^2\,4^{-J}\omega_{J-1}$. For small $\varepsilon$ the first part is absorbed, and the second one is smaller than the term $J\,2^{-J}\omega_{J-1}$ that is there already. So the induction is the same, and Lemma~\ref{e:lem:Atail} holds with $\mathfrak D_\varphi$.

\emph{Dense beams.} In the proof of Lemma~\ref{e:lem:Abig} $v$ is fixed with $g(v)\ge A_1$, and for the $w$ and $\sigma$ that are used there $gg_*\ge c\,g(v)$ and $g'g'_*\le s_0^2$. So $|\lambda|\ge\frac12\log g(v)\ge2\eta$, if $A_1$ is large, and $(\lambda-\bar\theta^{-1}\Delta\varphi)^2\ge\frac14\lambda^2$. Hence the lower bound $c\,g(v)\log g(v)$ holds for the integrand of $\mathfrak D_\varphi$ too. The second claim in Lemma~\ref{e:lem:Abig} follows from this and from the bound for the fast particles, as there. We use it for one number $N$ with $R^{-N}\le\varepsilon^4$, for example $N=1600$.
\end{proof}
\begin{lemma}\label{e:lem:Rone}
Let $\mathsf p=R^{12}\,\mathsf t+\varepsilon R^6\,\mathsf t^{1/2}+\varepsilon^2+\varepsilon\,\mathsf e^{1/2}$. At the points of $\mathcal G$ we have for small $\varepsilon$
\begin{equation}\label{e:eq:Rone}
\int_{\mathsf B_0}\ang v^4\,|G_1|\dd v\le C\,\bigl(\mathsf t^{1/2}+\varepsilon^2+\varepsilon\,\mathsf e^{1/2}\bigr),\qquad\int_{\mathsf B_0}\ang v\,\mathsf h[f|M_b]\dd v\le C\,\mathsf p .
\end{equation}
\end{lemma}
\emph{The first inequality contains no power of $R$. In the second one the powers of $R$ stand only at the entropy production $\mathfrak D_\varphi$ after the correction,} up to the harmless number $\varepsilon^4$. We shall multiply $\mathsf p$ by $\varepsilon$, and for every $\kappa\in(0,1)$
\begin{equation}\label{e:eq:Rp}
\varepsilon\,\mathsf p\le(\kappa+\varepsilon R^{12})\,\mathfrak D_\varphi+C_\kappa\,\bigl(\varepsilon^3+\varepsilon^2\,\mathsf e^{1/2}\bigr).
\end{equation}
\begin{proof}
Let $\mathsf Y_1$ be the first integral. (The letter $\mathsf Y$ without an index is the displacement.) By \eqref{e:eq:BG} it is small.

\emph{Duality.} Let $\psi$ be a function with $|\psi|\le C\ang v^4$ and $\psi=0$ outside of $\mathsf B_0$, let $\nu_b$ be the frequency of the collisions for $M_b$, and $\norm\psi_*=(\int\nu_b^{-1}M_b\psi^2\dd v)^{1/2}$. As in the proof of Lemma~\ref{e:lem:Anear} let $\mathcal L_{M_b}\zeta=(1-\mathbf\Pi)\psi$ with $\mathbf\Pi\zeta=0$, where $\mathbf\Pi$ is the projection for $M_b$, and $\zeta_R=\zeta\,\mathbf 1_{\mathsf B_0}$. Then $|\zeta|\le C\ang v^3$ and $\int\nu_bM_b\zeta^2\le C\norm\psi_*^2$, and with Lemma~\ref{e:lem:Rtail} for the tails we get as there
\[
\int G\,\psi\dd v=-\int Q(f,f)\,\zeta_R\dd v+\int Q(G,G)\,\zeta_R\dd v+O(R^3\,\mathsf t).
\]
Let $\mathsf X=f'f'_*-ff_*$. By \eqref{e:eq:weak}
\begin{equation}\label{e:eq:Rsplit}
-\int Q(f,f)\,\zeta_R\dd v=\frac14\int|v-w|\,\bigl(\mathsf X-\bar\theta^{-1}\Lambda\,\Delta\varphi\bigr)\,\Delta\zeta_R+\frac1{4\bar\theta}\int|v-w|\,\Lambda\,\Delta\varphi\,\Delta\zeta_R .
\end{equation}
By the Cauchy--Schwarz inequality the first integral is at most $\mathfrak D_\varphi^{1/2}(\int|v-w|\,ff_*\,(\Delta\zeta_R)^2)^{1/2}$. \emph{The second one is the part of $G$ that we subtract.} For, with $M_bM_{b*}$ in place of $\Lambda$ it is equal to
\[
\frac1{\bar\theta}\int M_b\,\varphi\,\mathcal L_{M_b}\zeta_R\dd v=\frac1{\bar\theta}\int M_b\,\varphi\,\psi\dd v+O\bigl(\varepsilon\,(\mathsf e^{1/2}+\mathsf N)\norm\psi_*+\mathsf N\bigr).
\]
Indeed, where $\varphi\ne0$, we have $|v-U_b|\le\frac12Rr_b$ and $|\mathcal L_{M_b}(\zeta-\zeta_R)|\le\mathsf N$. And the integral of $M_b\varphi\,\mathbf\Pi\psi$ is at most $C\varepsilon(\mathsf e^{1/2}+\mathsf N)\norm\psi_*$, because the integrals of $\hat M\varphi$ with $1$, $v$ and $|v|^2$ are $\mathsf N$ by Lemma~\ref{e:lem:Rcancel} and the parameters of $M_b$ and $\hat M$ differ at most by $C(\mathsf e^{1/2}+\mathsf N)$.

\emph{The error in this replacement.} The number $\Lambda$ lies between $ff_*$ and $f'f'_*$, and $M_bM_{b*}=M_b'M_{b*}'$. So $|\Lambda-M_bM_{b*}|\le|ff_*-M_bM_{b*}|+|f'f'_*-M_b'M_{b*}'|$, and by the symmetry of the collisions the error is at most
\[
C\int|v-w|\,\bigl|ff_*-M_bM_{b*}\bigr|\,|\Delta\varphi|\,|\Delta\zeta_R|,\qquad ff_*-M_bM_{b*}=GM_{b*}+M_bG_*+GG_* .
\]
We insert $G=\bar\theta^{-1}M_b\varphi+G_1$. In the terms without $G_1$ all functions have the weight $M_bM_{b*}$, and by the Cauchy--Schwarz inequality they are at most $C\varepsilon^2(\int\nu_bM_b\zeta^2)^{1/2}\le C\varepsilon^2\norm\psi_*$. In the other ones we use $|\Delta\varphi|\,|\Delta\zeta_R|\le C\varepsilon(\ang v_R^6+\ang w_R^6)$, the first inequality in \eqref{e:eq:Rsix}, which holds for $M_b$, $|G|$ and $M_b|\varphi|$ too, and
\[
\int\ang v\ang v_R^6\,|G_1|\dd v\le C\,(R^3\,\mathsf Y_1+R^6\,\mathsf t).
\]
So they are at most $C\varepsilon(R^3\mathsf Y_1+R^6\mathsf t)$. In the same way the integral of $Q(G,G)\zeta_R$ is at most $C\varepsilon^2\norm\psi_*$ for the products of $M_b\varphi$ with itself, and $C(\varepsilon+\mathsf Y_1+R^3\mathsf t)(\mathsf Y_1+R^3\mathsf t)$ for the rest. Altogether, since $R^3\mathsf t$ and $\varepsilon R^3$ are at most one,
\begin{equation}\label{e:eq:Rdual}
\Bigl|\int G_1\,\psi\dd v\Bigr|\le\mathfrak D_\varphi^{1/2}\Bigl(\int|v-w|\,ff_*\,(\Delta\zeta_R)^2\Bigr)^{1/2}+C\,(\varepsilon^2+\varepsilon\,\mathsf e^{1/2})\norm\psi_*+C\,\bigl(\mathsf Y_1^2+\varepsilon R^3\,\mathsf Y_1+R^3\,\mathsf t\bigr).
\end{equation}

\emph{The first claim.} Let $\psi=\ang v^4\operatorname{sgn}(G_1)\,\mathbf 1_{\mathsf B_0}$. By \eqref{e:eq:Rsix} the integral with $(\Delta\zeta_R)^2$ is at most $C$. So $\mathsf Y_1\le C\mathfrak D_\varphi^{1/2}+C(\varepsilon^2+\varepsilon\mathsf e^{1/2})+C(\mathsf Y_1+\varepsilon R^3)\mathsf Y_1+CR^3\mathsf t$. The third term is absorbed, and $R^3\mathsf t\le\mathsf t^{1/2}$. In particular
\begin{equation}\label{e:eq:Rq}
\mathsf Y_1^2+\varepsilon R^3\,\mathsf Y_1+R^3\,\mathsf t\le C\,\mathsf p .
\end{equation}

\emph{Where $f$ is large.} Let $\mathsf V_+=\{v\in\mathsf B_0:f\ge2M_b\}$ and $\mathsf j=\int_{\mathsf V_+}\ang v^4G\dd v$. In $\mathsf V_+$ we have $M_b\le G$ and $|\varphi|/\bar\theta\le C\varepsilon R^3\le\frac12$. So $G_1\ge\frac12G$ there. Let $\psi=\ang v^4\mathbf 1_{\mathsf V_+}$. Then $\norm\psi_*^2\le CR^3\mathsf j$, and as in \eqref{e:eq:Abracket}
\begin{equation}\label{e:eq:Rbracket}
\int|v-w|\,ff_*\,(\Delta\zeta_R)^2\le C\norm\psi_*^2+C\,R^6\,(\mathsf j+\mathsf t).
\end{equation}
We insert this in \eqref{e:eq:Rdual}. With \eqref{e:eq:Rq}
\[
\tfrac12\,\mathsf j\le C\,\mathfrak D_\varphi^{1/2}R^3\,(\mathsf j+\mathsf t)^{1/2}+C\,(\varepsilon^2+\varepsilon\,\mathsf e^{1/2})\,R^{3/2}\,\mathsf j^{1/2}+C\,\mathsf p\le\tfrac14\,\mathsf j+C\,R^6\,\mathsf t+C\,R^3\,(\varepsilon^4+\varepsilon^2\,\mathsf e)+C\,\mathsf p .
\]
Since $R^3\varepsilon\le1$, this gives $\mathsf j\le C\mathsf p$. In $\mathsf V_+$ we have $\mathsf h[f|M_b]\le f\log\frac f{M_b}\le CG(\ang v^2+\log^+f)$. So with Lemma~\ref{e:lem:Rtail}, for $f\ge A_1$, the part of the second integral in \eqref{e:eq:Rone} over $\mathsf V_+$ is at most $C(\mathsf j+\mathsf t)\le C\mathsf p$.

\emph{Where $f$ is not large.} In $\mathsf B_0\setminus\mathsf V_+$ we have $|G|\le M_b$, so $|G_1|\le2M_b$ and
\[
\mathsf h[f|M_b]\le\frac{G^2}{M_b}\le\frac2{\bar\theta^2}\,M_b\,\varphi^2+\frac{2\,G_1^2}{M_b} .
\]
\emph{The integral of $\ang vM_b\varphi^2$ is at most $C\varepsilon^2$, without a power of $R$.} Let $\psi=\ang vG_1/M_b$ in this set and zero else, and $\mathsf y_2=\int G_1\psi\dd v$. Then $|\psi|\le2\ang v$ and $\norm\psi_*^2\le C\mathsf y_2$, and \eqref{e:eq:Rdual}, \eqref{e:eq:Rbracket} and \eqref{e:eq:Rq} give
\[
\mathsf y_2\le C\,\mathfrak D_\varphi^{1/2}\bigl(\mathsf y_2+R^6\,(\mathsf j+\mathsf t)\bigr)^{1/2}+C\,(\varepsilon^2+\varepsilon\,\mathsf e^{1/2})\,\mathsf y_2^{1/2}+C\,\mathsf p\le\tfrac12\,\mathsf y_2+C\,\mathsf p,
\]
because $\mathfrak D_\varphi^{1/2}(R^6\mathsf j)^{1/2}\le R^6\mathsf t+\mathsf j$. This proves the second claim.

\emph{Proof of} \eqref{e:eq:Rp}. We have $\varepsilon\cdot\varepsilon R^6\mathsf t^{1/2}\le\kappa\,\mathsf t+C_\kappa\varepsilon^4R^{12}$, and $\varepsilon R^{12}\le1$.
\end{proof}

\subsection{The pointwise bound}\label{e:sec:Rpoint}
Let $\mathfrak D^\sharp=\mathfrak D_\varphi$ on $\mathcal G$ and $\mathfrak D^\sharp=\mathfrak D$ else.
\begin{proposition}\label{e:prop:Rpoint}
For small $\varepsilon$ we have at almost every point
\[
\mathsf T\le-c\,\mathfrak D^\sharp+C\,\varepsilon\,(\mathsf e+\mathsf z^2\,\mathbf 1_S)+C\,\varepsilon^2R^6\,\rho^2\,r_b\,\mathbf 1_{\{\mathsf e\ge\kappa_0\}}+C\,\bigl(\varepsilon^2\,(\mathsf e^{1/2}+\mathsf z)+\varepsilon^3\bigr)\,\mathbf 1_{S\cap\{\mathsf e<\kappa_0\}},
\]
and $\mathfrak D\le2\,\mathfrak D^\sharp+C\,\varepsilon^2\,\mathbf 1_{S\cap\{\mathsf e<\kappa_0\}}$.
\end{proposition}
\begin{proof}
Outside of $S$ all derivatives of the parameters and $\varphi$ are zero, and $\mathsf T=-\bar\theta\mathfrak D$. Let $(t,x)\in S$.

\emph{Case 1: $(t,x)\notin\mathcal G$.} By \eqref{e:eq:BT2}, by $|\Delta\varphi|\le C\varepsilon R^3$ and by Lemma~\ref{e:lem:Atail}
\[
|\mathsf T_2|\le\tfrac14\bar\theta\,\mathfrak D+C\,\varepsilon^2R^6\,\rho^2\,r_b\,(1+\mathfrak D(g)),\qquad|\mathsf T_3|\le C\,\varepsilon^2R^3\Bigl(\int\ang vf\dd v+\rho^2\,r_b\,(1+\mathfrak D(g))\Bigr).
\]
The parts with $\rho^2r_b\,\mathfrak D(g)=\mathfrak D$ are absorbed. If $\mathsf e\ge\kappa_0$, the integral of $\ang vf$ is at most $C\mathsf e$, $|\mathsf B|\le C\varepsilon\,\mathsf e$ by Lemma~\ref{e:lem:FB}, and $|\mathsf T_1|\le\delta\,\mathfrak D+C(\delta)\,\varepsilon^2\rho^2r_b$ by Lemma~\ref{e:lem:Fflux}. If $\mathsf e<\kappa_0$ and $\mathfrak D(g)\ge R^{-16}$, then $\rho$ and $r_b$ are between two constants and $1\le CR^{16}\,\mathfrak D$. So all these terms, except the first one in the bound for $\mathsf T_2$, are at most $C\varepsilon R^{22}\mathfrak D$ by Corollary~\ref{e:cor:Aflux}, and $\mathsf B\le C\varepsilon R^{16}\mathfrak D+C\varepsilon(\mathsf e+\mathsf z^2)$ by \eqref{e:eq:Fsigma}, because $|\sigma|\le C$ there. For small $\varepsilon$ this is absorbed.

\emph{Case 2: $(t,x)\in\mathcal G$.} We follow Case 3 in the proof of Proposition~\ref{e:prop:Bpoint}, but we split $G$ as in Section~\ref{e:sec:Rone}. We call a number \emph{admissible} if for every $\kappa\in(0,1)$ it is at most $(\kappa+C\varepsilon R^{12})\,\mathfrak D_\varphi+C_\kappa(\varepsilon\,\mathsf e+\varepsilon\,\mathsf z^2+\varepsilon^2(\mathsf e^{1/2}+\mathsf z)+\varepsilon^3)$. By \eqref{e:eq:Rp} $\varepsilon\mathsf p$ is admissible, and $\varepsilon\mathsf t$, $\varepsilon^2R^6\mathsf t^{1/2}$ and $\varepsilon\mathsf e^{1/2}\mathsf t^{1/2}$ are admissible too. It is enough to show that $\mathsf T+\bar\theta\,\mathfrak D_\varphi$ is at most an admissible number. From $G=\bar\theta^{-1}M_b\varphi+G_1$, \eqref{e:eq:Rone}, Lemma~\ref{e:lem:Rtail} and \eqref{e:eq:Bpar} we have
\begin{equation}\label{e:eq:Rdiff}
\begin{gathered}
\int\ang v\ang v_R^3\,|G|\dd v\le C\,(\varepsilon+\mathsf t^{1/2}),\qquad\int\ang v\ang v_R^6\,|G|\dd v\le C\,(\varepsilon+\varepsilon R^3\,\mathsf e^{1/2}+R^6\,\mathsf t^{1/2}),\\
\int\ang v\ang v_R^6\,|M_b-\hat M|\dd v\le C\,(\mathsf e^{1/2}+\mathsf N).
\end{gathered}
\end{equation}

\emph{The square.} By \eqref{e:eq:squareex} $-\bar\theta\,\mathfrak D+2\mathsf T_2\le-\bar\theta\,\mathfrak D_\varphi+\mathsf A_f$. With Lemma~\ref{e:lem:Rcancel} we get
\begin{equation}\label{e:eq:RT}
\mathsf T\le-\bar\theta\,\mathfrak D_\varphi+(\mathsf A_f-\mathsf A_{\hat M})-\int(f-\hat M)\,\mathcal T\varphi\dd v+\bigl(\mathsf T_1-\mathsf T_2+\mathsf B\bigr)+C\,\varepsilon^2(\mathsf e^{1/2}+\mathsf z)+\mathsf N .
\end{equation}
Since $(\Delta\varphi)^2\le C\varepsilon^2(\ang v_R^6+\ang w_R^6)$ and $|\mathcal T\varphi|\le C\varepsilon^2\ang v\ang v_R^3$, the second and the third term are by \eqref{e:eq:Rsix} and \eqref{e:eq:Rdiff} at most $C\varepsilon^2(\mathsf e^{1/2}+\varepsilon+R^6\mathsf t^{1/2})+\mathsf N$, because $\varepsilon R^3\le1$, and this is admissible.

\emph{The flux of entropy.} In $\mathsf B_0$ we have $f\log f=M_b\log M_b+G\,(\log M_b+1)+\mathsf h[f|M_b]$. By Lemma~\ref{e:lem:Rtail} the velocities outside of $\mathsf B_0$ contribute at most $C\mathsf t$ to the integral of $(v_1-u)f\log f$, and $|U-U'|\le C\mathsf t$ for the mean velocity $U$ of $f$, because $G$ is orthogonal to $1$ and $v$ on $\mathsf B_0$. So with $\mathsf q_b=\int_{\mathsf B_0}\frac12c_1|c|^2f\dd v$ we get as in the proof of \eqref{e:eq:Aiii}, but with \eqref{e:eq:Rone} in place of \eqref{e:eq:Aii},
\[
\mathsf T_1=-\frac{\rho\,\partial_y\bar\theta}{\theta'}\,\mathsf q_b+O(\varepsilon\,\mathsf p).
\]

\emph{The collisions.} Since $Q(M_b,M_b)=0$, we have
\[
-\mathsf T_2=2\int Q(\hat M,G)\,\varphi\dd v+2\int Q(M_b-\hat M,G)\,\varphi\dd v+\int Q(G,G)\,\varphi\dd v .
\]
By \eqref{e:eq:Rdiff} the second integral is at most $C\varepsilon(\mathsf e^{1/2}+\mathsf N)(\varepsilon+\mathsf t^{1/2})$ and the third one at most $C\varepsilon(\varepsilon+\mathsf t^{1/2})^2$. Both are admissible. The first one is $-\int G\,\mathcal L_{\hat M}\varphi\dd v$. As in Section~\ref{e:sec:Bpoint}, with Lemma~\ref{e:lem:Rtail} for the tails, it is equal to $\int_{\mathsf B_0}G\,\mathsf b_1\dd v+O(\varepsilon R^3\mathsf t)$, and with
\[
\sigma_b=\int_{\mathsf B_0}\bigl(c_1^2-\tfrac13|c|^2\bigr)f\dd v,\qquad\Pi_i=\int_{\mathsf B_0}c_1c_if\dd v
\]
the computation there gives
\[
\int_{\mathsf B_0}G\,\mathsf b_1\dd v=\mathsf b\,\sigma_b+\frac{\bar\rho\,\partial_y\bar\theta}{\bar\theta}\bigl(\mathsf q_b+(U'_1-u^{\mathrm E})\,\sigma_b+U'_2\Pi_2+U'_3\Pi_3\bigr)+\varepsilon\,\mathsf N ,
\]
with $\mathsf b$ at the point $(t,y(t,x))$. By \eqref{e:eq:Aiv} and \eqref{e:eq:RD} $|\sigma_b|+|\mathsf q_b|+|\Pi_i|\le C(\mathfrak D^{1/2}+\mathsf N)\le C(\mathsf t^{1/2}+\varepsilon)$, and the differences of the parameters are at most $C(\mathsf e^{1/2}+\mathsf N)$. So $\mathsf T_1-\mathsf T_2$ is equal to $\mathsf b\,\sigma_b$ up to an admissible number.

\emph{The macroscopic terms.} In the proof of Lemma~\ref{e:lem:FB} all linear terms in $\mathsf B$ cancel except the stress $\sigma=P-p$, that is,
\[
\mathsf B\le-\partial_xu^{\mathrm E}\,\sigma+C\,\varepsilon\,(\mathsf e+\mathsf z^2).
\]
By the last inequality in \eqref{e:eq:Fmom} the velocities outside of $\mathsf B_0$ contribute at most $C\mathsf e+\mathsf N$ to $\sigma$, and $|U-U'|\le C\mathsf t$. So $|\sigma-\sigma_b|\le C(\mathsf e+\mathsf t)$. Moreover $|\mathsf b(t,y)-\partial_xu^{\mathrm E}|\le C\varepsilon\,\mathsf z$, and $\varepsilon\,\mathsf z\,|\sigma_b|\le C\varepsilon\,\mathsf z\,(\mathsf t^{1/2}+\varepsilon)$ is admissible. Hence \emph{the stress cancels}, and $\mathsf T_1-\mathsf T_2+\mathsf B$ is at most an admissible number. We insert this in \eqref{e:eq:RT}, choose $\kappa$ small and then $\varepsilon$ small. The last claim is \eqref{e:eq:RD} on $\mathcal G$ and trivial else.
\end{proof}

\subsection{Proof of the upper bound}\label{e:sec:Rproof}
Existence and uniqueness are contained in Proposition~\ref{e:prop:Flow}. Let $H_0=H(f_0|M^{\mathrm E}(0))$. If $H_0\ge\varepsilon$, then this proposition gives the bound $C(H_0+\varepsilon)\le2CH_0$. If $\varepsilon\ge\varepsilon_2$ with a constant $\varepsilon_2$, then $\varepsilon\le\varepsilon_2^{-1}\varepsilon^2$, and it gives the claim too. So let $H_0\le\varepsilon\le\varepsilon_2$ with a small $\varepsilon_2$, and let $h=H_0/\varepsilon\le1$. In the units of the mean free path \eqref{e:eq:Fend} gives on $[0,T/\varepsilon]$
\begin{equation}\label{e:eq:Rfirst}
\mathcal E(t)\le C,\qquad\mathsf D=\int_0^t\!\int\mathfrak D\dd x\dd s\le C .
\end{equation}
Let $\mathcal E_*=\sup_{[0,t]}\mathcal E$ and $\mathsf d_t=\int_0^t\int\mathfrak D^\sharp\dd x\dd s$. We integrate Proposition~\ref{e:prop:Rpoint} over $[0,t]$.

\emph{Far from the reference.} We go through the proof of Lemma~\ref{e:lem:Fdense} with $\Lambda=\varepsilon^{-1/2}$ for the set where $\mathsf e\ge\kappa_0$. Where $\rho\le C_1\Lambda$, we have $\varepsilon^2R^6\rho^2r_b\le C\varepsilon^{3/2}R^6\,\mathsf e\le C\varepsilon\,\mathsf e$. Where $\rho\ge C_1\Lambda$, we use Lemma~\ref{e:lem:Adense} with $m\le C\mathcal E_*\le C$ and $m_1\le C\mathcal E_*$. This part contributes at most
\[
C\,\varepsilon^2R^6\bigl(m^2+(1+m)^2\,\mathsf D+\varepsilon^{-1/2}\,\varepsilon^{-1}\mathcal E_*\bigr)\le C\,\varepsilon^{1/2}R^6\,\mathcal E_*+C\,\varepsilon .
\]
\emph{Here we have used the first pass:} without \eqref{e:eq:Rfirst} the factor $R^6$ would do harm.

\emph{Near the reference.} By \eqref{e:eq:Rfirst} the set $S(s)\cap\{\mathsf e<\kappa_0\}$ has at most the length $C/\varepsilon$, because $S(s)$ is contained in an interval of the length $C(\varepsilon^{-1}+\mathcal E_*)$ by the proof of Lemma~\ref{e:lem:FZ}. By this lemma the integral of $\mathsf z^2\mathbf 1_S$ over $x$ is at most $C\mathcal E_*$. So by the Cauchy--Schwarz inequality
\[
\varepsilon^2\int_0^t\!\int_{S\cap\{\mathsf e<\kappa_0\}}(\mathsf e^{1/2}+\mathsf z)\dd x\dd s\le C\,\varepsilon^2\cdot\frac T\varepsilon\cdot\Bigl(\frac{\mathcal E_*}\varepsilon\Bigr)^{1/2}=C\,(\varepsilon\,\mathcal E_*)^{1/2}\le\tfrac18\,\mathcal E_*+C\,\varepsilon,
\]
and the term with $\varepsilon^3$ contributes at most $C\varepsilon^3\cdot\varepsilon^{-2}=C\varepsilon$. \emph{This is the size of the errors that belong to the flow itself.}

\emph{The correction.} Let $\mathsf e<\kappa_0$. Since $\ang v_R^3\le2R\ang v^2$, the function $s=c\min\{\mathsf e^{1/2},R^{-1}\}\,\ang v_R^3$ with a small constant $c$ is allowed in \eqref{e:eq:Cyoung}. So \eqref{e:eq:Cyoung} gives
\begin{equation}\label{e:eq:Rweight}
\int\ang v_R^3\,|f-\hat M|\dd v\le C\,(\mathsf e^{1/2}+R\,\mathsf e).
\end{equation}
(For $\mathsf e=0$ we have $f=\hat M$.)
By Lemma~\ref{e:lem:Rcancel} the integral of $\hat M\varphi$ is at most $\mathsf N$, and so $|\int f\varphi\dd v|\le C\varepsilon(\mathsf e^{1/2}+R\,\mathsf e)\mathbf 1_S+\mathsf N\,\mathbf 1_S$. For $\mathsf e\ge\kappa_0$ the integral of $f\varphi$ is at most $C\varepsilon R^3\rho\le C\varepsilon R^3\,\mathsf e$. Hence
\[
|\mathcal C(s)|\le C\,\varepsilon\,\Bigl(\frac{\mathcal E_*}\varepsilon\Bigr)^{1/2}+C\,\varepsilon R^3\,\mathcal E_*+\mathsf N\le\tfrac1{16}\,\mathcal E_*+C\,\varepsilon\qquad(0\le s\le t).
\]

\emph{Conclusion.} We insert all this in \eqref{e:eq:Rbal}. For small $\varepsilon_2$
\[
\mathcal E(t)+c\,\mathsf d_t\le\mathcal E(0)+\tfrac12\,\mathcal E_*(t)+C\,\varepsilon+C\,\varepsilon\int_0^t\mathcal E_*(s)\dd s .
\]
The right side does not decrease in $t$. So $\mathcal E_*(t)\le2\mathcal E(0)+C\varepsilon+C\varepsilon\int_0^t\mathcal E_*\dd s$, and Gronwall's inequality on the interval $[0,T/\varepsilon]$ gives $\mathcal E_*\le C(\mathcal E(0)+\varepsilon)\le C(h+\varepsilon)$. By Lemma~\ref{e:lem:FZ} and \eqref{e:eq:Cthree}, as in Step 3 of Section~\ref{e:sec:Fproof}, the entropy relative to $M^{\mathrm E}(t)$ is at most $C\mathcal E_*$. We multiply by $\varepsilon$, and \eqref{e:eq:Flow} is proved.\hfill\qed

\subsection{No solution is closer to the flow}\label{e:sec:Rlow}
\begin{proposition}\label{e:prop:Rlow}
If the smooth flow is not constant, there are $c>0$ and $\varepsilon_0>0$, depending only on the flow and on $T$, such that for $\varepsilon\le\varepsilon_0$ and for all $f_0$ as in Theorem~\ref{e:thm:Flow}
\[
\sup_{0\le t\le T}H\bigl(f(t)\,|\,M^{\mathrm E}(t)\bigr)\ge c\,\varepsilon^2 .
\]
\end{proposition}
\begin{proof}
\emph{The flow does not solve the free equation.} As in the proof of Lemma~\ref{e:lem:Rcancel} $(\partial_t+v_1\partial_x)M^{\mathrm E}$ is equal to $M^{\mathrm E}/\theta^{\mathrm E}$ times
\[
\partial_xu^{\mathrm E}\,\bigl(c_1^2-\tfrac13|c|^2\bigr)+\frac{\partial_x\theta^{\mathrm E}}{\theta^{\mathrm E}}\,c_1\bigl(\tfrac12|c|^2-\tfrac52\theta^{\mathrm E}\bigr),\qquad c=v-u^{\mathrm E}e_1 .
\]
If this were zero everywhere, $u^{\mathrm E}$ and $\theta^{\mathrm E}$ would not depend on $x$. Then $u^{\mathrm E}$ is constant, because it is constant for large $|x|$, and the equation for the momentum gives $\partial_x\rho^{\mathrm E}=0$. So the flow is constant. Hence there are smooth functions $\zeta(t,x)$ and $\psi(v)$ with compact supports in $(0,T)\times\R$ and in $\R^3$ and
\[
\ell=\iiint\zeta\,\psi\,(\partial_t+v_1\partial_x)M^{\mathrm E}\dd v\dd x\dd t\ne0 .
\]
They depend only on the flow. Let the supremum in the claim be $\delta\varepsilon^2$. We may suppose that $\delta\le1$. In the units of the mean free path the entropy of $f$ relative to $M^{\mathrm E}$ is at most $\delta\varepsilon$ at all times, and $\zeta$ becomes the function $\zeta(\varepsilon t,\varepsilon x)$, for which we write again $\zeta$. We test the equation with $\zeta\psi$ and get
\begin{equation}\label{e:eq:Rtest}
\frac{|\ell|}\varepsilon\le\Bigl|\iiint(f-M^{\mathrm E})(\partial_t+v_1\partial_x)(\zeta\psi)\dd v\dd x\dd t\Bigr|+C\iint_{\operatorname{supp}\zeta}\Bigl|\int Q(f,f)\,\psi\dd v\Bigr|\dd x\dd t .
\end{equation}
Let $\mathsf e=\int\mathsf h[f|M^{\mathrm E}]\dd v$. The support of $\zeta$ has at most the length and the duration $C/\varepsilon$. By \eqref{e:eq:Lmoments} and the Cauchy--Schwarz inequality the first term is at most
\[
C\,\varepsilon\cdot\frac1\varepsilon\cdot\Bigl(\delta\varepsilon+\varepsilon^{-1/2}(\delta\varepsilon)^{1/2}\Bigr)\le C .
\]
\emph{Where $\mathsf e\le1$,} we use $Q(M^{\mathrm E},M^{\mathrm E})=0$. So the integral of $Q(f,f)\psi$ is at most $C\int|v-w|\,|ff_*-M^{\mathrm E}M^{\mathrm E}_*|\le C\,\mathsf e^{1/2}$, and this contributes at most $C\varepsilon^{-1}\cdot\varepsilon^{-1/2}(\delta\varepsilon)^{1/2}=C\delta^{1/2}\varepsilon^{-1}$ to \eqref{e:eq:Rtest}.

\emph{Where $\mathsf e>1$,} the integral of $Q(f,f)\psi$ is at most $C\int|v-w|\,ff_*\le C(\rho^2r_b+\mathfrak D)$ by Lemma~\ref{e:lem:Atail}. The entropy of the datum is at most $\varepsilon^2\le\varepsilon$ in the original units, and we suppose that $\varepsilon_0\le\varepsilon_2$. So \eqref{e:eq:Rfirst} holds. Hence the part with $\mathfrak D$ is at most $C$. For $\rho^2r_b$ we go once more through the proof of Lemma~\ref{e:lem:Fdense} with $\Lambda=\varepsilon^{-1/2}$, now with $M^{\mathrm E}$ in place of $\hat M$. (This proof uses of $\hat M$ only that its parameters are in a compact set.) Where $\rho\le C_1\Lambda$, we have $\rho^2r_b\le C\varepsilon^{-1/2}\mathsf e$, and the integral is at most $C\varepsilon^{-1/2}\cdot\varepsilon^{-1}\cdot\delta\varepsilon\le C\varepsilon^{-1/2}$. Where $\rho\ge C_1\Lambda$, it is at most $C(m^2+(1+m)^2\,\mathsf D+\varepsilon^{-1/2}\cdot\varepsilon^{-1}\cdot\delta\varepsilon)\le C\varepsilon^{-1/2}$ by Lemma~\ref{e:lem:Adense}.

Altogether $|\ell|\le C(\delta^{1/2}+\varepsilon^{1/2})$. If $\varepsilon_0$ is small, then $C\varepsilon^{1/2}\le\frac12|\ell|$, and $\delta\ge c$.
\end{proof}
Since the supremum is also at least $H_0$, this proves \eqref{e:eq:Flowlow}, and the proof of Theorem~\ref{e:thm:Flow} is complete. \emph{So if the flow is not constant and $\varepsilon\le\varepsilon_0$, the largest distance from the flow is known for all data up to a constant factor:} it is of the order $H_0+\varepsilon^2$.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}